\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,longtable,array,indentfirst}
\usepackage{xcolor,listings}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathfrak D}
\newcommand{\Mt}{\mathcal M_\Theta}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Newt}{\operatorname{Newt}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\htg}{\operatorname{ht}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\eps}{\varepsilon}
\newcommand{\gb}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}
\title{Finite quantum theta functions for skew-symmetrizable seeds}
\author{Qiyue Tang}
\date{2 December 2026}
\begin{document}
\maketitle
\begingroup\renewcommand{\thefootnote}{}\endgroup
\begin{abstract}
For integral compatible skew-symmetrizable seeds, finite quantum theta functions form a bar-invariant, mutation-compatible basis of an algebra between the cluster and upper cluster algebras. We prove parity, positivity of highest coefficients, valuative independence, and unit Newton vertex coefficients, with independence preserved by base change. We obtain upper theta bases for large cluster complexes, reddening classes, and Markov matrices and their one-way acyclic extensions.
In mutation-acyclic classes, these are also bases of the cluster algebra. Further results include freezing and specialization criteria and a Chebyshev theta subalgebra in a mixed-sign extension.
\end{abstract}

\begingroup
\color{blue}
\section*{AI use and scholarly credit}
The results of this paper were developed through AI-assisted exploration, drawing on our earlier work and the research materials collected for this project. The arguments underwent multiple rounds of dialogue and review, and the manuscript was organized using the built-in mathematical writing skill.
\par
By posting this manuscript on this platform, I do not seek to assert ownership of the results or claim priority. I welcome anyone interested in preparing a finished account or checking the arguments; the eventual scholarly credit should go to those who undertake that work.
\par
\endgroup

\setcounter{tocdepth}{2}
\tableofcontents
\clearpage

\section{Introduction}
Cluster algebras were introduced by Fomin and Zelevinsky in 2001 as an
algebraic setting for total positivity and canonical bases \cite{FZ}.
Mutation gives many Laurent coordinate systems on the same field. The
Laurent phenomenon places every cluster variable in every such coordinate
ring, but does not by itself produce a basis of their intersection. A
canonical basis should contain the cluster monomials, have a labeling
independent of the initial seed, and explain multiplication and changes
of coordinates.

Fock and Goncharov's cluster ensembles, first proposed in 2003, place this
basis problem in a duality between cluster varieties and tropical points
\cite{FG}. Their duality conjectures predict canonical functions indexed
by integral points of a dual tropical space. Berenstein and Zelevinsky's
quantum cluster algebras \cite{BZ} replace the Laurent coordinate rings
by based quantum tori. The compatibility of the exchange matrix and the
skew form makes quantum mutation possible. Different symmetrizer entries
lead to different quantum dilogarithm parameters, so the
skew-symmetrizable case retains information that disappears after setting
the quantum parameter equal to one.

Gross--Hacking--Keel--Kontsevich construct classical theta functions by
broken lines in consistent scattering diagrams \cite{GHKK}. Their
construction gives formal functions for every tropical label and a
middle algebra spanned by the Laurent-finite functions. Under geometric
hypotheses, including enough global monomials on the appropriate dual
variety, the construction also gives finite multiplication and finite
generation. Thus formal existence, Laurent finiteness, and finite theta
expansion are separate steps in the basis problem. These distinctions
also matter when coefficients are specialized or variables are frozen.
Reading and Stella \cite[Section 3]{ReadingStella} study an ordinary
algebra generated by theta functions and discuss its relation to
possibly infinite theta expansions. Section~\ref{sec:infinite-binary-output}
gives an explicit family of principal coefficient seeds and two
specified inputs whose product has infinitely many output labels.

Mandel's refined scattering construction \cite{Mandel} relates quantum
theta coefficients to refined tropical counts. Davison and Mandel
\cite{DM} prove strong positivity for skew-symmetric quantum cluster
data: the Laurent coefficients of theta functions and their
multiplication coefficients are nonnegative Laurent polynomials in the
quantum parameter. Positivity then detects every nonzero coefficient at
the classical value. Their Remark 4.4 also describes the initial diagrams
for skew-symmetrizable data. In that larger setting, Nakanishi
\cite[Theorem 5.10 and Corollary 5.12]{Nakanishi} exhibits nonpositive
quantum scattering coefficients. Highest-coefficient positivity and
nonvanishing at the classical value consequently require separate
arguments.

Burcroff--Lee--Mou prove universal coefficient positivity for classical
rank-two scattering and positivity for generalized cluster scattering
diagrams \cite{BLM}. We use their rank-two formulas to detect all actual
carrier multiples in the imaginary region. In the positive Euler region,
the species Hall calculation gives rigid dilogarithm factors. The
resulting two classes of ray factors remain closed under scattering.
A finite-order induction carries this description to arbitrary rank
while retaining the original exponent and charge lattices.

Two recent developments clarify the scope of this argument.
Cheung--Magee--Mandel--Muller establish classical valuative independence,
Newton vertex monicity, and theta reciprocity \cite{CMMM}. Their quantum
extension uses the positivity available in the skew-symmetric setting.
Yang and Ye study generalized quantum scattering with normalized
compatibility $\widetilde B^T\Lambda=(I,0)$ and independent reciprocal
root parameters \cite{YY}. Their classical detection result uses
positivity in those root parameters. Here the diagonal symmetrizer is
arbitrary and the coefficients remain in $\Z[v^{\pm1}]$. The proof
establishes support preservation even when individual quantum Laurent
coefficients have mixed signs.

Let $v$ be an indeterminate. We use the ordering of $\Q(v)$ determined
by its highest term. For example, $v^2-1+v^{-2}$ is positive in this
ordering. This order controls finite multiplication and valuations;
the ray-factor argument separately controls specialization at $v=1$.
Set $R=\Z[v^{\pm1}]$ and $K=\Q(v)$. A seed with $n\ge1$ mutable and $f\ge0$ frozen variables has exponent lattice $M=\Z^{n+f}$; write $M_\R=M\otimes_\Z\R$. For $m\in M$, let $X^m$ be its based quantum monomial and $\Theta_m$ its broken-line theta series. The multiplication and broken-line conventions are given in Section~\ref{sec:data}. Let $\Theta_{\rm fin}\subseteq M$ consist of the labels whose theta series has finitely many nonzero monomial coefficients in a seed chart.
Bar fixes each $X^m$, sends $v$ to $v^{-1}$, and reverses products. Define
\[
 \Mt=\bigoplus_{m\in\Theta_{\rm fin}}R\Theta_m.
\]
A normalized cluster monomial is a based monomial in any seed with nonnegative mutable exponents and arbitrary frozen exponents. Here $\A$ is the $R$-algebra generated by all mutable cluster variables and the frozen variables and their inverses in the common skew field; $\U$ is the intersection of all seed quantum tori in that skew field.

\begin{theorem}\label{thm:main}
For every integral compatible seed with positive diagonal skew-symmetrizer, the theta series have coefficients in $R$, are invariant under bar, and are transported by quantum seed mutation. Laurent finiteness is independent of the seed. The module $\Mt$ is an algebra and
\[
 \A\subseteq\Mt\subseteq\U.
\]
Its structure constants have positive highest coefficient whenever nonzero. The set $\Theta_{\rm fin}$ is closed under addition and is saturated: $km\in\Theta_{\rm fin}$ for a positive integer $k$ if and only if $m\in\Theta_{\rm fin}$.
\end{theorem}
For a nonzero finite Laurent polynomial $f=\sum_{b\in M}f_bX^b$ with $f_b\in K$, set $\supp f=\{b:f_b\ne0\}$ and $\Newt(f)=\conv(\supp f)$, where $\conv$ denotes the real convex hull in $M_\R$. For a real linear functional $\ell:M_\R\to\R$, set $\val_\ell(f)=\min_{b\in\supp f}\ell(b)$.

\begin{theorem}\label{thm:newton}
Fix a seed. If $J\subset\Theta_{\rm fin}$ is finite and nonempty and $c_m\in K\setminus\{0\}$, then
\[
 \Newt\left(\sum_{m\in J}c_m\Theta_m\right)
 =\conv\bigcup_{m\in J}\Newt(\Theta_m).
\]
Every vertex of the polytope on the right belongs to the support of exactly one participating theta function. Its coefficient in that theta function is one.
For every nonzero commutative unital ring $S$ and homomorphism $R\to S$, the specialized finite theta functions remain linearly independent in the specialized based quantum torus. For each finite set of theta functions, the matrix of their monomial coefficients has a triangular maximal minor with diagonal entries one.
\end{theorem}
Cheung--Magee--Mandel--Muller prove valuative independence and Newton vertex monicity in \cite[Theorems 3.8, 3.10 and 3.15]{CMMM}. Their Remark 1.3 extends these results to the quantum setting covered by Davison--Mandel positivity. Theorem~\ref{thm:newton} treats finite theta functions for general compatible skew-symmetrizable seeds and gives coefficientwise base-change independence on the fixed exponent lattice.
Its proof follows the rational broken-line and reverse-reconstruction approach, using ordered wall-action supports and finite local certificates.
\begin{theorem}\label{thm:main-support}
For every integral compatible skew-symmetrizable seed, classical
specialization preserves the monomial support of each theta series at
every general endpoint. It also preserves the output labels of every
fixed ordered finite theta word. In particular, quantum and classical
Laurent-finite labels coincide, and
\[
 \Mt/(v-1)\Mt\simeq\mathcal M_{\rm cl},
\]
where $\mathcal M_{\rm cl}$ is the integer classical middle theta algebra.
\end{theorem}
Theorem~\ref{thm:support-specialization} proves the two coefficientwise
statements. Corollary~\ref{cor:middle-classical-isomorphism} gives the
algebra isomorphism. The same argument gives specialization of the
ordinary algebra generated by all formal theta functions whenever every
binary theta product has finite output
(Corollary~\ref{cor:canonical-finite-output-specialization}).

The ordinary algebra allows finite sums of finite words, although a word
may have an infinite theta expansion. Section~\ref{sec:ordinary-obstruction}
studies this algebra for the principal square quiver with two arrows on
each edge. A divided commutator gives an element in its coefficientwise
specialization kernel that is not divisible by $v-1$ inside the ordinary
algebra. Its proof uses the actual framed series, the complete frozen
mutation cocycle, and zero orders on an infinite sequence of analytic
points. Theorem~\ref{thm:ordinary-central-reduction} makes ordinary
specialization saturation independent of the compatible coefficient
realization; Corollary~\ref{cor:f0-all-coefficients} therefore gives
the same obstruction for every realization of this mutable matrix
and symmetrizer.

Theorem~\ref{thm:common-positive-convergence} gives a common positive
convergence domain for all classical theta series with standard
principal coefficients. Its proof uses finite symmetric coverings,
positive comparison, and Reineke's rooted-forest equations for
noncommutative Hilbert schemes \cite{ReinekeHilbert}.
Theorem~\ref{thm:ordinary-boundary-obstruction} relates ordinary
specialization saturation to algebraic-power growth at a finite
convergence boundary. For cyclic four-vertex seeds,
Theorem~\ref{thm:four-cycle-reflections} gives exact reflection
identities for the two negative basic series on the half-turn
fixed locus.

Freezing deletes the walls whose charges use the frozen directions.
Theorem~\ref{thm:positive-freezing-comparison} gives a positive
comparison of the full and retained theta systems.
Theorem~\ref{thm:freezing-principal-reduction} reduces finite-expansion
recognition to standard principal coefficients.
Sections~\ref{sec:double-freezing}--\ref{sec:cusp-freezing} prove
recognition for affine doubled seeds, labels outside the Tits cone
in doubled seeds, and zero-weight labels in rank-two cusp
configurations. The proofs control each original charge by actual
mutation words or by finite broken lines.

Section~\ref{sec:graded-finiteness} proves integral finite generation
for theta-positive rational polyhedra under a finite strict
separation condition, including their recession labels in degree zero.
Proposition~\ref{prop:graded-closure-specialization} identifies the
quantum and classical closure and finite-output conditions.

For an exchange matrix $B=(b_{ij})$, its directed graph has an arrow $i\to j$ when $b_{ij}>0$. It is acyclic when this graph has no directed cycle, and mutation-acyclic when some matrix in its mutation class is acyclic. To define reddening, start with the auxiliary extended matrix $\binom B{I_n}$ and apply the same matrix mutations. The bottom block is its $c$-matrix, and its columns are the $c$-vectors.
A sequence is reddening when all final $c$-vectors are entrywise nonpositive; it is green when every selected $c$-vector is entrywise nonnegative before its mutation. For index sets $I,F$, $B_{F,I}$ denotes the submatrix with rows in $F$ and columns in $I$. Freezing $F$ means retaining its variables but allowing mutation only in the complementary mutable set $I$.

\begin{theorem}\label{thm:applications}
\begin{enumerate}
\item A reddening sequence gives finite support boxes for every theta label and an $R$-basis of $\U$. In a mutation-acyclic class this is also a basis of $\A$.
\item The principal enlargement in Section~\ref{sec:coeff} has a central frozen kernel, and quotienting the enlarged algebras by the ideal generated by the central kernel monomials minus one gives $\U$ and $\Mt$, respectively.
\item Suppose that the classical upper algebra has a theta basis. Then the corresponding quantum theta functions form an $R$-basis of $\U$, and each nonzero summand in the theta expansion of a nonzero $f\in\U$ has support in $\Newt(f)$.
\item These hypotheses hold for the Markov matrix with any compatible integral coefficient realization. Thus $\Mt=\U$ in that class, although it admits no reddening sequence.
\item Partition the mutable indices as $I\sqcup F$, with $B_{F,I}\ge0$ entrywise and $B_{F,F}$ acyclic. All-label finiteness and the equality $\Mt=\U$ each pass from the frozen core to the full seed. In particular the connected Markov extensions of Section~\ref{sec:markov-extension} have upper theta bases.
\item If the cluster complex is large in the sense of Section~\ref{sec:large-complex}, all theta labels are finite and $\Mt=\U$.
\end{enumerate}
\end{theorem}
Berenstein--Zelevinsky \cite[Theorem 7.5]{BZ} prove equality of the quantum cluster and upper cluster algebras in mutation-acyclic classes, including skew-symmetrizable data. Equality with the intermediate theta algebra then follows from Theorem~\ref{thm:main}. The reddening application uses Qin's criterion \cite[Theorem 6.2.1(1)]{Qin}, and the Markov application uses Zhou's classical principal-coefficient basis \cite[Theorem 5.1]{Zhou}.
Gao \cite{Gao} studies skew-symmetrizable quantum theta functions and their relation to quantum greedy bases.
Qin's freezing operators identify theta functions on charge-coordinate faces and transfer upper bases to frozen seeds under the hypotheses of \cite[Theorems 5.2, 6.13 and 6.18]{QinFreeze}. In the classical quiver-with-potential setting, Fei--Weyman \cite[Corollary 2.13 and Theorem 2.14]{FW} establish source--sink and optimized-vertex extensions of cluster models under full-rank and Noetherian hypotheses.
Our unfreezing theorem transfers finite quantum theta upper bases to one-way extensions over $R$, including the nonskew-symmetric Markov extensions of Section~\ref{sec:markov-extension}.

The formal theta coefficients and finite structure constants satisfy parity formulas in the original quantum parameter, including unequal symmetrizer entries (Theorem~\ref{thm:parity} and Corollary~\ref{cor:structure-parity}). Integral specialization embeds the quantum upper algebra modulo $v-1$ into its classical counterpart; classical unfreezing gives an isomorphism for the upper-basis classes above (Theorem~\ref{thm:integer-injection} and Corollary~\ref{cor:integer-classes}).
\section{Compatible lattices and scattering conventions}\label{sec:data}
Let $n\ge1$ and $f\ge0$ be integers. Put $N=\Z^n$ and $M=\Z^{n+f}$, with standard bases denoted by $e_i$ in the indicated lattice. Write $m=(m_{\rm mut},m_{\rm fr})\in M$, where $m_{\rm mut}\in\Z^n$ and $m_{\rm fr}\in\Z^f$. We write $M_\R=M\otimes_\Z\R$ and $M_\Q=M\otimes_\Z\Q$. A compatible datum consists of integer matrices
\[
 p=\binom BC:N\longrightarrow M,\qquad
 \Lambda=-\Lambda^T,\qquad
 p^T\Lambda=(D\ \ 0),\quad D=\diag(d_1,\ldots,d_n),\ d_i>0.
\]
Here $B$ is $n\times n$, $C$ is $f\times n$, and $\Lambda$ is $(n+f)\times(n+f)$. If $pa=0$, then $a^Tp^T\Lambda=(a^TD,0)=0$, so $a=0$. Thus $p$ is injective. The identity $p^T\Lambda p=DB$ makes $DB$ skew-symmetric. The sublattice $pN$ may be nonsaturated. For an extended matrix $p=(p_{ij})$, mutation $\mu_k$ at $1\le k\le n$ is defined by
\[
 (\mu_k(p))_{ij}=
 \begin{cases}
 -p_{ij},&i=k\text{ or }j=k,\\
 p_{ij}+[p_{ik}]_+[p_{kj}]_+-[-p_{ik}]_+[-p_{kj}]_+,&i\ne k,\ j\ne k,
 \end{cases}
\]
where $[a]_+=\max(a,0)$; on vectors and matrices this notation applies entrywise.

The based quantum torus is the free $R$-module
\[
 \T_R=\bigoplus_{m\in M}RX^m,\qquad
 X^mX^{m'}=v^{\Lambda(m,m')}X^{m+m'}.
\]
Here $\Lambda(m,m')=m^T\Lambda m'$ and $X_i=X^{e_i}$ for $1\le i\le n+f$. For a commutative unital $R$-algebra $S$, put $\T_S=S\otimes_R\T_R$, with the same based monomials and the image of $v$ in its multiplication law. For a seed $s$, subscripts $s$ indicate its exponent lattice $M_s$, real span $M_{s,\R}$, charge map $p_s$, compatible form $\Lambda_s$, and torus $\T_{s,R}$; write $\Theta_{\rm fin,s}$ for its finite theta labels.
For a scalar localization $L$ of $R$, write $\U_L$ for the intersection of the seed tori $\T_{s,L}$ in the common skew field; thus $\U_R=\U$. Bar is the $\Z$-linear anti-involution $\overline{v}=v^{-1}$, $\overline{X^m}=X^m$. For $F=\sum_{b\in M}c_bX^b$, define $[X^m]F=c_m$, with value zero when $m$ is absent. Products are first expressed in the based monomials using the displayed multiplication rule.
Let $P=\N^n$, including zero, and $N^+=P\setminus\{0\}$. For $a\in P$ set $\htg(a)=\sum_i a_i$. For a series, its support is again the set of exponents with nonzero coefficients. Formal series below have support in a finite union of translates of $pP$. On a fixed translate $b+pP$, truncation at height $H$ retains the terms $X^{b+pa}$ with $\htg(a)\le H$. For a finite union, take these truncations in each translate; their retained exponent sets are finite.
Convergence on a fixed support set means eventual agreement on every such truncation. Products are defined coefficientwise: injectivity of $p$ makes each coefficient a finite sum, since a fixed nonnegative charge has finitely many decompositions in $P$.

Set $G=M/pN$, and give $X^m$ degree $[m]\in G$ and every scalar degree zero. Thus $\T_R=\bigoplus_{\gamma\in G}\T_\gamma$, where $\T_\gamma$ is the span of the monomials of degree $\gamma$. A finite union of translated positive cones meets only finitely many $G$-classes.

Define, for $a,b\in N$ and $m\in M$,
\[
 \nu_a(m)=\Lambda(pa,m)=\sum_i d_i a_i m_i,\qquad
 \Omega(a,b)=\Lambda(pa,pb)=a^TDBb.
\]
The map $a\mapsto\nu_a$ is injective. In particular, at a general point of a wall, all wall degrees with the same supporting hyperplane lie on the same ray in $N$.
Extend each $\nu_a$ linearly to $M_\R$, and write $\nu_a^\perp=\{Q\in M_\R:\nu_a(Q)=0\}$. For a primitive charge $a\in N^+$, a wall of charge ray $\R_{>0}a$ has rational polyhedral support of codimension one in $M_\R$, contained in $\nu_a^\perp$ and a group element in $1+X^{pa}K[[X^{pa}]]$. For a wall element $g$, write $\Ad_g(F)=gFg^{-1}$. A transverse path uses $\Ad_g$ when $\nu_a$ decreases along the crossing, and $\Ad_g^{-1}$ when it increases.
Both preserve the $G$-degree, since their exponent shifts lie in $pP$. On a monomial $X^m$, the favorable action is $\Ad_g$ when $\nu_a(m)>0$ and $\Ad_g^{-1}$ when $\nu_a(m)<0$. A wall is central when its support is a cone with vertex at the origin. Such a wall is incoming when its support contains $pa$, and outgoing otherwise. For an affine support, incoming means that translation by $tpa$ preserves the support for every $t\ge0$; equivalently, $pa$ lies in its recession cone.
A path-ordered product is the composition, in crossing order, of the wall actions along a path transverse to the walls and disjoint from wall boundaries and intersections of distinct supporting hyperplanes, computed at each height. A diagram is consistent when this product is the identity around every such loop. Diagrams are equivalent when their path-ordered products agree. They have finitely many nontrivial walls at every bounded positive height.
Boundaries of walls and intersections of distinct supporting hyperplanes are called seams. Their codimension-two cells are joints. A joint is parallel to a charge $a$ if $pa$ belongs to its tangent space, and perpendicular to that charge otherwise. We use the rational existence and uniqueness theorem for scattering diagrams \cite[Theorem 2.13]{DM}, or \cite[Theorem 2.6]{Mandel}, and endpoint transport \cite[Theorem 2.14]{Mandel}.

For independent indeterminates $w,z$, define $\Psi_w(z)\in\Q(w)[[z]]$ by
\[
 \Psi_w(z)=\exp\left(\sum_{j\ge1}
 \frac{(-1)^{j+1}z^j}{j(w^j-w^{-j})}\right).
\]
The initial wall of direction $e_i$ is the full hyperplane $\nu_{e_i}^\perp$ with label $\Psi_{v^{d_i}}(X^{pe_i})$. The cluster diagram is the consistent completion obtained by adding outgoing walls. An endpoint is general if it lies outside all walls. It is lattice general if it lies outside every proper rational linear hyperplane in $M_\R$, as in \cite[Section 3.1]{DM}. A general wall point lies in the relative interior of a wall and outside the seams.
A broken line ending at a point $Q$ is a continuous piecewise affine path on $(-\infty,0]$ with finitely many genuine bends, whose segment decorated by $cX^m$ has velocity $-m$. It begins with $X^m$, avoids seams, and at a transverse wall crossing selects one nonzero monomial from the wall action on its current decoration. Taking the constant action term is allowed. For lattice-general $Q$, the sum of final monomials over these paths defines $\Theta_{m,Q}$; set $\Theta_{0,Q}=1$.
At fixed height these sums are finite. At other general endpoints, $\Theta_{m,Q}$ denotes the coefficientwise continuation constructed below. The positive seed chamber is $Q_i>0$ for $1\le i\le n$. We omit $Q$ when it is fixed, and write $\Theta_m^s$ for the theta function in the positive chart of seed $s$. Each $\Theta_{m,Q}$ is homogeneous of degree $[m]\in G$, because every bend adds a charge in $pP$.

\begin{lemma}\label{lem:endpoint-continuation}
The theta sums at lattice-general endpoints extend uniquely to all general endpoints by local constancy at each finite charge height. The extension has support in $m+pP$, coefficient one at $X^m$, and satisfies endpoint transport.
\end{lemma}
\begin{proof}
First let $Q$ be lattice general. Every seam of the central cluster diagram has rational linear span $V$ of codimension at least two. If the straight path $Q-tm$, $t\le0$, met that seam, then $Q\in V+\R m$, a proper rational subspace. This contradicts lattice generality. If $\nu_a(m)=0$, the path stays off $\nu_a^\perp$ because $\nu_a(Q)\ne0$; all other wall crossings are transverse. Selecting the constant action terms gives the straight contribution $X^m$.
Any genuine bend adds a nonzero charge in $P$, so injectivity of $p$ excludes another contribution to this exponent. For $m=0$, use the constant path.
Now let $Q$ be any general endpoint and fix an integer height $H\ge0$. Only finitely many closed wall supports are nontrivial through height $H$. Choose an open ball $B_H$ centered at $Q$ disjoint from these supports, and a lattice-general point $Q_H\in B_H$. Such points are dense, since the proper rational hyperplanes form a countable family. Define the coefficients through height $H$ at $Q$ to be those of $\Theta_{m,Q_H}$.
Endpoint transport for generic endpoints, \cite[Theorem 2.14]{Mandel}, makes them independent of $Q_H$: a path in $B_H$ has identity wall product through height $H$. The same argument in the intersection of two such balls proves independence of the ball. Choose the balls nested as $H$ increases. The truncations then agree at every lower height and define a series supported in $m+pP$. Each coefficient, including the coefficient one at $X^m$, is inherited from a lattice-general endpoint.

For a path between general endpoints, fix a height and perturb its endpoints within their corresponding balls to lattice-general points. The added short paths have identity products at that height. Generic endpoint transport therefore gives the asserted transport identity through that height. Passing through all heights proves the identity for the extended series. The same local constancy determines every coefficient, proving uniqueness.
\end{proof}
For an integer $r\ge0$, the centered Gaussian polynomials are defined by
\[
 \prod_{j=0}^{r-1}(1+w^{r-1-2j}z)
  =\sum_{s=0}^r\gb r s w z^s.
\]
For integers $s$, set $\gb r s w=0$ when $s<0$ or $s>r$. For $r\in\Z$ and $s\ge0$, define
\[
 C_r(s;w)=
 \begin{cases}
 \gb r s w,&r\ge0,\\
 (-1)^s\gb{-r+s-1}s w,&r<0.
 \end{cases}
\]
Since $\Psi_w(w^2z)=(1+wz)\Psi_w(z)$, the initial wall action is
\begin{equation}\label{eq:gaussian-action}
 \Ad_{\Psi_{v^{d_i}}(X^{pe_i})}(X^m)
 =\sum_{s\ge0}C_{m_i}(s;v^{d_i})X^{m+spe_i},
\end{equation}
These coefficients belong to $R$ and are bar invariant. The inverse action uses $C_{-m_i}$.

\section{Integral actions and mutation}\label{sec:integral}
\subsection{Integral ray factorization}
Let $G_K$ be the group obtained by exponentiating the completed positive Lie algebra $\prod_{a\in N^+}KX^{pa}$, with commutator bracket $[X^{pa},X^{pb}]=(v^{\Omega(a,b)}-v^{-\Omega(a,b)})X^{p(a+b)}$, acting by conjugation on the completed torus. The exponential and group products are taken degreewise in positive height. Let $G_R$ consist of those elements whose action coefficients on every $X^m$ lie in $R$. The identity term is required to be $X^m$; every other term has positive charge.
Composition preserves $G_R$. Solving the identity $gg^{-1}=1$ one height at a time proves that inversion also preserves it.

\begin{lemma}\label{lem:ray}
Choose any total order on the positive rational rays of $P$. Every $g\in G_K$ has a unique degreewise ordered factorization $g=\prod_\rho g_\rho$ with $g_\rho\in\exp(\prod_{a\in\rho\cap N^+}KX^{pa})$. If $g\in G_R$, all $g_\rho$ belong to $G_R$. If $g$ commutes with bar, so do its ray factors.
\end{lemma}
\begin{proof}
Modulo height greater than one, each homogeneous component belongs to a unique ray. Having determined factors below height $h$, compare their ordered product with $g$ in height $h$. The quotient is central in that truncation and splits uniquely by ray. This determines the next coefficient and proves existence and uniqueness by induction.
At a fixed shift $pa$ of height $h$, the coefficient of $g(X^m)$ is the coefficient of the factor on the ray of $a$, plus products of coefficients of smaller heights from the other factors, with powers of $v$. No other factor can contribute a single term of shift $pa$. Subtracting these integral terms gives the height-$h$ action coefficient of the ray factor in $R$. Applying bar and uniqueness proves the last assertion.
\end{proof}

\begin{proposition}\label{prop:integral}
The cluster diagram has a representative with integral, bar-compatible wall actions. Its theta series have integral bar-invariant coefficients, leading term $X^m$, and classical specialization equal to the classical theta series.
\end{proposition}
\begin{proof}
Use full ray factors in the usual joint induction. At a joint $\mathfrak j$ where the diagram is consistent below height $h$, the full local monodromy is in $G_R$. Factor it by Lemma~\ref{lem:ray}, and attach the required full ray factors, with the orientation prescribed by the loop, on the outgoing supports $\mathfrak j-\R_{\ge0}pa$. Only factors whose leading height is $h$ are needed at this stage.
Walls are cylindrical in the frozen subspace. At a codimension-two joint the charges annihilating its tangent space form a saturated rank-two sublattice. The restriction of $\Omega$ is either zero, in which case all local actions commute, or nondegenerate, in which case $pa$ is transverse to the joint for every nonzero incident charge. Brackets have the sum charge and vanish when $\Omega$ does. These are precisely the properties used in \cite[Lemmas C.6--C.7]{GHKK}.
A newly introduced wall passing through a new joint away from its boundary contributes twice with inverse signs in height $h$. A side boundary of $\mathfrak j-\R_{\ge0}pa$ is tangent to $pa$ and hence cannot be a perpendicular joint. Thus all perpendicular local products are trivial. Comparing with the rational consistent diagram leaves central walls of height $h$. Their labels glue across perpendicular facets; every remaining facet is parallel to their direction.
Such a polyhedral support contains its direction and is incoming. There is no new incoming datum, so the residual diagram is empty. Bar is preserved by Lemma~\ref{lem:ray}.
At a lattice-general endpoint, each genuine bend consumes positive height. At bounded height there are finitely many walls, shifts, and bend sequences; a transverse sequence determines at most one path ending at $Q$. A tangent segment selects only the constant term. Thus the theta coefficients are finite sums of products of integral bar-invariant action coefficients.
Lemma~\ref{lem:endpoint-continuation} gives the unique zero-charge contribution $X^m$ and extends these coefficient assertions to every general endpoint.
The integral actions specialize at $v=1$. On a ray they fix the kernel of its normal and multiply a normal coordinate by a one-variable unit; hence their specialization lies in the classical tropical-vertex group. The initial actions specialize to the classical initial actions. Consistency and rational uniqueness identify the specialized diagram. Degreewise finite broken-line sums commute with specialization at lattice-general endpoints.
Applying the same finite-height continuation to both diagrams gives the assertion at all general endpoints.
\end{proof}

\subsection{Transverse completion and the slab}
Fix $k$ and write $z=X^{pe_k}$. The transverse degree of a charge $a$ is $\sum_{i\ne k}a_i$. Invert all nonzero polynomials in $z$. Monomials normalize this Ore set by $z\mapsto v^{2\Lambda(m,pe_k)}z$. A choice of representatives for $M/\Z pe_k$ identifies the localized torus, as a vector space, with a direct sum of copies of $K(z)$.
Complete in positive transverse degree, allowing only finitely many integral $e_k$-coordinates at each fixed transverse degree in wall labels. Let $\bar G$ be the associated group; let $\widetilde G$ be its subgroup with all original charge coordinates nonnegative. The group $\widetilde G$ embeds in both the original completion and the transverse completion. Denote the slab action by $S=\Ad_{\Psi_{v^{d_k}}(z)}$.

\begin{lemma}\label{lem:slab}
The cluster diagram admits a representative in the transverse completion with the pure $e_k$ wall retained as a separate slab. Its other labels belong to $\widetilde G$, and there are finitely many nontrivial walls at bounded transverse degree. This representative is consistent on the Ore-localized torus.
\end{lemma}
\begin{proof}
Let $a_i\ge0$ and let $a$ lie off the $e_k$ axis. Formula~\eqref{eq:gaussian-action} gives a finite polynomial for $S(X^{pa})$ when $(Ba)_k\ge0$, and for $S^{-1}(X^{pa})$ when $(Ba)_k\le0$. All resulting charges remain nonnegative. These are the favorable conjugations used at a slab joint.
Induct on transverse degree. At a general slab joint, the two possible oriented local products can be written $g_2Sg_1S^{-1}$ when $(Ba)_k>0$, and $S^{-1}g_2Sg_1$ when $(Ba)_k<0$. Insert the ray correction on the opposite half-wall on the unconjugated side. The favorable conjugation just established puts this correction in $\widetilde G$ and makes its $e_k$ support finite. When $(Ba)_k=0$ it commutes with the slab. Away from the slab, use the ordinary central joint correction.
At a perpendicular slab joint, all incident non-slab positive charges project to one positive ray modulo $\Z e_k$. Writing them as $\alpha e_k+\beta n$ with $\beta>0$ shows that $(Ba)_k=\beta(Bn)_k$ has one common sign. Hence the chosen favorable conjugation works for the whole local product. The new support lies on the negative side when $(Ba)_k>0$ and on the positive side when $(Ba)_k<0$, precisely the unconjugated side in the displayed loop words.
Its intersection with the slab is only its source joint, so it creates no further transverse slab joint. Away from the slab the three-case perpendicular-joint argument of Proposition~\ref{prop:integral} applies.
Parallel joints require a separate comparison. Fix transverse height $J$ and use the original positive-charge completion, further truncated at original height $H$. Induct on $H$ against the rational consistent diagram. A first discrepancy is central at that original height; perpendicular products are trivial, so the facet-gluing argument of Proposition~\ref{prop:integral} makes any residual support incoming, a contradiction. Letting $H$ tend to infinity proves agreement in this positive-charge completion.
The transverse-positive subgroup embeds in it: at each transverse height its $e_k$ support is finite. Thus the non-slab parallel products are trivial there as well. At parallel slab joints, cancel the commuting slab and its inverse first.
For uniqueness in the transverse group, where negative $e_k$ charges are allowed, take the first transverse height $J$ of a discrepancy and minimize its finite polyhedral support, separately for each charge $a$. If $(Ba)_k\ge0$, a discrepancy in the positive half-space can be followed along $+pa$ until its last exit from the finite union of outgoing cones. The exit remains on that side and its central local loop would force the discrepancy to vanish, a contradiction.
Hence its support is in the negative half-space. For $(Ba)_k\le0$ it is in the positive half-space. When $(Ba)_k=0$ these statements place it in the slab, impossible for a non-slab normal with positive transverse charge. At a perpendicular slab joint, the remaining discrepancy pieces consequently all lie on the unconjugated side of the favorable loop. Consistency then makes their local discrepancy product trivial.
The same last-exit argument now removes all remaining pieces, proving uniqueness through $J$.

Taking the transverse limit gives the asserted representative. Products involving the slab act on $K(z)$; equality of their expansions is equality of these rational coefficients, since the Laurent expansion of a rational function is injective. Thus consistency also holds on the stated localized torus. This is the geometric construction of \cite[Appendix C.2]{GHKK} with finite Gaussian conjugations.
\end{proof}

\subsection{Mutation and Laurent finiteness}
For a matrix $B$, write $B_{k,*}$ for row $k$ and $B_{\bullet k}$ for column $k$. For mutation in direction $k$, let $E$ be the identity on $M$ except for column $k$, which is $-e_k+[-pe_k]_+$, and let $F$ be the identity on $N$ except for row $k$, which is $-e_k^T+[B_{k,*}]_+$. Then
\[
 p'=EpF,\qquad\Lambda'=E^T\Lambda E,\qquad
 T_k(m)=m+[m_k]_+pe_k.
\]
A linear lattice map $L$ acts on based series by $L(\sum_m c_mX^m)=\sum_m c_mX^{Lm}$, fixing the coefficients; for a piecewise linear map this convention applies to each linear piece. Both $E$ and $F$ are involutions; the quantum mutation pullback is $S^{-1}E$. The piecewise linear map on labels and endpoints is $ET_k$. On a half-space containing $Q$ its linear part is denoted $ET_{k,Q}$. Since $F$ is integral and invertible, $EpN=p'N$, so $E$ induces an isomorphism $G\to M/p'N$. Moreover,
\[
 ET_k(m)-Em=[m_k]_+Epe_k=[m_k]_+p'Fe_k\in p'N.
\]
Thus tropical label transport carries degree $[m]$ to degree $[Em]$.

\begin{proposition}\label{prop:mutation}
Theta series satisfy
\[
 \Theta'_{ET_k(m),\,ET_k(Q)}=ET_{k,Q}(\Theta_{m,Q}).
\]
For fixed transverse charge $(a_i)_{i\ne k}$, only finitely many values of $a_k$ occur in $\Theta_{m,Q}$. If a theta function is finite in one positive seed chart, it is finite in every seed chart and belongs to $\U$.
\end{proposition}
\begin{proof}
First take $Q$ lattice general. The two linear pieces of $ET_k$ are invertible integral maps, so $ET_k(Q)$ is lattice general as well. The linear shear $\tau(m)=m+m_kpe_k$ is symplectic. Writing $S_{\pm pe_k}=\Ad_{\Psi_{v^{d_k}}(X^{\pm pe_k})}$, the dilogarithm functional equation gives $S_{-pe_k}=\tau S_{pe_k}^{-1}$. Apply this identity to the slab representative of Lemma~\ref{lem:slab}.
On the two half-spaces, $T_k$ changes wall supports and labels by the corresponding linear maps; the identity identifies their slab products. The resulting diagram has the mutated incoming walls, and rational uniqueness identifies it with the mutated cluster diagram.

A broken line is transformed segment by segment. At the slab, a favorable action with pairing $r\ge0$ has indices $0\le j\le r$. The transformed bend index is $r-j$, and $\gb r j {v^{d_k}}=\gb r {r-j}{v^{d_k}}$. Straight crossings are included as $j=0$ or $r$. Away from the slab the linear maps preserve the quantum pairing and the selected action coefficients. This is a bijection, also after every finite truncation, and proves the displayed identity.
The coefficient identity extends to every general endpoint by Lemma~\ref{lem:endpoint-continuation}. On a neighborhood with fixed sign of $Q_k$, the endpoint map is linear. The preimages of finitely many target charge positions form a finite set, so the identity at any fixed target height follows from a sufficiently high source truncation.
For slice finiteness, bound the transverse height by $J$. There are at most $J$ non-slab bends and at most $J+1$ slab crossings. The $k$th mutable exponent on every segment is bounded in absolute value by
\[
 |m_k|+J\max\bigl(\{0\}\cup\{|b_{ki}|:i\ne k\}\bigr),
\]
since slab bends do not change that coordinate. Each slab action is a finite Gaussian with that bound; at the other bends, the transverse construction supplies finite $e_k$ support. Finitely many sequences and choices remain, with an $e_k$ bound independent of the endpoint. The same bound therefore holds for the continued coefficients at general endpoints.
Suppose now that the original positive-chart theta is finite. Move the endpoint to the adjacent seed chamber using the rational slab action. This preserves the finite set of transverse charge positions, although it can a priori introduce infinitely many $e_k$ terms. The series after transport is a theta series, so slice finiteness makes each of these finitely many slices finite. The mutation identity then gives a finite Laurent polynomial in the adjacent torus. Iterate along any finite mutation sequence.
The intersection of these tori is $\U$.
\end{proof}
\subsection{Parity of theta coefficients}\label{sec:parity}
Define the quadratic function $q_{B,D}:N\to\Z/2\Z$ by
\[
 q_{B,D}(a)=\sum_i d_i a_i^2+\sum_{i<j}d_i b_{ij}a_i a_j\pmod2.
\]
Its polarization is $q_{B,D}(a+b)-q_{B,D}(a)-q_{B,D}(b)=\Omega(a,b)$ modulo two: the diagonal cross terms are even, and the remaining terms give $a^TDBb$ since $DB$ is skew-symmetric. We use $(-1)^e$ for the sign determined by $e\in\Z/2\Z$. The following is the weighted version of the parity property in \cite[Proposition 3.11]{DM}.

\begin{theorem}\label{thm:parity}
For $m\in M$, $a\in P$ and a general endpoint $Q$, put $c_{m,a,Q}(v)=[X^{m+pa}]\Theta_{m,Q}$. Then
\[
 c_{m,a,Q}(-v)=(-1)^{\nu_a(m)+q_{B,D}(a)}c_{m,a,Q}(v).
\]
\end{theorem}
\begin{proof}
On the positive charge completion over $K$, define, for $f\in K$ and $a\in P$,
\[
 \mathscr J\bigl(f(v)X^{pa}\bigr)=f(-v)(-1)^{q_{B,D}(a)}X^{pa}.
\]
The polarization identity compensates for the sign acquired by $v^{\Omega(a,b)}$ under $v\mapsto-v$. Thus $\mathscr J$ is a semilinear algebra involution preserving every charge and height truncation. In the degree-$je_i$ term of the initial wall logarithm, parameter substitution gives the sign $(-1)^{d_i j}$, while $q_{B,D}(je_i)=d_i j^2\equiv d_i j$. Hence each initial wall element is fixed.
Apply $\mathscr J$ to every wall label, leaving its support unchanged. Path products are transformed by this algebra involution, so the new diagram is consistent and has the same incoming data and outgoing supports. Rational scattering uniqueness makes it equivalent to the original diagram.

On series supported in $m+pN$ with the prescribed positive-cone bounds, define
\[
 \mathscr J_m\bigl(f(v)X^{m+pa}\bigr)
 =f(-v)(-1)^{\nu_a(m)+q_{B,D}(a)}X^{m+pa},\qquad a\in N.
\]
Injectivity of $p$ makes the charge $a$ unique. For charge series $g,h$ and a series $F$ in this exponent coset, direct multiplication gives
\[
 \mathscr J_m(gFh)=\mathscr J(g)\mathscr J_m(F)\mathscr J(h).
\]
For example, left multiplication by $X^{pb}$ has phase $\nu_b(m)+\Omega(b,a)$, and
\[
 \nu_b(m)+\Omega(b,a)+\nu_{a+b}(m)+q_{B,D}(a+b)
 \equiv q_{B,D}(b)+\nu_a(m)+q_{B,D}(a)\pmod2.
\]
Right multiplication has phase $-\nu_b(m)+\Omega(a,b)$ and gives the same identity. Consequently $\mathscr J_m$ intertwines each wall action, including its inverse, with the action in the transformed diagram.
For lattice-general $Q$, since $\mathscr J_m(X^m)=X^m$, applying it to the decorations of a broken line gives the corresponding decorations in the transformed diagram. The geometry and nonzero term choices are unchanged. At total charge $a$, genuine bends consume at most $\htg(a)$ steps and use only finitely many walls and shifts in that truncation. A transverse decorated bend sequence is uniquely reconstructed backwards from $Q$; a tangent crossing contributes only the constant term.
Thus the coefficient sum is finite, as in Proposition~\ref{prop:integral}, and $\mathscr J_m$ carries the theta series to the theta series of the transformed diagram. Equivalence of diagrams identifies the latter with $\Theta_{m,Q}$. Comparing coefficients proves the formula. Each continued coefficient at a general endpoint is a coefficient at a lattice-general endpoint at a sufficiently high truncation, so the same parity identity holds there. Integrality follows from Proposition~\ref{prop:integral}.
\end{proof}

\begin{proposition}\label{prop:parity-mutation}
For mutation at $k$, use the matrices $E,F$ of Section~\ref{sec:integral} and fix a general endpoint $Q$. Let $\sigma=1$ when $Q_k>0$ and $\sigma=0$ when $Q_k<0$, and fix $m\in M$ and $a,b\in N$. Write $B'$ for the mutable block of $p'$ and $\nu'$ for the pairing defined by the mutated compatible datum. Set
\[
 m'=ET_k(m),\qquad
 a'=Fa+\bigl([m_k]_+-\sigma m_k-\sigma(Ba)_k\bigr)e_k.
\]
Then, modulo two,
\[
 q_{B',D}(b)=q_{B,D}(Fb),\qquad
 \nu'_{a'}(m')+q_{B',D}(a')=\nu_a(m)+q_{B,D}(a),
\]
Hence the coefficient parity is preserved by the term transport of Proposition~\ref{prop:mutation}.
\end{proposition}
\begin{proof}
The two quadratic functions in the first equality have polarization $F^TDBF=DB'$. At $e_k$ both have value $d_k$. For $i\ne k$, $Fe_i=e_i+[b_{ki}]_+e_k$, so
\[
 q_{B,D}(Fe_i)=d_i+d_k\bigl([b_{ki}]_+^2-b_{ki}[b_{ki}]_+\bigr)=d_i\pmod2.
\]
Their difference is linear and vanishes on the standard basis, proving the first equality.

Put $t=\sigma((Ba)_k+m_k)-[m_k]_+$, the change of the $k$th coordinate in $Fa'=a+te_k$. Compatibility and the first equality give
\begin{align*}
 &\nu'_{a'}(m')+q_{B',D}(a')-\nu_a(m)-q_{B,D}(a)\\
 &\hspace{2em}\equiv d_k\bigl(tm_k-[m_k]_+(Ba)_k+t^2-t(Ba)_k\bigr)\pmod2.
\end{align*}
For each $\sigma\in\{0,1\}$, substitution reduces the parenthesis modulo two to $[m_k]_+([m_k]_+-m_k)=0$. Finally, subtract $m'$ from $ET_{k,Q}(m+pa)$ and use $p'=EpF$ to obtain the displayed charge $a'$.
\end{proof}

For a frozen exponent $f$, $\nu_a(f)=0$, so the parity formula is unchanged by $m\mapsto m+f$. Changing the compatible form with $p,D$ fixed also leaves $\nu_a(m)$ and $q_{B,D}$ unchanged.

\section{Two-wall factorization and the ordering at infinity}\label{sec:twowall}
For a nonzero rational function $c(v)\in\Q(v)$, let $\deg_\infty c$ be its numerator degree minus its denominator degree, and let $\lc_\infty c$ be the quotient of the leading coefficients. Set $\deg_\infty0=-\infty$. Write $c>_\infty0$ when $\lc_\infty c>0$. Together with zero these elements form the positive cone of an ordered field. Finite sums of positive elements cannot vanish. Multiplication by any integral power of $v$ preserves this order.

\subsection{Framed Hall series}
Let $q$ be a prime power, $k=\mathbb F_q$, $t=\sqrt q$, and let $\mathcal C$ be an essentially small hereditary $k$-linear length category with finite-dimensional Hom and Ext spaces. Suppose it has a positive additive integer degree $j(E)$ and finitely many isomorphism classes of bounded degree. Write
\[
 \chi(E,F)=\dim_k\Hom(E,F)-\dim_k\Ext^1(E,F).
\]
Assume for the moment that $\chi$ is symmetric. Write $[E]$ for the isomorphism class of an object $E$. Let $F^E_{M,N}$ count the subobjects of $E$ isomorphic to $N$ with quotient $M$, and use the Hall product $[M]*[N]=\sum_E F^E_{M,N}[E]$. For a formal variable $z$, define
\[
 I([E])=\frac{t^{\chi(E,E)}}{|\Aut E|}z^{j(E)},\qquad
 G(z)=\sum_{[E]}I([E]).
\]
The extension-counting identity
\[
 \sum_E\frac{F^E_{M,N}}{|\Aut E|}
 =\frac{q^{-\chi(M,N)}}{|\Aut M|\,|\Aut N|}
\]
shows that $I$ is an algebra homomorphism. Without symmetry the same identity gives the quantum phase $t^{\chi(N,M)-\chi(M,N)}$.

\begin{lemma}\label{lem:framing}
For each simple $S$, write $\End S=\mathbb F_{q^{\eps_S}}$. Suppose $\lambda\in\Z_{>0}$ and $\eps_S\mid\lambda j(S)$ for every simple. There is an exact $k$-linear functor $F_\lambda$ to finite-dimensional vector spaces with $\dim F_\lambda(E)=\lambda j(E)$. If $\operatorname{Gen}_\lambda(E)$ denotes vectors lying in no $F_\lambda(U)$ for a proper subobject $U$, then
\begin{equation}\label{eq:framing}
 \frac{G(t^\lambda z)}{G(t^{-\lambda}z)}
 =\sum_{[E]}t^{\chi(E,E)-\lambda j(E)}
  \frac{|\operatorname{Gen}_\lambda(E)|}{|\Aut E|}z^{j(E)},
\end{equation}
and each orbit count on the right is a nonnegative integer.
\end{lemma}
\begin{proof}
The category $\operatorname{Ind}(\mathcal C)$ of filtered colimits of objects of $\mathcal C$ is a Grothendieck category and has injective envelopes; see \cite[Section 2, following Theorem 2.3]{Krause}. Let $J_S$ be the injective envelope of $S$. Essentiality gives $\Hom(T,J_S)=0$ for a different simple $T$, and $\Hom(S,J_S)=\End S$. Writing $[E:S]$ for the multiplicity of $S$ in a composition series of $E$, exactness gives
\[
 \dim_k\Hom(E,J_S)=\eps_S[E:S].
\]
Thus the direct sum of $\lambda j(S)/\eps_S$ copies of $\Hom(-,J_S)^*$, where $*$ denotes the $k$-linear dual, over simple isomorphism classes, is the required functor. At any fixed object only finitely many summands are nonzero.

Exactness preserves finite intersections of subobjects. Each object has finitely many subobjects, by the bounded-degree and finite-Hom assumptions. A vector $x\in F_\lambda(E)$ therefore has a unique minimal generating subobject. Consequently
\[
 q^{\lambda j(E)}=\sum_{U\subset E}|\operatorname{Gen}_\lambda(U)|.
\]
If $g\in\Aut E$ fixes a generating vector, that vector belongs to $F_\lambda(\ker(g-1))$, so $g=1$. The action on generating vectors is free. The corresponding identity in the completed Hall algebra is
\[
 \left(\sum_{[E]}[E]\right)*
 \left(\sum_{[E]}|\operatorname{Gen}_\lambda(E)|[E]\right)
 =\sum_{[E]}q^{\lambda j(E)}[E].
\]
Applying $I$ gives
\[
 G(z)\sum_{[E]}|\operatorname{Gen}_\lambda(E)|I([E])
 =G(t^{2\lambda}z).
\] Substitute $t^{-\lambda}z$ to obtain \eqref{eq:framing}.
\end{proof}

If a rational wall series has these Hall realizations at unbounded prime powers, every nonzero coefficient of its favorable action is $>_\infty0$: a nonzero rational function has only finitely many zeros and poles, and its eventual sign on positive real arguments is its leading sign. Converting $X^m z^j$ to based monomials supplies $v^{-\lambda j}$, giving the centered ratio $G(v^\lambda z)/G(v^{-\lambda}z)$.
\subsection{Two-wall ray factors}
Fix positive integers $d_1,d_2,e$ with $d_1\mid e$ and $d_2\mid e$, and use $\Omega(a,b)=e(a_1b_2-a_2b_1)$. Factor
\begin{equation}\label{eq:hall-rays}
 \Psi_{v^{d_1}}(X^{(1,0)})\Psi_{v^{d_2}}(X^{(0,1)})
 =\prod_a^{\mu(a)\text{ increasing}}G_a(X^a),
 \qquad\mu(a)=\frac{a_1}{a_1+a_2},
\end{equation}
Here $X^aX^b=v^{\Omega(a,b)}X^{a+b}$, and $a$ runs over the primitive nonzero vectors of $\N^2$. Thus $(0,1)$ comes first. Products and factorization are interpreted at each total height. Put
\[
 q(a)=d_1a_1^2+d_2a_2^2-ea_1a_2,\qquad
 \delta(a)=\gcd(d_1a_1,d_2a_2),
\]
with the usual convention $\gcd(r,0)=r$ for $r>0$.

\begin{proposition}\label{prop:hallray}
For $\lambda\in\delta(a)\Z_{>0}$, every nonzero coefficient of $G_a(v^\lambda z)/G_a(v^{-\lambda}z)$ is positive at infinity. If $G_a=1+\sum_{j\ge1}g_jz^j$ and $g_j\ne0$, then
\[
 \deg_\infty g_j=-j^2q(a),\qquad\lc_\infty g_j=1.
\]
If $q(a)>0$ and $G_a\ne1$, then $q(a)=\delta(a)$ and $G_a=\Psi_{v^{\delta(a)}}$. If $q(a)\le0$, every nonzero coefficient of $\log G_a$ is positive at infinity.
\end{proposition}
\begin{proof}
Over $\mathbb F_q$, take $K_i=\mathbb F_{q^{d_i}}$ and the $(K_2,K_1)$-bimodule $A=\mathbb F_{q^l}^{\oplus e/l}$, where $l=\operatorname{lcm}(d_1,d_2)$. Representations are maps $A\otimes_{K_1}V_1\to V_2$. The vertex-arrow exact sequence for Hom and Ext gives heredity and Euler form
\[
 \chi(\alpha,\beta)=d_1\alpha_1\beta_1+d_2\alpha_2\beta_2-e\alpha_1\beta_2.
\]
The difference $\chi(\beta,\alpha)-\chi(\alpha,\beta)$ is $\Omega(\alpha,\beta)$. Vertex vector-space Hall series are exactly the two dilogarithms, because their degree-$j$ coefficients are
\[
 \frac{t^{d_i j^2}}{|\operatorname{GL}_j(\mathbb F_{q^{d_i}})|}
 =\frac{t^{-d_i j^2}}{\prod_{h=1}^j(1-t^{-2d_i h})}.
\]
Every representation has subobject $(0,V_2)$ and quotient $(V_1,0)$, fixing the order on the left of \eqref{eq:hall-rays}.
Use slope $\mu$, with semistability meaning that every nonzero subobject has slope at most that of the object. Stability requires strict inequality for every nonzero proper subobject. The unique Harder--Narasimhan filtration puts the highest slope subobject on the right in our Hall convention. Its integrated factorization is precisely \eqref{eq:hall-rays}. The category $\mathcal C_a$ of semistable objects of slope $\mu(a)$ is abelian and extension closed.
It is hereditary: an ambient lift killing a Yoneda two-extension has middle term an extension of same-slope objects, hence lies in $\mathcal C_a$. It is a length category with positive degree $j$ for dimension vector $ja$, and its Euler form is symmetric. A stable object $S$ of dimension $ja$ has division endomorphism ring of degree $\eps_S$ over $\mathbb F_q$. Its action on every nonzero vertex space is faithful, so $\eps_S\mid jd_i a_i$ for both vertices, and hence $\eps_S\mid j\delta(a)$.
Lemma~\ref{lem:framing} proves the action assertion. Rational factorization uses only additions and multiplications of initial coefficients, so it has no poles at $v=\sqrt q>1$.
The representation space of dimension $ja$ is affine of dimension $ej^2a_1a_2$. Its geometric semistable locus is open: each destabilizing dimension vector gives a closed incidence image under a projective Grassmannian projection. To compare geometric and rational semistability, split the species over an algebraic closure and give each split vertex the original slope and rank weights divided by $d_i$. The geometric Harder--Narasimhan filtration is unique and Frobenius invariant, hence descends.
Thus this open set counts exactly $\mathcal C_a$.
For a nonzero $g_j$, choose a prime power $q_0$ at which it is nonzero. Along extensions $q=q_0^h$ with $h\equiv1\pmod l$, the same species and nonempty semistable open set base change correctly. This open set has $q^{ej^2a_1a_2}(1+O(q^{-1}))$ points, by the elementary polynomial zero bound. Dividing by the two general linear groups and multiplying by $q^{j^2q(a)/2}$ gives $g_j(\sqrt q)=q^{-j^2q(a)/2}(1+O(q^{-1}))$. This proves its asserted rational degree and leading coefficient.
The set of nonzero degrees is additive, since direct sums preserve semistability and two nonzero rational coefficients are simultaneously nonzero for all sufficiently large prime powers.

If $q(a)>0$, then $\delta(a)\mid q(a)$. For a stable constituent of dimension $ja$, heredity gives
\[
 j^2q(a)=\eps_S-\dim\Ext^1(S,S)\le\eps_S\le j\delta(a).
\]
Thus $j=1$, $q(a)=\eps_S=\delta(a)$, and $S$ is rigid. Two different stable objects of this dimension would have zero Hom and positive Euler pairing, which is impossible. The category is therefore the direct-sum category of this unique simple, giving the dilogarithm. This holds at all sufficiently large prime powers where the ray is nonzero and consequently as a rational identity.
If $q(a)<0$, all terms of a nontrivial partition $j=j_1+\cdots+j_s$ in the logarithm have strictly smaller degree, since $\sum j_i^2<j^2$. The leading term of $g_j$ survives; when $g_j=0$, additivity of its support excludes such partitions altogether.
Finally suppose $q(a)=0$ and both coordinates are positive. Set $b=e/d_1$, $c=e/d_2$. Rationality of a zero direction requires $bc(bc-4)$ to be a square. Writing $r\ge0$ for the integer square root gives $(bc-2-r)(bc-2+r)=4$, which forces $bc=4$. The cases $(b,c)=(2,2),(1,4),(4,1)$ have primitive zero directions $(1,1),(1,2),(2,1)$.
Stable objects exist: use a nonzero arrow in the first case, a surjection from the larger field to a two-dimensional space over the smaller field in the second, and the dual injection in the third. The subobject slope criterion verifies stability directly. Direct sums give every $j\ge1$. All $g_j$ have degree zero and leading coefficient one, so the degree-zero leading series is $(1-z)^{-1}$. Its logarithm has coefficient $1/j>0$ at $z^j$.
\end{proof}

\subsection{Dilogarithm and exponential factors}
For a charge $u\in N^+$ define $\delta_D(u)=\gcd_i(d_i u_i)$. We shall use factors of the two forms
\[
 \Psi_{v^d}(v^rX^{pu}),\quad d\in\Z_{>0},\ d\mid\delta_D(u),\ r\in\Z,
 \qquad\exp(c(v)X^{pu}),\quad c>_\infty0.
\]
The charge $u$ need not be primitive. An atomic factorization means a product of these factors on a fixed ray, finite at every bounded height.

\begin{lemma}\label{lem:twoatoms}
Two such initial factors have a two-wall completion whose ray labels admit atomic factorizations. Every new dilogarithm parameter divides the pairing of its charge with every exponent of the original lattice.
\end{lemma}
\begin{proof}
When the pairing vanishes the factors commute. Otherwise order the two directions so that their pairing is $e>0$. For two dilogarithms with parameters $d_1,d_2$, Proposition~\ref{prop:hallray} applies. Multiplying the two initial variables by $v^{r_1}$ and $v^{r_2}$ multiplies the coefficient of degree $j(a_1,a_2)$ by $v^{j(r_1a_1+r_2a_2)}$, preserving all conclusions.
Write the two original charges as $u,w$. For each original coordinate $i$, apply to a species representation the exact vector-space functor consisting of $d_i u_i/d_1$ copies of its first vertex space and $d_i w_i/d_2$ copies of its second. These are nonnegative integers. The division endomorphism ring of the rigid simple acts on every nonzero resulting space. Its degree $\delta(a)$ therefore divides $d_i(a_1u_i+a_2w_i)$ for each $i$.
For the remaining cases consider series with all positive-degree coefficients nonzero, leading degree $sj^2+\ell j$, positive leading coefficient, and $s\ge0$. Exponentials belong to this class with $s=0$. In the product of two such series the coefficient of $(a,b)$ has leading degree
\[
 s_1a^2+s_2b^2+eab+\ell_1a+\ell_2b.
\]
For increments $(a_i,b_i)$ on distinct increasing-slope rays, its excess over their reconstructed product is
\[
 2\sum_{i<j}(s_1a_ia_j+s_2b_ib_j+e b_i a_j)>0.
\]
Thus height induction in the ray factorization leaves the positive leading coefficient unchanged. Every mixed ray has quadratic coefficient $s_1a^2+s_2b^2+eab>0$, so its logarithm is positive at infinity by the strict square inequality used above. This treats two exponentials.

For a dilogarithm of parameter $d$ followed by such a series, move the dilogarithm to the right by conjugation. Write the second series as $\sum_{b\ge0}h_bX^{bpw}$. Here $e/d\in\Z_{>0}$, and the coefficient of $(a,b)$ is
\[
 h_bv^{ra}\gb{eb/d}a{v^d},\qquad b\ge1,\quad0\le a\le eb/d,
\]
of leading degree $sb^2+eab-da^2+ra+\ell b$. For distinct increasing-slope increments the excess degree is
\[
 2\sum_{i<j}\bigl(a_j(e b_i-d a_i)+s b_i b_j\bigr)>0,
\]
since $a_i/b_i<a_j/b_j\le e/d$. The finite band is closed under addition, so factorization stays in it. With an exponential input, the interior rays have positive quadratic coefficient; the upper boundary is exactly $\exp(c(v)v^{re/d}X^{p((e/d)u+w)})$, since its extreme Gaussian coefficient is one. The lower boundary is the original exponential. If the dilogarithm is second, move it to the left using the favorable inverse action.
The band is $0\le b\le ea/d$ and the excess is $2\sum_{i<j}(b_i(ea_j-db_j)+s a_i a_j)>0$.
\end{proof}

\section{Positivity in arbitrary rank}\label{sec:propagation}
The monoid lift and perturbation construction of \cite[Sections 5.1--5.2 and Lemma 2.11]{DM} reduces higher-valency joints to the two-wall factorizations of Lemma~\ref{lem:twoatoms} by induction on degree.
Denote the original charge lattice, symmetrizer and skew form by $N_0$, $D_0$ and $\Omega_0$. An auxiliary free positive lattice $N$ carries a map $\rho:N\to N_0$ sending every positive generator to a nonzero positive charge, with form $(\rho^*\Omega_0)(a,b)=\Omega_0(\rho a,\rho b)$ for $a,b\in N$. Divisibility for a dilogarithm of working charge $u$ always means $d\mid\delta_{D_0}(\rho u)$. Working height is the sum of coordinates in $N$.
If distinct working charge rays have the same geometric normal, their group elements commute. We separate their logarithms by working degree before applying the argument and multiply them only after projection. The local two-dimensional model lies in the effective normal quotient.

\begin{lemma}\label{lem:lift}
A finite set of positive incoming factors may be replaced by independent positive generators, preserving the original quantum coefficients, wall actions after projection, and incoming and outgoing conditions. If their original heights are $h_j$, a lifted charge $a$ has original height $\sum_jh_ja_j$.
\end{lemma}
\begin{proof}
If the old Hamiltonian lattice is $L$ with form $\omega$, and the shifts are $U_j\in L$, set
\[
 \widetilde L=L\oplus\bigoplus_j\Z\epsilon_j,\quad
 \pi(x,\textstyle\sum b_j\epsilon_j)=x+\sum b_jU_j,
 \quad\widetilde\omega=\pi^*\omega.
\]
Here $\widetilde\omega(x,y)=\omega(\pi x,\pi y)$ for $x,y\in\widetilde L$. The positive working generators $\epsilon_j$ act by their inclusions in $\widetilde L$. Take inverse images of the initial wall hyperplanes. Since $\ker\pi$ is in the radical, the rational scattering construction can be made cylindrical along it.
Projection then preserves codimension one, path products, and recession membership: a support saturated along $\ker\pi$ contains a working direction in its recession cone exactly when its projected support contains the projected direction. This verifies the saturation and surjectivity hypotheses of \cite[Lemma 2.11]{DM}.

The rule $X^x\mapsto X^{\pi x}$ is a homomorphism because the form is pulled back. Positive external charges ensure that only finitely many lifted charges can contribute below a fixed old height. Projection therefore respects completed products. Rational uniqueness identifies the projected completion with the old one. Coincident rays are multiplied after projection. \end{proof}

\begin{theorem}\label{thm:ordered}
At every bounded height the cluster diagram has a representative whose merged ray labels admit atomic factorizations. Every nonzero coefficient of a favorable wall action and of a theta series is positive at infinity.
\end{theorem}
\begin{proof}
We prove the factorization assertion simultaneously for all auxiliary charge maps and for central and generically translated initial diagrams. First apply Lemma~\ref{lem:lift} to make the initial factors independent. At any finite truncation, generic translations of the initial hyperplanes make each codimension-two joint lie on at most two initial walls. The associated affine consistent diagram and its central asymptotic diagram have the same initial factors.
This is the coefficient-independent perturbation construction in \cite[Section 5.2]{DM}.

Induct on working height $H$. Height one is the initial diagram. Suppose the assertion holds through $H-1$ and take a finite subdivided representative through $H$. At a joint, project to a pure initial tag ray by setting all other initial tags to zero. The quotient diagram has only the corresponding original full wall. Its label is therefore the complete original atom on that wall and the identity elsewhere. Replace this component of each incoming presentation by that original atom. On a fixed physical ray distinct tag-ray components commute, so this replacement preserves the finite jet. Every atom has positive leading first coefficient; hence a presentation of an identity component cannot contain a nontrivial height-one atom. After these replacements the only height-one factors are the at most two original initial atoms through the joint.
Consider a local completion with these positive incoming factors. Lift them to independent generators of weights $h_j$. A lifted charge of old height at most $H$ using any $h_j\ge2$ has lifted height at most $H-1$. For each fixed lifted ray using such a generator, every charge on that ray of old height at most $H$ has working height at most $H-1$. The induction hypothesis controls this truncated ray.
The remaining coordinate face has at most two generators and is controlled at all heights by Lemma~\ref{lem:twoatoms}. The span of charges using another coordinate is a Lie ideal, so setting those coordinates to zero gives the group quotient for this face. Pushing back proves that this local positive completion is positive through $H$.
Fix now a working charge $w$ of height $H$. On a fixed physical ray the logarithm is the direct sum of its commuting pure tag-ray components. Choose full atomic lifts $L_r$ of incoming labels $I_r$ agreeing through $H-1$, and write $E_r=I_rL_r^{-1}$. In the group truncated through height $H$, these errors are central. Adding a full line with label $E_r$ to the local completion of the $L_r$ preserves consistency: a small loop meets the line with opposite signs, so its two central contributions cancel. Local uniqueness therefore multiplies the corresponding outgoing label by exactly $E_r$.
If the incoming component on the tag ray of $w$ admits a presentation through $H$, choose that component of its lift to agree through $H$. Its error component is then the identity. The preceding local induction gives the outgoing component a presentation through $H$ as well. Errors on other tag rays cannot affect it. All these comparisons take place after any local re-tagging has been projected back to the original working grading, grouping the local rays that map to the same old ray. Consequently failure of positive factorization on an outgoing component forces failure on its incoming continuation. For zero local pairing the labels commute and simply continue across the joint.
Suppose a wall piece fails to admit a positive factorization through height $H$. From a general point of that piece, move in the positive working shift direction of $w$. This ray avoids the codimension-two skeleton within the wall and crosses finitely many transverse facets. The preceding paragraph propagates the failure of factorization across each facet. Every noninitial outgoing support is a translated closed rational polyhedral cone whose recession cone does not contain this direction.
Its intersection with the ray is bounded. After leaving their finitely many bounded intersections, only initial full walls and the identity remain, all positively factorizable. This is a contradiction. If the direction is radical in a local quotient, its labels are unchanged across the joint; if it is entirely cylindrical, no new outgoing support in that direction is possible. Taking the asymptotic diagram proves the central statement and completes induction.

For a dilogarithm factor with positive pairing $\lambda$, divisibility gives
\[
 \frac{\Psi_{v^d}(v^{r+\lambda}z)}{\Psi_{v^d}(v^{r-\lambda}z)}
 =\sum_{j=0}^{\lambda/d}v^{rj}\gb{\lambda/d}j{v^d}z^j.
\]
For an exponential factor the ratio is $\exp(c(v)(v^\lambda-v^{-\lambda})z)$. Both have positive leading signs. Reverse favorable crossings give the same formula with the absolute pairing. Products and finite coefficient sums preserve those signs. A fixed theta coefficient only uses a bounded-height diagram, so this proves its positivity. Invariance under equivalent representatives identifies the coefficients obtained at different truncation heights.
\end{proof}
\section{The finite theta algebra}\label{sec:finite}
The leading-term order is $m\preceq m+pa$ for $a\in P$. A series is $m$-pointed if its support lies in $m+pP$ and its coefficient at $X^m$ is one. Pointed series are compatibly pointed across seeds when their leading labels are related by the tropical mutation maps. Finite collections of theta series are independent: choose a minimal label in this order, read its coefficient one, and remove it. For infinite expansions, the support condition gives the following recursion.
\begin{lemma}\label{lem:formal-expansion}
Fix a general endpoint $Q$ and a finite union $S=\bigcup_{j=1}^r(m_j+pP)$, with $r\ge1$ and $m_j\in M$. Every formal series $f$ with coefficients in $R$ and support in $S$ has a unique coefficientwise expansion
\[
 f=\sum_{m\in S}c_m\Theta_{m,Q},\qquad c_m\in R.
\]
On this fixed support set, the coefficient transformation and its inverse are continuous for the height truncations.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:endpoint-continuation} gives support in $m+pP$ and coefficient one at $X^m$ for every theta series used here, including the continued values. Partition the translating vectors $m_j$ by their classes in $G$. In one class choose a representative $r_0\in M$ and write $m_j=r_0+pb_j$, with $b_j\in\Z^n$. Put $b=r_0+p(\min_j(b_j)_1,\ldots,\min_j(b_j)_n)^T$. Then the part of $S$ in this class is contained in $b+pP$. Injectivity of $p$ identifies its exponent positions with $b+pa$, $a\in P$.
Define the coefficients in increasing order of $\htg(a)$ by
\[
 c_{b+pa}=[X^{b+pa}]f-
 \sum_{\substack{d\in P,\ d\le a\\d\ne a}}
 c_{b+pd}[X^{b+pa}]\Theta_{b+pd,Q},
\]
where $d\le a$ is coordinatewise. The sum is finite, and every $d$ in it has smaller height. The diagonal theta coefficient is one, so this recursion gives existence and uniqueness. If $b+pa\notin S$, then $[X^{b+pa}]f=0$ and no predecessor $b+pd\in S$ can contribute, since $S+pP=S$. Induction therefore gives $c_{b+pa}=0$ outside $S$. Apply the recursion in each of the finitely many classes.
Both coefficient transformations through height $H$ use only the finitely many input positions through that height. The common lower translate used above gives the same truncation topology on $S$: each original translating vector differs from $b$ by a fixed nonnegative charge, and there are finitely many such vectors. This proves continuity.
\end{proof}

\begin{lemma}\label{lem:detect}
Let $J\subset M$ be finite and fix $m\in M$. Define
\[
 H=\max\bigl(\{0\}\cup\{\htg(a):a\in P,\ m-pa\in J\}\bigr).
\]
Choose a point $Q$ outside all proper rational linear hyperplanes and satisfying $\nu_a(Q)\nu_a(m)>0$ whenever $0<\htg(a)\le H$ and $\nu_a(m)\ne0$. Then
\[
 [X^m]\sum_{j\in J}c_j\Theta_{j,Q}=c_m,
\]
where $c_j\in K$ for $j\in J$ and $c_m=0$ if $m\notin J$. Such points exist in an open neighborhood of $m$.
\end{lemma}
\begin{proof}
Injectivity of $p$ and finiteness of $J$ make the set defining $H$ finite. The strict conditions hold at $m$ and persist nearby. If a path from $j$ ends with exponent $m$, its total bend charge $a$ satisfies $m-pa=j$, so every bend has height at most $H$. Its last genuine bend would lie on the reverse ray $Q+\R_{\ge0}m$. For a possible wall charge $u$, the value $\nu_u(Q)+s\nu_u(m)$ is never zero: its two terms have the same strict sign when $\nu_u(m)\ne0$, and the first is nonzero otherwise.
Thus no last bend exists. Only the straight path from $m$ remains, with coefficient one. When $m=0$ use the constant path.
\end{proof}

This scattering-atlas coefficient detection follows \cite[Proposition 6.4(3)]{GHKK} and \cite[Theorem 1]{Atomic}. Its chart depends on the finite label set and target and may lie outside the cluster atlas.

\begin{proposition}\label{prop:finmult}
If $\Theta_m$ and $\Theta_n$ are finite, their product has a finite theta expansion with coefficients in $R$ and all output theta functions finite. Each nonzero coefficient is positive at infinity. Moreover, every output support is contained in the support of the product in a fixed positive seed chart.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:formal-expansion}, applied to the support set $m+n+pP$, gives a formal expansion with labels $m+n+pa$, coefficients in $R$, and leading coefficient $v^{\Lambda(m,n)}$. For a fixed output label, only finitely many preceding labels can affect it. Apply Lemma~\ref{lem:detect} to this finite truncation and use endpoint transport. Its expansion coefficient is a monomial coefficient of the product in the detecting chart.
By Theorem~\ref{thm:ordered}, it is zero or positive at infinity; quantum multiplication adds only powers of $v$.

In the fixed seed chart, each nonzero output contributes its label monomial with its nonzero expansion coefficient. All other contributions to that monomial also have positive leading sign. Therefore the label lies in the finite support of the product. Only finitely many output labels occur. The same noncancellation argument at every exponent shows that each entire output support is contained in that finite support. Proposition~\ref{prop:mutation} gives membership in $\U$.
\end{proof}
\begin{corollary}\label{cor:structure-parity}
For finite theta functions, write the finite expansion from Proposition~\ref{prop:finmult} as
\[
 \Theta_m\Theta_n=\sum_{a\in P}\alpha_a(v)\Theta_{m+n+pa}.
\]
Then
\[
 \alpha_a(-v)=(-1)^{\Lambda(m,n)+\nu_a(m+n)+q_{B,D}(a)}\alpha_a(v).
\]
\end{corollary}
\begin{proof}
Use the involutions $\mathscr J_m$ defined in the proof of Theorem~\ref{thm:parity}. For input charges $b,c\in P$, polarization gives
\begin{align*}
 &\nu_b(m)+q_{B,D}(b)+\nu_c(n)+q_{B,D}(c)+\Lambda(m+pb,n+pc)\\
 &\hspace{2em}\equiv\Lambda(m,n)+\nu_{b+c}(m+n)+q_{B,D}(b+c)\pmod2.
\end{align*}
Thus $\mathscr J_{m+n}(\Theta_m\Theta_n)=(-1)^{\Lambda(m,n)}\Theta_m\Theta_n$. Theorem~\ref{thm:parity} and the same polarization identity give
\[
 \mathscr J_{m+n}(\Theta_{m+n+pa})
 =(-1)^{\nu_a(m+n)+q_{B,D}(a)}\Theta_{m+n+pa}.
\]
Apply $\mathscr J_{m+n}$ to the finite expansion and compare its independent theta coordinates.
\end{proof}
\begin{proposition}\label{prop:scaling}
For subsets $S,T\subseteq M_\R$, write $kS=\{ks:s\in S\}$ and $S+T=\{s+t:s\in S,\ t\in T\}$. At a fixed endpoint $Q$ outside every proper rational linear hyperplane, and for every positive integer $k$,
\[
 k\supp\Theta_m\subseteq\supp\Theta_{km}
 \subseteq\underbrace{\supp\Theta_m+\cdots+\supp\Theta_m}_{k\text{ times}}.
\]
In particular $\Newt(\Theta_{km})=k\Newt(\Theta_m)$ whenever $\Theta_m$ is finite, and $\Theta_{\rm fin}$ is an additive saturated submonoid of $M$.
\end{proposition}
\begin{proof}
At a general wall point with primitive charge $u\in N$, let $H(z)$ be the merged ray label, $z=X^{pu}$, and $\delta=\gcd_i(d_i u_i)$. For $\lambda,\mu\in\delta\Z_{>0}$ put $A_\lambda(z)=H(v^\lambda z)/H(v^{-\lambda}z)$. Cancellation of the middle factors gives
\begin{equation}\label{eq:cocycle}
 A_{\lambda+\mu}(z)=A_\lambda(v^\mu z)A_\mu(v^{-\lambda}z).
\end{equation}
For a series in $z$, let $\supp_z$ be the set of powers with nonzero coefficients. All nonzero coefficients have positive leading sign, hence $\supp_zA_{k\delta}=\underbrace{\supp_zA_\delta+\cdots+\supp_zA_\delta}_{k\text{ times}}$. Stretching the slopes of a broken line by $k$, keeping its geometric image, multiplies each selected bend by $k$ and is permitted by this support identity. The resulting contribution cannot cancel. This proves the first inclusion.
The formal expansion of $\Theta_m^k$ has coefficient one at $\Theta_{km}$: the total leading charge is zero and $\Lambda(m,m)=0$. For each output charge $a$, endpoint transport preserves the charge filtration, and only the finitely many labels $km+pb$ with $0\le b\le a$ can affect its coefficient. Apply Lemma~\ref{lem:detect} to these labels at its detecting endpoint.
The coefficient is then a monomial coefficient of the transported product, hence is zero or positive at infinity by Theorem~\ref{thm:ordered}. Transport back to $Q$. The nonnegative leading signs prevent cancellation of any support term of $\Theta_{km}$ in the product, proving the second inclusion. The two inclusions imply scaling of convex hulls and equivalence of finiteness for $m$ and $km$. Additivity follows from Proposition~\ref{prop:finmult}, since its leading output is $\Theta_{m+n}$.
\end{proof}

\begin{corollary}\label{cor:finite-cone}
For a seed $s$, let $\mathscr C_s$ consist of all finite nonnegative real linear combinations of labels in $\Theta_{\rm fin,s}$. Then
\[
 \mathscr C_s\cap M_s=\Theta_{\rm fin,s}.
\]
For seeds $s,t$, let $\phi_{ts}:M_{s,\R}\to M_{t,\R}$ be the tropical map along a mutation sequence from $s$ to $t$. Then $\phi_{ts}$ satisfies $\phi_{ts}(\mathscr C_s)=\mathscr C_t$.
\end{corollary}
\begin{proof}
If an integral $m$ lies in the cone generated by finitely many finite labels, the rational linear system expressing $m$ as their nonnegative combination has a rational solution. Clearing denominators and using additivity gives $km\in\Theta_{\rm fin,s}$ for some positive integer $k$. Saturation gives $m\in\Theta_{\rm fin,s}$.
For $x\in\mathscr C_s$, intersect a finitely generated rational cone containing $x$ and generated by finite labels with a closed rational linearity cone of $\phi_{ts}$ containing $x$. This intersection is a rational polyhedral cone. Scale its finitely many rational generators to lattice points; the first assertion makes them finite labels. Their images are finite by mutation compatibility. Linearity on this cone gives $\phi_{ts}(x)\in\mathscr C_t$. Apply the same argument to the inverse map.
\end{proof}

\begin{corollary}\label{cor:frozen-translation}
Let $M_{\rm fr}\subset M$ consist of the exponents with zero mutable coordinates. For $f\in M_{\rm fr}$,
\[
 \Theta_{m+f}=v^{-\Lambda(f,m)}X^f\Theta_m
 =v^{-\Lambda(m,f)}\Theta_mX^f.
\]
In particular $\Theta_{\rm fin}+M_{\rm fr}=\Theta_{\rm fin}$.
\end{corollary}
\begin{proof}
Compatibility gives $\Lambda(pa,f)=0$ for every charge $a$. If $\gamma(t)$ is a broken line, replace it by $\gamma(t)-tf$ and add $f$ to every segment exponent. Wall supports are cylindrical in frozen directions, so this preserves crossing times, endpoint, and action coefficients. The charge coefficients of the two theta series agree. Since $\Lambda(f,pa)=0$, based-monomial multiplication supplies exactly the displayed phases. Multiplication by a monomial preserves finiteness.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Integrality, bar invariance, and mutation transport were established in Section~\ref{sec:integral}. Propositions~\ref{prop:finmult} and \ref{prop:scaling} give the algebra and label assertions. To include $\A$, take $m_i\ge0$ for all mutable indices. Suppose a path has successive genuine bend charges $a_1,\ldots,a_q$. After the first bend it lies in $\nu_{a_1}\le0$. If its previous segment lies in $\nu_{a_1+\cdots+a_{j-1}}\le0$, the next bend point also has $\nu_{a_j}=0$.
On the following segment the cumulative normal has derivative
\[
 \nu_{a_1+\cdots+a_j}(-m-p(a_1+\cdots+a_j))
 =-\nu_{a_1+\cdots+a_j}(m)\le0.
\]
Thus the last segment cannot reach the positive chamber. A tangent first segment cannot select a nonconstant action term. Only the straight path remains, so $\Theta_{m,Q}=X^m$. The same statement in every seed, using Proposition~\ref{prop:mutation}, identifies normalized cluster monomials and frozen units with finite theta functions. These generate $\A$.
\end{proof}

\section{Support under classical specialization}\label{sec:support-specialization}
Write $\theta_{m,Q}$ for the classical theta series and put $h=v-1$.
Proposition~\ref{prop:integral} gives $\Theta_{m,Q}|_{v=1}=\theta_{m,Q}$.
We shall prove the converse nonvanishing assertion coefficient by coefficient.

\subsection{Ray factors with visible classical support}
The following auxiliary grading retains the actual charge lattice. Let
$A=\N^r$ and let $\rho:A\to P$ send each generator to a nonzero charge.
Use symbols $Z^a$ with
\[
 Z^aZ^b=v^{\Omega(\rho a,\rho b)}Z^{a+b},\qquad
 Z^a\longmapsto X^{p\rho a}.
\]
For a nonzero actual carrier $u\in pP$, define
\[
 g(u)=\gcd\{\Lambda(u,m):m\in M\}.
\]
For $a\ne0$, set $u_a=p\rho a$. Compatibility gives
\[
 g(u_a)=\gcd_i\bigl(d_i(\rho a)_i\bigr)>0.
\]
The primitive normal is $\Lambda(u_a,-)/g(u_a)$. A factor with carrier $a$
has logarithm supported on the positive multiples of $a$; the carrier itself
may be nonprimitive. We use the following two classes:
\begin{enumerate}
\item $\mathsf R$ consists of the factors
$\Psi_{v^{g(u_a)}}(v^sZ^a)$, $s\in\Z$.
\item $\mathsf F$ consists of ray factors whose logarithmic coefficients
have at most simple poles at $v=1$, and whose induced classical
wall function, with respect to the primitive normal, is
\[
 f_a=1+\sum_{j\ge1}c_jz^{ja},\qquad c_j\in\Q_{>0}.
\]
\end{enumerate}
Every factor is a full formal series. A presentation through height $H$
means equality of the quantum group elements through that height with a
product of full factors of these classes. Factors above height $H$ are
irrelevant to this equality.

If $d\mid g(u_a)$ and $g(u_a)=rd$, comparison of logarithms gives
\begin{equation}\label{eq:rf-normalization}
 \Psi_{v^d}(v^sZ^a)
 =\prod_{j=0}^{r-1}
 \Psi_{v^{g(u_a)}}\bigl(v^{s+d(2j+1)-g(u_a)}Z^a\bigr).
\end{equation}
Indeed, the coefficient identity is
\[
 \sum_{j=0}^{r-1}
 \frac{v^{k(d(2j+1)-g(u_a))}}{v^{kg(u_a)}-v^{-kg(u_a)}}
 =\frac1{v^{kd}-v^{-kd}}\qquad(k\ge1).
\]
Thus every admissible dilogarithm admits a finite normalization. Each
normalized factor has classical wall function $1+z^a$.

\begin{lemma}\label{lem:rf-classical-limit}
Regularity of adjoint actions is preserved by completed products, inverses,
and ordered ray factorization. Their classical actions form the consistent
completion of the classical initial diagram.
\end{lemma}
\begin{proof}
Let $O$ be the local ring of rational functions regular at $v=1$, and put
$\epsilon=v-v^{-1}$. For a Hamiltonian coefficient $c_a(v)Z^a$, its adjoint
coefficient on $X^m$ is
\[
 c_a(v)\bigl(v^{\Lambda(u_a,m)}-v^{-\Lambda(u_a,m)}\bigr).
\]
The normal is nonzero. Choosing $m$ with nonzero pairing shows that the
adjoint is regular exactly when $c_a$ has at most a simple pole at $v=1$.
The logarithm of a regular adjoint is regular at each finite height, because
its coefficient there is a finite sum of products. Consequently the same
criterion applies to the logarithm of a ray group element.
The Hamiltonians satisfying $\epsilon c_a\in O$ form a Lie algebra: the
quantum commutator contributes a zero of order at least one, and it is zero
when the pairing vanishes. This algebra is also preserved by projections to
charge degrees and rays. Degreewise Baker--Campbell--Hausdorff formulas and
the recursive ray factorization therefore preserve it.
Taking $\lim_{v\to1}\epsilon c_a$ commutes with the bracket, since
\[
 \lim_{v\to1}\frac{v^b-v^{-b}}{v-v^{-1}}=b.
\]
It gives the classical Hamiltonian action and preserves path products.
Classical consistency and uniqueness identify the resulting completion.
The same argument applies before identifying auxiliary tags, where distinct
charge monomials are distinct.
\end{proof}

\begin{lemma}\label{lem:rf-two-wall}
The completion of two initial factors of classes $\mathsf R$ and
$\mathsf F$ has a presentation by these classes on each ray.
Every dilogarithm parameter divides the values of its normal on the original
lattice $M$.
\end{lemma}
\begin{proof}
Commuting inputs require no correction. Otherwise choose the favorable
order and write $u_1,u_2$ for the two carriers,
$\kappa=\Lambda(u_1,u_2)>0$, and $g_i=\gcd\Lambda(u_i,M)$.
Lemma~\ref{lem:rf-classical-limit} identifies their outgoing classical wall
functions. We use the universal positivity theorem
\cite[Corollary 9.8]{BLM}: a coefficient of a two-line classical completion
is a polynomial with nonnegative integer coefficients in the initial
wall-function coefficients. This statement allows formal series and
nonstandard lattice directions.

For two $\mathsf F$ inputs, introduce variables $U,V$ in their coefficients
of charges $pu_1,qu_2$, respectively, where $p,q\ge1$.
Their linear Hamiltonians are
$Uz^{pu_1}/(pg_1)$ and $Vz^{qu_2}/(qg_2)$.
The first commutator has coefficient
$\kappa UV/(g_1g_2)$ at $w=pu_1+qu_2$.
Converting to a primitive-normal wall function multiplies by $g(w)$, so the
coefficient of $UV$ is
\[
 \frac{g(w)\kappa}{g_1g_2}>0.
\]
Higher commutators have degree at least three in $U,V$.
Universal positivity preserves this contribution when the other initial
coefficients are restored. Taking $(p,q)=(ka,kb)$ for every $k\ge1$
proves strict positivity at every multiple of each interior carrier.
Every interior factor is therefore of class $\mathsf F$.

Next take an $\mathsf R$ factor on $u_R$ with parameter $d=g(u_R)$ and an
$\mathsf F$ factor on $u_F$. Put $g_F=g(u_F)$ and
$c=\Lambda(u_R,u_F)/d\in\Z_{>0}$.
The functional equation for $\Psi$ gives
\[
 \Ad_{\Psi_{v^d}(v^sX^{u_R})}X^{pu_F}
 =X^{pu_F}\prod_{j=1}^{cp}
       \bigl(1+v^{s+(2j-1)d}X^{u_R}\bigr).
\]
The conjugated logarithm is supported in the additive cone
\[
 pu_F+qu_R,\qquad p\ge1,\quad 0\le q\le cp.
\]
Exponentiation, removing the $u_F$-axis factor, and ordered ray
factorization remain in this cone. In the classical limit the term linear
in the $p$th initial $\mathsf F$ coefficient $U$ is the Hamiltonian
\[
 \frac{U}{pg_F}z^{pu_F}(1+z^{u_R})^{cp}.
\]
For $1\le q\le cp$, its wall-function coefficient at
$w=pu_F+qu_R$ is
\[
 \frac{g(w)}{pg_F}\binom{cp}{q}U>0.
\]
Universal positivity and replacement of $(p,q)$ by $(kp,kq)$ give class
$\mathsf F$ on every allowed interior ray, including the upper boundary.
The reverse input order uses the favorable inverse conjugation and the
reflected cone.

It remains to treat two normalized $\mathsf R$ inputs. We first specify the
lattice comparison for their classical limits. Set
\[
 K_0=\ker\Lambda(u_1,-)\cap\ker\Lambda(u_2,-),\qquad Q_0=M/K_0.
\]
The subgroup $K_0$ is saturated, so $Q_0$ is a free rank-two lattice. Every
local normal has the same value subgroup on $M$ and $Q_0$. The images of
$u_1,u_2$ are linearly independent, since pairing a relation with them gives
zero coefficients. For $m,m'\in M$ put $\nu_i(m)=\Lambda(u_i,m)$ and define
\[
 \omega_0(\bar m,\bar m')
 =\frac{\nu_1(m)\nu_2(m')-\nu_2(m)\nu_1(m')}{\kappa}.
\]
This is a well-defined nondegenerate rational alternating form on
$Q_0\otimes\Q$, and $\omega_0(\bar u_i,\bar m)=\nu_i(m)$.
After choosing an oriented lattice basis of $Q_0$, write
$\omega_0=\lambda\det$, $\lambda>0$. Write
\[
 \bar u_i=s_i v_i,\qquad v_i\text{ primitive},\qquad
 \det(v_1,v_2)=\Delta>0.
\]
Then
\begin{equation}\label{eq:rf-lattice-dictionary}
 g_i=\lambda s_i,\qquad
 \kappa=\lambda s_1s_2\Delta.
\end{equation}
The classical initial wall functions on $Q_0$ are
$1+z^{s_1v_1}$ and $1+z^{s_2v_2}$.

Here is the comparison with standard rank-two directions. Let
$L=\Z v_1+\Z v_2$, of index $\Delta$ in $Q_0$. Restricting the wall actions
to $L$ raises both initial functions to the power $\Delta$.
Consider instead the standard diagram on $L$ with initial functions
\[
 1+x^{\Delta s_1},\qquad 1+y^{\Delta s_2}.
\]
All its exponents lie in $\Delta L$. Restricting to that lattice and
relabeling $\Delta L$ by $L$ multiplies every primitive-normal evaluation
by $\Delta$. Its relabeled wall functions, raised to the power $\Delta$,
therefore give the preceding restricted diagram, by uniqueness.
For an outgoing primitive direction in $L$, let $I$ be the index of the
restriction of its $Q_0$-primitive normal to $L$. Thus its original
wall function is the relabeled standard wall function raised to
$\Delta/I$.
To check that this is a positive integer, take
$v_1=(1,0)$, $v_2=(t,\Delta)$ with $\gcd(t,\Delta)=1$.
For a primitive direction $(r_1,r_2)$ in $L$ the index is
\[
 I=\frac{\Delta}{\gcd(r_1+tr_2,\Delta)}.
\]
This proves the comparison directly; it is also the proper-index formula
of \cite[Theorem 9.5]{BLM}.

Fix now a primitive positive pair $a=(a_1,a_2)$ and put
\[
 q(a)=g_1a_1^2+g_2a_2^2-\kappa a_1a_2,\quad
 A_1=s_1a_1,\quad A_2=s_2a_2,\quad
 \ell_i=\Delta s_i.
\]
The $k$th actual carrier multiple corresponds in the standard diagram to
$(\Delta kA_1,\Delta kA_2)$. These two coordinates are divisible by
$\ell_1,\ell_2$, respectively. More explicitly, if
$b=\gcd(A_1,A_2)$, the primitive standard direction is
$(A_1/b,A_2/b)$ and the multiplicity is $\Delta kb$.
Thus the divisibility hypotheses of the standard coefficient formula
hold at every actual multiple. Moreover,
\[
 \ell_2A_1^2+\ell_1A_2^2-\ell_1\ell_2A_1A_2
 =\frac{\Delta s_1s_2}{\lambda}\,q(a).
\]
When $q(a)<0$, the strict-interior assertion of
\cite[Theorem B.1]{BLM} gives a strictly positive coefficient at every one
of these multiples. The positive integer power $\Delta/I$ preserves this
property.

If $q(a)=0$, set $N=\Delta^2s_1s_2$.
For an integer $N\ge5$,
\[
 (N-3)^2<N(N-4)<(N-2)^2,
\]
so the two null slopes are irrational. A positive rational null ray
therefore requires $N=4$.
The possibilities $(\Delta;s_1,s_2)$ are
$(1;2,2)$, $(1;4,1)$, $(1;1,4)$, and $(2;1,1)$.
The corresponding standard central wall functions are
\[
 \frac1{(1-x^2y^2)^2},\qquad
 \frac{1+x^4y^2}{(1-x^4y^2)^2},\qquad
 \frac{1+x^2y^4}{(1-x^2y^4)^2},\qquad
 \frac1{(1-x^2y^2)^2},
\]
as in \cite[Examples 5.21--5.22]{BLM}.
Their coefficients at the actual $k$th multiples are $k+1$ or $2k+1$,
and the same index comparison applies. Thus every ray with $q(a)\le0$
is of class $\mathsf F$.

For $q(a)>0$, the positive-Euler argument in
Proposition~\ref{prop:hallray} gives either the identity or
$\Psi_{v^{\delta}}$ on the carrier, where
$\delta=\gcd(g_1a_1,g_2a_2)$.
The exact divisibility can also be read directly: $\delta$ divides both
$g_i a_i$, and each $g_i$ divides $\Lambda(u_i,m)$ for every $m\in M$;
hence $\delta\mid\Lambda(a_1u_1+a_2u_2,m)$.
For completeness, the rigidity step uses a stable species representation
of dimension $ja$. Its finite division endomorphism ring has degree
$e$ dividing both $jg_i a_i$, so $e\le j\delta$. Since
$\delta\mid q(a)>0$ and the Euler identity gives
$j^2q(a)\le e$, one obtains
\[
 j^2\delta\le j^2q(a)\le e\le j\delta.
\]
Thus $j=1$, $q(a)=e=\delta$, and the stable object is rigid.
Two distinct stable objects of that dimension would have zero Hom and
positive Euler pairing; therefore at most one exists. Its semistable
category consists of its direct sums, whose Hall series is the stated
dilogarithm. Equality at unbounded prime powers gives the rational
identity coefficientwise. Initial shifts $v^{s_i}$ multiply the output
variable by $v^{a_1s_1+a_2s_2}$. Finally
\eqref{eq:rf-normalization} converts the resulting admissible factor into
normalized $\mathsf R$ factors.
\end{proof}

\subsection{Propagation in arbitrary rank}
\begin{theorem}\label{thm:rf-global}
At every finite height the cluster diagram admits an equivalent
representative whose ray labels have presentations by $\mathsf R$ and
$\mathsf F$ factors. The same assertion holds for any auxiliary positive
charge map and finite family of initial factors of these two classes,
with generic affine translations allowed.
\end{theorem}
\begin{proof}
We prove the assertion for all finite auxiliary data simultaneously.
Normalize admissible dilogarithms by \eqref{eq:rf-normalization}, give the
resulting factors independent tags, and use Lemma~\ref{lem:lift}.
Its projection is surjective, its kernel is radical, and all wall supports
may be chosen cylindrical along that kernel. It preserves normal value
subgroups, recession directions, and completed path products.
At a fixed height only finitely many positive tags occur. Generic
translations of the initial hyperplanes make each codimension-two joint
lie on at most two initial walls. The affine completion and its central
asymptotic diagram are provided by
\cite[Sections 5.1--5.2]{DM}.

We first give the local induction step. Assume the assertion through
ordinary height $H-1$ for all auxiliary data. Consider a local diagram
whose full-line inputs are complete factors $G_i$ of the two classes, on
independent new tags $\epsilon_i$, and give them old weights $h_i\ge1$.
Suppose at most two have weight one. Put
\[
 \operatorname{wt}(b)=\sum_i h_i b_i,\qquad
 |b|=\sum_i b_i,\qquad J=\{i:h_i\ge2\}.
\]
Degrees using an index in $J$ span a Lie ideal. Setting these tags to zero
therefore gives exactly the at-most-two-input completion on the remaining
coordinate face.
By induction take a presentation through new height $H-1$ of the full
local completion, and retain its factors whose carriers use $J$.
If $b$ uses $J$ and $\operatorname{wt}(b)\le H$, then $|b|\le H-1$.
Thus every coefficient of every retained ray logarithm that is required
through old height $H$ agrees with the actual completion.
On the complementary face insert the complete two-wall presentation from
Lemma~\ref{lem:rf-two-wall}. The face quotient identifies its coefficients
with those of the actual completion. Factors on the same physical ray
commute; comparing their logarithms degree by degree proves equality
through old height $H$. This supplies a presentation by full factors with
the required finite jet.

Now take a finite polyhedral representative of the actual affine diagram
through height $H$, refining it with a representative supplied by induction
through $H-1$. At every joint its incoming labels have presentations
through $H-1$. The only possible weight-one factors are the at most two
original initial atoms. Indeed every atom has a strictly positive first
classical wall-function coefficient, so a product of such atoms containing
a height-one carrier cannot have zero first classical coefficient.
Setting all but one initial tag to zero leaves the single-wall diagram.
Consequently its pure tag-ray component is the complete original atom
on that initial wall, and is the identity elsewhere. In the chosen
presentations replace this component by that atom itself. This preserves
the finite jet and leaves exactly one weight-one factor for each initial
wall through the joint, hence at most two.

We verify precisely how the highest-degree error propagates. For a local
incoming ray label $I_r$, choose a full-factor lift $L_r$ agreeing through
$H-1$. In the truncated group through height $H$,
\[
 E_r=I_r L_r^{-1}
\]
is central. Add a complete line with label $E_r$ to the consistent
completion of the $L_r$. A small loop crosses this line once in each
direction, and centrality cancels its two contributions. The incoming
label becomes $I_r$. Uniqueness of the local completion consequently gives
\begin{equation}\label{eq:rf-central-error}
 O_r=O_r(L)E_r
\end{equation}
for the total outgoing labels.
On a fixed physical ray, carriers from different tag rays have
positively proportional images under $\rho$. Their pairings vanish.
Its Lie algebra is therefore the degreewise direct sum of commuting
pure tag-ray Lie algebras. Projection of the logarithm to any such summand
is a Lie homomorphism, and each factor belongs to one summand.
Thus factorability is equivalent to factorability in each pure tag-ray
component. If a selected incoming component admits a
presentation through $H$, choose its lift to agree through $H$.
Its component of $E_r$ is the identity, so \eqref{eq:rf-central-error}
and the local induction step give a presentation for its outgoing
component through $H$. Other height-$H$ errors cannot change this
component. This comparison takes place in the original auxiliary grading
after any local re-tagging has been projected back: all local tag rays
mapping to the selected old tag ray are first grouped together.
The common primitive normal has the same orientation for all these
factors. On subsequently identifying tags, first classical coefficients
at coincident carriers add positively, so no first term is lost.

Suppose that a wall component fails to have a presentation through $H$.
Choose a general point in a cell carrying it and follow the positive
carrier direction. This path remains in its supporting hyperplane.
One can choose the point so that the path avoids the codimension-two
skeleton within that hyperplane: for each cell of that skeleton, the union
of its translates by the carrier direction has codimension at least one.
There are finitely many cells. The path therefore crosses finitely many
transverse facets at generic joints. The preceding local implication,
read backwards, propagates failure from the outgoing side to the incoming
side. At a commuting joint local consistency simply continues the label;
a facet parallel to the carrier direction is not crossed.
Every noninitial outgoing support is a closed rational polyhedron whose
recession cone omits that positive direction. Its intersection with the
tracing half-line is bounded. Indeed an unbounded sequence on the line,
inserted into the finitely many defining inequalities and divided by the
line parameter, would place the direction in the recession cone.
The path eventually leaves all finitely many noninitial supports.
Only an initial atom or the identity remains, both of which have
presentations. This contradiction completes the induction for the affine
diagram.

Taking recession cones gives its central asymptotic diagram. Subdivided
pieces with recession dimension smaller than the wall dimension disappear;
coincident remaining factors multiply. At any fixed height a generic path
has, after sufficiently large dilation, the ordered crossings prescribed
by these recession cones. Thus path products and consistency pass to the
asymptotic diagram. Projection and uniqueness give the original central
completion. The induction begins at height one, where all factors are
initial, and hence proves the assertion for every $H$.
\end{proof}

\subsection{Theta support and finite words}
\begin{theorem}\label{thm:support-specialization}
For every general endpoint $Q$, every $m\in M$, and every $a\in P$, write
\[
 \Theta_{m,Q}=\sum_{a\in P}t_{m,a,Q}(v)X^{m+pa}.
\]
Then
\begin{equation}\label{eq:theta-support-specialization}
 t_{m,a,Q}(v)\ne0\quad\Longleftrightarrow\quad
 t_{m,a,Q}(1)>0.
\end{equation}
For a fixed ordered finite word
$W_Q=\Theta_{m_1,Q}\cdots\Theta_{m_k,Q}$, let
$c_W^r(v)$ denote its formal theta coefficient at $r$. These coefficients
are independent of $Q$, specialize to the classical coefficients, and
satisfy
\begin{equation}\label{eq:word-support-specialization}
 c_W^r(v)\ne0\quad\Longleftrightarrow\quad c_W^r(1)>0.
\end{equation}
In particular quantum and classical words have the same output labels.
\end{theorem}
\begin{proof}
First take a lattice-general endpoint and a fixed target charge $a$.
Every contributing bend has positive charge and every partial sum is at
most $a$ coordinatewise. Thus the coefficient depends only on a diagram
through height $\htg(a)$. Use Theorem~\ref{thm:rf-global} at that height.
At an $\mathsf R$ factor with charge $b\in P$, a favorable crossing with
absolute pairing $\lambda$ has the centered Gaussian coefficients
\[
 v^{sj}\gb{\lambda/g(pb)}j{v^{g(pb)}},\qquad
 0\le j\le\lambda/g(pb).
\]
Every one specializes to a strictly positive binomial coefficient.
At an $\mathsf F$ factor with charge $b\in P$, the same classical action is
$f_b^{\lambda/g(pb)}$. At a genuine transverse crossing the exponent
$\lambda/g(pb)$ is a positive integer, and each positive carrier multiple
has strictly positive coefficient in this power. The quantum action has
no shifts off that carrier. For a product of factors a nonzero action
coefficient has a nonzero summand in its finite factorwise expansion;
every such summand has strictly positive classical value. This also
handles coincident factors without altering the crossing geometry.
A nonzero quantum broken-line sum therefore has at least one nonzero path
contribution whose classical value is strictly positive. All classical
path contributions are nonnegative. Matching of the finite group jets
identifies both adjoint-action jets, by
Lemma~\ref{lem:rf-classical-limit}, so the resulting classical coefficient
is the coefficient of the actual diagram. This proves the forward
implication in \eqref{eq:theta-support-specialization}; the reverse
implication follows by evaluation. Lemma~\ref{lem:endpoint-continuation}
extends the conclusion to every general endpoint.

Set $s=m_1+\cdots+m_k$. The word belongs to the fixed positive translate
$s+pP$. Lemma~\ref{lem:formal-expansion} gives its unique expansion
\[
 W_Q=\sum_{b\in P}c_W^{s+pb}(v)\Theta_{s+pb,Q}.
\]
Each wall action and its inverse add positive charges. Hence, on any
finite coordinate box $0\le b\le a$, they are continuous and preserve
the lower bound $s$. Applying endpoint transport to the expansion and
using uniqueness proves that its coefficients are independent of $Q$.
The recursion in that lemma consists of finite sums and products, and
therefore commutes with $v\mapsto1$; its specialization is exactly the
classical theta expansion.

Fix $r=s+pa$. Only the finitely many labels $s+pb$, $0\le b\le a$, can
contribute to its monomial coefficient. Choose a lattice-general point
$Q$ sufficiently near $r$ that
\[
 \nu_u(Q)\nu_u(r)>0
 \quad\text{if }0<\htg(u)\le\htg(a)\text{ and }\nu_u(r)\ne0.
\]
The reverse ray $Q+\R_{\ge0}r$ avoids every relevant wall hyperplane,
because $\nu_u(Q)+t\nu_u(r)$ is never zero for $t\ge0$.
A broken line with terminal exponent $r$ consequently has no last genuine
bend. Thus
\[
 [X^r]\Theta_{s+pb,Q}=\delta_{a,b}\quad(0\le b\le a),\qquad
 c_W^r(v)=[X^r]W_Q.
\]
For $r=0$ the same statement uses the constant terminal path.
Expanding the product gives the finite formula
\begin{equation}\label{eq:word-coefficient-finite-sum}
 c_W^{s+pa}(v)=
 \sum_{a_1+\cdots+a_k=a}
 v^{\sum_{i<j}\Lambda(m_i+pa_i,m_j+pa_j)}
 \prod_{i=1}^k t_{m_i,a_i,Q}(v).
\end{equation}
Every nonzero summand has strictly positive value at $v=1$ by the first
part, and every quantum phase specializes to one. A nonzero sum therefore
has strictly positive classical value. Evaluation proves the converse.
Labels outside $s+pP$ have zero coefficient on both sides, by the formal
expansion lemma. This proves \eqref{eq:word-support-specialization}.
\end{proof}

\begin{corollary}\label{cor:finite-word-specialization}
For every fixed ordered finite word, its quantum theta expansion has
finitely many nonzero outputs if and only if its classical theta expansion
does. In particular the condition that every binary theta product has
finite output is equivalent in the quantum and classical settings.
\end{corollary}
\begin{proof}
The output sets are equal by
\eqref{eq:word-support-specialization}.
\end{proof}

Let $\mathscr F_R$ be the ring of formal series with coefficients in $R$
and support contained in a finite union of translates of $pP$, with the
coefficientwise multiplication of Section~\ref{sec:data}.

\begin{corollary}\label{cor:middle-classical-isomorphism}
The quantum and classical Laurent-finite label sets are equal in every
seed. Write this common set as $S$. There is an isomorphism of
$\Z$-algebras
\[
 \Mt/h\Mt\ \simeq\ \Mt^{\rm cl}
       :=\bigoplus_{m\in S}\Z\theta_m,
 \qquad [\Theta_m]\longmapsto\theta_m.
\]
Moreover, inside the positive-charge formal ring $\mathscr F_R$,
\[
 \Mt\cap h\mathscr F_R=h\Mt.
\]
\end{corollary}
\begin{proof}
Equality of monomial supports in
\eqref{eq:theta-support-specialization} gives equality of Laurent-finite
labels in each chart. Mutation transports the same labels in both
settings. The specialization map is surjective because every classical
basis vector has its quantum lift. If a finite sum
$\sum c_m(v)\Theta_m$ specializes to zero, pointed independence of the
classical theta series gives $c_m(1)=0$ for every $m$. Division by the
monic polynomial $v-1$ in $\Z[v^{\pm1}]$ gives $c_m\in hR$.
This proves both the kernel statement and formal saturation.
The product formulas specialize coefficientwise, so the resulting
bijection is an algebra homomorphism.
Alternatively, closure follows directly from
Theorem~\ref{thm:support-specialization}: a nonzero classical output
coefficient contributes the leading monomial of that output with positive
coefficient to the product. For Laurent-finite inputs the product has
finite support, so it has finitely many output labels; positivity also
puts the whole support of each output inside that finite support.
The same assertions then hold quantum mechanically by support equality.
\end{proof}

\begin{corollary}\label{cor:canonical-finite-output-specialization}
Suppose every classical binary theta product has finite theta output.
Let $\mathcal C_R$ be the ordinary $R$-algebra generated by all quantum
theta series, and let $\mathcal C_{\Z}^{\rm cl}$ be the corresponding
classical algebra. Then
\[
 \mathcal C_R=\bigoplus_{m\in M}R\Theta_m,\qquad
 \mathcal C_R\cap h\mathscr F_R=h\mathcal C_R,
 \qquad \mathcal C_R/h\mathcal C_R\simeq\mathcal C_{\Z}^{\rm cl}.
\]
\end{corollary}
\begin{proof}
Corollary~\ref{cor:finite-word-specialization} transfers the assumed
binary finite-output condition. The displayed algebraic direct sum is
therefore an algebra containing all theta generators, hence equals
$\mathcal C_R$. The kernel and saturation argument of
Corollary~\ref{cor:middle-classical-isomorphism} applies to any of its
finite theta sums. Specialization respects multiplication.
\end{proof}

\section{Valuative independence}\label{sec:vit}
Fix a seed and a lattice-general endpoint $Q$. In this section and Section~\ref{sec:vertices}, supports are evaluated at this same $Q$; finiteness here means finiteness at $Q$. At a general wall point $y$, let $u$ be the primitive charge in $N$, and let $\delta=\gcd_i(d_i u_i)$. In particular $\nu_u(M)=\delta\Z$ and $\nu_u(pu)=0$. If $H_y(z)$ is the merged ray label at $y$, put $A_{y,\lambda}(z)=H_y(v^\lambda z)/H_y(v^{-\lambda}z)$ for $\lambda\in\delta\Z_{>0}$, and set
\[
 S_y=\supp_zA_{y,\delta}\subseteq\N,\qquad
 C_y=\conv_\Q(S_y/\delta).
\]
Here $\conv_\Q$ denotes finite rational convex combinations. The set $C_y$ is $[0,L_y]\cap\Q$ with $L_y=\max S_y/\delta$ if bounded, and $\Q_{\ge0}$ otherwise. It includes zero.

A rational broken line has segment exponents in $M_\Q$ and velocity equal to minus the segment exponent. At a transverse crossing at $y$, its incoming and outgoing exponents $x,x^{\prime}$ satisfy
\begin{equation}\label{eq:rbend}
 x'=x+|\nu_u(x)|c\,pu,\qquad c\in C_y.
\end{equation}
It has finitely many genuine bends and avoids seams. A crossing with $c=0$ may be inserted as a record. Its shear is
\[
 T=I+\operatorname{sgn}(\nu_u(x))c\,pu\otimes\nu_u,\qquad
 T^{-1}=I-\operatorname{sgn}(\nu_u(x))c\,pu\otimes\nu_u.
\]
Here $I$ is the identity on $M_\Q$, $\operatorname{sgn}$ is the sign of a nonzero real number, and $(pu\otimes\nu_u)(b)=\nu_u(b)pu$ for $b\in M_\Q$. Since $\nu_u(pu)=0$, the shear fixes the supporting hyperplane pointwise and has determinant one.

\begin{lemma}\label{lem:rational}
For $m\in M$, the final exponents of rational broken lines with initial exponent $m$ and endpoint $Q$ are exactly
\[
 \bigcup_{k\ge1}k^{-1}\supp\Theta_{km,Q}.
\]
If $\Theta_m$ is finite, their convex hull is $\Newt(\Theta_m)$, and every real linear functional attains its minimum on this set.
\end{lemma}
\begin{proof}
At bend $i$, let $y_i$ be the crossing point, $c_i\in C_{y_i}$ its bend parameter, $x_i$ the incoming exponent, and $u_i$ the primitive charge. Put $\nu_i=\nu_{u_i}$ and $\delta_i=\gcd_j(d_j(u_i)_j)$. Choose a finite expression $\delta_i c_i=\sum_j a_{ij}s_{ij}$, with $a_{ij}\in\Q_{\ge0}$, $s_{ij}\in S_{y_i}$ and $\sum_j a_{ij}=1$. Choose a common $k>0$ making all $kx_i$ integral and all
\[
 N_i=\frac{k|\nu_i(x_i)|}{\delta_i},\qquad N_i a_{ij}
\]
integers. The identity $k|\nu_i(x_i)|c_i=\sum_j(N_i a_{ij})s_{ij}$ expresses this increment as a sum of $N_i$ members of $S_{y_i}$. Equation~\eqref{eq:cocycle} permits this actual bend. Reparameterizing the path by $t\mapsto kt$ gives an actual broken line from $km$. Ordered positivity prevents cancellation of its final term. Conversely, divide all exponents of an actual path from $km$ by $k$.
Each selected integer in $\supp A_{N\delta}$ is a sum of $N$ members of $S_y$, so the divided rule is \eqref{eq:rbend}. This proves the equality. Proposition~\ref{prop:scaling} gives the convex-hull assertion. The finite support for $k=1$ is included and attains every minimum.
\end{proof}

\begin{lemma}\label{lem:localcertificate}
For a general wall point $y$ and a finite subset $F\subset S_y$, there is a relative neighborhood $W$ in its hyperplane such that $F\subset S_{y'}$ for every general $y'\in W$. Finite rational broken-line records with fixed initial exponent and endpoint vary continuously with their rational bend parameters while transversality, time order, and membership in the chosen relative neighborhoods persist.
\end{lemma}
\begin{proof}
Choose a height at least $s\htg(u)$ for every $s\in F$. In that finite diagram the merged truncated action is constant on the relative open cell containing $y$. Its nonzero coefficients therefore persist in a smaller relative neighborhood. Higher walls cannot change them.
For the continuity assertion, let $\nu_i=\nu_{u_i}$ be the normal of the $i$th recorded wall, where $u_i$ is its primitive charge. Let $T_1,\ldots,T_r$ be the recorded rational shears, $P_i=T_i\cdots T_1$ and $P_0=I$. Unfolding gives the line $P_r^{-1}Q-tm$. The crossing times and points are
\begin{equation}\label{eq:unfold}
 t_i=\frac{\nu_i(P_{i-1}P_r^{-1}Q)}{\nu_i(P_{i-1}m)},\qquad
 q_i=P_{i-1}(P_r^{-1}Q-t_i m).
\end{equation}
The nonzero denominators, strict inequalities $t_1<\cdots<t_r<0$, and the required locations are open conditions. Formula~\eqref{eq:unfold} is continuous wherever they hold.
These rational records avoid the seams of the full diagram for lattice-general $Q$. At a transverse hyperplane, the crossing-point map in \eqref{eq:unfold} is a surjective rational map of rank $\rank M-1$ onto that hyperplane. The preimage of any rational codimension-two seam span is a proper rational subspace. The same projection argument applies to an unrecorded crossing on any segment. A segment contained in a wall would itself require a proper rational linear condition on $Q$.
There are countably many such conditions. The chosen $Q$ avoids all of them. Additional wall crossings select the constant term.
\end{proof}

Fix a real functional $\ell$. Transport it backwards along a recorded path: just after bend $i$ it is $\ell_i=\ell\circ T_r\cdots T_{i+1}$. Call a crossing taut if its parameter minimizes $\ell_i(x+|\nu_u(x)|c\,pu)$ over $c\in C_y$.

\begin{lemma}\label{lem:taut}
A rational path attaining the minimum of $\ell$ among all rational paths with its initial exponent and endpoint is taut at every transverse crossing, including those where it does not bend.
\end{lemma}
\begin{proof}
If a crossing fails, insert it as a zero-bend record if necessary, and choose a rational $c'\in C_y$ giving a smaller value. Choose finite support certificates for all existing parameters and for $c'$. Lemma~\ref{lem:localcertificate} provides relative neighborhoods preserving them. Replace the selected parameter by $(1-\tau)c+\tau c'$ for a sufficiently small positive rational $\tau$, leaving all other parameters and crossing signs fixed.
Reconstruct the path from \eqref{eq:unfold}, keeping $m$ and $Q$ fixed. All open conditions persist, and the combined finite certificates make the new parameters legal. The full-diagram seam condition also persists by lattice generality and rationality of the new record.

The earlier exponent is unchanged, as are all later shears. Hence the change of final value is exactly
\[
 \tau|\nu_i(x)| (c'-c)\,
 \ell(T_r\cdots T_{i+1}pu_i)<0,
\]
contradicting minimality. The full cocycle identity and preserved finite certificates justify the bends after clearing denominators.
\end{proof}

\begin{lemma}\label{lem:reverse}
Suppose $\ell(w)\ne0$ for every $0\ne w\in M_\Q$. Two minimal rational paths with endpoint $Q$ and the same final exponent have the same initial exponent and the same genuine bend record.
\end{lemma}
\begin{proof}
At a reverse crossing, the outgoing exponent $b$ determines $|\nu_u(x)|=|\nu_u(b)|$. The transported functional remains nonzero on nonzero rational vectors because the shears are invertible and rational. Thus minimization has a unique parameter: zero if $\ell_i(pu)>0$, and $L_y$ if $\ell_i(pu)<0$ and $C_y$ is bounded. If it is unbounded in the latter case, no minimum exists, so that state cannot occur on a minimal path. The incoming exponent is uniquely $b-|\nu_u(b)|c\,pu$.
The two paths have the same final straight segment. Compare the finite union of their genuine bends, starting from $Q$. At the first possible difference they meet the same wall with the same outgoing exponent and future functional. The other path, even if straight there, must be taut. The unique parameter forces equality. Repeating over the finite union proves the claim. A zero final exponent forces all exponents to be zero by invertibility of the shears.
\end{proof}
\begin{proof}[Proof of the Newton assertion in Theorem~\ref{thm:newton}]
First take $\ell$ as in Lemma~\ref{lem:reverse}. Each finite theta support has a unique minimal exponent. A path contributing it is minimal among rational paths by Lemma~\ref{lem:rational}. Two distinct labels cannot have equal minimum values: genericity would make their minimal exponents equal, and Lemma~\ref{lem:reverse} would make the labels equal. A finite combination therefore has a unique theta summand supplying its smallest term, irrespective of the signs of its nonzero coefficients. This proves
\[
 \val_\ell\left(\sum c_m\Theta_m\right)=\min_m\val_\ell(\Theta_m).
\]
Both sides are minima of finitely many linear functions and hence continuous in $\ell$. Such generic functionals are dense, so the equality holds for every real $\ell$. Convex separation gives the asserted Newton equality. Choosing a generic $\ell$ in the interior of a vertex normal cone also proves unique ownership of every joint vertex.
\end{proof}

\begin{corollary}\label{cor:window}
For every convex set $P_0\subset M_\R$,
\[
 (K\otimes_R\Mt)\cap\operatorname{span}_K\{X^a:a\in P_0\cap M\}
 =\bigoplus_{\substack{m\in\Theta_{\rm fin}\\\supp\Theta_m\subset P_0}}K\Theta_m.
\]
The spans consist of finite sums. If $P_0$ is bounded, the right side has finitely many labels. Any collection of linear valuation lower bounds holds for a finite theta combination exactly when it holds for every nonzero summand.
\end{corollary}
\begin{proof}
The Newton equality puts every participating support inside the convex hull of the support of the sum. A bounded set has finitely many lattice points, and each theta contains its label. The valuation assertion follows from the minimum identity.
\end{proof}

\section{Vertex coefficients and base change}\label{sec:vertices}
\begin{lemma}\label{lem:2L}
At a general wall point $y$, write $u$ for its primitive charge, $\delta=\gcd_i(d_i u_i)$, and $A_\lambda=A_{y,\lambda}$. Suppose the basic-pairing action $A_\delta(z)$ is a polynomial of degree $L$. It is a finite product of Gaussian dilogarithm actions, has coefficients in $\N[v^{\pm1}]$, and has leading $z$ coefficient one. The same leading-coefficient assertion holds for $A_{h\delta}$, $h\ge1$.
\end{lemma}
\begin{proof}
For $L=0$ the action is one. For $L>0$, choose the atomic representative of Theorem~\ref{thm:ordered} through charge height $2L\htg(u)$. On the ray, its factors are $\Psi_{v^d}(v^t z^k)$, with $d\mid k\delta$, or $\exp(cz^k)$ with $c>_\infty0$. Their actions are respectively
\[
 \sum_{j=0}^{k\delta/d}v^{tj}\gb{k\delta/d}j{v^d}z^{kj},
 \qquad \exp\bigl(c(v)(v^{k\delta}-v^{-k\delta})z^k\bigr).
\]
Discard factors with $k>2L$. A remaining $k>L$ would give a nonzero coefficient above $L$ and at most $2L$, impossible by noncancellation. Thus $k\le L$. An exponential factor would give such a coefficient at the smallest multiple of $k$ above $L$, which is at most $L+k\le2L$. It too is impossible. Any remaining Gaussian factor of degree greater than $L$ gives the same contradiction.
Finally, if their degrees sum to more than $L$, the first partial sum exceeding $L$ is at most $2L$, and taking these top terms gives another forbidden nonzero coefficient. Hence their entire product has degree at most $L$. It agrees with $A_\delta$ through $2L$, so the polynomial equality is exact.

Its leading coefficient is a monomial $v^e$ with integer coefficient one. The wall action commutes with bar by Proposition~\ref{prop:integral}. Since $\delta\in\nu_u(M)$, this applies to $A_\delta$ itself, and forces $v^e=v^{-e}$, hence $e=0$. Iterating \eqref{eq:cocycle} gives
\[
 A_{h\delta}(z)=\prod_{j=0}^{h-1}A_\delta(v^{(h-1-2j)\delta}z).
\]
Its leading phase is $v^{L\delta\sum_{j=0}^{h-1}(h-1-2j)}=1$.
\end{proof}

\begin{proposition}\label{prop:monic}
Every vertex coefficient of a finite theta function is one. If $b$ is a vertex of $\conv\bigcup_{c_m\ne0}\Newt(\Theta_m)$ for a finite combination $\sum c_m\Theta_m$, then $[X^b]\sum c_m\Theta_m=c_{m_b}$ for its unique owner $m_b$.
\end{proposition}
\begin{proof}
Choose a generic functional in the interior of the vertex's minimum normal cone; this cone has nonempty interior even for a lower-dimensional polytope. Every path to the vertex is rationally minimal. Lemmas~\ref{lem:taut} and \ref{lem:reverse} show that there is exactly one merged-wall bend record. At each crossing its parameter is zero or the finite right endpoint of $C_y$. The former selects coefficient one.
The latter means $S_y$ is bounded, so Lemma~\ref{lem:2L} applies and its maximal action coefficient is also one. The product of these based action coefficients is one. Unique vertex ownership, proved in Section~\ref{sec:vit}, gives the final assertion.
\end{proof}

\begin{proposition}\label{prop:basechange}
For a finite nonempty set $J\subset\Theta_{\rm fin}$ let $E=\bigcup_{m\in J}\supp\Theta_m$. The matrix $([X^b]\Theta_m)_{b\in E,m\in J}$ has a unit triangular square minor of size $|J|$. Consequently the map
\[
 S\otimes_R\Mt\longrightarrow\T_S
\]
is injective for every nonzero commutative unital $R$-algebra $S$, where the based monomial lattice is unchanged. A finite nonzero combination over $S$ has Newton polytope equal to the convex hull of the Newton polytopes of its nonzero summands after specialization.
\end{proposition}
\begin{proof}
Choose a vertex of the joint polytope. Its row has entry one in its unique owner column and zero in every other column. Remove that column and choose a vertex of the remaining joint polytope. Repeat. Chosen rows are distinct, since an earlier row vanishes in every remaining column. In this order the selected square matrix is triangular with diagonal ones. It remains invertible after every base change, proving finite and hence arbitrary direct-sum independence.
Vertex coefficients of each theta remain one, so its polytope does not shrink. A joint vertex still has only its unique owner's nonzero scalar as coefficient, which remains nonzero even if $S$ has zero divisors. Thus the combination's joint vertices survive. All other terms lie in their convex hull.
\end{proof}

Propositions~\ref{prop:monic} and \ref{prop:basechange} complete Theorem~\ref{thm:newton}. In particular, for a finite theta function the quantum and classical Newton polytopes agree.

\subsection{The ordered scattering cone}
Let $R_{\ge0}^\infty=\{0\}\cup\{a\in R:\lc_\infty a>0\}$. In $\Mt$, require every scattering-chart coefficient of an element to lie in this set. Lemma~\ref{lem:detect} and Theorem~\ref{thm:ordered} give exactly
\[
 \bigoplus_{m\in\Theta_{\rm fin}}R_{\ge0}^\infty\Theta_m.
\]
This cone has no nonzero additively indecomposable element: every nonzero $f$ splits as $v^{-1}f+(1-v^{-1})f$, with both summands nonzero in the cone.

\begin{proposition}\label{prop:barcone}
In the bar-invariant part of the ordered scattering cone, the additively indecomposable nonzero elements are exactly the finite theta functions. They do not in general generate that cone additively.
\end{proposition}
\begin{proof}
Bar invariance of a finite combination is equivalent to bar invariance of every coefficient, by theta independence. The scalar semiring is therefore $\{0\}\cup\{a\in\Z[v+v^{-1}]:\lc_\infty a>0\}$. Its only nonzero additive indecomposable is $1$. A nonconstant member decomposes as $1+(a-1)$, since subtraction of the constant does not change the positive highest term. A constant is a positive integer and is indecomposable only when it is one.
Conversely a sum of nonconstant positive-leading bar-invariant polynomials cannot be the constant one: their highest degrees cannot cancel. Independence now gives the asserted indecomposables. For example $(v+v^{-1})\Theta_m$ is in the cone but cannot be a finite sum of theta functions with nonnegative integral multiplicities.
\end{proof}

\subsection{Formal series with a finite valuation bound}\label{sec:formal-vit}
For a nonzero formal series $f$ and a real linear functional $\ell$ on $M_\R$, define
\[
 \val_\ell(f)=\inf\{\ell(b):[X^b]f\ne0\}\in\R\cup\{-\infty\},
 \qquad \val_\ell(0)=+\infty.
\]
Every nonzero coefficient has valuation zero. For an $R$-algebra $A$, the notation $\Theta_{j,Q}\otimes_R A$ below means applying $R\to A$ to each monomial coefficient. Lemma~\ref{lem:formal-expansion} holds over $A$: its recursion divides only by the diagonal coefficient one.

\begin{lemma}\label{lem:formal-minimum}
Let $Q$ be lattice general and let $\lambda:M_\R\to\R$ be a real linear functional nonzero on every nonzero vector of $M_\Q$. If $\lambda$ attains a minimum on $\supp\Theta_{m,Q}$, the coefficient at its unique minimum exponent is one. If two theta functions attain the same minimum exponent, and that exponent minimizes $\lambda$ on both supports, their labels are equal.
\end{lemma}
\begin{proof}
Proposition~\ref{prop:scaling} and the clearing-denominators proof of Lemma~\ref{lem:rational} give
\[
 \conv\bigcup_{k\ge1}k^{-1}\supp\Theta_{km,Q}
 =\conv\supp\Theta_{m,Q}
\]
without boundedness of the support. An actual path to an attained minimum therefore minimizes $\lambda$ among rational paths. Lemmas~\ref{lem:taut} and \ref{lem:reverse} give its unique merged-wall bend record and the assertion about labels. At each bend, the minimizing parameter is zero or a finite right endpoint of $C_y$. Its coefficient is one in the first case, and Lemma~\ref{lem:2L} gives one in the second. Multiplication of these based action coefficients proves the claim.
\end{proof}
\begin{theorem}\label{thm:formal-vit}
Fix a lattice-general endpoint $Q$, a finite union
$S=\bigcup_{i=1}^r(b_i+pP)$ with $r\ge1$ and $b_i\in M$, a nonempty set $J\subseteq S$, and a real linear functional $\ell:M_\R\to\R$.
Let $A$ be a nonzero commutative unital $R$-algebra and $c_j\in A\setminus\{0\}$ for $j\in J$. If
\[
 \alpha=\inf_{j\in J}\val_\ell(\Theta_{j,Q})\in\R,
\]
where the valuations on the right are taken before base change, then the coefficientwise sum is defined and
\[
 \val_\ell\left(\sum_{j\in J}c_j(\Theta_{j,Q}\otimes_R A)\right)=\alpha.
\]
In particular a finite quantum valuation of a single theta function is preserved by every such base change.
\end{theorem}
\begin{proof}
Every exponent in $S$ has finitely many predecessors in $S$, by the coset decomposition in Lemma~\ref{lem:formal-expansion}. This proves local finiteness of the sum and its nonvanishing by triangular independence.
Choose a real functional $h$ with $h(pe_i)>0$ for all $i$ and $h(w)\ne0$ for every $0\ne w\in M_\Q$. The first conditions define a nonempty open cone, since $p$ is injective, and the latter exclude countably many proper hyperplanes. Put
\[
 \eta=\min_i h(pe_i)>0,\qquad H_0=\min_i h(b_i),
 \qquad E=\bigcup_{j\in J}\supp\Theta_{j,Q}.
\]
For $x=b_i+pa\in E$ and $\epsilon>0$,
\[
 (\ell+\epsilon h)(x)\ge\alpha+\epsilon H_0+\epsilon\eta\htg(a).
\]
Thus each sublevel set in $E$ is finite. Outside a countable set of positive $\epsilon$, the functional $\ell+\epsilon h$ is nonzero on all nonzero rational vectors. Its minimum on $E$ has one theta owner by Lemma~\ref{lem:formal-minimum}, and that theta coefficient is one. The corresponding coefficient in the sum is its nonzero $c_j$, even if $A$ has zero divisors. Hence the minimum of $\ell+\epsilon h$ on the support of the sum equals its minimum on $E$.
For any nonempty subset $E'\subseteq E$ with $q=\inf_{E'}\ell\in\R$, one has
\[
 q+\epsilon H_0\le\inf_{E'}(\ell+\epsilon h)
 \le\ell(x_\delta)+\epsilon h(x_\delta),
 \qquad \ell(x_\delta)<q+\delta,
\]
where $x_\delta\in E'$ is fixed before letting $\epsilon$ tend to zero. Taking this limit and then $\delta\downarrow0$ proves convergence to $q$. Apply this to $E$ and to the nonempty support of the sum. The latter has $\ell$ bounded below by $\alpha$ and bounded above at any chosen support point. Their equal perturbed minima therefore have equal limits.
\end{proof}

\section{Support certificates and reddening sequences}\label{sec:reddening}
For a mutation at $k$, let $\sigma=1$ if the current endpoint coordinate $Q_k>0$, and $\sigma=0$ if it is negative. Direct subtraction of the transformed label from the transformed final exponent in Proposition~\ref{prop:mutation} gives
\begin{equation}\label{eq:charge-rec}
 a'=J_{k,\sigma}(B)a+([m_k]_+-\sigma m_k)e_k,
\end{equation}
Here $J_{k,\sigma}(B)$ is the $n\times n$ matrix equal to the identity off row $k$, with entries $-1$ at $(k,k)$ and $[b_{kj}]_+-\sigma b_{kj}$ at $(k,j)$ for $j\ne k$. The frozen rows enter the exponent identity, while the charge recurrence depends only on the mutable matrix.

\begin{proposition}\label{prop:cert}
Choose finitely many mutation words along which all selected endpoint coordinates are nonzero. For a word $w$, let $a_w$ be the transported charge. Iterating \eqref{eq:charge-rec} defines an integer matrix $A_w$ and an integer offset $b_w(m)$ by $a_w=A_wa+b_w(m)$. If nonnegative rational weights satisfy
\[
 -\sum_{w,i}\lambda_{w,i}e_i^TA_w=\eta^T,\qquad\eta_i>0,
\]
then every support charge obeys
\[
 0\le a_j\le\left\lfloor\frac{\sum_{w,i}\lambda_{w,i}(b_w(m))_i}{\eta_j}\right\rfloor.
\]
For a fixed finite family $W$ of words, such weights exist if and only if
\[
 \{a\in\R_{\ge0}^n:A_wa\ge0\text{ for every }w\in W\}=\{0\}.
\]
There exists some finite family $W$ with such weights if and only if the same cone, with inequalities for all admissible finite words, is zero. All words use the same chosen endpoint and its successive transforms.
\end{proposition}
\begin{proof}
Actual transport preserves each nonzero coefficient and the target positive charge condition, so $a_w\ge0$. Weighted addition gives the bound. For fixed $W$, a certificate forces its cone to vanish. Conversely, finite-dimensional separation, equivalently the alternative theorem for linear inequalities, gives a nonnegative combination of the rows of the $A_w$ and the coordinate rows that is strictly negative. Dropping the nonnegative coordinate rows preserves strict negativity.
Rational approximation of the positive weights, with zero weights fixed, gives the required rational certificate. For the all-word assertion, intersect all homogeneous conditions with the compact simplex $a\ge0$, $\sum a_i=1$. If the intersection is empty, compactness gives a finite subfamily with empty intersection. Apply the fixed-family result to it.
\end{proof}

For one mutation from the positive chamber, \eqref{eq:charge-rec} yields
\begin{equation}\label{eq:onehop}
 a_k\le[-m_k]_++\sum_{i\ne k}[-b_{ki}]_+a_i.
\end{equation}
If $B$ is acyclic, $H=[-B]_+$ is nilpotent after ordering its vertices. Iterating $a\le[-m_{\rm mut}]_++Ha$ gives the finite bound
\[
 0\le a\le(I+H+\cdots+H^{n-1})[-m_{\rm mut}]_+.
\]
For the sharper reddening bound, suppose a mutation word takes $r$ to $s$ with auxiliary principal $c$-matrix $C^r(s)=-P$, where $P$ is the permutation matrix defined by $Pe_j=e_{\sigma(j)}$ for a permutation $\sigma$ of $\{1,\ldots,n\}$. Let $\phi:M_s\to M_r$ be the tropical label map along the inverse word, and $L$ its integral linear piece on the positive chamber of $s$.

\begin{lemma}\label{lem:opposite}
For each $m\in M_s$ there is a vector $b(m)\in\Z^n$, computable by \eqref{eq:charge-rec}, such that
\[
 Lp_s=-p_rP,\qquad Lm-\phi(m)=p_rb(m).
\]
The mutable block of $L$ is $-P$ and $DP=PD$.
\end{lemma}
\begin{proof}
On nonnegative mutable labels the theta functions are cluster monomials. Their degrees add under normalized multiplication, so $\phi$ is linear on the positive chamber with mutable columns the full $g$-vectors and frozen columns the identity columns. In this paragraph let $G$ denote the mutable block of $L$. Tropical duality gives $G^TDC^r(s)=D$; see \cite[Theorem 2.2.6 and Proposition 2.3.3]{Qin}. With $C^r(s)=-P$ this gives $G=-D^{-1}PD$. Its nonzero entries have absolute values $d_j/d_{\sigma(j)}$.
They are positive integers whose product along each permutation cycle is one. Hence all are one, proving $DP=PD$ and $G=-P$.

The exponent recurrence gives $Lp_s=p_rA$ for an integral product of $J$ matrices, and $L$ is symplectic. Compatibility then yields
\[
 (D\ \ 0)=p_s^T\Lambda_s
 =A^T(D\ \ 0)L=(-A^TDP\ \ 0),
\]
so $A=-P$. Summing the integral affine offsets in \eqref{eq:charge-rec} gives the second equality.
\end{proof}

\begin{theorem}\label{thm:box}
Put $d_s(m)=P^{-1}b(m)$. Then $d_s(m)\in\N^n$ and
\[
 \Theta^s_m=\sum_{0\le a\le d_s(m)}t_{m,a}(v)X^{m+p_sa},
 \qquad t_{m,a}(v)\in R,\quad t_{m,0}=t_{m,d_s(m)}=1.
\]
All labels are finite, and these theta functions are an $R$-basis of $\U$. If the mutation class is acyclic at some seed, $\A=\U$.
\end{theorem}
\begin{proof}
A term of charge $a$ transports to a term with charge $b(m)-Pa$ at endpoint $\phi(Q)$ in the $r$ diagram. At this endpoint the theta series has nonnegative charges. Hence $0\le a\le P^{-1}b(m)$. The initial term gives $b(m)\ge0$. The target theta's leading term pulls back to the corner $a=P^{-1}b(m)$, with coefficient one. This proves finiteness and the two corner assertions.
Proposition~\ref{prop:mutation} now gives upper-algebra membership and compatible pointedness at every seed. In Qin's notation take $q^{1/2}=v$, $p^*=p$, and the dominance order $g'=g+pa$. Full rank follows from compatibility, and the reddening word gives injective reachability. Thus \cite[Theorem 6.2.1(1), referring to Theorem 1.2.1(1)]{Qin} applies. In the mutation-acyclic case, \cite[Theorem 7.5]{BZ} gives $\A=\U$.
\end{proof}
The corner $m+p_sd_s(m)=L^{-1}\phi(m)$ is a bijective function of $m$. The support box and its occupied far corner show that $d_s$ is independent of the chosen opposing word. It is integer piecewise linear, homogeneous, and unchanged by frozen translation.

\begin{proposition}\label{prop:prod-box}
In the situation of Theorem~\ref{thm:box}, every nonzero output of $\Theta_m\Theta_n$ has label $g=m+n+p_sa$ satisfying
\[
 a\ge0,\qquad a+d_s(g)\le d_s(m)+d_s(n).
\]
The function $d_s$ is componentwise subadditive, and its continuous piecewise linear extension to $M_{s,\R}$ is convex.
\end{proposition}
\begin{proof}
The product is supported in the rectangle of charges from zero to $d_s(m)+d_s(n)$. Proposition~\ref{prop:finmult} puts the entire support of each output, including both its corners, inside that rectangle. Its leading label gives $a\ge0$, and its far corner gives the second inequality. The output $g=m+n$ occurs, so $d_s(m+n)\le d_s(m)+d_s(n)$. Positive homogeneity and continuous piecewise linearity extend this inequality to real arguments and imply convexity.
\end{proof}
\subsection{Finite expansions after freezing}\label{sec:finite-extension}
Let $I\subseteq\{1,\ldots,n\}$ and $F=\{1,\ldots,n\}\setminus I$.
Write $\Theta^I_{m,Q}$ for the theta series obtained by retaining only the initial walls indexed by $I$, on the same exponent lattice $M$ and at the same endpoint $Q$. Reordering the mutable coordinates as $I,F$ makes the restricted columns $p_I$ compatible with $\Lambda$, with diagonal $D_I=\diag(d_i)_{i\in I}$. Put $P_I=\{a\in P:a_k=0\text{ for }k\in F\}$. On series supported in $m+pP$, let $\pi_{m,I}$ retain just the coefficients at exponents in $m+pP_I$.

\begin{lemma}\label{lem:general-face}
For every label $m$ and lattice-general endpoint $Q$,
\[
 \pi_{m,I}\Theta_{m,Q}=\Theta^I_{m,Q}.
\]
\end{lemma}
\begin{proof}
The charge spaces indexed by $P\setminus P_I$ form a closed Lie ideal: adding a nonnegative charge cannot remove a positive coordinate outside $I$. The quotient of the completed positive-charge Lie algebra retains exactly the initial factors indexed by $I$. At each height its path products remain consistent, so scattering uniqueness identifies the quotient with the diagram for $I$. A broken line of total charge in $P_I$ has every bend charge in $P_I$.
Consequently taking this quotient commutes with its finite coefficient sum at each height, proving the identity. This is the charge-face mechanism of \cite[Lemma 5.1 and Theorem 5.2]{QinFreeze}, here applied with the individual parameters $v^{d_i}$.
\end{proof}

\begin{theorem}\label{thm:finite-extension}
Suppose $Q$ is lattice general and
\[
 \Theta^I_{m,Q}=\sum_{j\in J}c_j\Theta_{j,Q}
\]
is a finite coefficientwise identity with $J\subset M$ finite, distinct labels, nonzero $c_j\in K$, and every participating $\Theta_{j,Q}$ Laurent finite. Then $\Theta^I_{m,Q}=\Theta_{m,Q}$, this series is Laurent finite, and the expansion consists of the single term with label $m$ and coefficient one.
\end{theorem}
\begin{proof}
For any minimal label $u$ of $J$ in the positive-charge order, the coefficient at $X^u$ on the right is $c_u\ne0$. Thus $u\in m+pP$. Every label of $J$ lies above a minimal label, so $J\subseteq m+pP$. Comparing the coefficient at $X^m$ now forces $m\in J$ and $c_m=1$. In particular $\Theta_{m,Q}$ is one of the finite participants.

Define
\[
 \ell_I(x)=-\sum_{k\in F}d_k^{-1}\Lambda(x,e_k)\qquad(x\in M_\R).
\]
Compatibility gives $\ell_I(pe_i)=0$ for $i\in I$ and $-1$ for $i\in F$. Hence
$\val_{\ell_I}(\Theta^I_{m,Q})=\ell_I(m)$.
If $\Theta_{m,Q}$ differs from $\Theta^I_{m,Q}$, Lemma~\ref{lem:general-face} supplies an actual nonzero coefficient at $m+pa$ with $\sum_{k\in F}a_k>0$. Then
\[
 \val_{\ell_I}(\Theta_{m,Q})<\ell_I(m)
 =\val_{\ell_I}(\Theta^I_{m,Q})
 =\min_{j\in J}\val_{\ell_I}(\Theta_{j,Q}),
\]
contradicting $m\in J$. The last equality is finite valuative independence at $Q$. Finally pointed independence removes all other coefficients.
\end{proof}
Theorem~\ref{thm:finite-extension} is the finite-participant counterpart of the classical extension statements in \cite[Theorems 3.14 and 4.12]{CMMM}. The quantum comparison in \cite[Lemma 6.12]{MQ} assumes nonnegative specialized expansion coefficients.

\begin{corollary}\label{cor:controlled-extension}
The same-label conclusion holds for an infinite coefficientwise expansion with labels in a finite union of translates of $pP$, provided the participating quantum theta functions have a uniform finite lower bound for $\val_{\ell_I}$. It also holds if such an identity is given only after base change to a nonzero commutative unital $R$-algebra, under the same bound on the original quantum series.
If the original participating quantum series are all Laurent finite and the expansion is finite, the common series is Laurent finite.
\end{corollary}
\begin{proof}
Apply the unique triangular recursion of Lemma~\ref{lem:formal-expansion} in a finite union of cones containing the labels and $m+pP$. The pointed left side forces all coordinates outside $m+pP$ to be zero and its $m$ coordinate to be one. Theorem~\ref{thm:formal-vit}, with the bound taken before base change, replaces the last minimum identity in the preceding proof by an infimum identity. An actual nonzero off-face coefficient of the original $\Theta_{m,Q}$ would give the same strict contradiction.
The face identity proves equality of the original series. Triangular independence over the coefficient ring proves the assertion about the expansion.
\end{proof}

\begin{corollary}\label{cor:eventual-shift}
In the positive seed chart, suppose $\Theta_m^I\in\A_I$, where $\A_I$ is the cluster algebra with mutation restricted to $I$. There exists $f_0\in\N^F$ such that every $f\in\N^F$ with $f\ge f_0$ coordinatewise satisfies
\[
 \Theta_{m+f}=\Theta^I_{m+f}
 =v^{-\Lambda(f,m)}X^f\Theta_m^I,
 \qquad m+f\in\Theta_{\rm fin}.
\]
Here vectors in $\N^F$ have zero coordinates outside $F$.
\end{corollary}
\begin{proof}
Choose a finite cluster-word expression for $\Theta_m^I$. Every cluster variable obtained by mutation in $I$ is the same variable in the full seed. For $k\in F$, compatibility gives $\Lambda(e_k,p_Ia)=0$, so $X_k$ quantum commutes with each old cluster variable. Move its inverses to the left in each word, absorbing the scalar powers of $v$ into the coefficient.
This gives a finite expression $\sum_w r_wX^{c_w}U_w$, where $r_w\in R$, $c_w\in\Z^F$, and $U_w$ is a word in full cluster generators and original frozen inverses. Choose $(f_0)_k=\max(0,\max_w(-(c_w)_k))$. Then $X^f\Theta_m^I\in\A$ for every $f\ge f_0$.
Frozen translation in the seed with mutable set $I$ gives the displayed normalization. Theorem~\ref{thm:main} supplies a finite expansion in full finite theta functions, and Theorem~\ref{thm:finite-extension} identifies its label.
\end{proof}

\subsection{Finiteness under unfreezing}\label{sec:unfreezing}
Partition the mutable indices as $I\sqcup F$, where $F$ is nonempty, and let $s^{\rm fr}$ denote the seed obtained by freezing $F$. Its exponent lattice remains $M$; its charge lattice is $\Z^I$, with charge map $p_I$ given by the columns indexed by $I$. Write $p_F$ for the remaining columns. Subscripts $I$ and $F$ on vectors denote their corresponding coordinate subvectors. Assume
\begin{equation}\label{eq:oneway}
 B_{F,I}\ge0\quad\text{entrywise},\qquad B_{F,F}\text{ is acyclic}.
\end{equation}
Put $H=[-B_{F,F}]_+$ and define, for each label $m$,
\[
 t(m)=\sum_{j=0}^{|F|-1}H^j[-m_F]_+.
\]
The matrix $H$ becomes strictly triangular after ordering $F$, so $H^{|F|}=0$ and $(\operatorname{id}-H)t(m)=[-m_F]_+$.

\begin{lemma}\label{lem:frozen-face}
Every support charge of $\Theta_m^s$ satisfies $0\le a_F\le t(m)$. If $m_F\ge0$, then
\[
 \Theta_m^s=\Theta_m^{s^{\rm fr}}
\]
as formal series in the same based monomials.
\end{lemma}
\begin{proof}
For $k\in F$, equation~\eqref{eq:onehop} and $B_{F,I}\ge0$ give
\[
 a_k\le[-m_k]_++\sum_{j\in F}[-b_{kj}]_+a_j.
\]
Iteration of $a_F\le[-m_F]_++Ha_F$ through $|F|$ steps gives the bound.

When $m_F\ge0$, the bound gives $a_F=0$ for every support charge. Lemma~\ref{lem:general-face} identifies this zero-$F$-charge part with $\Theta_m^{s^{\rm fr}}$, proving the equality.
\end{proof}

\begin{theorem}\label{thm:unfreezing}
Assume \eqref{eq:oneway}. For a label $m$, define
\[
 g^{(k)}=-e_k+[-pe_k]_+\quad(k\in F),\qquad
 b=m-\sum_{k\in F}t_k(m)g^{(k)}.
\]
If $\Theta_b^{s^{\rm fr}}$ is finite, then $\Theta_m^s$ is finite. Writing
\[
 A_b=\{a_I\in\N^I:[X^{b+p_Ia_I}]\Theta_b^{s^{\rm fr}}\ne0\},
\]
one has
\begin{equation}\label{eq:unfreezing-bound}
 \supp\Theta_m^s\subseteq
 \{m+p_Ia_I+p_Fa_F:a_I\in A_b,\ 0\le a_F\le t(m)\}.
\end{equation}
Consequently, if every frozen theta label is finite, every theta label of $s$ is finite.
\end{theorem}
\begin{proof}
The $F$-coordinate columns of $g^{(k)}$ form $H-\operatorname{id}$. Thus
\[
 b_F=m_F+(\operatorname{id}-H)t(m)=[m_F]_+.
\]
Lemma~\ref{lem:frozen-face} identifies $\Theta_b^s$ with the finite frozen function. For each $k\in F$, the one-step cluster variable is
\[
 \Theta_{g^{(k)}}^s=X^{g^{(k)}}+X^{g^{(k)}+pe_k}.
\]
Fix an order on $F$ and multiply $\Theta_b^s$ by $(\Theta_{g^{(k)}}^s)^{t_k(m)}$ in that order. Its leading exponent is $m$, with coefficient a power of $v$. Iterating Proposition~\ref{prop:finmult} gives a finite theta expansion whose leading output is $\Theta_m^s$. Ordered noncancellation puts its entire support in the support of this product. The first factor contributes a charge in $A_b$, and the $k$th power contributes between zero and $t_k(m)$ copies of $e_k$.
This proves \eqref{eq:unfreezing-bound} and finiteness.
\end{proof}

\section{Central coefficient quotients and pairing twists}\label{sec:coeff}
Define the principal enlargement
\[
 M^+=\Z_g^n\oplus\Z_h^n\oplus\Z_z^f,\quad
 p^+a=(Ba,a,0),\quad
 \varphi(g,h,z)=(g,Ch+z),\quad\Lambda^+(a,b)=\Lambda(\varphi a,\varphi b).
\]
The subscripts name the coordinate blocks. Then $\varphi p^+=p$ and $(p^+)^T\Lambda^+=(D,0,0)$. The kernel
\[
 K_0=\{(0,h,-Ch):h\in\Z^n\}
\]
consists of central frozen exponents. Superscript $+$ on a torus, algebra, or theta function refers to this enlarged seed. The based-monomial map $\Phi(X^{m^+})=X^{\varphi m^+}$ is a torus algebra surjection. Along a fixed translated positive cone it is injective on exponent positions, because $p$ is injective. Pullback of wall supports and their actions therefore identifies every fixed-label theta coefficient and its finiteness on the two sides.
This follows either directly by lifting broken lines modulo the cylindrical kernel or by the saturated projection in Lemma~\ref{lem:lift}.

Berenstein--Zelevinsky \cite[Theorem 5.1 and Lemmas 5.4--5.5]{BZ} give the following adjacent-torus description. For mutation at $k$, let $\T_k$ be the adjacent torus and set $X'_k=X^{-e_k+[-pe_k]_+}+X^{-e_k+[pe_k]_+}$. Then
\begin{equation}\label{eq:adjacent}
 S_k=\T_R\cap\T_{k,R}
 =R\langle X_i^{\pm1}\ (i\ne k),X_k,X'_k\rangle,
 \qquad\U_R=\bigcap_{k=1}^nS_k.
\end{equation}
Here $R\langle\,\rangle$ denotes the generated subalgebra of the common skew field. Every element of $S_k$ has a unique finite Poincar\'e--Birkhoff--Witt (PBW) expression
\begin{equation}\label{eq:pbw}
 c_0+\sum_{r>0}\bigl(c_rX_k^r+c'_r(X'_k)^r\bigr),
 \qquad c_0,c_r,c'_r\in\T_{\widehat k,R},
\end{equation}
where $\T_{\widehat k,R}$ is the torus generated by all variables other than $X_k$. Coefficients are placed on the left. These statements remain valid after scalar localization. Each adjacent algebra $S_k$ is $G$-graded: the generators $X_i^{\pm1}$ are homogeneous, and the two exponents of $X'_k$ differ by $pe_k$. Taking homogeneous components in the finite intersection therefore makes $\U_R$ a $G$-graded subalgebra. The finite theta algebra is graded by $\deg\Theta_m=[m]$.
\begin{theorem}\label{thm:central}
The map $\Phi$ induces
\[
 \U^+/(X^\kappa-1:\kappa\in K_0)\simeq\U,
 \qquad
 \Mt^+/(X^\kappa-1:\kappa\in K_0)\simeq\Mt.
\]
Moreover $\Mt^+=\U^+$ if and only if $\Mt=\U$.
\end{theorem}
\begin{proof}
Put $G^+=M^+/p^+N$. Injectivity of $p$ gives the exact sequence
\[
 0\longrightarrow K_0\longrightarrow G^+\longrightarrow G\longrightarrow0.
\]
Define $\T^+_\alpha$ for $\alpha\in G^+$ by the same degree convention as $\T_\gamma$. For any $\alpha\in G^+$ mapping to $\gamma\in G$, the map $\Phi:\T^+_\alpha\to\T_\gamma$ is an $R$-module isomorphism: choosing a representative $a^+$ identifies the exponents on the two sides as $a^++p^+b$ and $\varphi a^++pb$, respectively, with $b\in\Z^n$.
The exchange variable requires a frozen correction. Let $a_k=-e_k+\sum_{i\le n}[-b_{ik}]_+e_i$, with zero frozen component, and $t_k=(0,[-C_{\bullet k}]_+)$. In the target it is $X^{a_k+t_k}+X^{a_k+t_k+pe_k}$. In the source the exchange variable has exponents $a_k^+=(a_{k,\rm mut},0,0)$ and $a_k^++p^+e_k$. If $\widetilde t_k=(0,0,[-C_{\bullet k}]_+)$, its corrected lift is
\[
 v^{-\Lambda^+(\widetilde t_k,a_k^+)}X^{\widetilde t_k}X_k^{\prime+}.
\]
Its two terms acquire the same phase because $\Lambda(t_k,pe_k)=0$. Its image is exactly $X'_k$. All other generators also lift, so $\Phi(S_k^+)=S_k$.
For $f\in S_k\cap\T_\gamma$, express it as a finite sum of homogeneous generator words and lift these words. Multiply each lift by its unique central kernel monomial to bring its degree to $\alpha$. The result lies in $S_k^+\cap\T^+_\alpha$ and maps to $f$. By the torus isomorphism in that degree this lift is unique, independently of the expression and of $k$. It therefore belongs to every $S_k^+$ when $f\in\U$. Equation~\eqref{eq:adjacent} proves surjectivity on upper algebras.
Choose one degree lift $\alpha(\gamma)$ for each $\gamma$. A finite kernel element can be written $F=\sum_{\gamma,\kappa}X^\kappa F_{\gamma,\kappa}$, with $F_{\gamma,\kappa}\in\U^+\cap\T^+_{\alpha(\gamma)}$. Its zero image implies $\sum_\kappa F_{\gamma,\kappa}=0$ by degreewise injectivity. Thus $F=\sum_{\gamma,\kappa}(X^\kappa-1)F_{\gamma,\kappa}$, proving the stated kernel.
Fixed-label coefficient correspondence gives $\Phi(\Theta^+_{m^+})=\Theta_{\varphi m^+}$ and equivalence of finiteness. Central frozen translation gives $\Theta^+_{m^++\kappa}=X^\kappa\Theta^+_{m^+}$. The same degreewise argument proves the quotient for $\Mt$. If $\Mt=\U$, lift each finite homogeneous theta expansion uniquely to a chosen degree $\alpha$ to obtain $\Mt^+=\U^+$. The opposite implication follows by quotienting.
\end{proof}

\begin{proposition}\label{prop:twist}
For fixed $p,D$, changing the compatible form preserves all theta coefficients and upper-algebra generation, under the based-monomial identification. More precisely, the change is a $G$-graded cocycle twist. Consequently
\[
 \Mt(p,\Lambda)=\U(p,\Lambda)
 \quad\Longleftrightarrow\quad
 \Mt^{\rm prin}(B,D)=\U^{\rm prin}(B,D),
\]
where the right side uses $p^{\rm prin}=\binom BI$ and $\Lambda^{\rm prin}=\left(\begin{smallmatrix}0&-D\\D&-DB\end{smallmatrix}\right)$. All-label finiteness is also equivalent on the two sides.
\end{proposition}
\begin{proof}
Let $I$ denote the coefficientwise identification of their based monomials. For two forms write $\Delta=\Lambda'-\Lambda$. Then $p^T\Delta=\Delta p=0$, so it descends to an integral skew form on $G$, automatically zero on torsion. If $F,H$ have degrees $\gamma,\eta$, their based-monomial images satisfy
\[
 I(F)I(H)=v^{\Delta(\gamma,\eta)}I(FH).
\]
The exchange generators are homogeneous, so \eqref{eq:adjacent} identifies the upper algebras as modules with this twisted product. Wall brackets use only $\Lambda(pa,pb)$, and wall actions only $\Lambda(pa,m)$; neither changes. Thus all theta coefficients agree.

On the principal enlargement compare $\Lambda^+$ with
\[
 \Lambda^{\rm st}=\begin{pmatrix}0&-D&0\\D&-DB&0\\0&0&0\end{pmatrix}.
\]
Their difference is such a twist. For $\Lambda^{\rm st}$ the $z$ variables are central and absent from the walls. Taking the common direct-sum decomposition by $z$ exponent in every seed shows that both $\U$ and $\Mt$ are obtained from their standard principal versions by adjoining these Laurent variables. Combine this with Theorem~\ref{thm:central}.
\end{proof}

\begin{corollary}\label{cor:coefficient-labels}
For fixed $B,D$, the coefficient of charge $a$ in $\Theta_{(g,h)}$ depends only on $g\in\Z^n$ and $a\in\N^n$, independently of the frozen label $h\in\Z^f$ and compatible realization $(C,\Lambda)$. In particular there is a subset $F(B,D)\subseteq\Z^n$ such that
\[
 \Theta_{\rm fin}(B,C,\Lambda)=F(B,D)\times\Z^f.
\]
Replacing $D$ by a positive integer multiple preserves this set.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:frozen-translation} preserves charge coefficients under frozen translation. The coefficient correspondence in Theorem~\ref{thm:central} is injective on the charge positions of each fixed label. Proposition~\ref{prop:twist} identifies those coefficients with the standard principal ones. In the standard principal model, replacing $D$ by $rD$ substitutes $v^r$ for $v$ in every coefficient. This substitution is injective on $R$, so it preserves the nonzero charge positions.
\end{proof}
\subsection{Ordinary theta words and principal coefficients}
\label{subsec:ordinary-coefficient-reduction}
Retain the principal enlargement $\varphi:M^+\to M$, its central kernel
$K_0$, and $G^+=M^+/p^+N$ from this section. Let
$\mathscr F_R^+$ and $\mathcal C_R^+$ denote the corresponding formal
ring and ordinary algebra generated by all theta series. Thus a member
of $\mathcal C_R^+$ is a finite sum of finite ordered words, even when
one of those words has infinitely many theta outputs.

\begin{lemma}\label{lem:ordinary-degree-lift}
For every $\alpha\in G^+$ with image $\gamma\in G$, the map $\Phi$
induces an isomorphism of pairs of $R$-modules
\[
 \bigl((\mathcal C_R^+)_\alpha\subseteq
             (\mathscr F_R^+)_\alpha\bigr)
 \ \simeq\
 \bigl((\mathcal C_R)_\gamma\subseteq
             (\mathscr F_R)_\gamma\bigr).
\]
Here the subscripts denote homogeneous components. The quotient group
$G$ may have torsion.
\end{lemma}
\begin{proof}
Every member of $\mathscr F_R$ has only finitely many $G$-degrees.
Fix a representative $u\in M$ of $\gamma$. A homogeneous member has
the unique form
\[
 \sum_{a\in\Z^n}c_aX^{u+pa},
 \qquad c_a\in R,
 \qquad \{a:c_a\ne0\}\subseteq a_0+P
 \quad\text{for some }a_0\in\Z^n.
\]
Indeed, its finite translated positive cones in this degree have
origins $u+pa_1,\ldots,u+pa_t$; the coordinatewise minimum of the
$a_j$ is such an $a_0$. Conversely, the displayed lower bound gives
an allowed translated positive cone. Injectivity of $p$ gives
uniqueness of the coefficients.

Choose $u^+\in M^+$ representing $\alpha$ and put $u=\varphi u^+$.
The source exponents $u^++p^+a$ and their images $u+pa$ are therefore
parametrized by exactly the same coefficient sequences and lower
bounds. This proves the asserted isomorphism on formal rings in the
specified degree. On the whole formal ring, $\Phi$ is well defined
because each source translated cone contributes at most one term to
any target exponent, and only finitely many such cones occur.

Each theta generator is homogeneous, so projecting a finite word
expression onto one $G$-degree simply keeps the words of that degree.
In particular $\mathcal C_R$ is the direct sum of its homogeneous
components. For a word of degree $\gamma$, lift each of its labels to
$M^+$. The resulting word has some degree $\alpha'\in G^+$ above
$\gamma$. The exact sequence
\[
 0\longrightarrow K_0\longrightarrow G^+
       \longrightarrow G\longrightarrow0
\]
gives a unique $\kappa\in K_0$ with
$\alpha-\alpha'=[\kappa]$. The monomial $X^\kappa=\Theta_\kappa^+$
is central, belongs to $\mathcal C_R^+$, and maps to $1$.
Multiplication of the lifted word by $X^\kappa$ puts it in degree
$\alpha$ without changing its image. Applying this operation to the
finitely many words in a homogeneous expression gives a preimage in
$(\mathcal C_R^+)_\alpha$. Injectivity follows from the already proved
isomorphism on the ambient homogeneous components.
\end{proof}

\begin{theorem}\label{thm:ordinary-central-reduction}
The ordinary theta algebras satisfy
\[
 \mathcal C_R^+/(X^\kappa-1:\kappa\in K_0)
       \ \simeq\ \mathcal C_R.
\]
For every ideal $J\subseteq R$, one has
\[
 \mathcal C_R^+\cap J\mathscr F_R^+=J\mathcal C_R^+
 \quad\Longleftrightarrow\quad
 \mathcal C_R\cap J\mathscr F_R=J\mathcal C_R.
\]
In particular, saturation with respect to $h=v-1$ for a compatible
datum $(B,C,\Lambda)$ is equivalent to saturation for the standard
principal datum
\[
 p^{\rm prin}=\binom{B}{I_n},\qquad
 \Lambda^{\rm prin}=\begin{pmatrix}0&-D\\D&-DB\end{pmatrix}.
\]
\end{theorem}
\begin{proof}
Surjectivity on ordinary algebras follows from
Lemma~\ref{lem:ordinary-degree-lift}. Let $F\in\ker\Phi$. Decompose
$F$ into its finitely many source degrees and group them by target
degree. Their images in different target degrees cannot cancel.
Within one such group choose a degree $\alpha_0$ and write
\[
 F=\sum_{j=1}^t F_j,\qquad
 \deg F_j=\alpha_0+[\kappa_j],\qquad
 E_j=X^{-\kappa_j}F_j\in(\mathcal C_R^+)_{\alpha_0}.
\]
All these products are ordinary finite words. Since
$\Phi(\sum_j E_j)=0$, injectivity in degree $\alpha_0$ gives
$\sum_jE_j=0$. Hence
\[
 F=\sum_j(X^{\kappa_j}-1)E_j.
\]
Adding the finitely many target-degree groups proves the kernel
formula. The converse inclusion in the kernel is immediate from
$\Phi(X^\kappa)=1$.

Both formal rings and ordinary algebras are algebraic direct sums
over their degree groups. The isomorphism of pairs in
Lemma~\ref{lem:ordinary-degree-lift} preserves multiplication by
every element of $R$, hence preserves intersection with $J$ times the
ambient module. Since $G^+\to G$ is surjective, the corresponding
intersection equality holds in every source degree if and only if
it holds in every target degree. This proves the assertion for $J$.

For completeness, changing the compatible form also preserves this
module property. If $\Lambda_1-\Lambda_0=\Delta$ and
$\Delta(pN,M)=0$, Proposition~\ref{prop:twist} identifies the
individual theta coefficient sequences. A term chosen from the
$i$th factor of a word with labels $m_1,\ldots,m_t$ has exponent
$m_i+pa_i$. The difference between the two multiplication phases is
\[
 \sum_{i<j}\Delta(m_i+pa_i,m_j+pa_j)
       =\sum_{i<j}\Delta(m_i,m_j).
\]
It is independent of the chosen charges. The two word series thus
differ by the single unit $v^{\sum_{i<j}\Delta(m_i,m_j)}$. Their
ordinary algebras are the same $R$-submodule of the common formal
module, so their saturation properties agree.

On $M^+$ compare $\Lambda^+$ with $\Lambda^{\rm st}$ of
Proposition~\ref{prop:twist}. Their difference annihilates $p^+N$.
For $\Lambda^{\rm st}$ the last $f$ coordinates are central, do not
occur in the charges, and contribute only finitely many Laurent
degrees to every formal element. Consequently the pair of modules
is
\[
 (\mathcal C_R^{+,\rm st}\subseteq\mathscr F_R^{+,\rm st})
 =
 (\mathcal C_R^{\rm prin}\subseteq\mathscr F_R^{\rm prin})
      \otimes_R R[z_1^{\pm1},\ldots,z_f^{\pm1}].
\]
Comparison in each $z$-degree shows that this Laurent extension
preserves and reflects the intersection equality. Combining it with
the central quotient and the change of form proves the principal
reduction.
\end{proof}

\begin{theorem}\label{thm:freezing-principal-reduction}
Fix a retained mutable set $I\subseteq\{1,\ldots,n\}$.
The following property is equivalent for all integral compatible
coefficient realizations with the same $B,D$:
\[
 \Theta_m^I=\sum_{r\in E}c_r\Theta_r,
 \quad |E|<\infty,\quad c_r\in K
 \quad\Longrightarrow\quad \Theta_m^I=\Theta_m.
\]
In particular it is equivalent to the property for standard
principal coefficients, with the same retained set $I$.
\end{theorem}
\begin{proof}
The cylindrical construction of Section~\ref{sec:coeff} commutes
with deleting the initial walls outside $I$: both charge maps
restrict to $\Z^I$ and $\varphi p^+=p$ remains valid. It therefore
gives
\[
 \Phi(\Theta_{u^+}^{+,I})=\Theta_{\varphi u^+}^I,
 \qquad \Phi(\Theta_{u^+}^+)=\Theta_{\varphi u^+}.
\]
The frozen directions $K_0$ remain central for both diagrams.
The degreewise formal isomorphism of
Lemma~\ref{lem:ordinary-degree-lift} holds after scalar extension to
$K$ as well.

Suppose a target finite identity as in the statement is given.
Projection to the full charge degree $[m]\in G$ keeps a finite
identity and permits us to assume $r=m+pa_r$, $a_r\in\Z^n$,
for every participating label. Choose $u^+$ with $\varphi u^+=m$
and set $r^+=u^++p^+a_r$. The formal difference
\[
 \Theta_{u^+}^{+,I}-\sum_{r\in E}c_r\Theta_{r^+}^+
\]
lies in one full degree $[u^+]\in G^+$ and has zero image.
Degreewise injectivity makes it zero. The property in the source
now yields $\Theta_{u^+}^{+,I}=\Theta_{u^+}^+$, whose image is the
desired target identity.

Conversely, apply $\Phi$ to any source finite identity, use the
target property, and apply degreewise injectivity to
$\Theta_{u^+}^{+,I}-\Theta_{u^+}^+$. This proves equivalence across
the central enlargement. A change of compatible form leaves every
individual full and frozen theta coefficient unchanged, since its
difference annihilates all the charges used by either diagram.
For $\Lambda^{\rm st}$, projection to a fixed degree in the extra
central Laurent variables and cancellation of its common monomial
reduces the identity to the standard principal seed. The reverse
implication follows by adjoining these same variables. These steps
prove the asserted equivalence.
\end{proof}

\section{Theta bases of upper cluster algebras}\label{sec:deformation}
\begin{lemma}\label{lem:integral-descent}
If a finite combination $\sum_{m\in J}c_m\Theta_m$, with $c_m\in K$, has all monomial coefficients in $R$, then all $c_m\in R$.
\end{lemma}
\begin{proof}
Choose a minimal label of the finite set $J$ in the positive-charge order. Its coefficient is precisely its scalar $c_m$, since its leading coefficient is one. Subtract this integral multiple and repeat. The process has $|J|$ steps.
\end{proof}

\subsection{Integral specialization}\label{sec:integral-specialization}
Write $\T_{s,\mathrm{cl},\Z}$ for the classical Laurent ring over $\Z$ in seed $s$, with variables $x_i$ obtained from the quantum seed variables at $v=1$ and monomials $x^m=\prod_{i=1}^{n+f}x_i^{m_i}$ for $m\in M$. Set $\U_{\mathrm{cl},\Z}=\bigcap_s\T_{s,\mathrm{cl},\Z}$ in the common classical fraction field. We write $\theta_m$ for the classical theta function obtained by coefficientwise specialization $v=1$.
Geiss--Leclerc--Schr\"oer prove the upper-algebra specialization injection over a characteristic-zero field in \cite[Proposition 3.5 and Corollary 3.6]{GLS}.

\begin{theorem}\label{thm:integer-injection}
For every seed $s$, coefficientwise specialization gives
\[
 \U_R\cap(v-1)\T_{s,R}=(v-1)\U_R,\qquad
 \U_R/(v-1)\U_R\lhook\joinrel\longrightarrow\U_{\mathrm{cl},\Z}.
\]
\end{theorem}
\begin{proof}
For two adjacent seed tori, use the finite expression \eqref{eq:pbw}. Its existence can be read by the degree of $X_k$ in the skew Laurent ring over the fraction field of $\T_{\widehat k,R}$: nonnegative degrees come from the original torus and negative degrees from powers of $X'_k$. The latter have degree $-1$, and both exchange variables belong to both tori. Different degrees give uniqueness.
Modulo $v-1$, the ring $\T_{\widehat k,R}$ becomes an integer Laurent domain. The term $(X'_k)^r$ has $x_k$-degree $-r$, with a nonzero classical exchange-polynomial factor. Hence a PBW expression whose initial monomial coefficients vanish modulo $v-1$ has every PBW coefficient divisible by $v-1$. Dividing those coefficients gives
\[
 (\T_{s,R}\cap\T_{s',R})\cap(v-1)\T_{s,R}
 =(v-1)(\T_{s,R}\cap\T_{s',R})
\]
for adjacent $s,s'$.
If $F=(v-1)H\in\U_R$ with $H\in\T_{s,R}$, this equality puts $H$ in each successive torus along any finite mutation path. Thus $H\in\U_R$. The same PBW expressions identify the reductions of $F$ in adjacent charts as one classical rational function, since the exchange polynomials remain nonzero. Following paths shows that this reduction belongs to every $\T_{s,\mathrm{cl},\Z}$. The kernel equality proves injectivity.
\end{proof}

\begin{lemma}\label{lem:matching-integral}
Let $J\subseteq M$. Suppose $\{\theta_j:j\in J\}$ is a basis of the classical upper algebra over $\Q$, and every $\theta_j$ is an integer Laurent polynomial in every seed with unit leading term $x^j$ and other exponents in $j+p(P\setminus\{0\})$. Then it is a $\Z$-basis of $\U_{\mathrm{cl},\Z}$. If $\{\Theta_j:j\in J\}$ is also an $R$-basis of $\U_R$ and specializes to this basis, the map in Theorem~\ref{thm:integer-injection} is an isomorphism.
\end{lemma}
\begin{proof}
Expand an integer upper-algebra element in the given rational basis. In the finite set of participating labels, a minimal label in the positive-charge order receives no contribution from another label. Its monomial coefficient is its basis coordinate and is integral. Subtract that integer multiple and repeat. This gives a finite integer expansion, and independence is inherited from the rational basis.
For the final assertion, lift every integer basis expansion using the same coefficients; injectivity is Theorem~\ref{thm:integer-injection}.
\end{proof}

\subsection{Frozen denominators and the specialization image}\label{sec:frozen-denominators}
Let $\mathcal M_{\rm cl}$ be the integer classical middle theta algebra.
Let $\A_{\rm cl,\Z}$ be the integer algebra generated by the classical
cluster variables and the original frozen variables and their inverses.
With $M_{\rm fr}$ as in Corollary~\ref{cor:frozen-translation}, put
$C_{\rm fr}=\Z[x^u:u\in M_{\rm fr}]$.

\begin{proposition}\label{prop:middle-image}
Coefficientwise specialization induces an algebra isomorphism
\[
 \Mt/(v-1)\Mt\simeq\mathcal M_{\rm cl},
 \qquad \A_{\rm cl,\Z}\subseteq\mathcal M_{\rm cl}.
\]
For a choice of representatives of the frozen translation orbits,
\[
 \mathcal M_{\rm cl}\simeq
 \bigoplus_{[m]\in\Theta_{\rm fin}/M_{\rm fr}}C_{\rm fr}
\]
as $C_{\rm fr}$-modules.
\end{proposition}
\begin{proof}
Corollary~\ref{cor:middle-classical-isomorphism} identifies the finite
label sets and the specialization kernel. Every classical cluster
generator lifts to its quantum counterpart, proving the displayed
inclusion. Frozen translation gives $\theta_{m+u}=x^u\theta_m$;
finite pointed independence gives the stated direct sum.
\end{proof}

\begin{corollary}\label{cor:frozen-denominator}
If $m\in M$ and a nonzero $h\in C_{\rm fr}$ satisfy the coefficientwise identity $h\theta_m\in\A_{\rm cl,\Z}$, then $m\in\Theta_{\rm fin}$. In particular this holds if $\theta_m$ is classical Laurent finite and belongs to $\operatorname{Frac}(C_{\rm fr})\otimes_{C_{\rm fr}}\A_{\rm cl,\Z}$.
\end{corollary}
\begin{proof}
Write $h=\sum_{u\in E}b_ux^u$ with $E\subset M_{\rm fr}$ finite and $b_u\ne0$. Proposition~\ref{prop:middle-image} writes $h\theta_m$ as a finite combination of $\theta_j$ with $j\in\Theta_{\rm fin}$. Its other expression is $\sum_{u\in E}b_u\theta_{m+u}$. Finite pointed independence, valid also for formal theta series, forces every $m+u$ to occur among the finite quantum labels. Frozen translation gives $m\in\Theta_{\rm fin}$. The last assertion follows by clearing the finitely many frozen denominators.
\end{proof}

\subsection{Finite support and specialization}

Let $\mathscr O=\Q[v^{\pm1}]_{(v-1)}$, a discrete valuation ring with uniformizer $\pi=v-1$, fraction field $K$, and residue field $\Q$. For finite $E\subset M$ write $W_E(L)=\bigoplus_{a\in E}LX^a$ when $L=K,\mathscr O,\Q$. When $L=\Q$, the map $R\to\Q$ sends $v$ to one. Let $\U_{\rm cl}$ be the classical upper algebra over $\Q$ for the same extended matrix. Write $S_k(L)=\T_L\cap\T_{k,L}$ for scalar localizations $L$ of $R$.
\begin{theorem}\label{thm:dim}
For every finite $E\subset M$,
\[
 \dim_K(\U_K\cap W_E(K))
 \le\dim_\Q(\U_{\rm cl}\cap W_E(\Q)).
\]
\end{theorem}
\begin{proof}
Reduce the PBW expression \eqref{eq:pbw} modulo $\pi$. Terms $X_k^r$ have positive $X_k$ degree $r$; terms $(X'_k)^r$ have degree $-r$, with a nonzero exchange-polynomial factor in the other variables. The classical Laurent ring is a domain. Hence this expression is still linearly independent over $\T_{\widehat k,\Q}$ after reduction. If an element of $S_k(\mathscr O)$ has every initial monomial coefficient divisible by $\pi$, all its PBW coefficients are divisible by $\pi$. Thus
\[
 S_k(\mathscr O)\cap\pi\T_{\mathscr O}=\pi S_k(\mathscr O),
 \qquad\U_{\mathscr O}\cap\pi\T_{\mathscr O}=\pi\U_{\mathscr O}.
\]
The second equality uses the finite intersection \eqref{eq:adjacent}. Scalar localization commutes with that finite intersection by clearing finitely many scalar denominators.
Put $V_E=\U_K\cap W_E(K)$ and
$L_E=V_E\cap W_E(\mathscr O)$. For $f\in L_E$, its finitely many
adjacent Laurent expressions have coefficients in $K$. Multiplying
by a sufficiently large power $\pi^a$ clears all their poles at
$v=1$, so $\pi^af\in\U_{\mathscr O}$. Since $f$ already belongs
to $\T_{\mathscr O}$, the saturation identity removes these factors
of $\pi$ one at a time and gives $f\in\U_{\mathscr O}$.

The ring $\mathscr O$ is a principal ideal domain and $E$ is finite.
Thus its submodule $L_E\subseteq W_E(\mathscr O)$ is finite and
free. Choose a $K$-basis of $V_E$ and multiply each basis vector by
a nonzero scalar to make all its monomial coefficients lie in
$\mathscr O$. These vectors lie in $L_E$, so
$K\otimes_{\mathscr O}L_E=V_E$ and
$\operatorname{rank}_{\mathscr O}L_E=\dim_KV_E$.
If $f\in L_E\cap\pi W_E(\mathscr O)$, then
$\pi^{-1}f\in W_E(\mathscr O)$ and $\pi^{-1}f\in V_E$ because
$V_E$ is a $K$-vector space. Hence
$L_E\cap\pi W_E(\mathscr O)=\pi L_E$. Consequently reduction
embeds $L_E/\pi L_E$ into $W_E(\Q)$, with
\[
 \dim_\Q(L_E/\pi L_E)=\dim_KV_E.
\]
Every element of $L_E$ belongs to every quantum torus over
$\mathscr O$. Its reductions in adjacent tori represent the same
classical rational function, since the exchange polynomials have
nonzero reduction. Following mutation paths places the reduction
in every classical torus. The image of $L_E/\pi L_E$ therefore
lies in $\U_{\rm cl}\cap W_E(\Q)$, proving the inequality.
\end{proof}

\begin{theorem}\label{thm:deform}
Suppose that the classical upper algebra $\U_{\rm cl}$ has a
$\Q$-basis $\{\theta_j:j\in J\}$ of theta functions. Then
$\{\Theta_j:j\in J\}$ is an $R$-basis of $\U_R$, and
$\Mt=\U_R$. Every nonzero summand in the theta expansion of a
nonzero $f\in\U_R$ has support in $\Newt(f)$.
\end{theorem}
\begin{proof}
Each $\theta_j$ belongs to the initial classical Laurent ring and
therefore has finite support. Theorem~\ref{thm:support-specialization}
gives
\[
 \supp\Theta_j=\supp\theta_j,
 \qquad \Newt(\Theta_j)=\Newt(\theta_j).
\]
Thus every $\Theta_j$ is finite. Apply
Proposition~\ref{prop:basechange} with $S=\Q$ and $v\mapsto1$.
For every finite nonzero classical combination this gives
\[
 \Newt\left(\sum_j c_j\theta_j\right)
 =\conv\bigcup_{c_j\ne0}\Newt(\theta_j).
\]
In particular the classical basis is valuatively independent.

Let $P_0\subset M_\R$ be a bounded rational polytope, put
$E=P_0\cap M$, and define
\[
 J(P_0)=\{j\in J:\supp\theta_j\subseteq P_0\}.
\]
This set is finite, since the coefficient of $x^j$ in $\theta_j$
is one, so that $J(P_0)\subseteq E$. Expand an element of
$\U_{\rm cl}\cap W_E(\Q)$ in the classical basis. The displayed
Newton identity forces the support of each participating theta
function into $P_0$. Conversely every $j\in J(P_0)$ gives an
element of this window. Hence
\[
 \U_{\rm cl}\cap W_E(\Q)
 =\bigoplus_{j\in J(P_0)}\Q\theta_j.
\]
The corresponding quantum theta functions belong to $\U_K$ by
Proposition~\ref{prop:mutation}; support preservation places them in
$W_E(K)$, and pointedness makes them linearly independent. Therefore
Theorem~\ref{thm:dim} gives
\[
 |J(P_0)|
 \le\dim_K(\U_K\cap W_E(K))
 \le\dim_\Q(\U_{\rm cl}\cap W_E(\Q))
 =|J(P_0)|.
\]
They consequently form a basis of the quantum window.

For $0\ne f\in\U_R$, take $P_0=\Newt(f)$. Its window expansion is
finite and has coefficients in $K$. Lemma~\ref{lem:integral-descent}
puts all these coefficients in $R$, since the initial monomial
coefficients of $f$ lie in $R$. Each participating theta has support
in $P_0$. This proves spanning and the asserted support bound;
pointedness proves independence. Finally
$\Mt\subseteq\U_R$ and every element of the displayed basis lies in
$\Mt$, so $\Mt=\U_R$.
\end{proof}
\subsection{Computing theta expansions}
Under the hypotheses of Theorem~\ref{thm:deform}, take $0\ne f\in\U_R$, put $P_0=\Newt(f)$ and choose a rational linear functional $h$ on $M_\R$ with $h(pe_i)=1$ for every $i$; this exists because $p$ is injective. Set
\[
 N_0=\left\lceil\max_{x\in P_0}h(x)-\min_{x\in P_0}h(x)\right\rceil.
\]
For every candidate label $m\in P_0\cap M$, compute the theta series to charge height $N_0$, retain its terms in $P_0$, and test the resulting finite polynomial in all adjacent algebras using \eqref{eq:pbw}. Precisely the labels whose entire theta is supported in $P_0$ pass this test. Indeed, the truncation contains every possible support term in that window. If it is in $\U$, the window basis from Theorem~\ref{thm:deform} expresses it using full theta functions supported there.
Triangular independence of the truncated coefficient columns, each with its distinct unit leading term in $P_0$, then identifies it with the theta of the candidate label. Finally solve the finite unit triangular system.

\subsection{Upper bases under unfreezing}\label{sec:unfreezing-bases}
Work first in the standard principal realization
\[
 M=\Z^{2n},\qquad p=\binom B{I_n},\qquad
 \Lambda=\begin{pmatrix}0&-D\\D&-DB\end{pmatrix}.
\]
Write $x_i=X^{e_i}$ and $y_i=X^{e_{n+i}}$. For $J\subseteq\{1,\ldots,n\}$, let $\U_R(J)$ and $\Mt(J)$ be the upper and finite theta algebras obtained by allowing mutation only in $J$. Write $\Theta_b^J$ for the theta function with label $b$ in this restricted seed. All these algebras lie in the original skew field.

\begin{theorem}\label{thm:pole-descent}
Let $k\notin J$ and suppose $B_{k,J}\ge0$ entrywise. If $\Mt(J)=\U_R(J)$, then
\[
 \Mt(J\cup\{k\})=\U_R(J\cup\{k\}).
\]
For a nonzero Laurent polynomial $f$, let $\nu_k(f)$ be its minimum initial $x_k$ exponent, and set $\nu_k(0)=+\infty$. Each nonzero element $f$ of the latter upper algebra has a finite integral theta expansion obtained in at most $\max(0,-\nu_k(f))$ steps of strict pole-order descent.
\end{theorem}
\begin{proof}
The initial $x_i$ commute. Define the exchange monomials
\[
 A=\prod_{i\ne k}x_i^{[-b_{ik}]_+},\qquad
 C=\prod_{i\ne k}x_i^{[b_{ik}]_+}.
\]
Skew-symmetrizability and $B_{k,J}\ge0$ imply $B_{J,k}\le0$. Thus $C$ involves only frozen $x_i$ and is a unit in $\U_R(J)$; $A$ is a product of initial cluster variables and also belongs to $\U_R(J)$. Both commute with $x_k$ and $y_k$. In the based normalization,
\[
 x_ky_k=v^{-2d_k}y_kx_k,\qquad
 x'_k=x_k^{-1}(A+v^{-d_k}Cy_k),\qquad
 x'_kx_k=A+v^{d_k}Cy_k.
\]
For a positive integer $t$, put
\begin{equation}\label{eq:monic-divisor}
 P_t(y_k)=\prod_{j=1}^t\bigl(y_k+v^{-(2j-1)d_k}AC^{-1}\bigr)
 =v^{-d_kt^2}C^{-t}(x'_k)^t x_k^t.
\end{equation}
The second equality follows by commuting $x_k$ through the exchange factors. This polynomial is monic of degree $t$ in $y_k$.
Assign degree one to $y_k$ and degree zero to every other initial variable. The row corresponding to $y_k$ in the principal coefficient block vanishes in columns $J$, and remains zero under mutations in $J$. Every resulting cluster variable therefore has $y_k$ degree zero. If $\T_s^0$ is the degree-zero subring of such a seed torus, that torus is
\[
 \T_s^0[y_k^{\pm1};\tau],\qquad \tau(a)=y_kay_k^{-1}.
\]
Here the skew Laurent notation means $y_ka=\tau(a)y_k$, with coefficients on the left. Conjugation by the frozen unit $y_k$ preserves every $\T_s^0$. The common degree decomposition gives
\begin{equation}\label{eq:independent-coefficient}
 E=\bigcap_s\T_s^0,\qquad
 \U_R(J)=E[y_k^{\pm1};\tau].
\end{equation}
Indeed, membership of a finite Laurent sum in each seed torus is equivalent to membership of each of its degree components. We have $A,C,C^{-1}\in E$.
First suppose $h\in\U_R(J)$ and $\nu_k(h)\ge0$. For a finite theta function of the frozen seed, its support has exponents $b+p_Ja$, $a\ge0$. Thus $B_{k,J}\ge0$ and its leading coefficient one give
\[
 \nu_k(\Theta_b^J)=b_k.
\]
Expand $h$ in its finite $R$-basis of frozen theta functions. Valuative independence shows that every participating $b$ has $b_k\ge0$. Lemma~\ref{lem:frozen-face}, applied to the single added vertex, identifies these functions with theta functions for $J\cup\{k\}$. Consequently
\begin{equation}\label{eq:no-pole}
 h\in\U_R(J),\quad \nu_k(h)\ge0
 \quad\Longrightarrow\quad h\in\Mt(J\cup\{k\}).
\end{equation}

Take $f\in\U_R(J\cup\{k\})\subseteq\U_R(J)$. Right multiplication by a sufficiently large power of $y_k$ makes $f$ polynomial in $y_k$ and preserves $\nu_k(f)$. Suppose $\nu_k(f)=-t<0$. Monic left division in $E[y_k;\tau]$ gives
\[
 f=P_tQ+R_t,\qquad \deg_{y_k}R_t<t.
\]
Here $\deg_{y_k}$ is the largest exponent with nonzero coefficient, with $\deg_{y_k}0=-\infty$. A highest term $a_sy_k^s$ is removed by subtracting
$P_t\tau^{-t}(a_s)y_k^{s-t}$. These operations take place in $E$ and require only addition and multiplication. The coefficients of $P_t$ have initial $x_k$ degree zero, and $\tau$ scales initial based monomials by powers of $v$. Hence
\[
 \nu_k(Q),\nu_k(R_t)\ge-t.
\]
Perform the same monic division in the initial skew Laurent ring in the generators other than $y_k$, with $y_k$ adjoined polynomially. Decompose its coefficients by their initial $x_k$ degree. Each coefficient of $P_t$ has $x_k$ degree zero, and $\tau$ preserves $x_k$ degree. Thus every subtraction in the division preserves the homogeneous degree, and taking an $x_k$ component commutes with the remainder map.

The adjacent $k$-mutated Laurent expansion has the form
\[
 f=\sum_j(x'_k)^j a_j,
\]
where each $a_j$ is Laurent in the other initial generators and has $x_k$ degree zero. The nonzero summands have distinct $x_k$ degrees $-j$. Therefore the largest occurring $j$ is $t$, and the lowest component is $(x'_k)^t a_t$. By \eqref{eq:monic-divisor} it equals
\[
 P_t\bigl(v^{d_kt^2}x_k^{-t}C^t a_t\bigr).
\]
The parenthesized expression is initially Laurent in $y_k$. Its lowest $y_k$ degree is nonnegative: otherwise multiplication by the nonzero constant coefficient of $P_t$ would leave a nonzero negative-degree term, contradicting polynomiality of the component of $f$. Thus its monic-division remainder is zero. Commutation of the remainder map with the ambient homogeneous projection gives
\[
 \nu_k(R_t)>-t.
\]
Now set $h=v^{-d_kt^2}C^{-t}x_k^tQ$. This element belongs to $\U_R(J)$, since $C$ and $x_k$ are frozen units there, and has $\nu_k(h)\ge0$. Equation~\eqref{eq:no-pole} gives $h\in\Mt(J\cup\{k\})$. Since $C$ commutes with $x'_k$, equation~\eqref{eq:monic-divisor} yields
\[
 P_tQ=(x'_k)^th\in\Mt(J\cup\{k\}).
\]
It follows that $R_t=f-(x'_k)^th$ remains in $\U_R(J\cup\{k\})$ and has smaller pole order. Induction terminates after at most $t$ steps, with \eqref{eq:no-pole} handling the final remainder. Right multiplication by the original compensating power of $y_k^{-1}$ finishes the expansion of the original $f$.
\end{proof}

\begin{corollary}\label{cor:block-spanning}
Suppose $B_{F,I}\ge0$ and $B_{F,F}$ is acyclic. If the frozen core has $\Mt=\U$ for one compatible realization with symmetrizer $D_I$, then the full matrix has $\Mt=\U$ for every compatible realization with symmetrizer $D$.
\end{corollary}
\begin{proof}
First use the standard principal realization of the full matrix, freezing $F$. Proposition~\ref{prop:twist} and Theorem~\ref{thm:central}, applied to the core matrix and $D_I$, give its theta upper basis in this induced compatible realization. Order $F=\{k_1,\ldots,k_s\}$ so that $b_{k_jk_i}\ge0$ for $i<j$. Theorem~\ref{thm:pole-descent} applies successively with mutable sets $I$, $I\cup\{k_1\}$, and so on. This proves the equality for the full standard principal seed.
Apply Proposition~\ref{prop:twist} and Theorem~\ref{thm:central} again, now to the full matrix and $D$, to obtain every compatible realization.
\end{proof}

\subsection{Large cluster complexes}\label{sec:large-complex}
In a fixed seed chart of the standard principal realization, project the labels of normalized cluster monomials to their mutable coordinates $\Z^n$. We say that the cluster complex is large when these projected labels are contained in no closed half-space $\{g:\ell(g)\ge0\}$ for a nonzero real linear functional $\ell$. This is the condition of \cite[Definition 8.27]{GHKK}, expressed in the seed basis for the label lattice.
The projection sends a principal cluster-monomial label to its usual $g$-vector: both are obtained from the initial exponent by the same tropical mutation maps. The full principal labels include every frozen translate of each such label.

\begin{corollary}\label{cor:large-complex}
If the cluster complex is large, every quantum theta label is finite and the theta functions form an $R$-basis of $\U$ for every compatible realization of the same $B,D$.
\end{corollary}
\begin{proof}
Consider first the full principal label lattice $M=\Z^{2n}$. A functional nonnegative on all cluster-monomial labels and their frozen translates must vanish on the frozen subspace, because both signs of each frozen unit occur. It then descends to a functional on the mutable label space. Largeness implies that this functional is zero.
For each functional on the unit sphere in $M_\R^*$, choose a cluster-monomial label on which it is negative. These strict inequalities give an open cover of the sphere. Compactness provides finitely many labels $g_1,\ldots,g_q$ with the same property. Their finitely generated cone is closed and has zero dual cone, hence equals $M_\R$. For any $m\in M$, the rational system $\sum_i\lambda_i g_i=m$, $\lambda_i\ge0$, has a nonnegative rational solution.
Clearing denominators gives $km=\sum_i n_i g_i$ with $k>0$ and $n_i\ge0$ integral. Cluster monomials are finite theta functions, so additivity and saturation of finite labels imply $m\in\Theta_{\rm fin}$.
Under the projection from the principal label lattice to the mutable label lattice, the classical cluster complex is the inverse image of the original one, as in the proof of \cite[Proposition 8.28]{GHKK}. That proposition supplies the classical full theta basis of $\U_{\rm cl}$ for this principal $\mathcal A$-type object. The functions are defined over $\Q$; their basis property descends to $\Q$ by finite coefficient comparison in each unique expansion.
Theorem~\ref{thm:deform} gives the principal quantum upper basis. Proposition~\ref{prop:twist} and Theorem~\ref{thm:central} transfer the result to the other compatible realizations.
\end{proof}

\subsection{Classical integral bases under unfreezing}\label{sec:classical-unfreezing}
In the standard principal model, write $x_i,y_i$ for the classical initial variables. For $J\subseteq\{1,\ldots,n\}$ and $b\in M$, write $\theta_b^J$ for the classical theta function with label $b$ and mutation restricted to $J$. Let $\U_{\mathrm{cl},\Z}(J)$ be the integer classical upper algebra with mutation restricted to $J$, and let $\mathcal M_{\mathrm{cl},\Z}(J)$ be the $\Z$-span of its finite classical theta functions. Classical finite theta multiplication \cite{GHKK} makes the latter an algebra.
Theorem~\ref{thm:support-specialization} gives a finite quantum lift of every finite classical theta function. Applying Proposition~\ref{prop:basechange} at $v=1$ gives finite classical valuative independence over $\Q$. Define $\nu_k(f)$ as the least initial $x_k$ exponent of a nonzero Laurent polynomial and set $\nu_k(0)=+\infty$.

\begin{theorem}\label{thm:classical-pole}
If $k\notin J$, $B_{k,J}\ge0$ entrywise and
$\mathcal M_{\mathrm{cl},\Z}(J)=\U_{\mathrm{cl},\Z}(J)$, then
\[
 \mathcal M_{\mathrm{cl},\Z}(J\cup\{k\})=\U_{\mathrm{cl},\Z}(J\cup\{k\}).
\]
Every nonzero $f\in\U_{\mathrm{cl},\Z}(J\cup\{k\})$ has an integral theta expansion obtained in at most $\max(0,-\nu_k(f))$ strict pole-order reductions.
\end{theorem}
\begin{proof}
Define
\[
 A=\prod_{i\ne k}x_i^{[-b_{ik}]_+},\qquad
 C=\prod_{i\ne k}x_i^{[b_{ik}]_+},\qquad x'_k=x_k^{-1}(A+Cy_k).
\]
Skew-symmetrizability gives $B_{J,k}\le0$, so $C$ uses only frozen variables of the core and is a unit there. The principal row of $y_k$ has zero entries in columns $J$ and remains zero under mutations in $J$. Consequently all resulting cluster variables have $y_k$-degree zero. If $\T^0_{s,\mathrm{cl},\Z}$ is the degree-zero subring of the corresponding Laurent ring, its common degree decomposition gives
\[
 E=\bigcap_s\T^0_{s,\mathrm{cl},\Z},\qquad
 \U_{\mathrm{cl},\Z}(J)=E[y_k^{\pm1}],\qquad A,C,C^{-1}\in E.
\]
The intersections here range over mutations in $J$.
For a core theta function $\theta_b^J$, its exponents lie in $b+p_J\N^J$. The sign hypothesis and unit leading term give $\nu_k(\theta_b^J)=b_k$. If $h\in\U_{\mathrm{cl},\Z}(J)$ has $\nu_k(h)\ge0$, its finite integer theta expansion therefore uses only labels $b_k\ge0$, by valuative independence applied over $\Q$. For such labels the full classical theta function equals the core function.
Indeed, the one-step charge inequality \eqref{eq:onehop} gives $a_k\le[-b_k]_+=0$, and the zero-$k$-charge quotient removes precisely the $k$th initial wall. These are the coefficientwise classical specializations of the support bound and frozen-face identity in Lemma~\ref{lem:frozen-face}; the identities hold through every fixed height. Thus $h\in\mathcal M_{\mathrm{cl},\Z}(J\cup\{k\})$.

Now take $f\in\U_{\mathrm{cl},\Z}(J\cup\{k\})$. Multiply by a power of $y_k$ to make $f$ polynomial in $y_k$; this leaves $\nu_k(f)$ unchanged. If $\nu_k(f)=-t<0$, divide in $E[y_k]$ by the monic polynomial
\[
 P_t(y_k)=(y_k+AC^{-1})^t=C^{-t}(x'_k)^t x_k^t,
 \qquad f=P_tQ+R_t,\quad\deg_{y_k}R_t<t.
\]
Every coefficient of $P_t$ has initial $x_k$-degree zero. Each subtraction in monic division therefore preserves the lower bound $-t$, so $\nu_k(Q),\nu_k(R_t)\ge-t$.
In the adjacent torus write $f=\sum_j(x'_k)^j a_j$, where $a_j$ is Laurent in the other initial variables. The nonzero summands have distinct $x_k$-degrees $-j$. The lowest component is consequently $(x'_k)^t a_t=P_t x_k^{-t}C^t a_t$. The quotient on the right is polynomial in $y_k$: if it had a negative lowest power, multiplication by the nonzero constant term $(AC^{-1})^t$ of $P_t$ would preserve that power in the integer Laurent domain, contradicting polynomiality of this component of $f$.
Performing the same monic division in the initial Laurent coefficient ring commutes with taking an $x_k$-degree component, because the coefficients of $P_t$ have degree zero. The degree-$-t$ remainder is therefore zero, and $\nu_k(R_t)>-t$. Set $h=C^{-t}x_k^tQ$. Both $C$ and $x_k$ are core units, so $h\in\U_{\mathrm{cl},\Z}(J)$, and $\nu_k(h)\ge0$. The first part of the proof gives
\[
 P_tQ=(x'_k)^th\in\mathcal M_{\mathrm{cl},\Z}(J\cup\{k\}).
\]
Hence $R_t$ remains in the full upper algebra with strictly smaller pole order. Induction, followed by multiplication by the compensating power of $y_k^{-1}$, gives a finite integer theta expansion. Classical theta independence makes these functions a basis.
\end{proof}

\begin{lemma}\label{lem:classical-coefficients}
For the principal enlargement and map $\varphi$ of Section~\ref{sec:coeff}, the monomial map $\Phi(x^{m^+})=x^{\varphi m^+}$ induces
\[
 \U^+_{\mathrm{cl},\Z}/(x^\kappa-1:\kappa\in K_0)
 \simeq\U_{\mathrm{cl},\Z}.
\]
The property that the finite classical theta functions form an integer upper-algebra basis passes in both directions between these two realizations.
\end{lemma}
\begin{proof}
Full column rank holds in every seed. By \cite[Proposition 1.8, Corollary 1.9 and Lemma 4.1]{BFZ}, the classical upper algebra is the finite intersection of the adjacent algebras over $\Z$. In that argument the exchange binomials are coprime in the integer Laurent ring: full rank excludes proportional columns, and their unit coefficients have no common integer prime factor.
Use the exact sequence $0\to K_0\to G^+\to G\to0$ from Theorem~\ref{thm:central}. Choose a degree $\alpha\in G^+$ over $\gamma\in G$ and a representative $a^+\in M^+$ of $\alpha$. The monomial map is an integer-module isomorphism of the two torus components, since their exponents are parametrized by the same $b\in N$ as $a^++p^+b$ and $\varphi(a^+)+pb$. Each adjacent generator lifts: the exchange variable uses the frozen correction $x^{(0,0,[-C_{\bullet k}]_+)}$ from that theorem.
Lift a finite sum of homogeneous generator words and move each word to degree $\alpha$ by its unique kernel monomial. Uniqueness in the torus component makes this lift independent of the adjacent chart. It therefore lies in their intersection.

For the kernel, group a finite zero-image sum by target degree and move its terms to one chosen source degree. Their images sum to zero, so their lifts sum to zero by the component isomorphism. Subtracting these zero sums writes the original element as a sum of $(x^\kappa-1)F_\kappa$, with $\kappa\in K_0$ and $F_\kappa\in\U^+_{\mathrm{cl},\Z}$. This proves the quotient statement.
Fixed-label theta correspondence and frozen translation are the coefficientwise classical versions of Theorem~\ref{thm:central}. Each label in a target degree has a unique lift to a prescribed source degree, because $\varphi p^+=p$ and $p$ is injective. Thus finite homogeneous theta expansions transfer in both directions through the component isomorphism. Their coefficients remain integers, and independence follows from their unit leading terms.
\end{proof}

\begin{corollary}\label{cor:integer-classes}
For reddening classes, large cluster complexes, the Markov matrix, and their successive one-way acyclic extensions satisfying \eqref{eq:oneway}, every compatible coefficient realization has
\[
 \U_R/(v-1)\U_R\simeq\U_{\mathrm{cl},\Z}.
\]
\end{corollary}
\begin{proof}
In a reddening class, Theorem~\ref{thm:box} gives finite quantum theta functions for all labels, with integral classical specializations in every seed. Their leading coefficients remain one, and Proposition~\ref{prop:mutation} supplies compatible pointedness. Compatibility makes $p$ full rank, and the reddening word gives injective reachability. The classical criterion \cite[Theorem 1.2.1(1)]{Qin}, with charge map $p$ and order $g'=g+pa$, therefore gives an integer classical basis indexed by all labels.
For a large cluster complex, \cite[Proposition 8.28]{GHKK} gives the principal classical basis used in Corollary~\ref{cor:large-complex}. For the Markov matrix, use \cite[Theorem 5.1]{Zhou}. These functions are integral by Proposition~\ref{prop:integral}; Lemma~\ref{lem:matching-integral} descends the rational bases to $\Z$. Lemma~\ref{lem:classical-coefficients} transfers them to each compatible realization.
Extra frozen variables absent from the exchange columns are handled by their independent Laurent degrees.
For an extension $I\sqcup F$, order $F=\{k_1,\ldots,k_s\}$ so that $b_{k_jk_i}\ge0$ for $i<j$. In the standard principal realization, apply Theorem~\ref{thm:classical-pole} successively, starting with the frozen core; its basis is supplied by Lemma~\ref{lem:classical-coefficients} applied to the core matrix. All classical labels remain finite: the construction in Theorem~\ref{thm:unfreezing} uses a finite core theta function and powers of one-step cluster variables with leading product label $m$.
Classical positive theta multiplication puts the support of its leading output $\theta_m$ inside that finite product. This verifies all-label finiteness at each step. Lemma~\ref{lem:classical-coefficients} then gives every compatible realization.

On the quantum side the corresponding bases, also indexed by all labels, are given by Theorem~\ref{thm:box}, Corollary~\ref{cor:large-complex}, the Markov argument in Section~\ref{sec:markov}, and Theorem~\ref{thm:unfreezing} with Corollary~\ref{cor:block-spanning}. Their classical specializations have the same labels. Lemma~\ref{lem:matching-integral} proves the isomorphism.
\end{proof}

\section{Low-rank applications}\label{sec:examples}
\subsection{Non-cluster families in rank three}
Consider principal coefficients and the standard compatible form for
\[
 B=\begin{pmatrix}0&-2&0\\1&0&-1\\0&2&0\end{pmatrix},
 \qquad D=\diag(1,2,1).
\]
The matrix is connected, skew-symmetrizable, singular, and acyclic. For
\[
 m_r=(r,0,-r;0,0,0),\qquad r\in\Z_{\ge1},
\]
the acyclic bound gives
\[
 \supp\Theta_{m_r}\subseteq\{m_r+pa:0\le a\le(2r,r,r)\}.
\]
These are not cluster-monomial labels. To verify this, use the acyclic valued representation description \cite[Theorem 7.3 and Corollaries 7.4--7.5]{Rupel}. With $H=[-B]_+$, a cluster monomial has mutable leading degree $(H-I)d+s$, where $d$ is a rigid representation dimension vector, $s\ge0$ records initial-variable factors, and $s_i d_i=0$. In the quotient-dimension convention for the cluster character, the leading degree is $(H-I)d$.
The counting-polynomial result for rigid representations in the same reference gives this formula over the formal parameter $v$.

Here $(H-I)(1,1,1)^T=(1,0,-1)^T$. The assumed label would force
\[
 d=r(1,1,1)^T+(I-H)^{-1}s.
\]
The inverse is $I+H+H^2\ge0$ with diagonal ones. If any $s_i>0$ then $d_i>0$, a contradiction. Thus $s=0$, but the Euler quadratic form at $r(1,1,1)$ is zero, whereas a nonzero rigid object has Euler value $\dim\End>0$.

Likewise, for
\[
 B=\begin{pmatrix}0&1&0\\-2&0&3\\0&-1&0\end{pmatrix},
 \quad D=\diag(2,1,3),\quad m_r=(-r,0,r;0,0,0),
\]
the support box is $0\le a\le(r,2r,2r)$. The same calculation forces rigid dimension $r(1,2,1)$, whose Euler value is $-r^2$, again impossible. After mutation at vertex two the matrix is
\[
 B_c=\begin{pmatrix}0&-1&3\\2&0&-3\\-2&1&0\end{pmatrix}.
\]
For endpoint anchor $(11,17,23)$ the words $21,23,31$, executed left to right, have rows
\[
 e_1^TA_{21}=(-1,0,0),\quad e_3^TA_{23}=(0,-1,2),\quad
 e_1^TA_{31}=(5,0,-3).
\]
Their weighted sum with weights $6,1,1$ is $(-1,-1,-1)$. All selected second-step endpoint coordinates are positive: after the first step they are read from $(11,-17,40)$ or $(80,17,-23)$. Formula~\eqref{eq:charge-rec} gives offsets $r,0,0$ on these rows for $m_r$. Thus the cyclic-chart support satisfies $a_1+a_2+a_3\le6r$.
The mutated original principal coefficient block is $\left(\begin{smallmatrix}1&0&0\\0&-1&3\\0&0&1\end{smallmatrix}\right)$; the charge bound also applies to a new principal realization at this seed.

\subsection{A rank-four class with no acyclic seed}
Take
\[
 B^{(0)}=\begin{pmatrix}0&2&-1&-1\\-2&0&1&1\\2&-2&0&0\\2&-2&0&0\end{pmatrix},
 \qquad D=\diag(2,2,1,1),
\]
with initial principal coefficients at seed $r$. The mutation class, up to relabeling, is closed on the following additional representatives:
\[
 B^{(1)}=\begin{pmatrix}0&0&1&-1\\0&0&-1&1\\-2&2&0&0\\2&-2&0&0\end{pmatrix},
 \quad
 B^{(2)}=\begin{pmatrix}0&0&-1&1\\0&0&-1&1\\2&2&0&-2\\-2&-2&2&0\end{pmatrix}.
\]
In the table, $(j,\pi)$ means $\mu_k(B^{(i)})_{ab}=B^{(j)}_{\pi(a),\pi(b)}$; permutation strings list the four images.
\begin{center}
\begin{tabular}{c|cccc}\toprule
 $i\backslash k$&1&2&3&4\\\midrule
 0&$(0,2134)$&$(0,2134)$&$(1,1234)$&$(1,1243)$\\
 1&$(2,1234)$&$(2,1243)$&$(0,1234)$&$(0,2134)$\\
 2&$(1,1234)$&$(1,1243)$&$(2,1243)$&$(2,1243)$\\\bottomrule
\end{tabular}
\end{center}
Each identity follows by the matrix mutation formula, and all permutations preserve $D$. Each representative contains a directed cycle: respectively $1231$, $13241$, and $1431$. Mutation commutes with relabeling, so induction on arbitrary word length proves that no seed is acyclic.

Nevertheless the word $(3,2,1,3,4,2,1,4)$ is green and ends at $B^{(0)}$ with principal $c$-matrix $-I$. Its successive selected $c$-columns are
\[
 e_3,\ e_2,\ e_1+2e_3,\ e_1+e_3,\ e_2+e_4,\ e_2+2e_4,\ e_1,\ e_4.
\]
These columns are nonnegative and nonzero. At the final seed $s$, $p_s=\binom{B^{(0)}}{-I}$ and the inverse positive-chamber map is $L=\diag(-I,I)$. Thus Theorem~\ref{thm:box} gives an upper theta basis in this non-mutation-acyclic class.

For a label with mutable coordinates $x=(x_1,x_2,x_3,x_4)$, write $d_i(x)$ for the $i$th component of $d_s(m)$; the frozen coordinates do not affect it. The coordinate bounds of the support box are
\begin{align*}
 d_1(x)=\max\{&0,-x_1,-x_1-x_3,-x_1-x_4,-x_1-x_3-x_4,\\
 &-x_1-2x_2-x_3-x_4,-2x_1-2x_2-x_3-x_4\},\\
 d_2(x)=\max\{&0,-x_2,-2x_1-x_2,-2x_1-x_2-x_3,-2x_1-x_2-x_4,\\
 &-2x_1-x_2-x_3-x_4,-2x_1-2x_2-x_3-x_4\},\\
 d_3(x)=\max\{&0,-x_3,-2x_2-x_3,-2x_1-2x_2-x_3,-2x_1-2x_2-2x_3\},\\
 d_4(x)=\max\{&0,-x_4,-2x_2-x_4,-2x_1-2x_2-x_4,-2x_1-2x_2-2x_4\}.
\end{align*}
Apply \eqref{eq:charge-rec} along $(4,1,2,4,3,1,2,3)$ on all $2^8$ sign branches. Seventy-two branches have strict rational witnesses. On each of the other 184 branches a nonzero nonnegative combination of the strict sign rows is zero, proving infeasibility. On each feasible branch, the active gradient minus every displayed competing gradient is a nonnegative rational combination of its sign rows.
The 1440 resulting equalities prove the maxima on the closures of the branches; continuity covers their boundaries. Appendix~\ref{app:rank4-certificate} gives the complete program and input data. It constructs and checks these rational certificates after reconstructing every mutation branch. For example $x=(-r,0,0,0)$ gives $d_s=2r(1,1,1,1)$ for every $r>0$.

\subsection{The Markov matrix}\label{sec:markov}
Let
\[
 B=\begin{pmatrix}0&-2&2\\2&0&-2\\-2&2&0\end{pmatrix}.
\]
Every positive diagonal skew-symmetrizer is $D=dI$. For every compatible integral $p=\binom BC$ and $\Lambda$, all theta labels are finite and their theta functions form an $R$-basis of $\U$.
Indeed, Zhou \cite[Theorem 5.1]{Zhou} proves the full classical
theta-basis statement for the principal-coefficient cluster variety
of the once-punctured torus. His row pairing matrix is $B^T$ in our
column convention, so its principal model is the one used here.
Theorem~\ref{thm:deform} gives the quantum upper basis for every
positive $d$. Proposition~\ref{prop:twist} and
Theorem~\ref{thm:central} transfer it to every compatible
realization.

There is no reddening sequence. Every principal matrix in the mutation history is $B$ or $-B$. By sign coherence, if the selected $c$-column has sign $\eps$, the column-sum update is
\[
 \sum_jc'_j=\sum_jc_j+
 \left(-2+\sum_{j\ne k}[\eps b_{kj}]_+\right)c_k=\sum_jc_j.
\]
It remains $(1,1,1)^T$ from the initial identity matrix. A terminal matrix with all columns nonpositive is therefore impossible. In the standard principal model the degree assigning one to mutable variables and zero to frozen variables is also preserved by mutation. A global monomial is an element of the upper algebra that is a monomial in some seed.
Every global monomial has nonnegative mutable exponents in that seed: a negative exponent would require a Laurent unit to be divisible by a nonunit adjacent exchange polynomial. Its degree is consequently nonnegative. The enough-global-monomials condition requires, at every nonzero tropical point, a global monomial with negative tropical value; see \cite[Definition 4.17]{DM}. At the tropical point defined by this degree, the value of a monomial is its degree.
Hence the condition fails for this principal-coefficient cluster variety.

A compatible nonsaturated example has one frozen variable:
\[
 p=\begin{pmatrix}0&-2&2\\2&0&-2\\-2&2&0\\1&1&1\end{pmatrix},\qquad
 \Lambda=\begin{pmatrix}0&-1&1&-2\\1&0&-1&-2\\-1&1&0&-2\\2&2&2&0\end{pmatrix}.
\]
Here $p^T\Lambda=(6I,0)$ and the Smith invariants are $(1,2,6)$, so $M/pN\simeq\Z\oplus\Z/2\oplus\Z/6$.

For arbitrary compatible Markov data, take $e_1$ with zero frozen part and list charges
\[
 a_0=000,\ a_1=100,\ a_2=101,\ a_3=102,\ a_4=112,\ a_5=122,\ a_6=222,
\]
where each three-digit string denotes its coordinate triple. Then
\begin{equation}\label{eq:markov}
 \Theta_{-e_1}=\sum_{j\in\{0,1,3,5,6\}}X^{-e_1+pa_j}
 +(v^d+v^{-d})(X^{-e_1+pa_2}+X^{-e_1+pa_4}).
\end{equation}
Zhou's negative-basic theta formula gives these seven classical support positions, and the quantum support is the same. On a slice of $k$th exponent $-r<0$, use a formal variable $z$ to record increments by $pe_k$ in its based-monomial coefficient sequence. Membership in $S_k$ requires this Laurent polynomial in $z$ to be divisible by
\[
 \prod_{s=1}^r(1+v^{(r+1-2s)d}z).
\]
This follows by expanding $(X'_k)^r$ in based monomials; multiplying by an exponent with $k$th coordinate zero gives the same phase in all orbit positions. For the seven positions, the negative slices are $\{a_0,a_1\}$ and $\{a_5,a_6\}$ at $k=1,r=1$, $\{a_3,a_4,a_5\}$ at $k=2,r=2$, and $\{a_1,a_2,a_3\}$ at $k=3,r=2$. Writing $c_j=[X^{-e_1+pa_j}]\Theta_{-e_1}$, the coefficients must satisfy
\[
 c_0=c_1=c_3=c_5=c_6,\qquad
 c_2=(v^d+v^{-d})c_1,\quad c_4=(v^d+v^{-d})c_3.
\]
Conversely these conditions put the polynomial in every $S_k$. There is exactly one with $c_0=1$, proving \eqref{eq:markov}. In the four-variable example it reads
\begin{align*}
 \Theta_{-e_1}={}&X^{(-1,0,0,0)}+X^{(-1,2,-2,1)}
 +(v^6+v^{-6})X^{(1,0,-2,2)}+X^{(3,-2,-2,3)}\\
 &+(v^6+v^{-6})X^{(1,-2,0,4)}+X^{(-1,-2,2,5)}+X^{(-1,0,0,6)}.
\end{align*}

\subsection{One-way Markov extensions}\label{sec:markov-extension}
Write $B_M$ for the preceding Markov matrix. For an integer $r\ge2$ and a nonzero column $c\in\N^3$, define
\[
 B_{r,c}=\begin{pmatrix}B_M&-rc\\c^T&0\end{pmatrix},
 \qquad D_{r,c}=\diag(1,1,1,r).
\]
The matrices $B_{r,c}$ are connected, skew-symmetrizable, and not skew-symmetric. A compatible principal realization is
\[
 p=\binom{B_{r,c}}{I_4},\qquad
 \Lambda=\begin{pmatrix}0&-D_{r,c}\\D_{r,c}&-D_{r,c}B_{r,c}\end{pmatrix}.
\]

\begin{corollary}\label{cor:markov-extension}
For every compatible realization with symmetrizer $D_{r,c}$, all theta labels for $B_{r,c}$ are finite and their theta functions form an $R$-basis of $\U$. For each label $m$, every support charge satisfies
\begin{equation}\label{eq:markov-extension-box}
 0\le a_4\le[-m_4]_+,\qquad
 0\le a_i\le2\sum_{j=1}^3[rc_j[-m_4]_+-m_j]_+\quad(1\le i\le3).
\end{equation}
The matrix $B_{r,c}$ admits no reddening sequence and is not mutation-acyclic.
\end{corollary}
\begin{proof}
Direct multiplication gives $p^T\Lambda=(D_{r,c},0)$. Freeze vertex four. The core is a compatible Markov seed with symmetrizer $I_3$ and additional frozen coefficients, so all its theta labels are finite by the Markov result above. Equation~\eqref{eq:oneway} holds with $F=\{4\}$ and $H=0$. Theorem~\ref{thm:unfreezing} gives finiteness, and Corollary~\ref{cor:block-spanning} gives the upper basis. For the support bound, $t_4(m)=[-m_4]_+$ and the core coordinates are
\[
 b_i=m_i-rc_i[-m_4]_+\quad(1\le i\le3).
\]
Each negative basic Markov theta function has charges with every coordinate at most two, by \eqref{eq:markov} and cyclic permutation. Positive basic theta functions and frozen monomials have charge zero. A product of these functions with leading label $b$ therefore has core charge coordinates at most $2\sum_j[-b_j]_+$. Proposition~\ref{prop:finmult} places the entire support of $\Theta_b$ in this product. Equation~\eqref{eq:unfreezing-bound} gives the stated box.
Cao--Li \cite[Lemma 4.9]{CaoLi} prove that existence of a green-to-red sequence for a skew-symmetrizable matrix passes to its principal submatrices. This is the valued version of the scattering deletion and projection argument in \cite[Section 5.1]{Muller}. The Markov principal submatrix has no such sequence, so $B_{r,c}$ has no reddening sequence. An acyclic valued quiver admits a maximal green sequence by mutating sinks in reverse topological order \cite[Remark 4.11]{CaoLi}. Let $\mathbf k$ be a reddening word for $B$ whose final $c$-matrix is $-P$, with $Pe_i=e_{\sigma(i)}$. For any mutable index $j$, $(j,j,\mathbf k)$ has the same final $c$-matrix because mutation is involutive. The Rotation Lemma \cite[Theorem 2.2.4]{BHIT} makes $(j,\mathbf k,\sigma^{-1}(j))$ a reddening word for $\mu_jB$. Hence the existence of a reddening word is mutation invariant. Every mutation-acyclic matrix therefore has a reddening sequence, whereas $B_{r,c}$ does not.
\end{proof}

The bound gives charge height at most
\[
 6\sum_{j=1}^3[rc_j[-m_4]_+-m_j]_++[-m_4]_+.
\]
For $r=2$, $c=e_1$, and $m=-e_4$, this is $13$. Put $I=\{1,2,3\}$ and let $p_I$ be the corresponding columns of the full extended matrix. For $c=e_1$ and $h\in\Z_{\ge0}$, Lemma~\ref{lem:frozen-face} gives
\begin{align*}
 \Theta_{-e_1+he_4}
 ={}&\sum_{a\in\{000,100,102,122,222\}}X^{-e_1+he_4+p_Ia}\\
 &+(v+v^{-1})\bigl(X^{-e_1+he_4+p_I(101)}+X^{-e_1+he_4+p_I(112)}\bigr).
\end{align*}
The three-digit strings denote charges in the Markov core. The core symmetrizer is $I_3$, which gives the parameter $v$ in these coefficients.

\begin{proposition}\label{prop:negative-fourth}
For $B_{2,e_1}$ with standard principal coefficients, let $e_1,\ldots,e_8$ be the standard basis of the exponent lattice, so $y_4=X^{e_8}$. Let $\Theta^I_{-e_1}$ be the seven-term Markov theta function for the seed obtained by freezing vertex four, embedded in the same based quantum torus. Then
\[
 \Theta_{-e_4}=X^{-e_4}
 +X^{-e_4+e_8}\bigl(\Theta^I_{-e_1}\bigr)^2.
\]
The right side has 26 nonzero based-monomial terms.
\end{proposition}
\begin{proof}
Put $m=-e_4$ and
\[
 \mathcal B=\{(a_1,a_2,a_3,a_4)\in\Z^4:
 0\le a_i\le4\ (1\le i\le3),\ 0\le a_4\le1\}.
\]
The support bound~\eqref{eq:markov-extension-box} gives
$\Theta_m=\sum_{a\in\mathcal B}c_aX^{m+pa}$.
Take $I=\{1,2,3\}$. Lemma~\ref{lem:general-face} identifies the
$a_4=0$ face of $\Theta_m$ with $\Theta^I_{-e_4}$.
For every $a\in\N^I$, compatibility gives
$\Lambda(p_Ia,-e_4)=\sum_{i\in I}d_i a_i(-e_4)_i=0$.
Every retained wall factor therefore fixes $X^{-e_4}$, so
$\Theta^I_{-e_4}=X^{-e_4}$. Hence
$c_{(0,0,0,0)}=1$ and $c_a=0$ for every other $a\in\mathcal B$
with $a_4=0$.

Here is the complete system determining the remaining coefficients.
For $1\le k\le4$, fix the coordinates $a_i$ with $i\ne k$ and set
\[
 r=-m_k-\sum_{i\ne k}b_{ki}a_i,\qquad
 P_{k,a}(z)=\sum_{j=0}^{b_k}c_{a+je_k}z^j,
 \quad a_k=0,\quad (b_1,b_2,b_3,b_4)=(4,4,4,1).
\]
If $r>0$, require
\begin{equation}\label{eq:negative-fourth-divisibility}
 P_{k,a}(z)\equiv0\pmod{
 G_{r,d_k}(z)},\qquad
 G_{r,d_k}(z)=\prod_{s=1}^{r}
        (1+v^{(r+1-2s)d_k}z).
\end{equation}
Indeed, $X'_k=X^{u}+X^{w}$ with
$u=-e_k+[pe_k]_+$, $w=-e_k+[-pe_k]_+$ and $u-w=pe_k$.
The based-monomial expansion of $(X'_k)^r$ has coefficient polynomial
$G_{r,d_k}$ on its $pe_k$-orbit. Multiplication by a monomial of
$k$th exponent zero changes every coefficient on that orbit by the
same power of $v$, since $\Lambda(pe_k,t)=d_kt_k=0$.
The PBW expansion in the adjacent torus therefore gives
\eqref{eq:negative-fourth-divisibility}. Conversely, division by this
monic polynomial expresses the entire slice in that torus.

There are $25,20,20,25$ negative slices for $k=1,2,3,4$, respectively.
Their remainder equations and the $125$ fixed-face equations form
a matrix over $R$ with $250$ columns. After the zero rows are removed
there are $381$ rows. The complete certificate in
Appendix~\ref{app:negative-fourth-certificate} constructs this matrix
directly from $B_{2,e_1}$ and $D$, using monic polynomial division.
At $v=2$ over $\mathbb F_{1000003}$ it selects a $250$ by $250$ minor
with determinant $934748$.
The appendix lists all ordered row indices and reconstructs the
minor by exact finite-field arithmetic.
Since this determinant is nonzero, the matrix has column rank $250$
over $\Q(v)$. Thus at most one element with the prescribed support
box and fixed face satisfies all adjacent divisibilities.

Now expand the seven-term formula for $\Theta^I_{-e_1}$ using
$X^uX^w=v^{\Lambda(u,w)}X^{u+w}$ in the original eight-dimensional
lattice. Its square has $25$ terms. Moreover,
\[
 pe_4=-2e_1+e_8,\qquad
 \Lambda(-e_4+e_8,-2e_1)=0,\qquad
 \Lambda(-e_4+e_8,p_Ia)=0.
\]
Consequently multiplication by $X^{-e_4+e_8}$ places those terms
on the face $a_4=1$ without changing their coefficients. The complete
nonzero coefficients of this face are as follows; each listed triple
is $(a_1,a_2,a_3)$.
\[
\begin{array}{c|l}
\text{coefficient}&\text{triples}\\ \hline
1&000,200,204,244,444\\
v+v^{-1}&100,102,122,322,324,344\\
v^2+2+v^{-2}&101,112,222,323,334\\
v^3+v+v^{-1}+v^{-3}&201,203,212,214,223,234\\
v^4+v^2+2+v^{-2}+v^{-4}&202,224\\
v^4+2v^2+2+2v^{-2}+v^{-4}&213
\end{array}
\]
The same verifier computes all $90$ remainders in
\eqref{eq:negative-fourth-divisibility} over $\Z[v^{\pm1}]$;
each is zero. These are exact Laurent-polynomial identities,
independent of the specialization used to prove uniqueness.
Adding $X^{-e_4}$ gives the required fixed face. The candidate
therefore equals $\Theta_{-e_4}$, and it has $26$ nonzero terms.
\end{proof}

The complete inputs and exact verification programs for both finite
calculations are given in Appendix~\ref{app:certificates}.

For comparison with Proposition~\ref{prop:cert}, every elementary Markov charge map satisfies
\[
 J_{k,\sigma}(\pm B_M)\mathbf1=\mathbf1,
 \qquad\mathbf1=(1,1,1)^T,
\]
because the changed coordinate is $-1+2=1$. Since every mutated matrix is $\pm B_M$, one has $A_w\mathbf1=\mathbf1$ for every word. The transported leading term has charge $b_w(m)\ge0$. Hence all vectors $t\mathbf1$, $t\in\N$, satisfy every word constraint $A_wa+b_w(m)\ge0$. Even the full collection of these constraints is unbounded, although the theta functions are finite.

\begin{proof}[Proof of Theorem~\ref{thm:applications}]
The first assertion is Theorem~\ref{thm:box}, the second is Theorem~\ref{thm:central}, and the third is Theorem~\ref{thm:deform}. The Markov calculation and transfer in Section~\ref{sec:examples} prove the fourth assertion, including the absence of a reddening sequence. Theorem~\ref{thm:unfreezing} and Corollaries~\ref{cor:block-spanning} and \ref{cor:markov-extension} give the fifth assertion. Corollary~\ref{cor:large-complex} gives the sixth.
\end{proof}
\subsection{A mixed-sign extension and its Chebyshev subalgebra}\label{sec:mixed-chebyshev}
Consider the compatible seed on $M=\Z^8$ given by
\[
 B=\begin{pmatrix}0&2&2&-3\\-2&0&-2&3\\-1&1&0&3\\1&-1&-2&0\end{pmatrix},
 \quad D_0=\diag(1,1,2,3),\quad D=4D_0,
\]
\[
 p=\binom B{2I_4},\qquad
 \Lambda=\begin{pmatrix}0&-2D_0\\2D_0&-D_0B\end{pmatrix}.
\]
Direct multiplication gives $p^T\Lambda=(D,0)$. Freeze indices $3,4$, retaining $I=\{1,2\}$. The block $B_{\{3,4\},I}=\left(\begin{smallmatrix}-1&1\\1&-1\end{smallmatrix}\right)$ has mixed signs. Moreover
\[
 \tfrac12(pe_1+pe_2)=(1,-1,0,0;1,1,0,0)\in M\setminus pN,
\]
since its bottom coordinates would force charge $(1/2,1/2,0,0)$.
Write $p_i=pe_i$ in this subsection, and set
\[
 m_0=(-1,1,0,0;0,0,0,0),\quad
 m=m_0+e_3+e_4,\quad
 \eta=2m+p_1+p_2=(0,0,2,2;2,2,0,0).
\]
For commuting indeterminates $U,V$, define $\mathcal T_k(U,V)\in\Z[U,V]$ for $k\ge0$ by
\[
 \mathcal T_0=2,\qquad \mathcal T_1=U,\qquad
 \mathcal T_{k+1}=U\mathcal T_k-V\mathcal T_{k-1}\quad(k\ge1).
\]

\begin{proposition}\label{prop:mixed-chebyshev}
Put $F=\Theta_m$ and $Z=X^\eta$. Then
\[
 F=X^m+X^{m+p_1}+X^{m+p_1+p_2}
   =X'_1X'_2-v^{-8}X^{m+p_2},\qquad FZ=ZF,
\]
where $X'_i$ is the variable obtained by one mutation at $i$ in the initial full seed.
For integers $b\ge0$ and $k\ge1$,
\[
 \Theta_{b\eta}=Z^b,\qquad
 \Theta_{km+b\eta}=Z^b\mathcal T_k(F,Z).
\]
These theta functions form an $R$-basis of the polynomial subalgebra $R[F,Z]\simeq R[U,V]$. Writing $H_{k,b}=\Theta_{km+b\eta}$ for $k,b\ge0$, their multiplication is
\[
 H_{0,b}H_{k,c}=H_{k,b+c},\qquad
 H_{k,b}H_{\ell,c}=
 \begin{cases}
 H_{k+\ell,b+c}+H_{|k-\ell|,b+c+\min(k,\ell)},&k\ne\ell,\\
 H_{2k,b+c}+2H_{0,b+c+k},&k=\ell,
 \end{cases}
\]
for $k,\ell\ge1$ and $b,c\ge0$. No $H_{k,b}$ with $k>0$ is a normalized cluster monomial.
\end{proposition}
\begin{proof}
We first determine $\Theta^I_{m_0}$. For any nonzero support charge $(a_1,a_2)$, the mutations $(1,2)$ transform it successively into $(1-a_1,a_2)$ and $(1-a_1,1-a_2)$ by Proposition~\ref{prop:mutation}. At a positive endpoint with first coordinates $(q_1,q_2)$, the corresponding endpoint coordinates are $(-q_1,q_2)$ and $(-q_1,-q_2)$, so each mutated coordinate is positive before its mutation. Nonnegativity of transformed charges implies $0\le a_1,a_2\le1$.
Charge zero contributes one. Charge $e_1$ has a single bend at wall 1 with Gaussian coefficient one; its bend point in the first two coordinates is $(0,q_2-q_1)$. Charge $e_2$ cannot occur, because its final exponent has first two coordinates $(1,1)$ and its reverse ray stays in the positive quadrant. For charge $e_1+e_2$, a single bend has zero initial pairing and is impossible. A last bend at wall 1 is also impossible, since the final first coordinate is positive.
The remaining order, wall 1 followed by wall 2, has bend points $(0,-q_1-q_2)$ and $(q_1+q_2,0)$, with both Gaussian coefficients one. Thus
\[
 \Theta^I_{m_0}=X^{m_0}+X^{m_0+p_1}+X^{m_0+p_1+p_2}.
\]
The walls are cylindrical in the other coordinates; those coordinates are uniquely recovered from the endpoint and the segment exponents. Lattice generality excludes seams. Frozen translation in the seed with mutable set $I$ gives the same three coefficients at label $m$.

The one-step exchange variables have exponents
\[
 g_1=(-1,2,1,0;0,0,0,0),\quad
 g_2=(0,-1,0,1;0,0,0,0),
 \qquad X'_i=X^{g_i}+X^{g_i+p_i}.
\]
The four pairing values are
\[
 \begin{pmatrix}\Lambda(g_1,g_2)&\Lambda(g_1,g_2+p_2)\\
 \Lambda(g_1+p_1,g_2)&\Lambda(g_1+p_1,g_2+p_2)\end{pmatrix}
 =\begin{pmatrix}0&-8\\0&0\end{pmatrix}.
\]
Since $g_1+g_2=m$ and $m+p_2=(1,1,2,0;0,2,0,0)$ has nonnegative mutable coordinates, the asserted expression for $F$ first proves $\Theta_m^I\in\A$. Theorem~\ref{thm:finite-extension} then identifies it with $\Theta_m$.
For all multiples of $m$, use the quantum Kronecker identity of \cite[Example 5.8]{MQ}, together with the coefficient comparison in \cite[Definition 6.6 and Lemma 6.7]{MQ}. After interchanging its two mutable indices and setting $\Lambda_{\rm MQ}=-\Lambda_*$ and $t=v^{-1}$, its source data have
\[
 m_*=(-1,1,0,0),\quad p_{1*}=(0,-2,1,1),\quad
 p_{2*}=(2,0,-1,-1),\quad
 \Lambda_*=\begin{pmatrix}0&2&0&0\\-2&0&0&0\\0&0&0&0\\0&0&0&0\end{pmatrix}.
\]
Writing $p_*=(p_{1*}\ p_{2*})$, we have $p_*^T\Lambda_*=(4I_2,0)$ and $2m_*+p_{1*}+p_{2*}=0$.
The parameter change inverts the initial dilogarithm, while the change of pairing reverses its crossing exponent; the resulting action agrees with ours. Both old mutable multipliers are four, so the similarity comparison introduces no further parameter rescaling. Its conclusion is equality of the charge coefficients of $\Theta_{km}^I$ and $\Theta_{km_*}$ for every $k\ge1$.
For $a=(a_1,a_2)\in\Z^2$, write $pa=a_1p_1+a_2p_2$, and use the analogous convention for $p_*a$. For charges $a,b\in\Z^2$ and integers $i,j$, compatibility gives
\[
 \Lambda(im+pa,jm+pb)
 =4i(b_1-b_2)-4j(a_1-a_2)+8(a_1b_2-a_2b_1).
\]
The same formula holds with $m,p,\Lambda$ replaced by $m_*,p_*,\Lambda_*$. Also $\Lambda(\eta,m)=\Lambda(\eta,p_1)=\Lambda(\eta,p_2)=0$. Consequently
\[
 X^\eta X^{(k-1)m+pa}=X^{(k+1)m+p(a+(1,1))}.
\]
In the source the corresponding shift is zero. Comparing coefficients in the source Chebyshev identity therefore gives
\[
 \Theta_{2m}^I=F^2-2Z,\qquad
 F\Theta_{km}^I=\Theta_{(k+1)m}^I+Z\Theta_{(k-1)m}^I\quad(k\ge2).
\]
This proves $\Theta_{km}^I=\mathcal T_k(F,Z)$ for $k\ge1$. Since $F,Z\in\A$, each right side has a finite full-theta expansion. Theorem~\ref{thm:finite-extension} identifies its full label. In the seed with mutable set $I$, $\eta$ is frozen and has zero pairing with this family, so the same argument applies to $Z^b\Theta_{km}^I$. For $k=0$, $Z^b$ is an initial cluster monomial and $H_{0,b}=Z^b$, whereas $\mathcal T_0=2$.
For independent commuting indeterminates $u,w$, the substitution $U=u+w$, $V=uw$ is injective and one has $\mathcal T_k(U,V)=u^k+w^k$ for $k\ge1$. This proves all displayed product identities. The labels $km+b\eta$ are distinct because $m,\eta$ are linearly independent. Pointed independence and the fact that $\mathcal T_k$ is monic in $U$ prove the basis and polynomial-algebra assertions. Finally,
\[
 H_{k,b}^2=H_{2k,2b}+2H_{0,2b+k}.
\]
A normalized cluster monomial squares to the normalized monomial with doubled label in its seed. Homogeneity of tropical mutation transports that doubled label to $2km+2b\eta$, contradicting this identity over $R$.
\end{proof}
The unshifted $\Theta^I_{m_0}$ is not in the full upper algebra. Its initial $X_3$-degrees are $0,-1,0$; the unique negative layer has a unit monomial coefficient. The adjacent-torus divisibility condition would require this unit to be divisible by the nonunit exchange binomial at 3. The same obstruction applies to every nonnegative shift in directions $3,4$ whose third coordinate is zero. Corollary~\ref{cor:eventual-shift} gives equality with the full theta for every shift at least $e_3+e_4$.
\section{A binary product with infinitely many theta outputs}
\label{sec:infinite-binary-output}
For an integer $r\ge3$, let $J_r$ be the $r\times r$ matrix all of whose
entries equal one, put $n=4r$, and set
\begin{equation}\label{eq:four-block-infinite-seed}
 B_r=\begin{pmatrix}
 0&J_r&0&-J_r\\
 -J_r&0&J_r&0\\
 0&-J_r&0&J_r\\
 J_r&0&-J_r&0
 \end{pmatrix},\qquad
 p_r=\binom{B_r}{I_n},\qquad
 \Lambda_r=d\begin{pmatrix}0&-I_n\\ I_n&-B_r\end{pmatrix},
 \quad d\in\Z_{>0}.
\end{equation}
Let $\tau$ exchange the first and third blocks and the second and fourth
blocks, preserving the position within each block. It acts on both the
mutable and frozen coordinates. Thus
\begin{equation}\label{eq:four-block-halfturn}
 \tau^2=I_n,\quad \tau B_r\tau=B_r,\quad
 (I_n+\tau)B_r=B_r(I_n+\tau)=0.
\end{equation}
All theta functions in this section are written in the initial positive
seed chamber, and all $n$ principal frozen coordinates are retained.

\begin{lemma}\label{lem:pure-frozen-detection}
For the datum \eqref{eq:four-block-infinite-seed}, every $k\in\Z^n$ and
$m\in\Z^{2n}$ satisfy
\[
 [X^{(0,k)}]\Theta_m=\delta_{m,(0,k)},\qquad
 [x^{(0,k)}]\theta_m=\delta_{m,(0,k)}.
\]
Consequently, if $W$ is an ordered finite theta word, its formal theta
coefficient at $(0,k)$ equals $[X^{(0,k)}]W$. The analogous equality holds
classically.
\end{lemma}
\begin{proof}
Block multiplication gives
$p_r^T\Lambda_r=(dI_n\ \ 0)$. Hence, for every charge $a$,
\[
 \Lambda_r(p_ra,(u,v))=d\,a^Tu.
\]
Suppose a broken line with final exponent $(0,k)$ had a last genuine bend
on a wall of charge ray $\R_{>0}a$. Its exponent immediately before the
bend would be $(0,k)-jp_ra$ for some $j>0$. The pairing of this exponent
with $p_ra$ equals zero, since both
$\Lambda_r(p_ra,(0,k))$ and $\Lambda_r(p_ra,p_ra)$ vanish.
It therefore commutes with every monomial in the wall element, and the
wall action fixes it. This contradicts the existence of the bend.
The only possible contribution is the straight line with initial label
$(0,k)$, and its coefficient is one. The same argument uses the zero
normal pairing in the classical wall action.

If the sum of the input labels of $W$ is $s$, its formal theta expansion
has labels $s+p_rb$, $b\in\N^n$. At a fixed monomial $s+p_rc$, only
$0\le b\le c$ can contribute. There are finitely many such $b$, so the
coefficient comparison remains valid for an infinite formal theta
expansion. Applying the first assertion proves the final assertion.
\end{proof}

\begin{lemma}\label{lem:four-block-nonfinite}
For every $a\in\Z^n$ with $B_ra\ne0$, the classical theta function
$\theta_{p_ra}$ has infinite Laurent support.
\end{lemma}
\begin{proof}
Associate to the four blocks the primitive vectors
\[
 w_1=(1,0),\quad w_2=(0,1),\quad
 w_3=(-1,0),\quad w_4=(0,-1),
\]
each repeated $r$ times. If $\bar\imath$ denotes the block containing
$i$, then $(B_r)_{ij}=\det(w_{\bar\imath},w_{\bar\jmath})$.
Choose the orientation in the geometric convention so that its charge
map has columns $B_r e_i$. The vectors generate $\Z^2$, so the construction of
\cite[Construction 5.3 and Lemma 5.2]{GHK} applies with all blowup
multiplicities equal to one. For very general base points, the geometric
fibers are, outside subsets
of codimension at least two, the complements of the strict boundary in
$\mathbb P^1\times\mathbb P^1$ blown up at $r$ general smooth points on
each of its four boundary components. Repetition of a boundary component
is explicitly allowed in that construction.

The intersection matrix of the strict boundary is
\[
 Q_r=\begin{pmatrix}
 -r&1&0&1\\1&-r&1&0\\0&1&-r&1\\1&0&1&-r
 \end{pmatrix}.
\]
The respective vectors
$(1,1,1,1)$, $(1,0,-1,0)$, $(0,1,0,-1)$, and $(1,-1,1,-1)$
are an eigenbasis, with eigenvalues $2-r,-r,-r,-r-2$.
Thus the boundary is negative definite. Its analytic contraction has a
normal compact target, and holomorphic functions extend across the
contracted point. It follows that the boundary complement has only
constant regular functions; this is the argument of \cite[Section 7]{GHK}.
The comparison outside codimension two preserves regular functions on
these normal surfaces.

Here is the passage from fibers to the whole cluster variety. Write
$K_r=\ker(B_r:\Z^n\to\Z^n)$ and let $\mathcal X_r$ be its cluster
$\mathcal X$ variety. The map
$\mathcal X_r\to\operatorname{Spec}\mathbb C[K_r]$ restricts on the initial
torus to the character inclusion $K_r\hookrightarrow\Z^n$.
The sublattice $K_r$ is saturated, since it is the kernel of a map to a
free abelian group. A global regular function restricts to a finite
Laurent polynomial on the initial torus. Grouping its terms by
$\Z^n/K_r$ gives
\[
 f=\sum_{\bar b\in\Z^n/K_r}x^{b_{\bar b}}
       F_{\bar b}(x^{K_r}),\qquad F_{\bar b}\in\mathbb C[K_r],
\]
with only finitely many nonzero summands. On a very general fiber these are
distinct torus characters. Constancy of the function on the fiber forces
$F_{\bar b}$ to vanish at every such base point whenever $\bar b\ne0$.
Those points are Zariski dense, so $F_{\bar b}=0$ for $\bar b\ne0$.
Conversely, each character from $K_r$ is globally regular. Hence
\begin{equation}\label{eq:four-block-global-functions}
 \Gamma(\mathcal X_r,\mathcal O_{\mathcal X_r})=\mathbb C[K_r].
\end{equation}

For principal coefficients the torus action whose quotient is
$\mathcal X_r$ assigns weight $u-B_rv$ to $x^{(u,v)}$; see
\cite[Proposition 7.7 and Appendix B]{GHKK}. Every monomial of
$\theta_{p_ra}$ has exponent $p_r(a+c)$, $c\in\N^n$, and therefore
weight zero. If this theta function were Laurent finite, mutation
invariance of Laurent finiteness would make it a regular function on
$\mathcal A_{\mathrm{prin}}$. Its weight zero would make it the pullback
of a regular function on $\mathcal X_r$. By
\eqref{eq:four-block-global-functions}, its monomials would then have
exponents $p_rk=(0,k)$ with $k\in K_r$.
Its leading monomial is $x^{p_ra}$, with coefficient one and nonzero
mutable exponent $B_ra$. This is a contradiction.
\end{proof}

\begin{theorem}\label{thm:binary-infinite-output}
For every $r\ge3$, every $d\ge1$, and every $1\le i\le4r$, the ordered
product
\[
 \Theta_{p_re_i}\Theta_{p_r\tau e_i}
\]
for \eqref{eq:four-block-infinite-seed} has infinitely many nonzero formal
theta coefficients over $R$. Its classical specialization has infinitely
many nonzero theta coefficients as well.
More precisely, write
\[
 \theta_{p_re_i}=\sum_{a\in\N^n}c_a x^{p_r(e_i+a)}.
\]
For every $a$ with $c_a>0$, the output label
\[
 q_a=(0,(I_n+\tau)(e_i+a))
\]
has classical coefficient at least $c_a^2$, and the quantum coefficient
at $q_a$ specializes to that classical coefficient.
\end{theorem}
\begin{proof}
No column of $B_r$ is zero. Lemma~\ref{lem:four-block-nonfinite} therefore
shows that infinitely many $c_a$ are nonzero, and classical positivity
makes them positive integers. Their charges have unbounded height,
since a bounded-height subset of $\N^n$ is finite.

The simultaneous permutation $\tau$ of the mutable and principal frozen
coordinates preserves $p_r$, $\Lambda_r$, and the initial walls.
Uniqueness of the consistent completion and transport within the
positive chamber give
\[
 \theta_{p_r\tau e_i}=\tau(\theta_{p_re_i})
     =\sum_{a\in\N^n}c_a x^{p_r\tau(e_i+a)}.
\]
This equality uses the same positive chart: the positive chamber is
convex and contains no wall, so moving the endpoint from $Q$ to $\tau Q$
does not change the series.
For any $a$ with $c_a>0$, choosing the displayed $a$-term in both factors
produces the exponent
\[
 p_r(e_i+a)+p_r\tau(e_i+a)
  =p_r(I_n+\tau)(e_i+a)
  =(0,(I_n+\tau)(e_i+a)),
\]
where \eqref{eq:four-block-halfturn} gives the last equality.
All classical product coefficients are nonnegative, so its coefficient
is at least $c_a^2$. Lemma~\ref{lem:pure-frozen-detection} identifies this
coefficient with the theta output coefficient at $q_a$.
Moreover,
\[
 \sum_{j=1}^n(q_a)_{{\rm fr},j}=2(1+\htg(a)).
\]
The unbounded heights thus yield infinitely many distinct output labels.

The quantum product is a product of two series supported in fixed
positive-charge translates. At each exponent its multiplication is a
finite sum over charge decompositions; specialization at $v=1$ therefore
commutes with that coefficient. Lemma~\ref{lem:pure-frozen-detection}
applies in the quantum torus as well. Consequently its theta coefficient
at every displayed $q_a$ has strictly positive value at $v=1$, and is
nonzero in $R$.
\end{proof}

\begin{corollary}\label{cor:all-label-span-not-algebra}
For \eqref{eq:four-block-infinite-seed}, the finite $R$-linear span
$\bigoplus_{m\in\Z^{2n}}R\Theta_m$ is a proper submodule of the ordinary
algebra generated by all theta functions and is not closed under
multiplication. The analogous assertion holds classically.
\end{corollary}
\begin{proof}
The product in Theorem~\ref{thm:binary-infinite-output} belongs to the
ordinary generated algebra. Uniqueness of the formal theta expansion
prevents it from belonging to the finite theta span.
\end{proof}

\section{The ordinary canonical theta algebra}\label{sec:ordinary-obstruction}
We use the algebra $\mathcal C_R=R\langle\Theta_m:m\in M\rangle$
of Corollary~\ref{cor:canonical-finite-output-specialization}. Its elements
are finite $R$-linear combinations of finite ordered theta words in
$\mathscr F_R$. Put $h=v-1$. The example below has
\[
 \mathcal C_R\cap h\mathscr F_R\supsetneqq h\mathcal C_R.
\]
All frozen variables remain distinct and invertible in the quantum
calculation. Analytic restrictions will be taken after classical
specialization.
Stability scattering for the associated local
$\mathbb P^1\times\mathbb P^1$ geometry is studied in \cite{LPRF0}.

\subsection{The square quiver and its basic theta series}\label{subsec:f0-product}
Consider the principal coefficient seed
\begin{equation}\label{eq:f0-seed}
 B_0=\begin{pmatrix}0&2&0&-2\\-2&0&2&0\\0&-2&0&2\\2&0&-2&0\end{pmatrix},
 \qquad p_0=\binom{B_0}{I_4},\qquad
 \Lambda_0=d\begin{pmatrix}0&-I_4\\ I_4&-B_0\end{pmatrix},
 \qquad d\in\Z_{>0}.
\end{equation}
Its labels are $(g,f)\in\Z^4\oplus\Z^4$. Write $x_i$ and $T_i$
for its classical mutable and frozen variables, respectively, and put
$Y_i=T_i x^{B_0e_i}$. The coefficient series $F_g$ is defined by
\[
 \theta_{(g,f)}=x^gT^fF_g(Y_1,Y_2,Y_3,Y_4),\qquad F_g(0)=1.
\]
The independence of $F_g$ from $f$ follows because frozen monomials commute
with every classical wall-crossing action. On the slice
$x=(u,w,u,w)$ and $T=(a,b,a,b)$ one has $Y=T$. Set
$\Phi_g(a,b)=F_g(a,b,a,b)$ and
$\Phi_{(g,f)}=a^{f_1+f_3}b^{f_2+f_4}\Phi_g$.
Thus
\begin{equation}\label{eq:f0-pair-degree}
 \theta_{(g,f)}\big|_{\rm slice}
 =u^{s_1(g)}w^{s_2(g)}\Phi_{(g,f)},\qquad
 s_1(g)=g_1+g_3,\quad s_2(g)=g_2+g_4.
\end{equation}

\begin{lemma}\label{lem:f0-basic-product}
Put $q=ab$ and $M(z)=\prod_{n\ge1}(1-z^n)^{-n}$. Then
\begin{align}
 A(a,b):=\Phi_{-e_1}=\Phi_{-e_3}
 &=\mathcal K(q)\prod_{n\ge0}(1+aq^n)^{n+1}(1+bq^n)^n,\label{eq:f0-A}\\
 C_0(a,b):=\Phi_{-e_2}=\Phi_{-e_4}&=A(b,a),\qquad
 \mathcal K(q)=\frac{M(q)^2}{M(q^2)^4}
 =\prod_{\substack{j\ge1\\j\ \mathrm{odd}}}(1-q^j)^{-2j}.\label{eq:f0-K}
\end{align}
\end{lemma}
\begin{proof}
Use the two arrows $A_1,A_2:1\to2$, $B_1,B_2:2\to3$,
$C_1,C_2:3\to4$, $D_1,D_2:4\to1$ and the potential
\[
 W=\sum_{\alpha,\beta,\gamma,\eta=1}^2
 \epsilon_{\alpha\beta}\epsilon_{\gamma\eta}
 A_\alpha B_\gamma C_\beta D_\eta,
 \qquad \epsilon_{12}=1=-\epsilon_{21},\quad
 \epsilon_{11}=\epsilon_{22}=0.
\]
Let $J$ be its Jacobian algebra. We first identify its noncentral incoming
stability data. King stability is normalized by $\theta(N)=0$ and
$\theta(U)<0$ for each nonzero proper subrepresentation.

The Jacobian relations interchange the two odd-position colors across an
even arrow, and interchange the two even-position colors across an odd arrow.
Consequently the paths of length $L$ from a fixed root have a basis indexed by
\[
 (L,i,j),\qquad 0\le i\le\lceil L/2\rceil,\qquad
 0\le j\le\lfloor L/2\rfloor.
\]
To prove independence, send $A_r,C_r$ to $u_r$ times their matrix units and
$B_s,D_s$ to $v_s$ times their matrix units over
$\mathbb C[u_1,u_2,v_1,v_2]$. The sorted paths with a fixed endpoint have
distinct images. This representation is therefore faithful. The sum of the
four cyclic versions of a length-four monomial maps to the same scalar
monomial times the identity matrix; hence it is central in $J$.

Let $E$ be stable of dimension $N\ne n\delta$, where $\delta=(1,1,1,1)$.
Its endomorphisms are scalar. If one of these central monomials acted
nontrivially, the four associated cyclic compositions would be invertible.
Each arrow in that cycle would then be an isomorphism, forcing $N=n\delta$.
Thus every length-four path vanishes on $E$. This argument applies in the uncompleted algebra.

After cyclic rotation write
\[
 a_0=N_1-N_3\ge0,\qquad c_0=N_4-N_2\ge0,
 \qquad -B_0N/2=(c_0,a_0,-c_0,-a_0).
\]
Suppose first $a_0,c_0>0$. A sufficiently close stability parameter has
signs $(+,+,-,-)$. Stability rules out a quotient at vertex $4$, so
$V_4=C_1V_3+C_2V_3$. The subrepresentation generated by $D_1V_4+D_2V_4$
is supported at vertices $1,2$: its component at vertex $3$ is a sum of
length-four images. Its weight is positive unless both $D_r$ vanish.
Hence $D=0$.

The two cut relations $\partial_{D_r}W=0$ are transverse at a stable
representation. Indeed, a nonzero dual relation among their differentials
would give maps $\widetilde D_r:V_4\to V_1$ for which
$(A,B,C,\widetilde D)$ satisfies all Jacobian relations. Adding these maps
can only remove subrepresentations, so stability is preserved. The preceding
argument, applied in the full algebra, again forces $\widetilde D=0$.
The dimension of the stable moduli space is consequently $1-q_D(N)$, with
\[
 q_D(N)=\sum_iN_i^2-2(N_1N_2+N_2N_3+N_3N_4)+2N_1N_4.
\]
Writing $N_1=r+a_0$, $N_3=r$, $N_2=s$, $N_4=s+c_0$ gives
\begin{equation}\label{eq:f0-cut-form}
 q_D(N)=2(r-s)^2+2a_0r+2c_0s+(a_0+c_0)^2.
\end{equation}
This is at least $4$, contradicting nonnegative moduli dimension.

If $a_0=0<c_0$, take a neighborhood with
$\theta_1>2|\theta_2|$ and $\theta_3<0$. When $\theta_4<0$, the same
quotient argument gives $V_4=CV_3$. The subrepresentation generated by
$DV_4$ has $\dim U_2\le2\dim U_1$, so
$\theta(U)\ge(\theta_1-2|\theta_2|)\dim U_1$ and $D=0$.
When $\theta_4>0$, the subrepresentation generated by $CV_3$ is supported
at $4,1,2$, again with $\dim U_2\le2\dim U_1$. Its weight is positive
unless $C=0$. The $C$-cut has
\[
 q_C=\sum_iN_i^2-2(N_4N_1+N_1N_2+N_2N_3)+2N_3N_4,
 \qquad q_C-q_D=4N_4(N_3-N_1)=0.
\]
Its transversality follows by the same reconstruction of cut arrows.
Equation~\eqref{eq:f0-cut-form} now permits only $c_0=1$, $r=s=0$,
the simple at vertex $4$. Rotation handles $c_0=0<a_0$.
For a fixed $N$, choose the parameter in $N^\perp$ away from the finitely
many hyperplanes $N'^\perp$ with $0<N'<N$ and $N'$ not proportional to $N$.
Every stable factor of a semistable representation then has dimension
proportional to $N$. The preceding estimates apply to all these finitely
many dimensions in one sufficiently small neighborhood. Multiples of a
vertex simple give the initial wall; all other factors are excluded.
Thus every noninitial noncentral incoming wall is absent in
an open neighborhood of its incoming direction.

The kernel of $B_0$ is
$\{(\alpha,\beta,\alpha,\beta):\alpha,\beta\in\Z\}$.
For a nonnegative kernel vector with $\alpha\ne\beta$, choose a generic
parameter with signs $(+,+,-,-)$. The $D$-cut gives
$q_D=2(\alpha-\beta)^2\ge2$, so there are no stable objects.
If one of $\alpha,\beta$ vanishes, the disconnected support gives the same
conclusion directly. Moreover, if $r+s\in\ker B_0$, then
$r^tB_0s=r^tB_0(r+s)=0$. Kernel coefficients of a
Baker--Campbell--Hausdorff logarithm are therefore additive, so their
wall-crossing invariants are independent of stability. Only the charges
$n\delta$ can contribute an additional central factor.

Let $G_i(Y)$ be the ordinary Euler series of cyclic quotients of $Je_i$.
The opposite-algebra convention in \cite[Lemma 2.3]{CMQ} is matched by
\[
 \rho(g,f)=(-g,f),\qquad \rho p_{B_0}=p_{-B_0},\qquad
 \rho^t\Lambda_{-B_0}\rho=-\Lambda_{B_0}.
\]
For the seed $-B_0$, its opposite Jacobian is the forward algebra $J$ above.
The positive-to-negative transmission in that seed becomes the
negative-to-positive transmission in the original seed. Hence the framed
series computes the transport defining $\theta_{-e_i}$, up to its central
factor. The theorem applies to nilpotent cyclic quotients; its finite
path-length truncation applies also when $J$ is infinite-dimensional.

The color torus has distinct weights on the path basis from a fixed root.
Its fixed cyclic quotients are precisely the finite lower ideals of that
basis. Every such quotient is nilpotent. Euler localization thus identifies
the ordinary Euler series of the full cyclic Hilbert schemes with that of
their nilpotent loci, coefficient by coefficient.

By consistency and uniqueness, the cluster and stability transmissions agree
after quotienting by kernel charges. Write $G_i=F_{-e_i}S_i$ for their
central difference. Let $\operatorname{pr}_{\ker B_0}$ retain the kernel charges.
The cluster Hamiltonian is generated by initial charges $ne_j$; none is in
$\ker B_0$, and every iterated bracket with total charge in $\ker B_0$ vanishes.
Applying its exponential to $\log x_i$ gives
$\operatorname{pr}_{\ker B_0}\log F_{-e_i}=0$. Consequently
\begin{equation}\label{eq:f0-central-projection}
 S_i=\exp(\operatorname{pr}_{\ker B_0}\log G_i).
\end{equation}
Here kernel charges act nontrivially on the principal mutable variables, so
this factor is computed before any specialization of frozen coordinates.

The square tiling has R-charge $1/2$ on every arrow. Each face and each
vertex satisfies the two R-charge equations, so the consistency hypotheses
of \cite[Remarks 4.13 and 5.4]{MR} hold. Each of the four arrow pairs
$A,B,C,D$ meets every potential term once, so every arrow belongs to a
perfect matching and the tiling is nondegenerate. Its toric crepant resolution is
$Y=K_{\mathbb P^1\times\mathbb P^1}$, with $\chi(Y)=4$; the tilting
dictionary sends a point to $\delta$. The degree-zero formula
\cite[Theorem 4.3 and Remark 4.8]{BBS}, in the form
\cite[Remark 5.2]{MP}, gives the numerical invariant
$\Omega(n\delta,1)=-4$.
For clarity, the framed-to-unframed identity used here is the general
noncommutative identity of \cite[Theorem 3.4]{MP}, with $y$ its refined
parameter and $\mathscr S$ its unframed stacky series:
\[
 Z^{\rm ref}_{f,\rm NC}=S_f\mathscr S\circ(S_{-f}\mathscr S)^{-1},
 \qquad S_f(Y^N)=(-y)^{f\cdot N}Y^N.
\]
Here $\circ$ is the quantum-torus multiplication
$Y^N\circ Y^{N'}=(-y)^{\langle N,N'\rangle}Y^{N+N'}$, with
$\chi_Q(N,N')=\sum_jN_jN'_j-\sum_{a:j\to k}N_jN'_k$ and
$\langle N,N'\rangle=\chi_Q(N,N')-\chi_Q(N',N)$.
Its restriction to kernel
charges is ordinary multiplication. The rational invariants are defined by
\[
 \overline\Omega(n\delta,y)
 =\sum_{k\mid n}\frac1k\frac{y^{-1}-y}{y^{-k}-y^k}
    \Omega((n/k)\delta,y^k).
\]
The kernel part of its logarithm for $f=e_i$ has coefficient
\[
 \frac{(-y)^n-(-y)^{-n}}{y^{-1}-y}\,
 \overline\Omega(n\delta,y).
\]
Since
\[
 \lim_{y\to1}\frac{(-y)^n-(-y)^{-n}}{y^{-1}-y}=-n(-1)^n,
 \qquad
 \overline\Omega(n\delta,1)=-4\sum_{k\mid n}k^{-2},
\]
the coefficient is $4(-1)^n\sigma_2(n)/n$, where
$\sigma_2(n)=\sum_{k\mid n}k^2$.
The fixed-point sign of \cite[Theorem 7.1 and Corollary 7.3]{MR} is
$(-1)^{N_i+\chi_Q(N,N)}$. All arrow multiplicities are even, so this is
the character $(-1)^{\sum_{j\ne i}N_j}$, whose value on $n\delta$ is
$(-1)^n$. Removing that character gives
$[Y^{n\delta}]\log G_i=4\sigma_2(n)/n$.
Equation~\eqref{eq:f0-central-projection} therefore yields
\begin{equation}\label{eq:f0-framed-quotient}
 F_{-e_i}(Y)=G_i(Y)/M(Y^\delta)^4.
\end{equation}

The extension order of the path basis alternately increases an odd or an
even color count. It is the length-one pyramid order. Vertex color is the
path length modulo four; on the stated slice the root has weight $a$, and
successive layers have alternating weights $a,b$. The ordinary, positive
length-one product of \cite[Definition 1.4 and Theorem 1.5]{Young} is
\[
 G_1(a,b,a,b)=M(q)^2
 \prod_{k\ge1}(1+a^kb^{k-1})^k(1+a^kb^{k+1})^k.
\]
Since $Y^\delta=q^2$, equation~\eqref{eq:f0-framed-quotient} gives
\eqref{eq:f0-A}. Rotation gives the other roots. Finally, the exponent of
$(1-q^j)$ in $M(q)^2/M(q^2)^4$ is $-2j$ for odd $j$ and zero for even
$j$, proving \eqref{eq:f0-K}.
\end{proof}

\begin{lemma}\label{lem:f0-holomorphic}
Every $\Phi_{(g,f)}$ is holomorphic on
$\mathcal D=\{(a,b)\in(\mathbb C^*)^2:|ab|<1\}$.
All fixed-order derivatives in the original charge variables converge there
after restriction to the slice. For $0<q<1$ and $k\in\Z$,
\begin{equation}\label{eq:f0-zero-orders}
 \operatorname{ord}_{a=-q^k}A(a,q/a)=|k-1|,
 \qquad \operatorname{ord}_{a=-q^k}C_0(a,q/a)=|k|.
\end{equation}
\end{lemma}
\begin{proof}
The products in \eqref{eq:f0-A}--\eqref{eq:f0-K} converge normally on
$\mathcal D$: on compact subsets their tails are bounded by a constant
times $\sum n r^n$ for some $r<1$. Their nonnegative formal coefficients
therefore sum absolutely to those products. Write
$g=g_+-g_-$, with disjoint nonnegative parts. Classical positivity and the
coefficient-one output at the sum of labels imply, after removing the common
leading Laurent monomial, the coefficientwise bound
\[
 0\le\theta_{(g,f)}\le T^fx^{g_+}
      \prod_i\theta_{-e_i}^{(g_-)_i}.
\]
The bound holds coefficientwise, where every sum is finite. On the slice this is a majorant by a frozen Laurent monomial times
$A^UC_0^V$, where $U=(g_-)_1+(g_-)_3$ and
$V=(g_-)_2+(g_-)_4$. It proves absolute local convergence for every label.
Locally increase the positive bounds on $|a|$ and $|b|$ while keeping their
product below $1$. The resulting exponential margin absorbs every fixed
power of the total charge, and hence every original-coordinate derivative.
A finite collection of these local polydiscs covers any given compact subset.
For fixed real $q$, the factor $\mathcal K(q)$ is nonzero. In the first product for
$A$, zeros at $a=-q^k$ occur for $k\le0$ with multiplicity $1-k$; in the
second they occur for $k\ge2$ with multiplicity $k-1$. There is no zero for
$k=1$. Interchanging $a,b$ proves the assertion for $C_0$.
\end{proof}

\subsection{Mutation on the analytic slice}\label{subsec:f0-covariance}
Let $\tau_o$ mutate $1,3$ and then interchange only the mutable indices
$1,3$; let $\tau_e$ mutate $2,4$ and interchange only $2,4$.
Both restore the top matrix $B_0$. Put $P=\tau_e\tau_o$ on mutable labels.
For $g\in\Z^4$, define
\[
 h_2=g_2+2\min(g_1,0)+2\max(g_3,0),\qquad
 h_4=g_4+2\max(g_1,0)+2\min(g_3,0).
\]
The complete mutable label is
\begin{equation}\label{eq:f0-P}
 Pg=\bigl(-g_3+2[h_2]_++2\min(h_4,0),\,-h_4,
          -g_1+2\min(h_2,0)+2[h_4]_+,\,-h_2\bigr),
\end{equation}
where $[z]_+=\max(z,0)$. Direct rectangular mutation gives the frozen block
and label shift
\begin{equation}\label{eq:f0-frozen-cocycle}
 C_1=\begin{pmatrix}0&0&3&-2\\0&0&2&-1\\3&-2&0&0\\2&-1&0&0\end{pmatrix},
 \qquad
 \beta(g)=\bigl([g_1]_++2[h_2]_+,[h_2]_+,
               [g_3]_++2[h_4]_+,[h_4]_+\bigr).
\end{equation}
Indeed, after $\tau_o$ the frozen columns are
$(-e_3,e_2+2e_1,-e_1,e_4+2e_3)$ and the frozen label has gained
$[g_1]_+e_1+[g_3]_+e_3$. The even mutations add
$[h_2]_+(2e_1+e_2)+[h_4]_+(2e_3+e_4)$ and give the displayed final block.

\begin{lemma}\label{lem:f0-covariance}
Put $H(g)=s_1(g)+s_2(g)$. If $H(g)=0$, write
$k=s_1(g)=-s_2(g)$ and set
$L_g=[g_1]_++[g_3]_+$, $M_g=[h_2]_++[h_4]_+$, $N_g=L_g+M_g$.
Then $s_1(Pg)=k$, $s_2(Pg)=-k$, and, for fixed $0<q<1$,
\begin{equation}\label{eq:f0-functional-covariance}
 \Phi_{Pg}(aq^2,q/(aq^2))
 =a^{-N_g}q^{-M_g}((1+a)(1+aq))^k\Phi_g(a,q/a).
\end{equation}
\end{lemma}
\begin{proof}
At fixed $b$-degree $s$, the $a$-degree of $A$ is at most $1+2s$, and
that of $C_0$ is at most $2s$. To see this, the only factor of $A$ of positive
$a$-degree and zero $b$-degree is $1+a$; every other factor, including
$\mathcal K$, has $a$-degree at most twice its $b$-degree. The majorant in
Lemma~\ref{lem:f0-holomorphic} therefore places every $\Phi_{(g,f)}$ in
$\mathbb C[a^{\pm1}][[b]][b^{-1}]$ with finite coefficient slices.
Before identifying opposite variables, the same estimate bounds
$\alpha_1+\alpha_3$ at fixed $\alpha_2+\alpha_4$, so it also justifies
the original partial completion.

The operation $\tau_o$ changes the charge variables on the slice by
$(a,b)\mapsto(a^{-1},ba^2)$. This preserves $b$-order and $ab$.
Mutation invariance of broken lines \cite[Proposition A.3 and Corollary A.4]{DM}
is therefore an identity in that common partial completion after adjoining
$(1+a)^{-1}$. Both sides converge for fixed nonzero $a\ne-1$ and
sufficiently small $b$, so the formal identity gives an analytic identity
there. The transformation preserves the connected domain $\mathcal D$;
analytic continuation gives the meromorphic identity on that domain.
The even operation follows by interchanging $a,b$. Composing these two
analytic identities gives
\[
 (a,b)\longmapsto(a^3b^2,a^{-2}b^{-1})=(aq^2,bq^{-2}).
\]
Each mutation has thus been established in a common partial completion
before the two analytic transformations are composed.

The exchange relations on the slice give
\[
 u''=w^2(1+a)/u,\qquad
 w''=w^3(1+a)^2(1+aq)/u^2.
\]
Equation~\eqref{eq:f0-P} gives
$h_2+h_4=s_2(g)+2s_1(g)=k$, and consequently
$s_1(Pg)=k$, $s_2(Pg)=-k$.
The normalized theta series for a coefficient block $C_1$ is the same
series $F_{Pg}$ evaluated at the monomials $x''^{B_0e_i}T^{C_1e_i}$:
wall actions depend only on $B_0$ and the mutable label. On the slice these
monomials are $(aq^2,bq^{-2},aq^2,bq^{-2})$. The frozen multiplier in
\eqref{eq:f0-frozen-cocycle} is $T^{\beta(g)}=a^{N_g}q^{M_g}$.
Finally,
\[
 \frac{u''}{w''}=\frac{u/w}{(1+a)(1+aq)}.
\]
Substituting these three identities in the mutation covariance of
\eqref{eq:f0-pair-degree} proves \eqref{eq:f0-functional-covariance}.
The original frozen factor $T^f$ cancels on both sides; the calculation
therefore applies to every frozen label without changing the frozen basis.
\end{proof}

\subsection{Nonzero height and growing zero orders}

We first determine the finiteness needed away from the hyperplane $H=0$.
The argument uses actual cluster labels in the original principal lattice.

\begin{lemma}\label{lem:f0-height-finiteness}
For the seed \eqref{eq:f0-seed}, every label $(g,f)$ with $H(g)>0$ is
Laurent finite in the positive seed chamber. If $H(g)<0$, its theta
function has a finite Laurent expansion at a general point of the
negative chamber.
For fixed $0<q<1$ and $k\ge1$, the latter labels satisfy
\begin{equation}\label{eq:f0-negative-height-order}
 \operatorname{ord}_{a=-q^k}\Phi_{(g,f)}(a,q/a)
 \ \ge\ -H(g)k+s_1(g).
\end{equation}
\end{lemma}
\begin{proof}
Consider the mutation words
$w_+=(1,3,2,4)$ and $w_-=(2,4,1,3)$, in the indicated order.
After $N$ repetitions, their principal coefficient matrices are
\begin{align*}
 C_+(N)&=\begin{pmatrix}
 2N+1&-2N&0&0\\2N&1-2N&0&0\\
 0&0&2N+1&-2N\\0&0&2N&1-2N
 \end{pmatrix},\\
 C_-(N)&=\begin{pmatrix}
 1-2N&0&0&2N\\0&2N+1&-2N&0\\
 0&2N&1-2N&0\\-2N&0&0&2N+1
 \end{pmatrix}.
\end{align*}
Here the top matrix returns to $B_0$ after each word.
We verify the formulas inductively. At the four mutations of $w_+$,
the active coefficient columns are, respectively,
\[
 (2N+1,2N,0,0)^T,\quad(0,0,2N+1,2N)^T,
\]
\[
 (2N+2,2N+1,0,0)^T,\quad(0,0,2N+2,2N+1)^T.
\]
They are nonnegative. Thus coefficient mutation at $k$ is
$c'_k=-c_k$ and $c'_j=c_j+[b_{kj}]_+c_k$ for $j\ne k$.
Applying these four substitutions gives $C_+(N+1)$.
For $w_-$ the active columns are
\[
 (0,2N+1,2N,0)^T,\quad(2N,0,0,2N+1)^T,
\]
\[
 (2N+1,0,0,2N+2)^T,\quad(0,2N+2,2N+1,0)^T,
\]
and the same rule gives $C_-(N+1)$. Both initial matrices at $N=0$
are $I_4$, proving the formulas.

The principal $g$-matrix is $C_\pm(N)^{-T}$, by tropical duality
\cite[Section 5]{GHKK}. The inverses, calculated in their two
$2\times2$ blocks of determinant one, are
\begin{align*}
 G_+(N)&=\begin{pmatrix}
 1-2N&-2N&0&0\\2N&1+2N&0&0\\
 0&0&1-2N&-2N\\0&0&2N&1+2N
 \end{pmatrix},\\
 G_-(N)&=\begin{pmatrix}
 1+2N&0&0&2N\\0&1-2N&-2N&0\\
 0&2N&1+2N&0\\-2N&0&0&1-2N
 \end{pmatrix}.
\end{align*}
Set
\[
 z_1=(-1,1,0,0),\quad z_2=(0,-1,1,0),\quad
 z_3=(0,0,-1,1),\quad z_4=(1,0,0,-1).
\]
The first and third columns of $G_+(N)$ and the second and fourth
columns of $G_-(N)$ give the actual cluster labels
\[
 u_j(N)=e_j+2Nz_j\qquad(1\le j\le4),
\]
with zero original frozen component. In particular these labels and the
$e_j$ are Laurent finite. The Laurent-finite labels are closed under
addition and saturated, by Theorem~\ref{thm:main}; their classical
counterparts agree by Corollary~\ref{cor:middle-classical-isomorphism}.
These properties are also the classical statements of
\cite[Theorem 7.5]{GHKK}.

Let $r=H(g)>0$, and put
$l=g-\frac r4(1,1,1,1)$. Then $\sum l_j=0$. Define
\[
 t=\max(0,l_2,l_2+l_3,-l_1),\qquad
 (\lambda_1,\lambda_2,\lambda_3,\lambda_4)
 =(t,t-l_2,t-l_2-l_3,t+l_1).
\]
All $\lambda_j$ are nonnegative rational numbers, and entrywise
subtraction gives $l=\sum_j\lambda_jz_j$. Choose an integer
$N>2\max_j\lambda_j/r$. The following is an exact finite conical
expression:
\begin{equation}\label{eq:f0-positive-cone-expression}
 g=\sum_{j=1}^4\left(\frac r4-\frac{\lambda_j}{2N}\right)e_j
   +\sum_{j=1}^4\frac{\lambda_j}{2N}u_j(N).
\end{equation}
Its coefficients are nonnegative rationals. Clearing their denominators
places a positive multiple of $g$ in the additive monoid of finite
labels. Saturation gives finiteness of $g$ itself. Frozen translation
preserves finiteness, proving the positive-height assertion.

The integral reflection $(g,f)\mapsto(-g,f)$ identifies the negative
chamber for $B_0$ with the positive chamber for $-B_0$, as in the
reflection used in Lemma~\ref{lem:f0-basic-product}. Reversing the cyclic
order identifies $-B_0$ with $B_0$ and preserves $H$. Hence $H(g)<0$
gives a finite negative-chamber expansion
\[
 \theta_{(g,f),Q_-}=\sum_{(u,j)\in E}c_{u,j}x^uT^j,
 \qquad E\text{ finite}.
\]
Every monomial has pair degrees $s_1(g),s_2(g)$, because both pair
functionals annihilate every column of $B_0$.
The negative-to-positive transport sends $x_i^{-1}$ to
$\theta_{(-e_i,0)}$ and fixes $T_i$. This follows from the monomial
identity for $-e_i$ at $Q_-$ and theta path transport.
Transporting the displayed finite Laurent sum and using
\eqref{eq:f0-pair-degree} gives
\begin{equation}\label{eq:f0-negative-chart-factorization}
 \Phi_{(g,f)}(a,b)
 =A(a,b)^{-s_1(g)}C_0(a,b)^{-s_2(g)}P_{g,f}(a,b),
\end{equation}
where $P_{g,f}$ is a finite Laurent polynomial. The identity holds in
the completion and hence meromorphically on the analytic domain of
Lemma~\ref{lem:f0-holomorphic}. At $a=-q^k\ne0$ the Laurent polynomial
$P_{g,f}(a,q/a)$ has no pole. The exact orders
\eqref{eq:f0-zero-orders} now give
\[
 -s_1(g)(k-1)-s_2(g)k=-H(g)k+s_1(g).
\]
This proves \eqref{eq:f0-negative-height-order}, including cases where
one of the two displayed exponents in
\eqref{eq:f0-negative-chart-factorization} is negative.
\end{proof}

\subsection{Periodic labels on the zero-height hyperplane}

For the rest of this section fix a real number $q$ with $0<q<1$.
We write $\Phi_g(a)$ and $\Phi_{(g,f)}(a)$ for the restrictions
$\Phi_g(a,q/a)$ and $\Phi_{(g,f)}(a,q/a)$, respectively.
They are holomorphic on $\mathbb C^*$ by
Lemma~\ref{lem:f0-holomorphic}.

\begin{lemma}\label{lem:f0-zero-height-periodicity}
Every integral mutable label $g$ with $H(g)=0$ is periodic under the
map $P$ in \eqref{eq:f0-P}.
\end{lemma}
\begin{proof}
Write
\[
 g=(k/2+r,-k/2+t,k/2-r,-k/2-t),\qquad k=s_1(g).
\]
Then $k\in\Z$ and $r,t\in\frac12\Z$, with the parity determined by
$k$. Substituting into \eqref{eq:f0-P} yields
\[
 t'=t+|k/2-r|-|k/2+r|,\qquad
 r'=r+|k/2+t'|-|k/2-t'|.
\]
For $k=0$ this is the identity. For $k\ne0$, set
$c=|k|/2$, $\varepsilon=\operatorname{sgn}(k)$ and
$\operatorname{clip}_c(x)=\min(\max(x,-c),c)$. The elementary identity
$|c-x|-|c+x|=-2\operatorname{clip}_c(x)$ gives
\begin{equation}\label{eq:f0-clipped-map}
 t'=t-2\varepsilon\operatorname{clip}_c(r),\qquad
 r'=r+2\varepsilon\operatorname{clip}_c(t').
\end{equation}

Suppose first that $k>0$. Define
\[
 S(r,t)=(2\operatorname{clip}_c(r)-t,r),\qquad
 I(r,t)=\max(|r+t|,2c+|r-t|).
\]
Since $\operatorname{clip}_c$ is odd, direct substitution gives
$P=-S^2$, and $S$ commutes with simultaneous negation.
We verify preservation of $I$. For $L\ge2c$, its sublevel set is
\[
 |r+t|\le L,\qquad |r-t|\le L-2c.
\]
At a fixed $r$, the possible values of $t$ form the interval
\[
 [-L-r,L-r]\cap[r-L+2c,r+L-2c].
\]
If nonempty, its midpoint is $r$ for $-c\le r\le c$, is $c$ for
$r\ge c$, and is $-c$ for $r\le-c$. Thus reflection
$t\mapsto2\operatorname{clip}_c(r)-t$ preserves the interval.
Interchanging $r,t$ also preserves the two inequalities. Their
composition is $S$, so $S$ and $P$ preserve every sublevel set and hence
$I$ itself.

Every such sublevel set is compact: the bounds on $r+t$ and $r-t$
bound both coordinates. Formula \eqref{eq:f0-clipped-map} is invertible,
with inverse obtained successively from
$r=r'-2\operatorname{clip}_c(t')$ and
$t=t'+2\operatorname{clip}_c(r)$.
It preserves the half-integral lattice with the specified parity.
The orbit therefore lies in a finite set, and invertibility makes it
periodic from its first term. For $k<0$, the change $t\mapsto-t$
conjugates \eqref{eq:f0-clipped-map} to the positive-sign map. This
proves the assertion for every $k$.
\end{proof}

\begin{lemma}\label{lem:f0-word-multiplier}
Let $W$ be the restriction to the analytic slice of a finite classical
theta word. Suppose that each factor has height zero and that the total
pair degree of $W$ is $(0,0)$. For every positive integer $\ell$ divisible
by the $P$-periods of its mutable labels, there are integers $I_W,J_W$
such that
\begin{equation}\label{eq:f0-word-multiplier}
 W(aq^{2\ell})=a^{-I_W}q^{-J_W}W(a).
\end{equation}
For any finite collection of such words the same $\ell$ can be used.
\end{lemma}
\begin{proof}
Extracting the frozen factors expresses the word as
\[
 W(a)=a^dq^e\prod_{i=1}^s\Phi_{g_i}(a),\qquad d,e\in\Z,
 \qquad\sum_i k_i=0,\quad k_i=s_1(g_i).
\]
The equality $\sum_i k_i=0$ is the first pair-degree condition; the
second follows since every factor has height zero.
At step $j$ of \eqref{eq:f0-functional-covariance}, put
\[
 U_j=\sum_i N_{P^jg_i},\qquad V_j=\sum_i M_{P^jg_i}.
\]
The binomial factors have total exponent $\sum_i k_i=0$ at every
step, because $P$ preserves each $k_i$. Multiplying the identities at
$a,aq^2,\ldots,aq^{2(\ell-1)}$ and using $P^\ell g_i=g_i$ gives
\[
 I_W=\sum_{j=0}^{\ell-1}U_j,\qquad
 J_W=\sum_{j=0}^{\ell-1}(2jU_j+V_j)-2\ell d.
\]
These are integers, and they give \eqref{eq:f0-word-multiplier}.
The factor $q^e$ is constant, and the frozen factor $a^d$ accounts
exactly for the last term in $J_W$. Lemma~\ref{lem:f0-zero-height-periodicity}
permits a common multiple of the finitely many periods occurring in any
finite collection of words.
\end{proof}

\begin{lemma}\label{lem:f0-mixed-jets}
Let $W$ be a finite classical theta word of total height zero containing
a factor of nonzero height. Then
\[
 \operatorname{ord}_{a=-q^k}W(a)\longrightarrow+\infty
 \qquad(k\longrightarrow+\infty).
\]
\end{lemma}
\begin{proof}
The sum of the heights of its factors is zero, so at least one factor
has negative height. Its zero orders tend to infinity by
\eqref{eq:f0-negative-height-order}. Every other factor is holomorphic
on $\mathbb C^*$, and frozen Laurent factors have no poles there.
Zero orders add under multiplication, proving the assertion.
\end{proof}

\subsection{A divided commutator}

\begin{theorem}\label{thm:f0-nonsaturation}
Let $R=\Z[v^{\pm1}]$, $h=v-1$, and let $\mathcal C_R$ be the ordinary
algebra generated by all quantum theta functions for
\eqref{eq:f0-seed}. Put
\[
 g=(1,-1,1,-1),\qquad
 C=[\Theta_{(g,0)},\Theta_{(-g,0)}].
\]
Then
\[
 C\in\mathcal C_R\cap h\mathscr F_R,
 \qquad C\notin h\mathcal C_R.
\]
The same conclusion holds over $\Q[v^{\pm1}]$ and
$\mathbb C[v^{\pm1}]$. In particular, coefficientwise classical
specialization of the ordinary canonical algebra has kernel strictly
larger than its ideal generated by $v-1$.
\end{theorem}
\begin{proof}
Every coefficient of the commutator $C$ vanishes at $v=1$. Division by
the monic polynomial $v-1$ therefore defines an element
$Q=C/h\in\mathscr F_R$, with the same positive charge bound. By its
construction $C\in\mathcal C_R$.

We first calculate the classical value of $Q$. For
$\alpha,\beta\in\N^4$, multiplication with the original eight-dimensional
form gives
\begin{equation}\label{eq:f0-poisson-pairing}
 \Lambda_0\bigl((g+B_0\alpha,\alpha),(-g+B_0\beta,\beta)\bigr)
 =-d\,g\mathbin{\cdot}(\alpha+\beta)+d\alpha^TB_0\beta.
\end{equation}
Indeed, the left side divided by $d$ is
\[
 -(g+B_0\alpha)^T\beta
 +\alpha^T(-g+B_0\beta)-\alpha^TB_0\beta,
\]
which reduces to \eqref{eq:f0-poisson-pairing} using $B_0^T=-B_0$.
In the commutator of two based monomials, a pairing $\lambda$ contributes
$v^\lambda-v^{-\lambda}$, whose quotient by $v-1$ has value $2\lambda$
at $v=1$. Derivatives of the scalar theta coefficients make no
contribution, since this difference already vanishes at $v=1$.

The half-turn $1\leftrightarrow3$, $2\leftrightarrow4$, applied also to
the frozen coordinates, preserves the seed and both labels $g,-g$.
It therefore preserves their coefficient series. For $\varepsilon=\pm1$,
define the charge-derivative vector
\[
 V_\varepsilon(Y)
 =\bigl(Y_1\partial_{Y_1}F_{\varepsilon g},\ldots,
        Y_4\partial_{Y_4}F_{\varepsilon g}\bigr).
\]
On the slice, each $V_\varepsilon$ has the form $(r,s,r,s)$,
which belongs to $\ker B_0$. Summing the last term of
\eqref{eq:f0-poisson-pairing} over $\alpha,\beta$ gives
$dV_+^TB_0V_-=0$.
The derivative convergence in Lemma~\ref{lem:f0-holomorphic} justifies
this calculation in the original four charge variables before they
are identified in pairs.

Define
\[
 F(a)=\Phi_g(a)\Phi_{-g}(a),\qquad D=a\frac{d}{da}
 \quad\text{with $q$ fixed}.
\]
For a charge monomial $Y^\alpha$, its restriction is
$a^{\alpha_1+\alpha_3-\alpha_2-\alpha_4}
 q^{\alpha_2+\alpha_4}$. Its $D$-derivative is therefore its restriction
multiplied by $g\cdot\alpha$. Equation
\eqref{eq:f0-poisson-pairing} gives
\begin{equation}\label{eq:f0-commutator-derivative}
 \left.Q\right|_{v=1,\,\mathrm{slice},\,u=w=1}=-2d\,DF(a).
\end{equation}

The map $P$ fixes $g$ and $-g$. For $g$ one has
$k=2$, $N_g=4$, $M_g=2$; for $-g$ one has
$k=-2$, $N_{-g}=M_{-g}=0$. Multiplication of their identities
\eqref{eq:f0-functional-covariance} yields
\begin{equation}\label{eq:f0-target-multiplier}
 F(aq^2)=a^{-4}q^{-2}F(a).
\end{equation}
Both factors have a convergent nonnegative expansion and a nonzero
leading term at positive $a,b$. Thus $F$ is a nonzero holomorphic
function on $\mathbb C^*$. In particular its order
$s=\operatorname{ord}_{a=-1}F$ is a finite nonnegative integer.

Suppose that $Q$ belonged to the ordinary algebra over
$\mathbb C[v^{\pm1}]$. It would have a finite expression as a linear
combination of finite theta words. The pair-degree functionals
$s_1,s_2$ annihilate the charge lattice, so every theta word is
homogeneous for this grading. Since $Q$ has degree $(0,0)$, taking this
homogeneous component leaves a finite expression involving only words
of total pair degree zero. Specialization, restriction to the analytic
slice, and division by the nonzero constant $-2d$ in
\eqref{eq:f0-commutator-derivative} would express $DF$ as a finite
complex linear combination of those analytic words.

Separate words whose factors all have height zero from words containing
a nonzero-height factor. Choose a positive integer $\ell$ divisible by
the periods of all height-zero labels in the former finite list.
Lemma~\ref{lem:f0-word-multiplier} applies with this common $\ell$.
Iteration of \eqref{eq:f0-target-multiplier} gives
\[
 F(aq^{2\ell})=a^{-I_0}q^{-J_0}F(a),\qquad
 I_0=4\ell>0,\quad J_0=4\ell^2-2\ell.
\]
For any integer pair $(I,J)$ put
\[
 M_{I,J,n}(a)=a^{-In}q^{-\ell I n(n-1)-Jn}.
\]
An induction on $n$ shows that a word with multiplier $(I,J)$ satisfies
$W(aq^{2\ell n})=M_{I,J,n}(a)W(a)$. Differentiating the target identity
with respect to $a$ gives
\begin{equation}\label{eq:f0-differentiated-target}
 DF(aq^{2\ell n})
 =M_{I_0,J_0,n}(a)\bigl(DF(a)-I_0nF(a)\bigr).
\end{equation}
Here the operator $D$ on the left is evaluated at the displayed argument;
the chain rule for $a\,d/da$ contributes no further factor.

Apply the alleged finite-word identity at $aq^{2\ell n}$, divide by
$M_{I_0,J_0,n}(a)$, and take the coefficient of $(a+1)^s$ in its Taylor
series at $a=-1$. For sufficiently large $n$, every mixed-height word
has zero Taylor coefficients through order $s$, by
Lemma~\ref{lem:f0-mixed-jets}. Substitution by the nonzero scalar
$q^{2\ell n}$ preserves the order at the corresponding point, and the
multiplier divided out is a nonvanishing holomorphic germ at $-1$.
The left side, by \eqref{eq:f0-differentiated-target}, is
\[
 [ (a+1)^s ]DF(a)-I_0n[(a+1)^s]F(a).
\]
This is an affine polynomial in $n$ with nonzero linear coefficient.

For a remaining word with multiplier $(I,J)$, set
$\Delta I=I-I_0$ and $\Delta J=J-J_0$. Its contribution is of the form
\begin{equation}\label{eq:f0-jet-exponential}
 (-1)^{-\Delta I n}
 q^{-\ell\Delta I n^2+(\ell\Delta I-\Delta J)n}P(n),
\end{equation}
where $P$ is a polynomial of degree at most $s$.
To see this, expand
$a^{-\Delta I n}=(-1)^{-\Delta I n}(1-(a+1))^{-\Delta I n}$.
For each fixed $j\le s$, the coefficient of $(a+1)^j$ is a polynomial
of degree at most $j$ in $n$. Multiplication by the fixed Taylor series
of $W(a)$ gives the assertion. If $\Delta I=0$, the factor depending on
$a$ is exactly one, so $P$ is constant.

Restrict to even integers $n$. This removes the sign in
\eqref{eq:f0-jet-exponential}. A finite family of distinct sequences
$q^{\alpha n^2+\beta n}$ is linearly independent over polynomial
coefficients on the sufficiently large even integers. Indeed, combine
equal pairs $(\alpha,\beta)$, take the smallest remaining $\alpha$ and
then the smallest $\beta$, and divide by its exponential. Because
$0<q<1$, every other term tends to zero faster than any inverse power of
$n$ relative to that term. A nonzero polynomial coefficient cannot
satisfy the resulting identity. Removing that pair and repeating proves
independence.

Consequently the affine polynomial on the left can only come from the
pair $(\alpha,\beta)=(0,0)$ on the right. In
\eqref{eq:f0-jet-exponential}, this pair forces
$\Delta I=\Delta J=0$. Its polynomial $P$ is constant, whereas the
left side has a nonzero linear coefficient. This is a contradiction.
Thus $Q$ is outside the ordinary algebra even over
$\mathbb C[v^{\pm1}]$. Since multiplication by $h$ is injective in the
formal ring, $C\notin h\mathcal C_R$. The same argument proves the
stated conclusions over $\Q[v^{\pm1}]$ and
$\mathbb C[v^{\pm1}]$.
\end{proof}

\begin{remark}\label{rem:f0-canonical-specialization}
For $d=1$, the seed \eqref{eq:f0-seed} is skew-symmetric and has the
compatible normalization used in \cite{DM}. The ordinary generated
algebra is their $\mathcal A_q^{\mathrm{can}}$, defined in
\cite[Section 3.1]{DM}; its distinction from an ordinary theta direct
sum is explicit in \cite[Section 4.8]{DM}.
Theorem~\ref{thm:f0-nonsaturation} gives a counterexample to the
$*=\mathrm{can}$ injectivity assertion of \cite[Theorem 1.6]{DM}
for that algebra. In the proof in Section 4.9, coefficientwise division
of an infinite theta expansion yields an element of the completion;
membership in the ordinary generated algebra is the additional step.
The finite-output specialization isomorphism is proved in
Corollary~\ref{cor:canonical-finite-output-specialization}.
\end{remark}

\begin{corollary}\label{cor:f0-all-coefficients}
Let $B=B_0$ and $D=dI_4$, $d>0$, with any integral compatible
coefficient realization $p=\binom{B_0}{C}$, $p^T\Lambda=(D,0)$.
Put $m=(1,-1,1,-1,0,\ldots,0)\in M$. Then
\[
 [\Theta_m,\Theta_{-m}]
       \in\mathcal C_R\cap h\mathscr F_R
          \setminus h\mathcal C_R.
\]
The same assertion holds after extending the scalar coefficients
from $\Z$ to $\Q$ or $\C$.
\end{corollary}
\begin{proof}
In the standard principal realization this is
Theorem~\ref{thm:f0-nonsaturation}. Use the enlargement and the
degreewise module-pair isomorphism of
Lemma~\ref{lem:ordinary-degree-lift}. The commutator and its formal
quotient by $h$ both have full charge degree zero. On the enlargement,
the difference $\Delta$ between the pulled-back form and the standard
form annihilates $p^+N$. For the two inputs $m^+$ and $-m^+$, its
word phase is $\Delta(m^+,-m^+)=0$, in either order. Thus the
commutator and its quotient have exactly the standard principal
coefficient sequences. The extra central Laurent coordinates have
degree zero in these sequences. Their adjoining preserves and
reflects membership by projection to that degree. The module-pair
isomorphism then transfers the same quotient's nonmembership to the
specified target realization. All these arguments commute with
the two stated scalar extensions.
\end{proof}

\section{Positive convergence and boundary growth}
\label{sec:positive-convergence}
The convergence arguments use classical theta series with standard
principal coefficients. Write $x_1,\ldots,x_n$ for the mutable
variables and $T_1,\ldots,T_n$ for the frozen variables. Put
$y_i=T_i x^{Be_i}$. For series supported in the same translated
positive-charge cone, $F\le G$ means that $G-F$ has nonnegative
coefficients. All comparisons retain the individual charge variables.

\subsection{Positive projection from a finite covering}

We use the following form of the restriction theorem of
Mandel--Qin \cite[Appendix A, Lemma A.6 and Theorem A.7]{MQ}.
A finite group acting on a seed and preserving its skew form gives a
consistent diagram on the invariant real subspace. Up to equivalence
preserving positive walls, the cluster diagram of the quotient seed is
a subdiagram of this restricted diagram. The charge projection sends
each original basis charge to its orbit charge. It preserves total
height, and no nonzero positive charge projects to zero. For principal
coefficients the frozen copies are included in these same orbits.

\begin{lemma}\label{lem:positive-cover-descent}
Let a finite seed covering have the group symmetry and charge
projection just described. Write $\pi$ for the projection of exponents
and charges and $\kappa$ for the embedding of the invariant real
subspace. For every integral covering label $u$, in corresponding
positive seed chambers one has
\[
 0\le\theta^{\rm base}_{\pi u}
       \le\theta^{\rm res}_{\pi u}
       \le\pi\bigl(\theta^{\rm cov}_{u}\bigr).
\]
In particular, Laurent finiteness of $\theta^{\rm cov}_u$ implies
Laurent finiteness of $\theta^{\rm base}_{\pi u}$.
\end{lemma}
\begin{proof}
The first two inequalities are the positive-extension assertion of
the restriction theorem. To prove the last one we check transport
for an arbitrary covering label, which need not be invariant.
Suppose the $i$th vertex orbit has size $m_i$, and let
$\widetilde d_i$ be the common normal weight on that orbit.
For a charge orbit $\mathcal O$, put $a=\pi\widetilde a$ for
any $\widetilde a\in\mathcal O$. Averaging its coordinates over
the group gives
\[
 \sum_{\widetilde a\in\mathcal O}
     \nu_{\widetilde a}(u)
   =|\mathcal O|\sum_i
        \frac{\widetilde d_i a_i(\pi u)_i}{m_i}.
\]
The quotient compatible form has normal weight
$\widetilde d_i/m_i$ on orbit $i$. Thus the displayed identity is
exactly the compatibility of the two normal pairings. Together with
$\pi p^{\rm cov}=p^{\rm base}\pi$, this identity says that the
projection intertwines the action of each invariant Hamiltonian on
every monomial. Exponentiation gives the same assertion for invariant
wall products. Each fixed height involves finite sums, so this
calculation also holds in the positive-charge completion.

Path products between two points of the invariant subspace are
invariant by \cite[Lemma A.6]{MQ}. At a fixed finite height choose
generic perturbations of $\kappa Q$ and use the finite-order
continuation in Lemma~\ref{lem:endpoint-continuation}. It follows
that
\[
 P_Q=\pi\bigl(\theta^{\rm cov}_{u,\kappa Q}\bigr)
\]
is transported by the restricted diagram. It has nonnegative
coefficients at every such endpoint. The projection of a fixed
positive charge has finitely many preimages, and its leading
coefficient is one. The latter assertion uses that a positive
covering charge cannot project to zero.

Write $m=\pi u$. Triangular recursion in total charge gives a unique
formal expansion
\[
 P_Q=\sum_{a\in P}c_a\theta^{\rm res}_{m+pa,Q},
 \qquad c_0=1.
\]
Fix $a$. Only labels $m+pb$ with $0\le b\le a$ can contribute to
$x^{m+pa}$. This finite set is preserved when one truncates transport
to the downward closed charge box $[0,a]$.
Put $r=m+pa$. Choose a general endpoint sufficiently close to $r$
that every relevant wall normal which is nonzero on $r$ has the
same sign on the endpoint. For a normal zero on $r$, choose the
endpoint off its hyperplane. The ray $Q+\R_{\ge0}r$ then misses
all relevant wall hyperplanes to which it is not parallel.
A broken line ending with exponent $r$ can have no last genuine
bend. Consequently only the straight term of
$\theta^{\rm res}_{r,Q}$ contributes to that monomial in the
truncated expansion, and its coefficient is $c_a$.
Since $P_Q$ has nonnegative coefficients, $c_a\ge0$.
Transport back to the positive chamber and use $c_0=1$ to obtain
$\theta^{\rm res}_m\le P$. This proves the comparison and the
finiteness assertion.
\end{proof}

Here is an explicit symmetric covering for every skew-symmetrizable
$B$. Set
\[
 L=\operatorname{lcm}(d_1,\ldots,d_n),\qquad
 m_i=L/d_i,\qquad I_i=\Z/m_i\Z,\qquad
 g_{ij}=\gcd(m_i,m_j).
\]
On the vertices $(i,a)$, $a\in I_i$, define
\begin{equation}\label{eq:symmetric-cover-matrix}
 \widetilde b_{(i,a),(j,b)}=
 \begin{cases}
 b_{ij}g_{ij}/m_i,&a\equiv b\pmod{g_{ij}},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The integer $m_i/g_{ij}=d_j/\gcd(d_i,d_j)$ divides $b_{ij}$,
because $d_ib_{ij}=-d_jb_{ji}$. The same identity makes
$\widetilde B$ skew-symmetric. Simultaneous translation of the
second coordinates by one defines a finite cyclic symmetry. For
each fixed $(j,b)$, summing the rows in $I_i$ gives $b_{ij}$.
Adding a matching frozen copy for every vertex therefore makes the
exponent projection satisfy $\pi\widetilde p=p\pi$. In the
quotient normalization the $m_i$ commuting initial factors have
Hamiltonian $-m_i\operatorname{Li}_2(-y_i)$, and the pairing with
the quotient dual basis is $1/m_i$. Their action is consequently
the original classical action $x_i\mapsto x_i(1+y_i)$.
Thus \eqref{eq:symmetric-cover-matrix} has precisely the
normalization required in Lemma~\ref{lem:positive-cover-descent}.

\subsection{A common domain of convergence}

\begin{lemma}\label{lem:basic-positive-majorant}
Put $Z_i=\theta_{(-e_i,0)}$. For $g\in\Z^n$ and
$f\in\Z^n$, write $(g_+)_i=\max(g_i,0)$ and
$(g_-)_i=\max(-g_i,0)$. Then
\begin{equation}\label{eq:basic-positive-majorant}
 0\le\theta_{(g,f)}
       \le T^f x^{g_+}\prod_{i=1}^n Z_i^{(g_-)_i}.
\end{equation}
\end{lemma}
\begin{proof}
The product on the right is a finite word of classical theta
functions: $x_i$ and the frozen Laurent monomials are initial
cluster monomials. The sum of its labels is $(g,f)$.
Its formal theta expansion has nonnegative coefficients by
Theorem~\ref{thm:support-specialization}, and the coefficient of
the leading output $(g,f)$ is one. Every theta series in this
expansion has nonnegative monomial coefficients. Taking coefficients
at any fixed charge, where only finitely many outputs occur, proves
the inequality.
\end{proof}

\begin{theorem}\label{thm:common-positive-convergence}
For every integral skew-symmetrizable seed of finite rank with principal
coefficients and every positive real mutable point $\xi$, there is
a neighborhood of $\xi$ in $(\C^*)^n$ and positive numbers
$\varepsilon_1,\ldots,\varepsilon_n$ such that all classical theta
series converge absolutely whenever
\[
 0<|T_i|<\varepsilon_i\quad(1\le i\le n).
\]
The same neighborhood and radii work for every label. Each fixed
theta series converges normally on compact subsets of this domain.
\end{theorem}
\begin{proof}
First suppose $B$ is skew-symmetric, and choose the quiver orientation
so that the opposite-algebra convention of \cite[Lemma 2.3]{CMQ}
gives its cluster diagram. Denote by $\mathfrak D_0$ the stability
diagram of the completed path algebra with zero potential.
We first compare it with the cluster diagram through an arbitrary
total charge height $H$.

Choose an integer $q>\max(H,2)$. The cyclic covering has vertices
$(i,s)$, $s\in\Z/q\Z$, and for each arrow $i\to j$ an arrow
$(i,s)\to(j,s+1)$. Every directed cycle has length a positive
multiple of $q$. The support of a charge of height at most $H$
therefore induces an acyclic full subquiver: a shortest directed
cycle in that support would have length at most its number of
vertices, which is at most $H$.

Projection of the positive Lie algebra to the face on this support
commutes with consistent completion. Indeed, charges with a
positive coordinate outside the support form an ideal, since
brackets add nonnegative charges. On the stability side a
representation, its subrepresentations, and their stability
inequalities depend only on the vertices on which its dimension
is nonzero. For an acyclic quiver, mutating successive sinks gives
a green-to-red sequence, and its zero potential is nondegenerate.
The cluster and zero-potential stability diagrams therefore agree
by \cite[Theorem 1.2.4]{Qin}. These two face observations
identify the covering diagrams through height $H$, including their
wall actions on monomials with arbitrary labels.

The positive-extension theorem of \cite[Theorem A.7]{MQ} places
the base cluster diagram inside the restricted covering cluster
diagram. The zero potential is non-wrapping, so
\cite[Theorem 6.1]{CMQ} identifies the restricted covering
stability diagram with $\mathfrak D_0$. Both statements preserve
height and the original principal charges. It follows, at every
fixed coefficient, that
\begin{equation}\label{eq:free-stability-majorant}
 0\le\theta_m\le\theta_m^0.
\end{equation}
Here $\theta^0$ denotes the broken-line sum for $\mathfrak D_0$.
Using a different finite covering for each $H$ is legitimate:
each comparison is between specified coefficients of the same two
base diagrams.

Let $a_{ij}$ count arrows in the projective-path orientation just
chosen. Let $H_i$ be the Euler series of finite-dimensional quotients
of the $i$th projective of the uncompleted path algebra. They satisfy
\begin{equation}\label{eq:free-hilbert-equations}
 H_i(y)=1+y_i\prod_j H_j(y)^{a_{ij}},\qquad H_i(0)=1.
\end{equation}
This is \cite[Theorem 2.2 and Proposition 2.3]{ReinekeHilbert}:
the cells are indexed by finite rooted path trees, and deleting the
root of a nonempty tree leaves one tree for each outgoing arrow.
The empty tree gives $1$ and the root gives $y_i$, yielding the
displayed recursion. The same coefficients apply to nilpotent
quotients by \cite[Proposition 3.1]{ReinekeHilbert}. Such quotients
are also precisely the nilpotent quotients of the completed
projective: every finite-dimensional nilpotent representation
factors through a finite path-length quotient. One can also
see this equality by scaling all arrows simultaneously. Every
fixed framed quotient has a finite weight decomposition and arrows
raise weights, so its representation is nilpotent. The full and
nilpotent quotient varieties have the same fixed locus, and
compactly supported Euler characteristic is unchanged by this
localization.

The Jacobian of \eqref{eq:free-hilbert-equations} with respect to
$(H_i)$ at $(y,H)=(0,\mathbf1)$ is the identity. The analytic
implicit function theorem gives convergent series $H_i$ near $y=0$.
By \cite[Lemma 2.3]{CMQ}, the wall transport $A$ from the positive
chamber to the negative chamber has the analytic form
\[
 A(x_i)=x_iH_i(T_jx^{Be_j}:1\le j\le n),\qquad A(T_i)=T_i.
\]
At $T=0$ its mutable Jacobian is the identity, so $A$ has an
analytic inverse near every $(\xi,0)$ with all $\xi_i\ne0$.

In the negative chamber a theta function whose mutable label is
coordinatewise nonpositive is its straight monomial. To verify
this for the stability diagram, suppose it had positive bend
charges $a_1,\ldots,a_s$, and put $b_k=a_1+\cdots+a_k$.
At the first bend $\nu_{b_1}$ vanishes. At the $k$th bend
$\nu_{a_k}$ vanishes, so induction gives
$\nu_{b_k}(\gamma)\ge0$ there. Along the next segment, with
initial label $m$, one has
\[
 \frac{d}{dt}\nu_{b_k}(\gamma(t))
     =-\nu_{b_k}(m)-\Lambda(pb_k,pb_k)
     =-\nu_{b_k}(m)\ge0.
\]
The endpoint would therefore satisfy $\nu_{b_s}(Q)\ge0$,
contrary to its strictly negative mutable coordinates.
Thus $Z_i^0=A^{-1}(x_i^{-1})$ in the positive chamber and is
analytic near $(\xi,0)$. Inequality
\eqref{eq:free-stability-majorant} gives convergence for the finitely
many actual $Z_i$.

For a general skew-symmetrizable $B$, take the finite symmetric
cover \eqref{eq:symmetric-cover-matrix}. Choose one covering
vertex over each $i$ and its label $-e_{(i,a)}$. The covering
negative basic theta series has a convergent positive expansion by
the skew-symmetric case. Its projection identifies finitely many
mutable and charge variables and preserves total height, so it
still converges on a sufficiently small common polydisc.
Lemma~\ref{lem:positive-cover-descent} bounds $Z_i$ by this projected
series. Hence all base $Z_i$ converge on a common domain.

Finally, shrink the mutable neighborhood to a compact Laurent
neighborhood. For a coefficient at charge $a$, the absolute value
of $x^{Ba}$ on it is bounded by a product of constants raised to
the coordinates of $a$. Shrinking the charge radii absorbs these
constants. Positivity bounds the absolute sum by its value at a
slightly larger positive radius. The finite product in
\eqref{eq:basic-positive-majorant} therefore proves absolute
convergence of every label on the same domain and normal
convergence on compact subsets. A frozen Laurent factor $T^f$
is bounded on every such compact subset of the punctured domain.
\end{proof}

\begin{corollary}\label{cor:cycle-catalan-majorant}
For the oriented $n$-cycle with $r$ arrows on each edge, where
$n\ge3$ and $r\ge2$, specialize $x_i=1$, $T_i=t$. The negative
basic theta functions satisfy coefficientwise
\[
 0\le Z_i(1,t)\le H(t),\qquad H=1+tH^r,
 \qquad H(0)=1.
\]
In particular, at
$a_r=(r-1)^{r-1}/r^r$ they converge and are at most $r/(r-1)$.
\end{corollary}
\begin{proof}
Cyclic symmetry makes all free-projective functions in
\eqref{eq:free-hilbert-equations} equal to $H$. The column sums of
$B$ vanish. Multiplication of every $x_i$ by this same $H$ thus
leaves every $y_i$ unchanged, and the inverse transport sends
$x_i^{-1}$ to $x_i^{-1}H$. This proves the comparison.
For real $H\ge1$, solve the equation as $t=(H-1)/H^r$.
Its derivative has the sign of $r-(r-1)H$ and first vanishes at
$H=r/(r-1)$, giving $t=a_r$. The implicit branch increases to
this finite value. Nonnegative coefficients and monotone
convergence give convergence and the stated value at $a_r$.
\end{proof}

\subsection{Divided adjoints and a boundary criterion}

Return temporarily to the standard principal quantum datum, and set
$\mathcal Q_i(X^{(g,0)+pa})=v^{d_i a_i}X^{(g,0)+pa}$ on a fixed
charge series. Define
$\mathcal P_i=(\mathcal Q_i^2-1)/(v^{2d_i}-1)$;
on charge $a\ge0$ it multiplies by
$1+v^{2d_i}+\cdots+v^{2d_i(a_i-1)}$, with value zero if $a_i=0$.

\begin{proposition}\label{prop:divided-marked-adjoint}
For every $g\in\Z^n$,
\[
 \frac{[X_i,\Theta_{(g,0)}]}{v-1}
   =-\frac{v^{2d_i}-1}{v-1}\,X_i\mathcal P_i(\Theta_{(g,0)}).
\]
If $C=FS$ are charge series, with $S$ invertible and all charge
origins chosen additively, the corresponding operators satisfy
\[
 \mathcal P_i(F)
   =\bigl(\mathcal P_i(C)-\mathcal Q_i^2(F)\mathcal P_i(S)\bigr)S^{-1}.
\]
\end{proposition}
\begin{proof}
For a term of charge $a$, the two products with $X_i$ have respective
phases $v^{-d_i a_i}$ and $v^{d_i a_i}$. Their difference is
$-v^{-d_i a_i}(v^{2d_i a_i}-1)$, which gives the first identity
term by term. For the second, charge additivity makes $\mathcal Q_i$
an automorphism between the indicated charge-graded products.
Subtracting $FS$ from $\mathcal Q_i^2(F)\mathcal Q_i^2(S)$ gives
\[
 \mathcal P_i(FS)
   =\mathcal P_i(F)S+\mathcal Q_i^2(F)\mathcal P_i(S).
\]
Right multiplication by $S^{-1}$ proves the formula.
\end{proof}

\begin{lemma}\label{lem:positive-boundary-moments}
Let $F_1,\ldots,F_q\in\R_{\ge0}[[t]]$ have positive convergence
radii. Put $\mathcal D=t\,d/dt$. Suppose that, for an integer
$k\ge0$ and polynomials $P_i\in\R_{\ge0}[t,Y_1,\ldots,Y_q]$,
\begin{equation}\label{eq:boundary-polynomial-bound}
 t^k\mathcal D F_i\le P_i(t,F_1,\ldots,F_q)
\end{equation}
coefficientwise. If all $F_i(\rho)$ are finite at some $\rho>0$,
then all the $F_i$ converge at some real number larger than $\rho$.
If their least radius $\rho$ is finite, there are constants
$c,\epsilon>0$ such that
\[
 1+\sum_iF_i(t)\ge c(\rho-t)^{-\epsilon}
\]
for all $t<\rho$ sufficiently close to $\rho$.
\end{lemma}
\begin{proof}
Write $F_i=\sum_{n\ge0}c_{i,n}t^n$ and, when the boundary values
are finite, define
$M_{i,s}=\sum_{n\ge0}n^s c_{i,n}\rho^n$.
Here $M_{i,0}=F_i(\rho)$, and the $n=0$ term is zero for $s>0$.
We prove inductively that all these moments are finite. Apply
$\mathcal D^s$ to \eqref{eq:boundary-polynomial-bound}.
Coefficientwise order is preserved, since all exponents are
nonnegative. The finite Leibniz rule makes the right side at
$\rho$ finite if moments through order $s$ are finite, while the
left side equals
\[
 \rho^k\sum_{n\ge0}(n+k)^s n c_{i,n}\rho^n
       \ge\rho^kM_{i,s+1}.
\]
This proves the induction.

Put $W=1+\sum_iF_i$ and replace all $Y_i$ in $\sum_iP_i$ by one
variable $Y$. The resulting polynomial $P(t,Y)$ has nonnegative
coefficients and satisfies $t^k\mathcal DW\le P(t,W)$.
Write $P=\sum p_{ab}t^aY^b$, let $d=\deg_tP$, $m=\deg_YP$,
$w=W(\rho)$, and set $C=\rho^{-k}\sum p_{ab}\rho^a$.
If $P=0$, all $F_i$ are constant. Otherwise $C>0$.
For the moment series
$G(u)=\sum_{s\ge0}(\mathcal D^sW)(\rho)u^s/s!$, the inequalities
just proved and the Leibniz rule give
\[
 G'(u)\le\rho^{-k}P(\rho e^u,G(u))
           \le Ce^{du}G(u)^m.
\]
The second inequality is coefficientwise: $a\le d$ implies
$e^{au}\le e^{du}$, and a nonnegative series with constant term
at least one satisfies $G^b\le G^m$ for $b\le m$.

Define $E_d(u)=(e^{du}-1)/d$ if $d>0$, and $E_0(u)=u$.
The solution of $H'=Ce^{du}H^m$, $H(0)=w$, is
\[
 H(u)=\begin{cases}
 w+CE_d(u),&m=0,\\
 w\exp(CE_d(u)),&m=1,\\
 \bigl(w^{1-m}-(m-1)CE_d(u)\bigr)^{-1/(m-1)},&m\ge2.
 \end{cases}
\]
It is analytic near zero and has nonnegative Taylor coefficients.
Induction on the coefficient in the differential inequality gives
$G\le H$. For some $u>0$, all moment series are therefore finite.
Tonelli's theorem for nonnegative terms now gives
\[
 \sum_{s\ge0}\frac{M_{i,s}u^s}{s!}
    =\sum_{n\ge0}c_{i,n}\rho^n e^{nu}
    =F_i(\rho e^u)<\infty.
\]
This proves the first assertion.

If $\rho$ is the finite least radius, the first assertion forces
$W(t)\to\infty$ as $t\uparrow\rho$. On $\rho/2\le t<\rho$,
\eqref{eq:boundary-polynomial-bound} gives
$W'(t)\le A W(t)^m$ for some $A>0$ and integer $m\ge0$.
For $m\le1$ integration bounds $W$ at finite $t$, a contradiction.
For $m\ge2$, integrate $W'/W^m\le A$ from $t$ to $\rho$:
\[
 \frac{W(t)^{1-m}}{m-1}\le A(\rho-t).
\]
This gives the second assertion with
$\epsilon=1/(m-1)$ and $c=((m-1)A)^{-1/(m-1)}$.
\end{proof}

\begin{theorem}\label{thm:ordinary-boundary-obstruction}
In standard principal coefficients, fix positive real numbers
$\xi_j,c_i$ and positive integers $w_i$. Put
\[
 F_j(t)=Z_j(x=\xi,T_i=c_i t^{w_i}),\qquad
 \rho=\min_j\operatorname{rad}(F_j).
\]
Here $\operatorname{rad}(F)$ denotes the radius of convergence at zero.
If $\mathcal C_R\cap h\mathscr F_R=h\mathcal C_R$ and
$\rho<\infty$, then there exist $c,\epsilon>0$ such that
\[
 1+\sum_jF_j(t)\ge c(\rho-t)^{-\epsilon}
 \quad\text{as }t\uparrow\rho.
\]
Consequently, finite boundary values of all the $F_j$, or growth
$1+\sum_jF_j(t)=o((\rho-t)^{-\epsilon})$ for every
$\epsilon>0$, imply failure of saturation. For the same $B,D$ this
failure holds in every compatible coefficient realization.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:common-positive-convergence} gives $\rho>0$.
Let $L=\operatorname{lcm}(d_i)$, set $\eta_i=Lw_i/d_i$, and let
$U=X^{(\eta,0)}$, an initial cluster monomial. The standard
principal pairing gives, on a term of charge $a$ in
$\Theta_{(-e_j,0)}$,
\[
 \Lambda((\eta,0),(-e_j,0)+pa)=-L\sum_iw_i a_i.
\]
Since $(v^b-v^{-b})/(v-1)$ has value $2b$ at $v=1$, one obtains
coefficientwise
\[
 \left.\frac{[U,\Theta_{(-e_j,0)}]}{h}\right|_{v=1}
   =-2Lx^\eta\sum_iw_iT_i\partial_{T_i}Z_j.
\]
The numerator belongs to $\mathcal C_R\cap h\mathscr F_R$.
Under the assumed saturation its unique formal quotient belongs
to $\mathcal C_R$, hence has a finite ordered-word expression.
Specialize that expression. By
\eqref{eq:basic-positive-majorant}, the coefficientwise absolute
value of each of its finitely many summands is bounded, on the
chosen ray, by
\[
 b\,t^a\prod_iF_i(t)^{b_i},
 \qquad b\ge0,\quad a\in\Z,\quad b_i\in\N.
\]
Mutable and frozen Laurent monomials only change the positive
constant $b$ and the integer $a$. The positive weights $w_i$ make
each radial coefficient a finite sum of actual charge coefficients.
Choose one nonnegative $k$ clearing the finitely many negative
radial exponents in all these word expressions. The specialized
commutator identity, after division of the numerical bound by
$2L\xi^\eta>0$, gives
\[
 t^k\mathcal DF_j\le P_j(t,F_1,\ldots,F_n)
\]
for polynomials $P_j$ with nonnegative real coefficients.
Lemma~\ref{lem:positive-boundary-moments} proves the growth
assertion and both obstructions. The last statement follows from
Theorem~\ref{thm:ordinary-central-reduction}.
\end{proof}

\subsection{Reflection identities for the cyclic four-vertex seed}

For an integer $r\ge1$, take standard principal coefficients and
\[
 B^{\rm cyc}_r=
 \begin{pmatrix}0&r&0&-r\\-r&0&r&0\\0&-r&0&r\\r&0&-r&0\end{pmatrix}.
\]
Write $x_i=X^{e_i}$, $T_i=X^{f_i}$, and
$Y_i=T_i\prod_jx_j^{b_{ji}}$ in the classical torus. Here $e_i$ and
$f_i$ are the mutable and principal frozen coordinate vectors.
Put $Z_i=\theta_{-e_i}$. On the fixed locus of the half-turn, set
\begin{equation}\label{eq:four-cycle-fixed-locus}
 x=(u,w,u,w),\qquad T=(a,b,a,b).
\end{equation}
Then $Y=T$. Each charge $c\in\N^4$ contributes the monomial
$a^{c_1+c_3}b^{c_2+c_4}$, so only finitely many charges contribute
to a fixed pair of powers. Equivariance under the half-turn and pointedness give
unique series $A_r,C_r\in\Z_{\ge0}[[a,b]]$ with constant term one such
that
\[
 Z_1=Z_3=u^{-1}A_r(a,b),\qquad
 Z_2=Z_4=w^{-1}C_r(a,b).
\]
In this subsection write $A=A_r$, $C=C_r$, and define
\[
 S_a(a,b)=(a^{-1},a^rb),\qquad
 S_b(a,b)=(ab^r,b^{-1}).
\]

\begin{theorem}\label{thm:four-cycle-reflections}
The actual negative basic theta functions satisfy
\begin{align}
 C\circ S_a&=C,& A(A\circ S_a)&=a^{-1}(1+a)^2C^r,
       \label{eq:four-cycle-reflection-a}\\
 A\circ S_b&=A,& C(C\circ S_b)&=b^{-1}(1+b)^2A^r.
       \label{eq:four-cycle-reflection-b}
\end{align}
The first pair is an identity of $b$-adic Laurent series in $a$, and
the second is an identity of $a$-adic Laurent series in $b$. They hold
analytically wherever both sides are evaluated at positive arguments
in the respective common convergence domains. In particular,
\begin{equation}\label{eq:four-cycle-fixed-slice}
 A(1,b)^2=4C(1,b)^r
\end{equation}
for sufficiently small $b\ge0$.
\end{theorem}
\begin{proof}
First the free-path-algebra comparison in the proof of
Theorem~\ref{thm:common-positive-convergence} gives
\begin{equation}\label{eq:four-cycle-forest-bound}
 0\le A\le H_A,\qquad 0\le C\le H_C,
 \qquad H_A=1+aH_C^r,\quad H_C=1+bH_A^r.
\end{equation}
The inequalities are coefficientwise. To check the direction of
transport, its free-path-algebra counterpart sends
$x_i$ to $x_iH_i(Y)$. On~\eqref{eq:four-cycle-fixed-locus},
$H_1=H_3$ and $H_2=H_4$, so
$\prod_jH_j^{b_{ji}}=1$ for every $i$. It fixes every $Y_i$ on this
locus, and its inverse sends $x_i^{-1}$ to $x_i^{-1}H_i(Y)$.
This is the negative-to-positive transport used for $Z_i$.

In the rooted-tree expansion of~\eqref{eq:four-cycle-forest-bound},
each vertex of type $C$ has at most $r$ children of type $A$.
Every $A$ vertex has a $C$ parent, apart from the root when its
type is $A$. Consequently
\begin{equation}\label{eq:four-cycle-coefficient-degrees}
 \deg_a[b^q]A\le rq+1,\qquad
 \deg_a[b^q]C\le rq.
\end{equation}
Indeed the same bounds hold for $H_A,H_C$, and their coefficients
dominate those of $A,C$. Thus $[b^q]A$ and $[b^q]C$ are finite
polynomials. Substitution by $S_a$ gives an element of
$a^{-1}\Z[a][[b]]$ for $A$ and of $\Z[a][[b]]$ for $C$.
Products are therefore defined coefficientwise. At each fixed
$a>0$, the equations for $H_A,H_C$ have the solution $(1+a,1)$ at
$b=0$, with Jacobian
$\left(\begin{smallmatrix}1&-ra\\0&1\end{smallmatrix}\right)$.
The analytic implicit function theorem and coefficientwise
domination give a common positive convergence interval in $b$,
both before and after $S_a$. Interchanging the two types gives
the corresponding assertions for $S_b$.

Perform the actual mutations at vertices $1$ and $3$. They commute.
The four incident cycle edges reverse. The only possible new edge,
between $2$ and $4$, receives contributions $-r^2$ and $r^2$ from
the two mutations, which cancel. Their mutable block is therefore
$-B^{\rm cyc}_r$, and their accumulated
principal frozen columns are, in the original order,
\begin{equation}\label{eq:four-cycle-full-columns}
 -f_1,\quad f_2+rf_1,\quad -f_3,\quad f_4+rf_3.
\end{equation}
These follow directly from the rectangular exchange-matrix mutation
rule: the first odd mutation adds $rf_1$ to the second column and
negates the first, and the other adds $rf_3$ to the fourth and
negates the third. Since the odd vertices are not adjacent, neither
step changes the other odd column. The exchange relations give
\[
 x'_1=x'_3=\frac{w^r(1+a)}u,\qquad x'_2=x'_4=w,
 \qquad Y'=(a^{-1},a^rb,a^{-1},a^rb).
\]
The permutation $2\leftrightarrow4$ identifies the new mutable
block with $B^{\rm cyc}_r$. Corollary~\ref{cor:coefficient-labels}
identifies the charge coefficients of the new theta functions with
their standard principal counterparts. Substituting the actual
coefficient monomials $Y'$ consequently gives
\begin{equation}\label{eq:four-cycle-new-negative}
 Z'_1=\frac{u}{w^r(1+a)}A(S_a(a,b)),\qquad
 Z'_2=w^{-1}C(S_a(a,b)).
\end{equation}
Formula~\eqref{eq:four-cycle-full-columns} retains every original
frozen coordinate in this substitution.

The inverse tropical label of the first new negative basic is
\[
 g=e_1-re_4-f_1.
\]
Indeed $g_1=1$, $T_1(g)=g+pe_1=e_1-re_2$, and
$E_1(e_1)=-e_1+re_2$, so $E_1T_1(g)=-e'_1$ in the notation
of Proposition~\ref{prop:mutation}. The next mutation at $3$
fixes this label because its third coordinate is zero.
The negative chamber and its neighbor
across the first wall give
\begin{equation}\label{eq:four-cycle-negative-exchange}
 Z_1\theta_g=T_1^{-1}Z_4^r+Z_2^r.
\end{equation}
Here is the finite wall computation. In the adjacent negative
chamber, the label $g$ is a monomial. Crossing the common first
wall into the negative chamber sends it to
\[
 x_1T_1^{-1}x_4^{-r}+x_1x_2^{-r}.
\]
Indeed the two exponents differ by $pe_1$, and the native wall
acts with exponent one. The negative chamber and its neighbor
are images of the positive chambers of the opposite seed under
negation, so the intervening path crosses just this chamber wall;
this is the opposite-seed construction of \cite[Appendix C]{MQ}.
Multiplication by $x_1^{-1}$ and transport of this finite identity
give~\eqref{eq:four-cycle-negative-exchange}. Each negative-cone
monomial transports to the corresponding product of the $Z_i$.
Mutation covariance identifies $\theta_g=Z'_1$. The unchanged
label $-e_2$ gives $Z'_2=Z_2$.

Substitution of~\eqref{eq:four-cycle-new-negative} into the last
two identities gives $C\circ S_a=C$ and
\[
 \frac{A(A\circ S_a)}{w^r(1+a)}
       =w^{-r}(a^{-1}+1)C^r,
\]
which is~\eqref{eq:four-cycle-reflection-a}. The even mutations
give~\eqref{eq:four-cycle-reflection-b} by the same computation
with $a,A,u$ and $b,C,w$ interchanged. Evaluation at $a=1$ is
legitimate by~\eqref{eq:four-cycle-coefficient-degrees} and the
convergence already proved, and yields
\eqref{eq:four-cycle-fixed-slice}.
\end{proof}

\begin{proposition}\label{prop:four-cycle-potential}
There is a unique $\mathscr S_r\in\Q[[a,b]]$ with constant term
zero such that
\[
 a\partial_a\mathscr S_r=\log A_r,
 \qquad b\partial_b\mathscr S_r=\log C_r.
\]
Its boundary values are
$\mathscr S_r(a,0)=-\operatorname{Li}_2(-a)$ and
$\mathscr S_r(0,b)=-\operatorname{Li}_2(-b)$. For $a>0$ and
sufficiently small positive $b$,
\begin{equation}\label{eq:four-cycle-potential-reflection}
 \mathscr S_r(S_a(a,b))-\mathscr S_r(a,b)
   =-\operatorname{Li}_2(-a^{-1})+\operatorname{Li}_2(-a).
\end{equation}
There is the analogous formula with $a$ and $b$ interchanged.
\end{proposition}
\begin{proof}
Negation of all exponents preserves the classical log-canonical
Poisson bracket. Its composition with negative-to-positive
Hamiltonian wall transport is a Poisson map on the Laurent torus
generators and their inverses. It sends $x_i$ to $Z_i$ and $T_i$
to $T_i^{-1}$ and commutes with the half-turn. Since the cycle is
connected and skew-symmetric, its symmetrizer is $dI_4$ for some
$d>0$. In standard principal coordinates,
\[
 \Lambda=d\begin{pmatrix}0&-I_4\\I_4&-B^{\rm cyc}_r\end{pmatrix},
 \qquad
 \Lambda^{-1}=d^{-1}\begin{pmatrix}-B^{\rm cyc}_r&I_4\\-I_4&0\end{pmatrix}.
\]
Thus, up to a nonzero constant, the symplectic form is
\[
 \sum_i d\log x_i\wedge d\log T_i
       -\frac12\sum_{i,j}b_{ij}\,d\log x_i\wedge d\log x_j.
\]
Its restriction to~\eqref{eq:four-cycle-fixed-locus} is
\[
 2\bigl(d\log u\wedge d\log a+
        d\log w\wedge d\log b\bigr):
\]
the four contributions of the $B^{\rm cyc}_r$ term cancel.
On this locus the map is
$(u,w,a,b)\mapsto(u^{-1}A,w^{-1}C,a^{-1},b^{-1})$.
Subtracting the original restricted form from its pullback gives
\[
 2\bigl(b\partial_b\log A-a\partial_a\log C\bigr)
       d\log a\wedge d\log b.
\]
It is zero. Hence, if $\log A=\sum l_{pq}a^pb^q$ and
$\log C=\sum k_{pq}a^pb^q$, then $q l_{pq}=p k_{pq}$.
The coefficient of $a^pb^q$ in $\mathscr S_r$ is therefore
$l_{pq}/p$ when $p>0$, and $k_{0q}/q$ when $p=0,q>0$.
This defines the unique required series. Setting $b=0$ retains
only the two commuting odd native walls; their actions on the
negative basic monomials give $A(a,0)=1+a$ and $C(a,0)=1$.
Interchanging odd and even gives $A(0,b)=1$ and $C(0,b)=1+b$.
These four boundary values give the two dilogarithms.

For its analytic interpretation at any fixed $a>0$, the
coefficient of $b^q$ in $\log C$ is a polynomial in $a$ for
$q>0$: $[b^0]C=1$ and~\eqref{eq:four-cycle-coefficient-degrees}
bound every product entering that coefficient. Thus
$[b^q]\mathscr S_r=[b^q]\log C/q$ is a finite polynomial.
Equivalently one can define the convergent function by
\[
 \mathscr S_r(a,b)=-\operatorname{Li}_2(-a)
       +\int_0^b\frac{\log C(a,t)}{t}\,dt.
\]
The convergence and nonvanishing of $C$ near $(a,0)$ justify
the integral and termwise differentiation. Put
$G=\mathscr S_r\circ S_a-\mathscr S_r$.
The first identity in~\eqref{eq:four-cycle-reflection-a} gives
$b\partial_bG=0$. At $b=0$ the boundary values give exactly
\eqref{eq:four-cycle-potential-reflection}. Its logarithmic
$a$ derivative, computed from the second reflection identity,
is $\log a-2\log(1+a)$, in agreement with the displayed
dilogarithms. Interchange the two types for the other formula.
\end{proof}

\section{Positive comparison under freezing}
\label{sec:freezing-comparison}
Let $I$ be a retained mutable subset and let
$J=\{1,\ldots,n\}\setminus I$ be the newly frozen subset. The full
and retained theta functions are first evaluated in the common
positive seed chamber. All original frozen variables remain
invertible. Put $P_I=\{a\in P:a_j=0\text{ for }j\in J\}$.
Freezing recognition at a label $m$ means the implication
\[
 \Theta_m^I\in\operatorname{span}_K\{\Theta_r:r\in M\}
       \quad\Longrightarrow\quad \Theta_m^I=\Theta_m,
\]
where the span consists of finite sums.

\begin{theorem}\label{thm:positive-freezing-comparison}
There is a unique coefficientwise expansion
\begin{equation}\label{eq:positive-freezing-expansion}
 \Theta_m=\sum_{a\in P}b_{m,a}(v)\Theta^I_{m+pa},
 \qquad b_{m,0}=1,\qquad b_{m,a}(v)\in R.
\end{equation}
For every $a\in P$,
\[
 b_{m,a}(1)\ge0,
 \qquad b_{m,a}(v)\ne0\quad\Longleftrightarrow\quad
 b_{m,a}(1)>0.
\]
If $a\in P_I\setminus\{0\}$, then $b_{m,a}=0$.
The comparison maps for successive freezings compose, and their
nonzero supports compose by existence of an intermediate label.
\end{theorem}
\begin{proof}
Every retained theta has leading coefficient one and tail in
$pP_I$. Recursion over full charge height therefore gives the
unique expansion in \eqref{eq:positive-freezing-expansion}.
At a fixed charge $a$, only predecessors $0\le b\le a$ occur,
so the recursion is finite and takes place in $R$.
Projection to the charge face $P_I$ identifies the full theta with
the retained theta by Lemma~\ref{lem:general-face}. This proves the
assertion for $a\in P_I$.

Choose compatible finite-height representatives by completing the
retained initial walls first, adjoining the other initial walls,
and then completing again. Charges outside $P_I$ form a Lie ideal,
so every additional correction has a charge outside $P_I$.
The retained-charge wall actions are therefore unchanged.

Fix $a$ and put $r=m+pa$. Through height $H=\htg(a)$ the retained
wall supports are cylindrical in the $J$ position coordinates.
Indeed, their initial walls have this property, the normals use
only retained coordinates, and the consistent completion can be
constructed in the quotient by these position directions and
then pulled back. The Lie brackets and outgoing directions commute
with that projection. Uniqueness identifies the resulting diagram
with the retained diagram at every finite height.

Choose the retained coordinates of an endpoint close enough to
those of $r$ for the last-bend detector of
Lemma~\ref{lem:detect} to apply to all labels $m+pb$, $0\le b\le a$.
Only retained coordinates enter their wall normals. The remaining
position coordinates can be chosen freely, and the detector gives
\begin{equation}\label{eq:freezing-detector-delta}
 [X^r]\Theta^I_{m+pb,Q}=\delta_{a,b}.
\end{equation}
If $a-b\notin P_I$, the coefficient is already zero by retained
charge support. For the other predecessors, the reverse ray with
final exponent $r$ misses every relevant wall by the detector
choice.

Take a bounded generic path in the retained position coordinates
from the positive chamber to this endpoint. Choose $M_0>0$ bounding
their absolute values along the path and put
$d_* =\max(\{d_i:i\in I\}\cup\{1\})$.
Keep all newly frozen position coordinates constant with
\[
 d_jQ_j=L\quad(j\in J),\qquad L=d_*M_0H+1.
\]
A full wall absent from the retained diagram has a charge $c$
with $\sum_{j\in J}c_j\ge1$. If $\htg(c)\le H$, its normal
satisfies throughout the path
\[
 \nu_c(Q)\ge
 L\sum_{j\in J}c_j-d_*M_0\sum_{i\in I}c_i\ge1.
\]
Thus the lifted path misses every such wall relevant to the
truncation. A small generic perturbation preserves this strict
inequality. Its starting point lies in the full positive chamber.
The full and retained path products agree on the whole downward
closed box $[0,a]$, since both actions only add positive charges.
Transporting \eqref{eq:positive-freezing-expansion} and applying
\eqref{eq:freezing-detector-delta} therefore gives
\[
 b_{m,a}(v)=[X^r]\Theta_{m,Q}.
\]
Theorem~\ref{thm:support-specialization} now proves both
nonnegativity after specialization and the asserted equivalence
of nonzero supports. The endpoint may depend on $a$; each
coefficient has been proved separately in a finite truncation.

For successive retained subsets $I'\subseteq I$, substitute the
two triangular expansions. A fixed total charge has finitely many
decompositions, so substitution is legitimate. Uniqueness gives
the direct comparison to $I'$. Its classical coefficients are
sums of products of nonnegative coefficients, hence are nonzero
exactly when at least one intermediate label contributes.
The same support statement quantum mechanically follows from
the specialization equivalence just proved.
\end{proof}

\begin{proposition}\label{prop:freezing-positive-filtration}
Suppose $J=\{j\}$. Identify the classical formal theta modules by
their abstract label symbols $\mathbf e_m$, $m\in M$; thus
$\mathbf e_m$ represents $\theta_m$ in the full module and
$\theta_m^I$ in the retained module. Write
$\mathcal B_r$ for the part of the full-to-retained comparison
with added $j$-charge $r$, and $M_r$ for the part of full theta
multiplication with added $j$-charge $r$. Then
$\mathcal B_0=\operatorname{id}$ and $M_0=\mu_I$, where $\mu_I$
is retained theta multiplication. For nonnegative formal inputs
whose coefficients and products are defined at every finite
charge, one has
\[
 \sum_{k=0}^r\mathcal B_{r-k}M_k(F,G)
     =\sum_{a+b=r}\mu_I(\mathcal B_aF,\mathcal B_bG),
 \qquad
 \mathcal B_r\mu_I(F,G)
     \le\sum_{a+b=r}\mu_I(\mathcal B_aF,\mathcal B_bG).
\]
For each $r\ge0$, the cone
\[
 \mathcal K_r=\{F\ge0:\mathcal B_1F=\cdots=\mathcal B_rF=0\}
\]
is closed under retained multiplication. If $F,G\in\mathcal K_r$,
then $M_k(F,G)=0$ for $1\le k\le r$, and every label $m$ appearing
with positive coefficient in $\mu_I(F,G)$ satisfies
$\mathbf e_m\in\mathcal K_r$.
\end{proposition}
\begin{proof}
The full comparison is a change of the formal theta coordinates
for the same functions. Accordingly
$\mathcal B\mu_{\rm full}=\mu_I(\mathcal B\otimes\mathcal B)$.
Taking added $j$-charge $r$ proves the identity. All its summands
are nonnegative by Theorem~\ref{thm:positive-freezing-comparison}
and classical theta positivity; keeping its $k=0$ summand gives
the inequality. If $F,G\in\mathcal K_r$, the right side at any
$1\le s\le r$ is zero. The summands on the left are individually
zero, giving both $\mathcal B_s\mu_I(F,G)=0$ and $M_s(F,G)=0$.
Finally a positive coefficient of a label cannot disappear in
$\mathcal B_s\mu_I(F,G)$, because all its contributions are
nonnegative. This proves the last assertion.
\end{proof}

\subsection{Single-direction slices}

\begin{lemma}\label{lem:freezing-slice-pole}
Let $j$ be mutable. Suppose a series $F$ is supported in
$m+p\{a\in P:a_j=0\}$ and is a finite $K$-linear combination of
full theta functions. Every monomial $X^u$ in $F$ then has $u_j\ge0$.
Consequently, if a retained theta has a finite full-theta expansion,
its monomials have nonnegative ordinary exponents at every newly
frozen vertex in every seed reachable by retained mutations.
\end{lemma}
\begin{proof}
Partition monomials into classes modulo $\Z pe_j$. Two exponents
$m+pa$ and $m+pb$ of $F$ can belong to the same class only if
$p(a-b)=kpe_j$. Injectivity of $p$ implies $a-b=ke_j$, and
$a_j=b_j=0$ implies $k=0$. Each class therefore contains at most
one nonzero monomial of $F$.

All subsequent substitutions are made separately in the rational
coefficient field of a single class. Proposition~\ref{prop:mutation}
makes each such slice of a full theta a finite Laurent polynomial;
its rational mutation is therefore defined before expanding in the
new positive charge. No other transverse class enters this calculation.

The unimodular monomial part of mutation maps these classes
bijectively to the classes modulo $\Z p'e_j$; the remaining
exchange substitution acts within each class. If $u_j<0$, the
image of a nonzero monomial $cX^u$ is, up to a nonzero scalar and
a monomial, the reciprocal of a polynomial
\[
 \prod_{s=1}^{-u_j}(1+v^{b_s}z),\qquad z=X^{p'e_j},
\]
for integral $b_s$. This polynomial has nonzero constant term and
positive degree. Over $K$, it cannot divide a Laurent monomial,
so its reciprocal is not a Laurent polynomial in $z$.
No other original class contributes to this mutated class, and
no other monomial of $F$ was in the original class. Its infinite
tail cannot cancel. On the other hand, each of the finitely many
mutated theta functions has finite support on that class by
Proposition~\ref{prop:mutation}. This contradiction gives $u_j\ge0$.
Mutations at retained vertices are the same for the full and
retained seeds, including their frozen rows and tropical labels.
They preserve a finite full-theta expression. Repeating the
argument in each such seed proves the consequence.
\end{proof}

\begin{proposition}\label{prop:one-direction-roof}
In the positive chart, write the normalized classical theta series as
\[
 \theta_m=x^m\sum_{c\in\N^{\{1,\ldots,n\}\setminus\{j\}}}
       P_c(t)y_{\ne j}^c,\qquad t=y_j.
\]
Every $P_c$ is a polynomial, and
\begin{equation}\label{eq:one-direction-roof}
 \deg_tP_c\le[-m_j]_+
                  +\sum_{i\ne j}[-b_{ji}]_+c_i
\end{equation}
when $P_c\ne0$. The same bound holds for the quantum charge support.
If the full theta has no monomial of $j$-charge one, then every
monomial on its $j$-charge-zero face has nonnegative ordinary
$x_j$ exponent.
\end{proposition}
\begin{proof}
Slice finiteness follows from Proposition~\ref{prop:mutation} in
both adjacent seeds. Classical mutation of the charge variables is
\[
 t'=t^{-1},\qquad
 y'_i=y_i t^{[b_{ji}]_+}(1+t)^{-b_{ji}}\quad(i\ne j).
\]
The tropical leading label contributes
$t^{[m_j]_+}(1+t)^{-m_j}$ to the normalized series. Thus
\[
 P_c(t)=t^{s(c)}(1+t)^{-u(c)}P'_c(t^{-1}),
 \quad
 s(c)=[m_j]_++\sum_{i\ne j}[b_{ji}]_+c_i,
 \quad u(c)=m_j+\sum_{i\ne j}b_{ji}c_i.
\]
If $q_c$ is the order of the nonzero polynomial $P'_c$ at zero,
comparison at $t=\infty$ gives
$\deg P_c=s(c)-u(c)-q_c$.
Since $q_c\ge0$, this is \eqref{eq:one-direction-roof}.
Support preservation transfers the bound to the quantum series.

Suppose $u(c)<0$ and $P_c(0)>0$. Put
$Q_c(t)=t^{s(c)}P'_c(t^{-1})$. Its Laurent coefficients are
nonnegative. From $P_c=(1+t)^{-u(c)}Q_c$ and nonnegativity,
the absence of negative powers in $P_c$ forces their absence in
$Q_c$. Consequently
\[
 [t]P_c=[t]Q_c+(-u(c))Q_c(0)>0.
\]
This contradicts the absence of charge one. Since $u(c)$ is the
ordinary $x_j$ exponent of this slice, the last assertion follows.
\end{proof}

\subsection{An optimized retained chart}

\begin{theorem}\label{thm:optimized-freezing}
Suppose only vertex $j$ is newly frozen and $b_{ji}\ge0$ for all
$i\ne j$. If $m_j\ge0$ and $Q_j>0$, then
\[
 \Theta_{m,Q}=\Theta^I_{m,Q},\qquad
 I=\{1,\ldots,n\}\setminus\{j\}.
\]
In particular, freezing recognition holds for every label whenever
a sequence of retained mutations reaches a seed with this row
condition. It also holds for every retained theta which is a
localized cluster monomial in a retained seed.
\end{theorem}
\begin{proof}
For every $a\in P$, one has $(pa)_j=\sum_{i\ne j}b_{ji}a_i\ge0$.
Construct the full diagram from the retained diagram and the
$j$th initial wall at a fixed charge cutoff. All walls with
positive $j$-charge lie in the closed halfspace $Q_j\le0$.
This follows by induction on height. The initial such wall has
$Q_j=0$. A correction with positive $j$-charge must arise at a
joint incident to a previous positive-$j$ wall, because the
retained diagram is already consistent. That joint is contained
in $Q_j\le0$. The outgoing correction of charge $a$ is supported
on $\mathfrak j-\R_{\ge0}pa$, whose $j$ coordinate cannot
increase. Subdivision, merging and the highest-degree joint
correction all preserve the halfspace. Taking compatible finite
cutoffs proves the assertion for the completed diagram.

Every segment exponent of a broken line with initial label $m$
is $m+pa$ and has $j$th coordinate at least $m_j\ge0$.
Since its velocity is minus that exponent,
\[
 \gamma_j(t)=Q_j+\int_t^0(m+pa(s))_j\,ds\ge Q_j>0.
\]
It therefore encounters only retained walls. The same calculation
for retained broken lines gives a contribution-preserving
bijection with the full broken lines, proving the equality.

Now suppose a retained theta has a finite full-theta expression.
Lemma~\ref{lem:freezing-slice-pole} makes the leading exponent
at the newly frozen vertex nonnegative. The equality just proved
applies in an optimized retained seed. Both systems have the same
exchange maps at retained vertices, so transport back gives the
same-label identity in the original seed.
Finally, for a localized retained cluster monomial the exponents
at retained mutable vertices are already nonnegative.
Lemma~\ref{lem:freezing-slice-pole} makes those at the newly
frozen vertices nonnegative as well. It is then a full cluster
monomial; its full theta label is the same transported label.
This proves the last assertion, also for more than one newly
frozen vertex.
\end{proof}

\section{Freezing for doubled exchange matrices}
\label{sec:double-freezing}

\subsection{Leading coefficients under mutation}

For a finite mutation word $\mu$, let $\phi_\mu$ be its tropical label
map and let $L_\mu$ be the product of its linear maps on the successive
endpoint half-spaces. Thus Proposition~\ref{prop:mutation} gives
\begin{equation}\label{eq:leading-coefficient-transport}
 \Theta^{\mu}_{\phi_\mu(m),L_\mu Q}=L_\mu\Theta_{m,Q}.
\end{equation}
The right hand side sends $X^u$ to $X^{L_\mu u}$ and leaves its
coefficient unchanged. Define the integral matrix $\mathsf C_\mu$ and
the leading charge $\alpha_\mu(m)$ by
\begin{equation}\label{eq:leading-charge-definition}
 L_\mu^{-1}p_\mu=p\mathsf C_\mu,
 \qquad L_\mu^{-1}\phi_\mu(m)=m+p\alpha_\mu(m).
\end{equation}
These are computed in the original charge lattice.

\begin{lemma}\label{lem:mutation-leading-detector}
The matrix $\mathsf C_\mu$ is integral and invertible, and
$\alpha_\mu(m)\in\N^n$. The coefficient of
$X^{m+p\alpha_\mu(m)}$ in $\Theta_{m,Q}$ is one. If mutation at $k$
is appended to $\mu$, put $m_\mu=\phi_\mu(m)$ and
$\sigma=\boldsymbol1_{(L_\mu Q)_k>0}$. Then
\begin{align}
 \mathsf C_{\mu k}
   &=\mathsf C_\mu J_{k,\sigma}(B_\mu),\label{eq:leading-C-recurrence}\\
 \alpha_{\mu k}(m)
   &=\alpha_\mu(m)+
      ([ (m_\mu)_k]_+-\sigma(m_\mu)_k)\mathsf C_\mu e_k.
      \label{eq:leading-alpha-recurrence}
\end{align}
Here $J_{k,\sigma}$ is the matrix in~\eqref{eq:charge-rec}.
For a finite sum $F=\sum_{r\in E}c_r\Theta_{r,Q}$ with distinct
labels and $0\ne c_r\in K$, every word $\mu$ detects a nonzero
coefficient
\begin{equation}\label{eq:finite-family-leading-detection}
 [X^{r+p\alpha_\mu(r)}]F=c_r
 \quad\text{for at least one }r\in E.
\end{equation}
All assertions also hold for the classical theta functions.
\end{lemma}
\begin{proof}
At one mutation, write $L=ET_{k,Q}$. The identities in
Section~\ref{sec:integral} give, by multiplication of the displayed
matrices,
\[
 L^{-1}p'=pJ_{k,\sigma}(B),\qquad
 L^{-1}ET_k(m)=m+([m_k]_+-\sigma m_k)pe_k.
\]
The matrix $J_{k,\sigma}$ is an involution: its off-diagonal entries
are confined to row $k$, its diagonal entry there is $-1$, and all
other diagonal entries are $1$. Composing the first identity gives
an integral invertible $\mathsf C_\mu$. Pulling the second identity
back through the preceding word gives
\eqref{eq:leading-alpha-recurrence}. These calculations establish
\eqref{eq:leading-charge-definition} and
\eqref{eq:leading-C-recurrence} by induction.

At the transformed endpoint the theta series has its label monomial
with coefficient one by Lemma~\ref{lem:endpoint-continuation}.
Equation~\eqref{eq:leading-coefficient-transport} and invertibility
of $L_\mu$ identify its preimage as one original monomial with the
same coefficient. The original series is supported in $m+pP$;
injectivity of $p$ therefore gives $\alpha_\mu(m)\in P$.

For the last assertion, choose a minimal member of
$\{\phi_\mu(r):r\in E\}$ for the order
$u\preceq v$ if $v-u\in p_\mu P$. This is a partial order because
$p_\mu$ is injective. Tropical mutation is bijective, so the members
remain distinct. The coefficient at that minimal label in
$\sum_r c_r\Theta^\mu_{\phi_\mu(r),L_\mu Q}$ is exactly its scalar:
any other contribution would come from a strictly smaller label.
Applying the common inverse linear map $L_\mu^{-1}$ proves
\eqref{eq:finite-family-leading-detection}. The argument uses only
pointed supports, coefficient one at the label, and the mutation
identity; each has its classical counterpart.
\end{proof}

Mutable relabelings are included by their permutation lattice maps.
If $\Pi_M$ permutes the mutable coordinates and fixes every original
frozen coordinate, and $\Pi_N$ is the same permutation on charges,
then $p'=\Pi_Mp\Pi_N^{-1}$. Its endpoint and label maps are both
$\Pi_M$, so it replaces $\mathsf C$ by $\mathsf C\Pi_N^{-1}$ and
leaves $\alpha$ unchanged. In particular a copy exchange below
permutes columns, while keeping the original frozen rows fixed.

For a positive initial endpoint the matrix $\mathsf C_\mu$ is the
principal $c$-matrix pattern with initial exchange matrix $-B$. To
check this convention, the mutable block $\ell_{k,Q}$ of one
endpoint map satisfies
\[
 \ell_{k,Q}=D^{-1}J_{k,\sigma}(B)^TD,
 \qquad
 (L_\mu Q)_k=d_k^{-1}(\mathsf C_\mu e_k)^TDQ_{\rm mut}.
\]
The first formula follows from $d_i b_{ik}=-d_k b_{ki}$; composition
gives the second. A nonzero sign-coherent column has the sign of the
displayed endpoint coordinate. Its mutation row is
$-e_k^T+[\varepsilon(-B_\mu)_{k,*}]_+$, where
$\varepsilon=2\sigma-1$. This is exactly
$J_{k,\sigma}(B_\mu)$. Induction using sign coherence
\cite[Corollary 5.5]{GHKK} proves the identification. In particular
$\mathsf C_\mu$ and the leading charges are independent of the
positive endpoint. A step is called green here when its selected
endpoint coordinate is positive; its selected leading-charge
column is then nonnegative and nonzero.

\subsection{Paired mutations and the Tits cone}

Let $B^\circ=(b^\circ_{ij})$ be a connected integral
skew-symmetrizable matrix of size $\ell$, with
$D^\circ B^\circ$ skew-symmetric, and put
\begin{equation}\label{eq:sign-double-data}
 A^\circ=|B^\circ|,
 \quad \mathsf A=2I_\ell-A^\circ,
 \quad \widehat B=
 \begin{pmatrix}B^\circ&-B^\circ\\-B^\circ&B^\circ\end{pmatrix},
 \quad \widehat D=\diag(D^\circ,D^\circ).
\end{equation}
Connected means that the undirected graph with edges
$b^\circ_{ij}\ne0$ is connected. Assume
$\rho(A^\circ)\ge2$, where $\rho$ denotes spectral radius.
The mutable vertices of $\widehat B$ are denoted $i_+,i_-$.
For a mutable label $(x,z)\in\Z^\ell\oplus\Z^\ell$ put $s=x+z$.
Every charge shift preserves $s$.

Let $S_i$ be the identity except in row $i$, where its entries are
$-1$ on the diagonal and $a^\circ_{ij}$ off the diagonal. These
are the simple-root reflections of the Cartan matrix $\mathsf A$.
Define the amplitude reflections $V_i$ by
\begin{equation}\label{eq:sign-double-amplitude}
 (V_i s)_i=-s_i,
 \qquad (V_i s)_j=s_j+a^\circ_{ji}s_i\quad(j\ne i),
 \qquad V_i=(D^\circ)^{-1}S_i^TD^\circ.
\end{equation}
The Tits cone in this convention is
\[
 \mathcal T=\bigcup_{V\in\langle V_1,\ldots,V_\ell\rangle}
              V\R_{\ge0}^{\ell}.
\]
A legal firing at $i$ means $s_i<0$ followed by $s\mapsto V_i s$.
A sequence is fair if each vertex occurs infinitely often.

\begin{lemma}\label{lem:sign-double-pair}
Replace a firing at $j$ by the actual mutations $j_+,j_-$, followed
by the exchange of the two mutable names. This operation returns
the mutable matrix to $\widehat B$. Its label transformation sends
$x_j$ to $-z_j$ and $z_j$ to $-x_j$. For $i\ne j$, if
$b^\circ_{ij}>0$, its other label increments are
\begin{equation}\label{eq:pair-label-increments}
 \Delta x_i=a^\circ_{ij}([x_j]_++\min(z_j,0)),\qquad
 \Delta z_i=a^\circ_{ij}(\min(x_j,0)+[z_j]_+).
\end{equation}
If $b^\circ_{ij}<0$, interchange the two right hand sides; if it
is zero, both increments vanish. The pair sum is transformed by
$V_j$.

Every finite legal firing word gives a green actual mutation word.
At a pair boundary, put
$P_t=S_{i_0}\cdots S_{i_{t-1}}$. The two active columns of the
leading-charge matrix obey
\begin{equation}\label{eq:pair-column-sums}
 \mathsf C_{r,i_+}+\mathsf C_{r,i_-}=(P_t)_{\bar r,i},
\end{equation}
where $\bar r$ is the base vertex of the original copy $r$.
For a pair at $j$, the increments of every other pair of columns are
\begin{align}
 \Delta\mathsf C_{r,i_+}
   &=[-b^\circ_{ji}]_+\mathsf C_{r,j_+}
       +[b^\circ_{ji}]_+\mathsf C_{r,j_-},\label{eq:pair-C-increments}\\
 \Delta\mathsf C_{r,i_-}
   &=[b^\circ_{ji}]_+\mathsf C_{r,j_+}
       +[-b^\circ_{ji}]_+\mathsf C_{r,j_-}.
       \nonumber
\end{align}
The active columns become $-\mathsf C_{\bullet,j_-}$ and
$-\mathsf C_{\bullet,j_+}$. All original frozen rows remain in
their original order.
\end{lemma}
\begin{proof}
There is no arrow between $j_+$ and $j_-$. The changes to an entry
outside these rows and columns cancel: the two columns are opposite,
so their terms
$[b_{uj}]_+[b_{jv}]_+-[-b_{uj}]_+[-b_{jv}]_+$
are negatives of one another. The row of the second mutated vertex
is unchanged by the first mutation. After both mutations, the two
rows and columns have changed sign; exchanging their names returns
the original matrix. Substitution in $ET_k(m)$ gives
\eqref{eq:pair-label-increments}; adding its two entries gives
\eqref{eq:sign-double-amplitude}.

Every legal firing prefix is reduced in the Weyl group of
$\mathsf A$ by Eriksson's reduced-word theorem
\cite[Theorem 2.8]{Donnelly}. The cited positive-firing convention
is changed to the present one by replacing $s$ by $-s$; the
transpose Cartan matrix has the same Coxeter group. Taking inverses
reverses the author's product order, so the prefix defining $P_t$
is reduced as well. Consequently its active root $P_te_i$ is
positive and nonzero. Start the endpoint at $(q,q)$ with $q>0$.
The pair operations keep the copies equal, and the active coordinate
before the next pair is
\[
 (d_i^\circ)^{-1}(P_te_i)^TD^\circ q>0.
\]
The first mutation leaves the second active endpoint coordinate
unchanged, because the two vertices are not adjacent. Thus both
steps are green. For any fixed prefix, a sufficiently small
lattice-general perturbation preserves all these strict signs.
The preceding endpoint-independent description of $\mathsf C$
therefore applies.

At a green step the row operator in
\eqref{eq:leading-C-recurrence} is
$-e_k^T+[-\widehat B_{k,*}]_+$. Multiplying the two operators and
then swapping the active columns gives
\eqref{eq:pair-C-increments} and the asserted negative swap. Each
such operator for a complete pair commutes with the simultaneous
exchange of all copies. The initial matrix does too. The sum of
the two columns over each base pair consequently evolves by right
multiplication by $S_j$. Initially these sums are the coordinate
vectors of the base lattice. Induction proves
\eqref{eq:pair-column-sums}.
\end{proof}

\subsection{Growth of roots along a fair word}

\begin{lemma}\label{lem:fair-root-growth}
Let $\mathsf A$ be a connected symmetrizable generalized Cartan
matrix of finite rank. Let $i_0,i_1,\ldots$ be an infinite word
whose every prefix is reduced and in which every simple reflection
occurs infinitely often. Write
$w_t=S_{i_0}\cdots S_{i_{t-1}}$ and $\beta_t=w_te_{i_t}$.
Then every simple-root coordinate of $\beta_t$ tends to $+\infty$.
\end{lemma}
\begin{proof}
Use the invariant symmetric form $(\ ,\ )$ supplied by a positive
symmetrizer. Its simple-root squared lengths are positive, its
off-diagonal entries are nonpositive, and the latter are negative
exactly on edges. The real roots $\beta_t$ are positive and distinct.
Their squared lengths belong to the finite set of simple-root
squared lengths; let $L$ be the largest of these lengths.

Two positive real roots $\beta,\gamma$ in a common finite inversion
set satisfy
\begin{equation}\label{eq:coinversion-lower-bound}
 (\beta,\gamma)>-
   \frac{(\beta,\beta)+(\gamma,\gamma)}2\ge-L.
\end{equation}
Indeed, failure of the strict inequality makes $(\beta,\gamma)<0$.
The real-root string relation
$p-q=2(\beta,\gamma)/(\beta,\beta)$ implies that
$\beta+\gamma$ is a root; see \cite[Section 1]{BilligPianzola}.
Its squared length is nonpositive, so it is imaginary. A Weyl
element sending both roots to negative roots would send this
positive imaginary root to a negative root, contradicting the
Weyl invariance of the positive imaginary roots
\cite[Chapter II, (2.29)--(2.30)]{MacdonaldRam}.
The two roots are distinct and positive, so the exceptional root
string case $\gamma=\pm\beta$ does not arise. Positive
imaginary-root invariance can also be seen one reflection at a
time: a positive imaginary root has another nonzero simple-root
coordinate, a simple reflection changes only its own coordinate,
and sign coherence of roots forces its image to stay positive.

For $\beta=\sum_i c_i e_i$ put $\operatorname{ht}(\beta)=\sum_i c_i$.
The heights $\operatorname{ht}(\beta_t)$ tend to infinity, since
there are only finitely many nonnegative integer vectors of bounded
height. Choose any subsequential limit
\[
 \delta=\lim_k\frac{\beta_{t_k}}{\operatorname{ht}(\beta_{t_k})}.
\]
It is nonnegative and has height one. For each fixed $j$, the roots
$\beta_j,\beta_{t_k}$ lie in the inversion set of a common finite
prefix when $t_k>j$. Division of
\eqref{eq:coinversion-lower-bound} by
$\operatorname{ht}(\beta_{t_k})$ gives
$(\beta_j,\delta)\ge0$. For every fixed Weyl element $w$, only
finitely many positive real roots have negative image under
$w^{-1}$; hence $w^{-1}\delta$ is nonnegative. This finite-inversion
property follows by induction on the length of $w$, since a simple
reflection changes the sign of only its own positive simple root.

Put $\delta_t=w_t^{-1}\delta$. Every $\delta_t$ is nonnegative and
nonzero, and
\[
 \delta_{t+1}=\delta_t-
 \frac{2(\delta,\beta_t)}{(e_{i_t},e_{i_t})}e_{i_t}.
\]
Thus every coordinate is nonincreasing. A zero coordinate stays
zero. If a coordinate at $i$ is zero, wait until the next occurrence
of $i$, which exists by fairness. At that time
\[
 0\le(\delta_t,e_i)
   =\sum_{j\ne i}(\delta_t)_j(e_j,e_i)\le0.
\]
Every neighboring coordinate is consequently zero at that time,
and those zeros persist. Iterating along the finite connected graph
would make all coordinates zero at a finite time if $\delta$ had
any zero coordinate. This contradicts invertibility of $w_t$.
Every possible limit $\delta$ therefore has strictly positive
coordinates.

If one coordinate $(\beta_t)_r$ had a bounded subsequence, its
normalized vectors would have a convergent further subsequence in
the compact height-one simplex. The $r$th coordinate of the limit
would be zero, a contradiction. Every coordinate hence tends to
$+\infty$.
\end{proof}

\subsection{Escape of each original charge}

\begin{theorem}\label{thm:sign-double-tits-freezing}
For the doubled data~\eqref{eq:sign-double-data}, suppose the pair
sum $s=x+z$ of a label lies outside $\mathcal T$. There is a common
sequence of actual mutation words, depending only on $s$, for
which every coordinate of $\alpha_\mu(m)$ tends to infinity for
every label with this pair sum. Every nonempty freezing set then
has the following property: a theta function of the smaller diagram
with pair sum $s$ has no finite full-theta expansion over $K$.
This holds for standard principal coefficients and for every
integral compatible coefficient realization with the same
$\widehat B,\widehat D$. It also holds classically.
\end{theorem}
\begin{proof}
Keep a pointer in the cyclic order $1,\ldots,\ell$. At each step
fire the first negative amplitude encountered from the pointer and
move the pointer to the following vertex. This process cannot
terminate: otherwise a product of the $V_i$ would send $s$ to the
nonnegative orthant, putting $s$ in $\mathcal T$.
It is fair. At least one vertex fires infinitely often. If its
neighbor fired only finitely often, then after the neighbor's last
firing it would receive infinitely many negative integer increments
and no positive increments. It would eventually stay negative.
The cyclic pointer must then choose it after finitely many further
steps, a contradiction. Connectivity propagates infinite firing
to every vertex.

The resulting legal prefixes are reduced and give green paired
mutations by Lemma~\ref{lem:sign-double-pair}. Their active base
roots have every coordinate tending to infinity by
Lemma~\ref{lem:fair-root-growth}. Fix an original copy $r$ and a
label with the prescribed $s$. Its $r$th leading charge is
nondecreasing, since a green step adds
$[-(m_\mu)_k]_+\mathsf C_\mu e_k$.
Suppose it were bounded. Its nonnegative integer increments would
then be zero after some step.

At a sufficiently late pair event $i$, put
$c_i^+=\mathsf C_{r,i_+}$ and $c_i^-=\mathsf C_{r,i_-}$.
These are nonnegative integers and, by
\eqref{eq:pair-column-sums}, their sum is the strictly positive
active root coordinate $(P_t)_{\bar r,i}$. Vanishing of the charge
increment says
\[
 c_i^+[-x_i]_++c_i^-[-z_i]_+=0,
 \qquad x_i+z_i=s_i<0.
\]
Exactly one of $c_i^+,c_i^-$ is positive. Call that copy the selected
copy and its positive value $c_i$. Its mutable label is nonnegative;
the other mutable label is strictly negative.

For a source event $j$ and target $i\ne j$, compare
\eqref{eq:pair-label-increments} with
\eqref{eq:pair-C-increments}. If $b^\circ_{ij}>0$, the positive
contribution goes to the same copy as the selected source; if
$b^\circ_{ij}<0$, it goes to the opposite copy. In either case it
has size $a^\circ_{ji}c_j$, and the corresponding label increment
is $a^\circ_{ij}s_j<0$. Both increments at the other copy are zero.
This follows by substituting either
$(x_j,z_j)=(u,s_j-u)$ or $(s_j-u,u)$, with $u\ge0$.
The two edge weights may differ, but
$b^\circ_{ij}$ and $b^\circ_{ji}$ have opposite signs.

For consecutive events $e<f$ at the same vertex $i$, the negative
swap at $e$ gives, for either copy $\sigma\in\{+,-\}$,
\begin{align*}
 \mathsf C_{r,i_\sigma}(f)+\mathsf C_{r,i_{-\sigma}}(e)
   &=\sum_{e<h<f}\Delta_h\mathsf C_{r,i_\sigma},\\
 m_{i_\sigma}(f)+m_{i_{-\sigma}}(e)
   &=\sum_{e<h<f}\Delta_hm_{i_\sigma}.
\end{align*}
Only neighboring events contribute. If the selected copy switched
between $e$ and $f$, take $\sigma$ to be the selected copy at $f$.
The first left hand side would be positive. Some neighbor would
therefore give a positive contribution to it, and the corresponding
contribution to the second sum would be strictly negative. All
other contributions to that second sum are nonpositive, whereas
its left hand side is a sum of two selected nonnegative labels.
This is impossible. After a common finite initial segment, each
base vertex consequently has a fixed selected copy.

Orient a base edge $i\to j$ when the selected column at $i$
contributes to the selected column at $j$. Opposite signs of the
exchange entries imply that exactly one orientation is chosen on
each edge. For consecutive $i$-events $e<e'$ the two column
identities become
\begin{align}
 c_i(e')&=\sum_{\substack{j\to i\\e<h<e'\text{ at }j}}
                     a^\circ_{ji}c_j(h),\label{eq:selected-incoming-mesh}\\
 c_i(e)&=\sum_{\substack{i\to j\\e<h<e'\text{ at }j}}
                     a^\circ_{ji}c_j(h).
                     \label{eq:selected-outgoing-mesh}
\end{align}
Every displayed value is a positive integer. Each vertex has an
incoming and an outgoing edge, since neither sum can be empty.
Choose a cutoff after every vertex has appeared in the fixed-copy
tail. For an event $e$ after this cutoff, take the first outgoing
neighbor event $f$ between $e$ and the next event at $i$; such an
event exists by~\eqref{eq:selected-outgoing-mesh}. Say it is at
$j$. The previous event at $j$ lies before $e$, by the choice of
$f$, and is still in the tail. Thus $e$ occurs in the incoming
interval for $f$. The two mesh equalities give
\[
 c_i(e)\ \ge\ a^\circ_{ji}c_j(f)
       \ \ge\ a^\circ_{ji}a^\circ_{ij}c_i(e).
\]
Both edge weights are positive integers. They must equal one,
both inequalities must be equalities, and each of the two sums
has exactly its displayed summand. In particular $c_i(e)=c_j(f)$.

Increase the cutoff once more so that every vertex has fired
after the preceding cutoff. For an event $f$ beyond this second
cutoff, choose any incoming edge $i\to j$ to its vertex $j$, and
let $e$ be the last event at $i$ before $f$. The event $f$ lies
between $e$ and the next $i$-event. The uniqueness just proved
forces $c_j(f)=c_i(e)$, with $e<f$ and $e$ beyond the first cutoff.
Repeatedly choose this predecessor while its index is beyond the
second cutoff. The indices decrease through integers and must
reach the fixed finite interval between the cutoffs. All late
$c$-values are therefore bounded by a maximum over that interval.
But $c_i(e)=(P_t)_{\bar r,i}$, which tends to infinity by
Lemma~\ref{lem:fair-root-growth}. This contradiction proves
$\alpha_\mu(m)_r\to\infty$. The argument applies to every original
copy and every label with the common pair sum.

Now use standard principal coefficients and suppose
$\Theta_m^I=\sum_{r\in E}c_r\Theta_r$ is a finite expansion, where
$I$ is retained and its complement is nonempty. Project to the
full charge degree $[m]\in M/pN$. Pointed independence removes
all other degree components, so every remaining label is
$r=m+pa_r$ with $a_r\in\Z^n$. Its pair sum is therefore $s$.
For any deleted vertex $j$, every monomial of the left hand side
has the fixed original principal frozen coordinate $(m_{\rm fr})_j$.
For each prefix, Lemma~\ref{lem:mutation-leading-detector} produces
a nonzero coefficient of the right hand side with that coordinate
equal to $(r_{\rm fr})_j+\alpha_\mu(r)_j$ for some $r\in E$.
The minimum of these finitely many quantities tends to infinity.
This contradicts the fixed coordinate on the left.

The degreewise lift in Theorem~\ref{thm:freezing-principal-reduction}
preserves the pair sum and carries a finite expansion in any
compatible coefficient realization to one with standard principal
coefficients. Thus the nonexistence assertion descends as well.
The proof for classical coefficients uses the classical detector
and the same integral recurrences.
\end{proof}

\section{Affine doubled seeds}\label{sec:affine-freezing}
Retain the doubled seed of the preceding section, with connected
$B^\circ\in\operatorname{Mat}_{\ell\times\ell}(\Z)$,
$A^\circ=|B^\circ|$, and symmetrizer $D^\circ$.
Assume $\rho(A^\circ)=2$. Let $\delta\in\Z_{>0}^{\ell}$ be the
primitive vector satisfying $A^\circ\delta=2\delta$, and put
\[
 w=D^\circ\delta,\qquad
 H(x,z)=w^T(x+z),\qquad x,z\in\R^\ell.
\]
The eigenspace has dimension one by Perron--Frobenius theory; it is
rational because $2I-A^\circ$ is integral, so such $\delta$ exists.
Every charge shift preserves $x+z$ and hence $H$.

\begin{theorem}\label{thm:affine-sign-double-freezing}
For every integral compatible coefficient realization of
\[
 \widehat B=\begin{pmatrix}B^\circ&-B^\circ\\
                          -B^\circ&B^\circ\end{pmatrix},
 \qquad \rho(|B^\circ|)=2,
\]
every theta label whose mutable part satisfies $H>0$ is Laurent finite.
For every retained mutable set $I$, every label $m$, and every finite
set of labels $E$, the identity
\[
 \Theta_m^I=\sum_{r\in E}c_r\Theta_r,
 \qquad c_r\in K,
\]
implies $\Theta_m^I=\Theta_m$.
The same assertions hold for classical theta functions.
\end{theorem}

\subsection{Paired words and their cluster labels}

Fix an order of the $\ell$ pairs. In this subsection a period consists
of mutating both members of each pair in that order, without swapping
their names. The mutable matrix returns to $\widehat B$ at the end of
each period: mutation of a pair changes the sign of its base row and
column, and all pairs together change every sign twice.

\begin{lemma}\label{lem:affine-paired-covers}
There are two fixed two-sheeted Cartan graphs associated with this
period. For $i$ before $j$, the graph for the principal coefficient
matrix joins the same sheets when $b^\circ_{ij}>0$ and opposite sheets
when $b^\circ_{ij}<0$; the graph for the endpoint-leading matrix
$\mathsf C$ has the opposite rule. The row weights are
$a^\circ_{ij}$ and $a^\circ_{ji}$ in the two directions.
Every active column in either pattern is nonnegative and nonzero.
On its connected component every coordinate of the active columns
tends to infinity as the period tends to infinity.
\end{lemma}
\begin{proof}
At a green step the principal coefficient update is right
multiplication by the identity matrix with row $k$ replaced by
$-e_k^T+[\widehat B_{k\bullet}]_+$.
The endpoint-leading update instead uses
$-e_k^T+[-\widehat B_{k\bullet}]_+$.
Between the two mutations of a pair, the row of the second member
is unchanged because the two members have no connecting arrow.
If $i$ precedes $j$, then at the $i$ pair the sign on their base edge
is its original sign, whereas at the $j$ pair it is its negative.
Inspection of the two rows gives exactly the two stated sheet rules.
Their update rows are the simple reflection rows of
$2I-\widetilde A$, where $\widetilde A$ is the indicated adjacency
matrix. This also verifies the claim at intermediate single mutations.

The graph is either connected or has two connected components, each
of which maps onto the connected base graph. The positive vector
$(\delta,\delta)$ restricts to a positive eigenvector of eigenvalue
$2$ on every component. Each component Cartan form is thus positive
semidefinite of corank one after symmetrization. Its Weyl group is
infinite. Indeed, if the group were finite, averaging any positive
definite inner product would give an invariant positive definite
form. Its radical vector $\widetilde\delta$ is fixed by every simple
reflection, while that reflection negates its own simple root.
Consequently $\widetilde\delta$ would be orthogonal to every simple
root, an impossibility.

Every power of a Coxeter word is reduced for such a component
\cite[Theorem 2.8]{KP}. Its successive inversion roots are therefore
positive. This proves greenness by induction on the actual steps:
assuming agreement with the predicted reflection product before a
step, its active column is that positive root. For the principal
pattern this is the sign condition for the stated update. For the
endpoint pattern its pairing with a positive initial endpoint,
with the positive symmetrizer weights, is strictly positive, which
is the sign condition for that update. Both patterns thus agree
with their respective reflection products at every step.
The word restricted to any component is an infinite reduced word in
which each generator occurs once per period.
Lemma~\ref{lem:fair-root-growth} gives the last assertion.
\end{proof}

We next obtain actual cluster $g$-vectors. The matrix
$C^{\rm prin}$ in the proof above is the lower block of the full
principal extended exchange matrix. Its $g$-matrix satisfies
\begin{equation}\label{eq:affine-tropical-duality}
 G=\widehat D^{-1}(C^{\rm prin})^{-T}\widehat D,
 \qquad \widehat D=\operatorname{diag}(D^\circ,D^\circ),
\end{equation}
by tropical duality \cite[Theorem 1.2 and Proposition 1.3]{NZ}.
The positive-root induction above supplies the sign coherence needed
along these words. The distinction between $C^{\rm prin}$ and
$\mathsf C$ is retained throughout.

For one connected principal Cartan component, temporarily write
$A=2I-M_0$, $D_0$, and $\delta_0$ for its Cartan matrix,
symmetrizer, and primitive positive radical vector. If the component
has $q$ vertices, number them in their order of mutation. Define
\[
 U_{ii}=1,\quad U_{ij}=-(M_0)_{ij}\ (i<j),\quad
 U_{ij}=0\ (i>j),\qquad
 V=D_0^{-1}U^TD_0.
\]
Then $A=U+V$. The simple reflections $r_i=I-e_iA_{i\bullet}$ give
\[
 \mathsf R=r_1\cdots r_q=-U^{-1}V,
 \qquad \mathsf R-I=-U^{-1}A.
\]
These formulas follow by eliminating the coordinates in the displayed
order: $U\mathsf R=-V$ is precisely the collection of the reflection
row equations. Set
\[
 z_0=U\delta_0,\qquad
 \lambda_0^T=\delta_0^TD_0U=-z_0^TD_0,
 \qquad w_0=D_0\delta_0.
\]
The equality for $\lambda_0$ follows from
$(U+V)\delta_0=0$. Direct multiplication gives
$\mathsf R\delta_0=\delta_0$,
$\lambda_0^T\mathsf R=\lambda_0^T$, and
$\lambda_0^T\delta_0=w_0^Tz_0=0$.

The form $D_0A$ induces a positive definite rational form on the
lattice modulo $\Z\delta_0$. Its integral isometry group is finite:
the images of any fixed lattice basis have bounded positive definite
norm and hence belong to finite sets. Some power of $\mathsf R$
therefore acts identically on that quotient. Thus, for an integer
$p_0>0$, one has $\mathsf R^{p_0}=I+\delta_0b^T$.
Commutation with $\mathsf R$ makes $b^T$ a left fixed vector, and
$\mathsf R-I=-U^{-1}A$ has corank one. Hence
$b^T=c_0\lambda_0^T$ for a rational $c_0$.
Reducedness of the Coxeter powers makes $c_0\ne0$.
If $i$ is the first vertex of this component, then
$(\lambda_0)_i=(D_0)_{ii}(\delta_0)_i>0$, and
$\mathsf R^{Np_0}e_i$ is a positive active root for every $N$.
Its formula forces $c_0>0$. Consequently
\begin{equation}\label{eq:affine-exact-g-tail}
 \mathsf R^{Np_0}=I+Nc_0\delta_0\lambda_0^T,
 \qquad
 G^{(Np_0)}=I+Nc_0z_0w_0^T,
 \qquad
 G^{(Np_0)}e_i=e_i+Nc_0(w_0)_i z_0.
\end{equation}
Here $G^{(Np_0)}$ is the $g$-matrix on this component after $Np_0$
complete periods. The last two identities use
\eqref{eq:affine-tropical-duality} and
$\lambda_0^T\delta_0=0$. A common multiple of the periods treats
all components together. Thus every component direction $z_0$
occurs in a sequence of actual cluster labels of the form
$e_i+Nc z_0$, $c>0$, for integral $N\ge0$.

\begin{lemma}\label{lem:affine-tail-cone}
The cone generated by these component directions, over all pair
orders, is the linear space
\begin{equation}\label{eq:affine-tail-space}
 L=\{(u,u):w^Tu=0\}
       +\{(B^\circ v,-B^\circ v):v\in\R^\ell\}.
\end{equation}
Every integral label whose mutable part belongs to
$\R_{>0}^{2\ell}+L$ is Laurent finite.
\end{lemma}
\begin{proof}
For a base order $o$, let $U_o$ be its upper triangular matrix and
$z_o=U_o\delta$. Scale each component direction so that its radical
vector is the restriction of $(\delta,\delta)$.
Summing the component directions gives
$(z_o,z_o)$. Reversing the order replaces $z_o$ by $-z_o$.
Interchanging two adjacent positions $i,j$ changes $z_o$ by
\[
 a^\circ_{ij}\delta_j e_i-a^\circ_{ji}\delta_i e_j.
\]
For every edge this is a positive multiple of
$e_i/w_i-e_j/w_j$. Connectivity shows that these differences span
$w^\perp$. The whole symmetric subspace in
\eqref{eq:affine-tail-space} therefore belongs to the lineality of
the cone of component directions.

A split principal cover is described by signs
$\varepsilon_i\in\{1,-1\}$ for which
$\operatorname{diag}(\varepsilon)B^\circ
 \operatorname{diag}(\varepsilon)$ is acyclic; take an order in
which its positive entries are above the diagonal. The two component
directions sum to $(z_o,z_o)$, and direct separation of earlier and
later neighbors gives
\[
 \varepsilon_i(z_o)_i
       =-\tfrac12\bigl(B^\circ(\varepsilon\delta)\bigr)_i.
\]
Indeed, substitute
$\delta_i=\tfrac12\sum_j a^\circ_{ij}\delta_j$ in
$(z_o)_i=\delta_i-\sum_{j>i}a^\circ_{ij}\delta_j$ and use
$\varepsilon_i\varepsilon_j b^\circ_{ij}>0$ for $i<j$.
Subtracting half their symmetric sum from either component gives
both signs of a positive multiple of
$(B^\circ(\varepsilon\delta),-B^\circ(\varepsilon\delta))$.

The admissible sign vectors $\varepsilon$ span $\R^\ell$.
For a tree every orientation is acyclic, so every sign vector is
admissible. If the connected support contains a cycle, consider the
symmetric matrix $(D^\circ)^{1/2}A^\circ(D^\circ)^{-1/2}$.
Its edge weights are $\sqrt{a^\circ_{ij}a^\circ_{ji}}\ge1$.
A unit cycle already has spectral radius $2$; strict monotonicity of
the Perron root under a proper connected enlargement shows that the
whole graph is that cycle and every edge has weight one. Integrality
then makes both directed weights one. Of its switched orientations
only the two directed cycles can fail to be acyclic, with at most two
sign vectors producing each. For $\ell\ge4$ the remaining number is
greater than $2^{\ell-1}$. Such a subset of the sign cube spans:
a proper hyperplane contains at most one point in each pair obtained
by changing a coordinate with nonzero coefficient. For $\ell=3$ the
two cyclic orientations have opposite switching-invariant edge
products, so at most two of the eight sign vectors are excluded.
This proves the spanning assertion in all cases.
It gives the antisymmetric summand of $L$. Conversely a connected
cover direction is symmetric, while each split direction has just
been decomposed into a symmetric direction and a vector from the
displayed antisymmetric summand. Hence the cone is exactly $L$.

Write an integral mutable label as $m=q+\sum_a t_a z_a$, where
$q$ is strictly positive, $t_a\ge0$, and the sum is finite.
The directions $z_a$ are among those just constructed. Formula
\eqref{eq:affine-exact-g-tail} supplies actual cluster labels
$g_a(N)=e_{i_a}+Nc_a z_a$, $c_a>0$. For a sufficiently large
finite $N$,
\[
 m=\left(q-\sum_a\frac{t_a}{Nc_a}e_{i_a}\right)
       +\sum_a\frac{t_a}{Nc_a}g_a(N),
\]
and the vector in parentheses is coordinatewise nonnegative.
All data can be chosen rational: a real solution of the finite
rational linear system with the strict inequalities has a rational
solution. Clearing denominators and applying additivity and
saturation of finite labels, or Corollary~\ref{cor:finite-cone},
proves finiteness. Arbitrary frozen labels are allowed by
Corollary~\ref{cor:frozen-translation}.
\end{proof}

We will enlarge $L$ by actual cluster variables. Suppose a subspace
$L'$ is generated as a cone by finitely many directions with actual
families $e_i+Nc t$, $c>0$. Suppose $H$ vanishes on $L'$, and choose
additional rational coordinates $d_1,\ldots,d_k$ on the quotient by
$L'$ so that $(H,d_1,\ldots,d_k)$ are full quotient coordinates.
Assume there are finitely many actual cluster-variable families
$g_{j,N}$, $N\in\Z$, such that
\begin{equation}\label{eq:affine-translation-criterion}
 H(g_{j,N})=a_j>0,\qquad
 (d_1,\ldots,d_k)(g_{j,N})=b_j+Nv_j,
 \qquad \operatorname{span}\{v_j\}=\R^k.
\end{equation}
Then every label with $H>0$ is Laurent finite. To verify this without
taking a closure of the cluster cone, choose a small strictly
positive rational vector $q$ with $H(q)<H(m)$.
The convex hull of each family $g_{j,N}/a_j$ in its height-one
quotient contains the whole affine line with direction $v_j/a_j$.
After keeping $k$ independent directions, the sum of those lines,
with any fixed positive weights of sum one, is the entire quotient
height-one space. Thus finitely many members of these families and
nonnegative rational coefficients match all quotient coordinates of
$m-q$. Their difference from $m-q$ lies in $L'$. Express that
difference by the finitely many tail directions and use the finite
$N$ substitution from the preceding proof. Its error is a sum of
nonnegative multiples of standard basis vectors tending to zero,
so $q$ absorbs it for a sufficiently large finite $N$.
This gives a finite nonnegative rational combination of actual
cluster labels and initial labels, proving the assertion.

\subsection{Positive height for symmetric affine graphs}

For now $B^\circ$ is skew-symmetric and the common scalar in its
symmetrizer is suppressed. The space $L$ has quotient coordinates
\[
 H(x,z)=\delta^T(x+z),\qquad
 d_\eta(x,z)=\eta^T(x-z),\quad \eta\in\ker((B^\circ)^T).
\]
We construct the additional directions needed in
\eqref{eq:affine-translation-criterion}.

\paragraph{Equal or opposite rows.}
If rows $i,j$ of $B^\circ$ are equal up to a sign $\sigma$, their
columns have the same relation and $\delta_i=\delta_j$.
Swapping $i_+$ with $j_+$ for $\sigma=1$, or with $j_-$ for
$\sigma=-1$, is a seed automorphism when the corresponding principal
frozen names are exchanged as well. Apply this automorphism by
reindexing each mutation word; the resulting word is evaluated on
the original principal seed with its frozen rows fixed. It preserves $H$ and
sends the symmetric direction $(e_i-e_j,e_i-e_j)$ to
$-(e_i-\sigma e_j,-e_i+\sigma e_j)$.
Both signs of the symmetric direction belong to $L$; applying the
permutation to the actual tail families therefore adds both signs
of this antisymmetric direction. If
\[
 T=\operatorname{span}\{e_i-\sigma e_j:
       B^\circ_{i\bullet}=\sigma B^\circ_{j\bullet}\},
\]
the enlarged tail cone contains
\begin{equation}\label{eq:affine-twin-space}
 L'=\{(u,u):\delta^Tu=0\}
       +\{(v,-v):v\in\operatorname{im}B^\circ+T\}.
\end{equation}
Here $T\subseteq\ker B^\circ$ and is orthogonal to
$\operatorname{im}B^\circ$. In particular, if
$T=\ker B^\circ$, then $L'=\ker H$ and the previous finite-cone
argument proves all positive-height labels finite.

We use an elementary mutation observation repeatedly. If a
skew-symmetric mutable matrix has opposite rows at two nonadjacent
vertices $a,b$, mutating both and swapping their names restores the
entire matrix. For each pair of external vertices the two quadratic
mutation contributions cancel, and the two selected rows and columns
first change sign and then exchange places. This verifies the whole
matrix, including its external submatrix.
If $f$ is a kernel grading, with original frozen degrees zero, its
degrees at every step satisfy
\begin{equation}\label{eq:affine-kernel-grading}
 f'_k=-f_k+\sum_j[B_{jk}]_+f_j
      =-f_k+\sum_j[-B_{jk}]_+f_j,
 \qquad f'_j=f_j\ (j\ne k).
\end{equation}
The two sums agree by homogeneity of the exchange relation. This
formula uses the current mutable matrix, while all original frozen
degrees stay zero. It remains valid for every accumulated principal
coefficient matrix. If $F$ is the current row of degrees, then
$FB=0$, and the $g$-matrix mutation replaces its $k$th column by
$-G_{\bullet k}+\sum_j[\varepsilon B_{kj}]_+G_{\bullet j}$,
where $\varepsilon$ is the sign of the current principal $k$th
column. Since $FB=0$, the two sign choices give the same degree update
in~\eqref{eq:affine-kernel-grading}. Starting with $G=I$ and
$F=f^T$ proves $F=f^TG$ for the original grading column $f$.
If the common exchange degree at $a,b$ is $P$,
the two mutations followed by the swap change their degrees to
$P-f_b,P-f_a$. Conjugating this operation by any finite mutation
word thus gives a closed mutable-matrix word with a calculable
linear action on kernel gradings. A closed word acts by the same
linear operator on those gradings at each iteration, regardless of
whether its principal coefficient matrix returns.

\paragraph{Cycles.}
Take the directed unit cycle on $0,\ldots,n-1$, $n\ge3$, with
$b^\circ_{i,i+1}=1$ cyclically. Set $a=n-2$, $b=n-1$.
Mutate successively the plus vertices $0,\ldots,n-3$, then $a,b$,
then $n-3,\ldots,0$, and finally swap $a,b$. Denote this word by
$R_+$. Its minus-sheet analogue is $R_-$.
We verify that both return the mutable matrix.
Rows are written using the standard row vectors $e_j^T$, with minus
vertices indexed by $n+j$. Before mutation at $0$ its row is
$e_1^T-e_b^T-e_{n+1}^T+e_{n+b}^T$. Before mutation at $1$, when
that mutation occurs in the prefix, its row is
\[
 e_0^T+e_2^T-e_b^T+e_n^T-e_{n+1}^T-e_{n+2}^T.
\]
Before each subsequent prefix mutation at $2\le j\le n-3$, the row is
\[
 e_{j-1}^T+e_{j+1}^T-e_b^T-e_{n+j}^T-e_{n+j+1}^T.
\]
These identities follow successively from matrix mutation: the
negative term at the next vertex cancels the preceding positive
external term, and the edge to the preceding vertex reverses.
At the end of the prefix, for $n\ge4$, the last two rows are
\[
 e_{n-3}^T-e_{n+a}^T-e_{n+b}^T,\qquad
 -e_{n-3}^T+e_{n+a}^T+e_{n+b}^T.
\]
For $n=3$ they are
$e_0^T+e_n^T-e_{n+a}^T-e_{n+b}^T$ and its negative.
They are nonadjacent and opposite. The observation above, followed
by the inverse prefix, proves the matrix return.

A grading constant with values $A,B$ on the two sheets evolves
under the prefix, for $n\ge4$, to plus degrees
$(B,2B,\ldots,2B,A,A)$ and unchanged minus degrees $B$.
The first two changes follow from the first two displayed rows;
each following change is $2B+A-A=2B$.
For $n=3$ the plus degrees are $(B,A,A)$.
The last two exchange degrees are $2B$, so after their mutation and
swap both last degrees are $\widetilde A=2B-A$.
During the reverse prefix, every step at $j\ge1$ has exchange degree
$2B+\widetilde A$ and current degree $2B$; its new degree is
$\widetilde A$. At $0$ the exchange degree is $B+\widetilde A$
and the current degree is $B$. This also covers $n=3$, when the
reverse prefix has only that step. Thus every plus degree becomes
$\widetilde A$. Hence
\[
 R_+:(A,B)\longmapsto(2B-A,B),\qquad
 R_-:(A,B)\longmapsto(A,2A-B).
\]
For $H=(\mathbf1,\mathbf1)$ and
$d_0=(\mathbf1,-\mathbf1)$, the time-ordered product $R_+R_-$
fixes $H$ and sends $d_0$ to $d_0-4H$.
Its positive and negative iterates provide an actual variable
family of fixed positive height and unbounded $d_0$ in both directions.

If $n$ is odd, the equations
$\eta_{i+1}=\eta_{i-1}$ show that $\ker B^\circ$ is generated by
$\mathbf1$, so this is the whole missing quotient direction.
If $n$ is even, a second generator is
$\varepsilon_i=(-1)^i$. Put $d_1=(\varepsilon,-\varepsilon)$.
Both cycle reflections fix $d_1$: the last two selected degrees
are $1,-1$, their common exchange degree is zero, and after
mutation and swap they are again $1,-1$; inverse transport restores
the preceding degrees. Swapping the two sheets at all odd base
vertices changes $B^\circ$ to $-B^\circ$ and interchanges $d_0,d_1$.
The same cycle word for $-B^\circ$ has the same grading recurrence
because the two sums in \eqref{eq:affine-kernel-grading} agree.
Conjugating by this swap provides a translation in $d_1$ fixing
$d_0,H$. The two directions are independent, so
\eqref{eq:affine-translation-criterion} applies.

For an arbitrary orientation of the cycle, diagonal sign changes
of $B^\circ$ correspond to swapping individual sheet pairs.
For odd $n$ they transform it to the displayed cycle or its negative.
For even $n$, write $t_i=b^\circ_{i,i+1}\in\{1,-1\}$.
The kernel equations are
$t_i\eta_{i+1}=t_{i-1}\eta_{i-1}$.
If $\prod_i t_i=-1$ they force every coordinate to vanish, and
$L=\ker H$ already. If that product is $1$, the orientation is
sign-equivalent to the displayed cycle. This covers every cycle
orientation.

\paragraph{The trees with two branching vertices.}
The affine $D_l$ tree has two end pairs of leaves joined by a chain
of $l-3$ vertices, for $l\ge5$. All tree orientations are equivalent
under diagonal sign changes. Each leaf pair gives a signed
equal-row vector, so $T$ contains their two independent differences.
The kernel equations at the leaves force the two chain endpoints
to have zero coordinate. Along the chain the remaining equations
determine every second coordinate. If $l$ is odd, the chain length
is even, so every chain coordinate vanishes and the two leaf
relations give the whole kernel. Thus \eqref{eq:affine-twin-space}
is $\ker H$. The $D_4$ star has four leaves; its three leaf
differences similarly give its whole kernel.

For $l=2m+2$, $m\ge2$, label the leaves $0,1,2m+1,2m+2$ and the
chain $2,\ldots,2m$, oriented
$0,1\to2\to\cdots\to2m\to2m+1,2m+2$.
The height vector $\delta$ equals $1$ on leaves and $2$ on the chain.
Write $z_j=2j$ ($1\le j\le m$) and
$q_j=2j+1$ ($1\le j<m$). Besides the two leaf differences the
kernel is generated by the vector $\eta$ which equals $\delta$
on the leaves and the $q_j$, and is zero on the $z_j$.
This follows from the same two-step recurrence on the chain and
the two endpoint equations. Set $d=(\eta,-\eta)$.

Here is a closed word translating this last quotient direction.
Let $U$ first mutate the minus copies of the support of $\eta$,
which are pairwise nonadjacent, and then mutate
$p_j=z_j^+$ in order. Put $c_j=z_j^-$ and introduce disjoint
external row vectors
\[
 v_0=e_{0^+}^T+e_{0^-}^T+e_{1^+}^T+e_{1^-}^T,\quad
 v_j=e_{q_j^+}^T+e_{q_j^-}^T\ (1\le j<m),
\]
\[
 v_m=e_{(2m+1)^+}^T+e_{(2m+1)^-}^T
       +e_{(2m+2)^+}^T+e_{(2m+2)^-}^T.
\]
After the first part of $U$, the mutation at $q_j^-$ creates the
reverse edge between $p_j,p_{j+1}$ and the forward edge between
$c_j,c_{j+1}$. At an interior $p_j,c_j$ the two neighboring
contributions cancel; at the two ends the two leaf contributions
and the single chain contribution leave coefficients $1,-1$.
Reversing the edges incident with the mutated vertices and adding
these independent two-path contributions gives
\begin{align*}
 \operatorname{row}(p_j)&=-v_{j-1}+v_j+e_{p_{j-1}}^T-e_{p_{j+1}}^T
                      +\epsilon_j e_{c_j}^T,\\
 \operatorname{row}(c_j)&=v_{j-1}-v_j+e_{c_{j+1}}^T-e_{c_{j-1}}^T
                      -\epsilon_j e_{p_j}^T,
\end{align*}
where nonexistent endpoint terms are omitted,
$\epsilon_1=1$, $\epsilon_m=-1$, and the other $\epsilon_j$ are zero.
In the second part, the successive rows about to be mutated are
\[
 -v_0+v_1-e_{p_2}^T+e_{c_1}^T,\quad
 -e_{p_{j-1}}^T+v_j-e_{p_{j+1}}^T+e_{c_1}^T\ (1<j<m),
\]
\[
 -e_{p_{m-1}}^T+v_m+e_{c_1}^T-e_{c_m}^T.
\]
At each step the previous $v_{j-1}$ cancels and the
$e_{c_1}^T$ term passes to the next row. The row of $c_1$, initially
$v_0-v_1+e_{c_2}^T-e_{p_1}^T$, becomes
$-v_1+e_{c_2}^T+e_{p_j}^T-e_{p_{j+1}}^T$ after the $j$th step
for $j<m$, and becomes
$-v_1+e_{c_2}^T-e_{c_m}^T+e_{p_m}^T$ at the last step.
The rows of $c_j$ for $1<j<m$ have no $p$ entries and stay fixed.
The last row becomes
$v_{m-1}-e_{c_{m-1}}^T+e_{c_1}^T-e_{p_m}^T$.
These identities give
\begin{equation}\label{eq:affine-grouped-cycle}
 \operatorname{row}(c_j)=e_{c_{j+1}}^T-e_{c_{j-1}}^T+u_{j-1}-u_j,
 \quad u_j=v_j\ (1\le j<m),\quad u_m=e_{p_m}^T,
\end{equation}
with cyclic indices, in particular $u_0=u_m$.
For $m=2$ the two internal terms cancel.

More generally, for any rows of the form
\eqref{eq:affine-grouped-cycle}, with disjoint nonnegative external
$u_j$, mutate $c_1,\ldots,c_{m-2}$. The first row is
$e_{c_2}^T-e_{c_m}^T+u_m-u_1$ and each subsequent row is
$e_{c_{j-1}}^T+e_{c_{j+1}}^T-e_{c_m}^T-u_j$.
The final two rows are $e_{c_{m-2}}^T-u_{m-1}$ and its negative.
The same mutation-and-swap construction followed by the inverse
prefix therefore restores the entire matrix. If the initial
degrees at all $c_j$ are $A$ and every $u_j$ has total degree $B$,
the prefix makes each selected degree $B$, and the last two become
$B-A$. In each inverse step the exchange degree is $B+(B-A)$
and the current degree is $B$, so every $c_j$ acquires degree $B-A$.
For $m=2$ this is the opposite-row observation directly.

Apply this construction after $U$. After its first part, all
vertices in the support of $\eta$ have $H=d=\delta_i$ on both
sheets; the $z_j$ copies have $H=2,d=0$.
Thus every $v_j$ has degree $4$ for both gradings. The successive
rows above then give degree $H=d=4$ at each mutated $p_j$.
At the end of $U$, all $c_j$ have $(H,d)=(2,0)$, every other
vertex has $H=d$, and every $u_j$ has both degrees $4$.
The grouped-cycle reflection therefore fixes $H$ and replaces
$d$ by $2H-d$ on the entire current seed. Conjugating by $U$ and
its inverse gives the same reflection on the original seed.
The full sheet swap fixes $H$ and negates $d$, so their product
gives $d\mapsto d+2H$. Its two-sided iterates supply the missing
one-dimensional quotient direction. Together with the leaf
differences this proves positive-height finiteness for every $D_l$.

\paragraph{The three exceptional trees.}
Number the central vertex by $0$ and number each arm consecutively,
with all edges oriented away from $0$. The arm lengths and positive
radical vectors are
\[
 \begin{array}{c|c|c}
 &\text{arm lengths}&\delta\\\hline
 E_6&(2,2,2)&(3,2,1,2,1,2,1)\\
 E_7&(1,3,3)&(4,2,3,2,1,3,2,1)\\
 E_8&(1,2,5)&(6,3,4,2,5,4,3,2,1).
 \end{array}
\]
Bases of their skew kernels are respectively
\[
 \eta_6=(1,0,1,0,1,0,1),
\]
\[
 \eta_{71}=(0,-1,1,0,1,0,0,0),\qquad
 \eta_{72}=(0,-1,0,0,0,1,0,1),
\]
\[
 \eta_8=(0,-1,0,0,1,0,1,0,1).
\]
Substitution verifies the kernel equations; elimination on these
finite matrices gives dimensions $1,2,1$, respectively. Put
$d_6=(\eta_6,-\eta_6)$ and $d_8=(\eta_8,-\eta_8)$.
For $E_7$ write
$d_1=(\eta_{71},-\eta_{71})$ and
$d_2=(\eta_{72},-\eta_{72})$.
The complete integer certificates in
Appendix~\ref{app:affine-exceptional-certificate} give the following
closed words. Each is a prefix $U$, mutations at the indicated
opposite pair, its swap, and the reverse prefix.
\[
 \begin{array}{c|r|c|l}
 &|U|&(a,b)&\text{action on the kernel gradings}\\\hline
 E_6&53&(2,3)&H\mapsto H,\quad d_6\mapsto-2H-d_6\\
 E_{7,1}&39&(6,7)&H\mapsto H,\quad(d_1,d_2)\mapsto(-H-d_2,-H-d_1)\\
 E_{7,2}&202&(5,6)&H\mapsto H,\quad(d_1,d_2)\mapsto(-H+d_2,H+d_1)\\
 E_8&75&(9,10)&H\mapsto H,\quad d_8\mapsto2H-d_8.
 \end{array}
\]
All indices begin with zero. The appendix includes every entry of
each prefix and verifies every matrix mutation, the full principal
coefficient matrix, tropical duality, and
\eqref{eq:affine-kernel-grading} over the integers.
In particular these are finite exact certificates for the displayed
four matrix identities.

Compose each reflection with the full sheet swap, which negates all
the $d_j$ and fixes $H$. For $E_6,E_8$ this gives translations by
$-2H,+2H$, respectively. For the first and second $E_7$ reflections,
square the resulting word; the translations of $(d_1,d_2)$ are
$(-2H,-2H)$ and $(-2H,2H)$. These directions span the respective
kernel quotients. The mutable matrix returns after each word.
Formula~\eqref{eq:affine-kernel-grading} therefore gives the stated
translation multiplied by every integer $N$, using the inverse word
when $N<0$. Each fixed original vertex provides actual cluster
variables with fixed height $\delta_i>0$.
Criterion~\eqref{eq:affine-translation-criterion} now proves
positive-height finiteness for all three trees.

\subsection{Descent to arbitrary affine symmetrizers}

The preceding cases exhaust connected symmetric integral adjacency
matrices of spectral radius $2$. Here is the classification needed
for this assertion. An edge of weight at least two contains a
two-vertex submatrix of spectral radius at least two; strict Perron
monotonicity forces exactly two vertices and weight two.
Otherwise the graph is simple. If it contains a cycle, that cycle
already has spectral radius two, so the graph is the cycle itself.
A tree of degree at least five contains a star of spectral radius
at least $\sqrt5>2$. A vertex of degree four forces exactly the
four-leaf star, since that star has spectral radius two.
If there are two vertices of degree three, choose their connecting
path and one edge in each of the other two directions at both ends.
This is a $D$ tree with spectral radius two: the vector equal to two
on the path and one at its four leaves is an eigenvector.
It must be the whole graph. A tree with maximum degree two is a
path, whose spectral radius is
$2\cos(\pi/(n+1))<2$. Finally, with one degree-three vertex, let
the three arm lengths be $a\le b\le c$. The positive eigenvector
is linear along each arm and vanishes one step beyond its leaf.
The equation at the center is therefore
\[
 \frac1{a+1}+\frac1{b+1}+\frac1{c+1}=1.
\]
It forces $a+1\le3$. If $a+1=3$, equality forces $b+1=c+1=3$;
if $a+1=2$, then $b+1=3$ or $4$, giving $c+1=6$ or $4$.
These are precisely the three exceptional arm lists above.
The two-vertex weight-two case has invertible $B^\circ$, so it
was already covered by Lemma~\ref{lem:affine-tail-cone}.

For the original skew-symmetrizable $B^\circ$, apply the finite
symmetric covering \eqref{eq:symmetric-cover-matrix} to its base
matrix. Its fiber sizes are $m_i=L_0/d_i^\circ$, where
$L_0=\operatorname{lcm}_i d_i^\circ$.
For a fixed covering row above $i$, the sum of absolute entries
towards the fiber above $j$ is $a^\circ_{ji}$.
Since $(A^\circ)^Tw=2w$, the vector with value $w_i$ on that fiber
is a positive eigenvector of the covering adjacency with eigenvalue
two. Every connected component therefore has spectral radius two
and is one of the graphs just treated.
Every component meets every original fiber, by connectivity and
the positive row sum on each original edge. The cyclic covering
group is transitive on each fiber and consequently on components.
If there are $c$ components, each contains $m_i/c$ vertices above $i$.

The doubled covering is a disjoint union of the doubled component
seeds. For a mutable label $(x,z)$ with $H(x,z)>0$, choose a positive
integer $k$ making its invariant lift integral; its entries over
$i$ are $kx_i/m_i$ and $kz_i/m_i$ on the two sheets.
On each component its height is
\[
 \sum_i\frac{m_i}{c}w_i
        \left(\frac{kx_i}{m_i}+\frac{kz_i}{m_i}\right)
       =\frac{k}{c}H(x,z)>0.
\]
Choose the same integral lift for any frozen label after increasing
$k$ if necessary. The theta function of the lifted label is a finite
product of Laurent-finite component theta functions.
Lemma~\ref{lem:positive-cover-descent} makes the classical theta
of $km$ in the original principal seed Laurent finite. Saturation
of finite labels gives finiteness for $m$, and
Theorem~\ref{thm:support-specialization} gives its quantum finiteness.
Corollary~\ref{cor:coefficient-labels} transfers this assertion to
every compatible coefficient realization with the same $B,D$.

\subsection{Freezing in all heights}

We finish the proof of
Theorem~\ref{thm:affine-sign-double-freezing}.
First use standard principal coefficients. Discard zero coefficients
and combine repeated labels in the given expansion. Projection to the
full charge degree $[m]$ and pointed independence remove every other
degree component. Thus each remaining label has the form $m+pa$,
$a\in\Z^{2\ell}$, and has the same pair sum and height as $m$.
If $H(m)>0$, the first assertion makes every participating theta Laurent
finite. Theorem~\ref{thm:finite-extension} then gives the required
identity.

For nonpositive height, the numbers-game reflections preserve
$w^Ts$. A vector of nonnegative coordinates has positive $w$-sum
unless it is zero. Therefore $H<0$, or $H=0$ with $s\ne0$, puts
$s$ outside the Tits cone. Theorem~\ref{thm:sign-double-tits-freezing}
applies to these labels.
It remains to treat $s=0$. A paired mutation then leaves every
other mutable pair unchanged and negates the selected pair.
Thus at the start of period $N$ a nonzero label is
$((-1)^Nx,-(-1)^Nx)$. Choose $i$ with $x_i\ne0$.
Exactly one active member of this pair is negative, with negative
part $|x_i|$, and the selected member alternates each period.
By Lemma~\ref{lem:affine-paired-covers}, its endpoint-leading root
is eventually positive at every coordinate of its component.
If the cover is connected, every original charge receives these
increments; if it splits, the two copies lie in different components
and the alternation supplies infinitely many increments to each.
The nonnegative charge increment formula from
Lemma~\ref{lem:mutation-leading-detector} therefore makes every
original charge coordinate diverge. The period is independent of
$x$, so it works simultaneously for every finite set of nonzero
labels with $s=0$.

For a proper retained set $I$, the smaller theta has bounded degree
in every deleted principal frozen coordinate. Remove from its
finite full-theta expression any pure frozen terms. If a nonzero
mutable label remained, the finite-family conclusion of
Lemma~\ref{lem:mutation-leading-detector} would give nonzero
coefficients with each such degree unbounded, a contradiction.
Thus all remaining full labels are pure frozen. Comparing the unit
leading term forces $m$ itself to be pure frozen, in which case
both theta functions are $X^m$. If $I$ is the full mutable set the
identity is tautological. Finally
Theorem~\ref{thm:freezing-principal-reduction} transfers the
freezing assertion to every compatible coefficient realization.
This proves the theorem.

\section{Freezing in rank-two cusp configurations}
\label{sec:cusp-freezing}
Let $B$ have rank two and no zero column, and put
$L=\operatorname{im}(B_\R)\cap\Z^n$. Choose an orientation of $L$.
Its unimodular determinant will be denoted by $\det$.
Suppose that the distinct positive rays of the columns of $B$ form a
smooth complete fan in $L_\R$. In their cyclic order write
\begin{equation}\label{eq:cusp-data}
 Be_i=s_iw_j\quad(i\in I_j),\qquad
 \det(w_{j-1},w_j)=1,\qquad
 w_{j-1}+w_{j+1}=-\bar d_jw_j.
\end{equation}
Here $j\in\Z/s\Z$, $s\ge3$, the $w_j\in L$ are primitive,
the sets $I_j$ are nonempty and partition the mutable indices,
$s_i\in\Z_{>0}$, and $\bar d_j\in\Z$.
The alternating form on $L_\Q$ defined by
\[
 \varpi(Ba,u)=a^TDu
\]
is well defined: if $Bk=0$ and $u=Bb$, then
$k^TDu=k^TDBb=-(Bk)^TDb=0$.
It is alternating because $DB$ is skew-symmetric.
If $\varpi(Ba,Bb)=0$ for every $b$, then $a^TDB=0$ and hence
$Ba=0$, which proves nondegeneracy.
Orient $L$ so that $\varpi=\kappa\det$, $\kappa>0$.
The restriction of the $i$th coordinate to $L$ is then
\begin{equation}\label{eq:cusp-native-normal}
 u_i=\gamma_i\det(w_j,u),\qquad
 \gamma_i\in\Z_{>0},\qquad d_i\gamma_i=\kappa s_i
 \quad(i\in I_j).
\end{equation}
The integrality follows because $w_j$ is primitive and the coordinate
functional vanishes on $w_j$; positivity follows from the last equality.
A label $m$ has \emph{zero weight} if
$m_{\rm mut}\in L$. Equivalently,
$a^TDm_{\rm mut}=0$ for every $a\in\ker(B_\R)$:
the image of $B$ is contained in this orthogonal complement by
skew-symmetry, and both spaces have dimension two.
Set
\begin{equation}\label{eq:cusp-boundary-condition}
 R_j=\sum_{i\in I_j}s_i\gamma_i,
 \qquad b_j=R_j-\bar d_j,
 \qquad b_j\ge2\text{ for all }j,
 \qquad b_j>2\text{ for some }j.
\end{equation}
The use of the lattice $L$ supplies coordinates for a plane; the charge
map remains the original $p:N\hookrightarrow M$.

\begin{theorem}\label{thm:cusp-freezing}
Assume \eqref{eq:cusp-data}--\eqref{eq:cusp-boundary-condition}.
Let $I$ be a proper retained mutable subset and let $m\in M$ have
$m_{\rm mut}\in L$.
If $\Theta_m^I$ is a finite $K$-linear combination of full theta
functions, then $m_{\rm mut}=0$ and
\[
 \Theta_m^I=\Theta_m=X^m.
\]
The same assertion holds classically. These conclusions hold for every
integral compatible coefficient realization with the specified $B,D$.
\end{theorem}

We prove a stronger separation statement in standard principal
coefficients. Write a full label as $(u,f)\in\Z^n\oplus\Z^n$.
For a finite family of such labels in one full charge degree, the
differences satisfy $u-u'=B(f-f')$.

\begin{proposition}\label{prop:cusp-finite-family-separation}
Let $\mathcal E\subset L\times\Z^n$ be finite, let the labels in $\mathcal E$ be distinct
and have one full charge degree, and suppose that at least one has
nonzero mutable part. There are a label $(u_*,f_*)\in\mathcal E$ with
$u_*\ne0$ and charges $a(N)\in\N^n$, with every coordinate tending
to infinity, such that for every sufficiently large $N$,
\[
 [x^{(u_*,f_*)+pa(N)}]\theta_{(u,f)}
       =\begin{cases}1,&(u,f)=(u_*,f_*),\\0,&(u,f)\in\mathcal E\setminus\{(u_*,f_*)\}.
        \end{cases}
\]
The coefficients are evaluated in the original positive chamber.
\end{proposition}

\subsection{Two polygons and a family of finite broken lines}
Choose a strictly convex rational polygon whose oriented edge
directions are $w_1,\ldots,w_s$, all with positive lengths
$\varepsilon_j$. Here is an elementary construction. For each $j$,
completeness expresses $-w_j$ as a nonnegative rational combination
of two adjacent rays. Adding the resulting $s$ relations gives
$\sum_j\varepsilon_jw_j=0$ with every $\varepsilon_j>0$ rational.
Take these vectors as the successive edges. For any fixed edge,
the determinants of its direction with subsequent edge directions
are first nonnegative and then nonpositive. Their weighted sum
is zero. Thus every successive vertex lies in the same closed
left half-plane of that edge. Adjacent determinants are positive,
so each vertex is a strict corner. The resulting closed polygon
is convex and has exactly the prescribed edges.
Place the origin in its interior and write
\[
 \Pi=\{x\in L_\R:\det(w_j,x)+q_j\ge0\ (1\le j\le s)\},
 \qquad q_j>0.
\]
If $p_j$ is the vertex on sides $j,j+1$, then
\begin{equation}\label{eq:cusp-physical-edges}
 p_j-p_{j-1}=\varepsilon_jw_j,
 \qquad
 \varepsilon_j=q_{j-1}+q_{j+1}+\bar d_jq_j>0.
\end{equation}
Take the original mutable endpoint coordinates
$Q_i=\gamma_iq_j$ for $i\in I_j$. In the affine plane $Q+L_\R$,
with $Q$ as its origin, the initial walls of group $I_j$ lie on
$\det(w_j,x)=-q_j$. They retain their separate principal charge
variables. Put $\omega_i=s_iq_j$ for $i\in I_j$.
Every wall of charge $a$ in this plane satisfies
\begin{equation}\label{eq:cusp-root-equation}
 \det(x,Ba)=\omega a.
\end{equation}
Indeed its original equation is
$\sum_i d_i a_i(Q_i+x_i)=0$, and
\eqref{eq:cusp-native-normal} changes this to
$\kappa(\omega a+\det(Ba,x))=0$.
In particular a positive charge with $Ba=0$ has no wall in this slice.

Let $C$ be the cyclic $s\times s$ matrix
$(Cz)_j=b_jz_j-z_{j-1}-z_{j+1}$ and define
\[
 \rho=C^{-1}\varepsilon.
\]
The two neighboring terms occur once each, also when $s=3$.
For $z\ne0$,
\[
 z^TCz=\sum_j(z_j-z_{j+1})^2+\sum_j(b_j-2)z_j^2>0.
\]
Moreover $C^{-1}$ has positive entries. To verify this, suppose
$Cy\ge0$ and $y$ has a negative minimum at $j$. Then
$(Cy)_j\le(b_j-2)y_j\le0$. Equality forces both neighboring
coordinates to have the same minimum and $b_j=2$.
Propagation around the connected cycle reaches an index with
$b_j>2$, a contradiction. Thus $y\ge0$. If a coordinate is zero,
the same row argument propagates zero to all coordinates, unless
$Cy=0$; applying this to each nonzero nonnegative coordinate vector
proves strict positivity of the inverse. Hence every $\rho_j>0$.

The support numbers $q_j+\rho_j$ define a larger polygon. Its edge
lengths are $R_j\rho_j$, since $C\rho=\varepsilon$ and
\eqref{eq:cusp-physical-edges}. Let $c_j$ be its vertex on sides
$j-1,j$. Then
\begin{equation}\label{eq:cusp-auxiliary-edges}
 c_{j+1}-c_j=R_j\rho_jw_j,
 \qquad
 c_{j+1}-p_j=\rho_{j+1}w_j-\rho_jw_{j+1}.
\end{equation}
These identities follow by pairing with the two adjacent primitive
normals, whose determinant is one.

At an initial packet with $\det(w_j,u)<0$, the largest permitted
count of color $i\in I_j$ is
$-u_i=-\gamma_i\det(w_j,u)$. Choosing each largest term changes the
mutable exponent by the linear shear
\[
 A_ju=u-R_j\det(w_j,u)w_j.
\]
The corresponding affine shear
\[
 \mathcal A_j(x)=x-R_j\bigl(\det(w_j,x)+q_j\bigr)w_j
\]
fixes the initial line pointwise and takes $c_j$ to $c_{j+1}$.
Both shears have determinant one. Put
\[
 T=A_s\cdots A_1,\qquad c=c_1.
\]
The affine composition is $x\mapsto c+T(x-c)$.

There are unique cyclic solutions
\begin{equation}\label{eq:cusp-riccati}
 \eta_j=b_j-\eta_{j-1}^{-1}>1,
 \qquad
 0<\zeta_j=b_j-\zeta_{j-1}^{-1}<1.
\end{equation}
For the first, compose $x\mapsto b_j-1/x$ on
$[1,\max b_j]$; the composition preserves this interval and sends
its left endpoint strictly above one. A fixed point yields the
cyclic solution. The difference of two solutions satisfies
$e_j=e_{j-1}/(\eta_{j-1}\widetilde\eta_{j-1})$, so a nonzero cyclic
difference is impossible. For the second, compose the inverse maps
$x\mapsto1/(b_j-x)$ on $[0,1]$. The composite has an interior fixed
point. Each inverse map has derivative at most one on $[0,1]$,
and a factor with $b_j>2$ has derivative at most
$(b_j-1)^{-2}<1$ there. The composite is therefore a strict
contraction of $[0,1]$, which proves uniqueness.
Set
\[
 v_j=w_{j-1}-\eta_{j-1}^{-1}w_j,
 \qquad \widetilde v_j=w_{j-1}-\zeta_{j-1}^{-1}w_j.
\]
Using the fan relation gives
$A_jv_j=\eta_jv_{j+1}$ and
$A_j\widetilde v_j=\zeta_j\widetilde v_{j+1}$.
Thus
\begin{equation}\label{eq:cusp-eigencone}
\begin{gathered}
 e_L=v_1,\quad e_R=-\widetilde v_1,\quad
 Te_L=\lambda e_L,\quad Te_R=\lambda^{-1}e_R,\\
 \lambda=\prod_j\eta_j>1,\qquad
 \det(e_L,e_R)=\zeta_s^{-1}-\eta_s^{-1}>0.
\end{gathered}
\end{equation}
Here $\prod_j\zeta_j=\lambda^{-1}$ follows from $\det T=1$.

Develop the successive initial lines by
$F_0=\operatorname{id}$,
$F_j=F_{j-1}\circ\mathcal A_j^{-1}$, and put
$w'_j=DF_{j-1}(w_j)$, with $w'_0=w_s$. Direct substitution gives
\begin{equation}\label{eq:cusp-developed-chain}
 w'_{j-1}+w'_{j+1}=b_jw'_j,
 \quad\det(w'_j,w'_{j+1})=1,
 \quad w'_{j+s}=T^{-1}w'_j.
\end{equation}
Every $w'_j$ lies strictly inside the cone spanned by $e_L,e_R$.
For a direct verification, the coefficients of $w'_0=w_s$ in this
basis are
$\eta_s/(\eta_s-\zeta_s)$ and
$\zeta_s/(\eta_s-\zeta_s)$; those of $w'_1=w_1$ are both
$\eta_s\zeta_s/(\eta_s-\zeta_s)$.
The ratios of successive first coefficients are $\zeta_{j-1}$,
and those of the second coefficients are $\eta_{j-1}$, by the
recurrence. They are positive in both directions. The quotient of
the second coefficient by the first strictly increases with $j$,
so the developed directions are strictly ordered inside this cone.

In coordinates centered at $c$, the developed $j$th line is
$\det(w'_j,z)=\rho_j$. Its intersection with the next line is
\[
 o_j=-\rho_{j+1}w'_j+\rho_jw'_{j+1},
 \qquad
 o_j-o_{j-1}=\varepsilon_jw'_j,
 \qquad o_{j+s}=T^{-1}o_j.
\]
The middle equality follows by inserting
\eqref{eq:cusp-developed-chain} and $C\rho=\varepsilon$.

Fix $u\ne0$ in $L$. Choose a cyclic start so that
$u=a w_s+b w_1$, $a>0$, $b\ge0$; a ray label is assigned to
$w_s$. Then $\det(w'_j,u)<0$ for $j\ge1$, and $u$ has strictly
positive coordinates in the eigenbasis \eqref{eq:cusp-eigencone}.
Translate the endpoint to a point just inside side $s$, close to a
fixed point in that side's relative interior. Relative to this endpoint,
\begin{equation}\label{eq:cusp-endpoint-cone}
 h_0=-p_{s-1}=t_0w_s+\delta y,
 \qquad0<t_0<\varepsilon_s,
 \qquad q_s=\delta\det(w_s,y)>0,
\end{equation}
where $\delta>0$ is sufficiently small and $y$ points inside the
polygon. Since $w_s$ is strictly inside the eigencone, $h_0$ is
also inside it.

For $J=Ns$ the unfolded endpoint is $z_N=-T^{-N}c$.
The line $z_N-tu$, $t\le0$, crosses the $j$th developed line at
\[
 t_j=\frac{\det(w'_j,z_N)-\rho_j}{\det(w'_j,u)}.
\]
Expansion of the two fractions and
$\det(w'_j,w'_{j+1})=1$ give
\[
 t_{j+1}-t_j=
 \frac{\det(u,z_N-o_j)}
 {\det(w'_j,u)\det(w'_{j+1},u)}.
\]
The numerator decreases with $j$, since
$\det(u,o_j-o_{j-1})=\varepsilon_j\det(u,w'_j)>0$.
For its last value use
$o_{J-1}=T^{-N}(p_{s-1}-c)$, obtained from the two defining line
equations. It gives
\[
 \det(u,z_N-o_{J-1})=\det(T^Nu,h_0)>0
\]
for all sufficiently large $N$, because the expanding $e_L$ term
dominates and $\det(e_L,h_0)>0$.
Finally
$\det(w'_J,z_N)-\rho_s=q_s>0$ and
$\det(w'_J,u)<0$, so $t_J<0$.
We have proved $t_1<\cdots<t_J<0$.
Folding the line back gives a finite broken line taking every largest
initial term in the indicated $N$ periods. At all other walls it
takes the constant term. The fixed-degree generic realization of this
path is justified below.

Before packet $j$ of period $k$, its positive crossing magnitude is
\[
 H_{k,j}=-\det\bigl(w_j,A_{j-1}\cdots A_1T^ku\bigr)
       =-\det(w'_{ks+j},u)>0.
\]
The charge of color $i\in I_j$ accumulated in $N$ periods is
\begin{equation}\label{eq:cusp-growing-charges}
 a_i(N)=\gamma_i\sum_{k=0}^{N-1}H_{k,j}.
\end{equation}
The eigenbasis expressions above show
$H_{k,j}=c_j(u)\lambda^k+O(\lambda^{-k})$ with $c_j(u)>0$.
Thus every original charge coordinate tends to infinity.

Every nonfinal crossing lies on the forward cut
$C_j=p_j+\R_{\ge0}w_j$. Indeed the next initial affine normal
increases strictly to zero along the next segment. At the present
crossing $p_j+t w_j$, its value is $-t$, so the strict ordering of
crossing times forces $t>0$.
The last backward ray meets side $s$ at
\[
 x_N=\frac{q_s}{-\det(w_s,T^Nu)}T^Nu.
\]
It tends to $q_s e_L/(-\det(w_s,e_L))$.
Its coordinate along that side tends to
\[
 \frac{\det(e_L,h_0)}{\det(e_L,w_s)}
 =t_0+\delta\frac{\det(e_L,y)}{\det(e_L,w_s)}.
\]
By shrinking $\delta$, this is strictly between $0$ and
$\varepsilon_s$. Choose a small compact neighborhood of the
endpoint for which these inequalities have a common positive margin.
The choice of polygon shape, $\rho$, and the recurrence data remains
fixed as this endpoint varies.

\subsection{A function increasing along every relevant broken line}
The forward cuts partition the exterior of $\Pi$ into sectors
\[
 U_j=p_{j-1}+\R_{>0}w_j+\R_{>0}w_{j-1}.
\]
Set
\[
 \beta_j=\eta_j\rho_j-\rho_{j+1},\qquad
 \alpha_j=\beta_{j-1}/\eta_{j-1}.
\]
The recurrence and $C\rho=\varepsilon$ give
\begin{equation}\label{eq:cusp-positive-widths}
 \beta_j=\varepsilon_j+\beta_{j-1}/\eta_{j-1}>0,
 \qquad\beta_j-\alpha_j=\varepsilon_j.
\end{equation}
For the positivity, iterate the equality once around the cycle and
divide by $1-\lambda^{-1}>0$.
Define
\[
 g_j(x)=\det(v_j,x-c_j),\qquad z_j(u)=\det(v_j,u).
\]
If $x=p_{j-1}+A w_j+B w_{j-1}$ with $A,B>0$, then
\begin{equation}\label{eq:cusp-g-domains}
 g_j(x)=\alpha_j+A+B/\eta_{j-1}>0.
\end{equation}
On the whole $j$th initial line,
\[
 x-c_{j+1}=A_j(x-c_j),\qquad
 g_{j+1}(x)=g_j(x)/\eta_j.
\]
On its cut $x=p_j+t w_j$ one has $g_j(x)=\beta_j+t$;
on its physical facet $x=p_{j-1}+t w_j$ one has
$g_j(x)=\alpha_j+t$.

We will also need positivity of $g_j$ on the whole physical polygon.
The point $x^-_{j-1}=p_{j-1}-\beta_{j-1}w_{j-1}$ differs from
$c_j$ by a multiple of $v_j$. The fan and Riccati relations give
\[
 v_j=\frac{w_{j-2}}{\eta_{j-1}}+
 \frac{R_{j-1}-\eta_{j-2}^{-1}}{\eta_{j-1}}w_{j-1}.
\]
Both coefficients are positive. The minimum of
$\det(v_j,x)$ on $\Pi$ is consequently at $p_{j-2}$, where both
adjacent facet inequalities are equalities. Since
$p_{j-2}-x^-_{j-1}=(\beta_{j-2}/\eta_{j-2})w_{j-1}$,
\begin{equation}\label{eq:cusp-core-g-positive}
 \min_{x\in \Pi}g_j(x)=
 \frac{\beta_{j-2}}{\eta_{j-2}\eta_{j-1}}>0.
\end{equation}

Unwrap the cyclic indices and put $H_1=1$,
$H_{j+1}=\eta_jH_j$. The nodes and heights
\[
 G_j=H_j\alpha_j,
 \qquad k_j=\rho_j/H_j
\]
satisfy
\[
 G_{j+1}-G_j=H_j\varepsilon_j>0,
 \qquad k_j-k_{j+1}=\frac{\beta_j}{\eta_jH_j}>0,
 \qquad (G_{j+s},k_{j+s})=(\lambda G_j,\lambda^{-1}k_j).
\]
For $0<\epsilon<1$ let $\mathcal Q_\epsilon$ be the continuous
piecewise linear interpolation through
$(G_j,(1-\epsilon)k_j+\epsilon k_{j-1})$, $j\in\Z$.
The nodes fill the positive axis in both directions. This function is
positive and strictly decreasing, satisfies
$\mathcal Q_\epsilon(\lambda G)=\lambda^{-1}\mathcal Q_\epsilon(G)$,
and is $O(G^{-1})$ at infinity. Put
\[
 \chi_j(g)=H_j\mathcal Q_\epsilon(H_jg),\qquad g>0.
\]
It is periodic in $j$, and
\begin{equation}\label{eq:cusp-calibration-gluing}
 \chi_{j+1}(g/\eta_j)=\eta_j\chi_j(g),
 \qquad
 \chi_j(\beta_j)=(1-\epsilon)\rho_{j+1}/\eta_j+\epsilon\rho_j.
\end{equation}
In particular, for $g\ge\beta_j$,
\begin{equation}\label{eq:cusp-cut-gap}
 \rho_j-\chi_j(g)\ge(1-\epsilon)\beta_j/\eta_j>0.
\end{equation}

For a state with position $x\in U_j$, mutable exponent $u$, and
full principal frozen exponent $f$, define
\begin{equation}\label{eq:cusp-calibration}
 \mathcal K_j(x,u,f)=
 \omega f-\det(c_j,u)+\chi_j(g_j(x))z_j(u).
\end{equation}
On a straight segment $x'=-u$, this has derivative
\begin{equation}\label{eq:cusp-straight-increase}
 \frac{d\mathcal K_j}{dt}=-\chi_j'(g_j(x))z_j(u)^2\ge0.
\end{equation}
It remains continuous at interpolation knots, so the inequality
holds across them as well.

For a transverse crossing of the native packet at side $j$, let
$\nu_i$ be its selected counts and put
\[
 E=\sum_{i\in I_j}s_i
       \bigl(\gamma_i|\det(w_j,u)|-\nu_i\bigr)\ge0.
\]
The upper count of each color is its actual nonnegative integer
$|u_i|$, by \eqref{eq:cusp-native-normal}. Every summand in $E$ is
nonnegative; $E=0$ exactly when every color takes its largest term.
A nonzero $E$ is at least $\min_{i\in I_j}s_i$.
If $\det(w_j,u)<0$, the new mutable exponent is
$A_ju-Ew_j$; if $\det(w_j,u)>0$, it is
$A_j^{-1}u-Ew_j$. In both cases the frozen exponent increases by
$\sum_i\nu_i e_i$.
Using \eqref{eq:cusp-auxiliary-edges} and
\eqref{eq:cusp-calibration-gluing} gives, in either direction,
\begin{equation}\label{eq:cusp-native-increase}
 \Delta\mathcal K=(\rho_j-\chi_j(g_j(x)))E.
\end{equation}
For example, in the forward direction the changes of the first two
terms in \eqref{eq:cusp-calibration} sum to $\rho_jE$, while
$z_{j+1}(A_ju-Ew_j)=(z_j(u)-E)/\eta_j$.
The reverse direction gives
$z_j(A_j^{-1}u-Ew_j)=\eta_jz_{j+1}(u)-E$, and the same formula.
Thus every crossing of a cut which omits a largest native term has
a uniformly positive increase, including a crossing which selects
only constant terms.

\subsection{Positive increases for every other wall}
For a charge $a$, its increase at a noncut bend in $U_j$ is
\begin{equation}\label{eq:cusp-wall-cost}
 W_j(x,a)=\omega a-\det(c_j,Ba)+\chi_j(g_j(x))z_j(Ba).
\end{equation}
We prove that every effective noncut degree has a uniform positive
lower bound for $W_j$. The proof uses the finite charge filtration
of the actual scattering diagram.

At a physical vertex $p_j$, the root equation and the strict
inequalities of all other facets force the charge to be supported on
$I_j\cup I_{j+1}$. Write
\[
 Ba=Xw_j+Yw_{j+1},\qquad
 X=\sum_{i\in I_j}s_i a_i,\quad
 Y=\sum_{i\in I_{j+1}}s_i a_i.
\]
The two classical initial polynomials in the smooth basis
$(w_j,w_{j+1})$ are
\[
 \prod_{i\in I_j}(1+T_ix^{s_i})^{\gamma_i},\qquad
 \prod_{i\in I_{j+1}}(1+T_iy^{s_i})^{\gamma_i},
\]
of degrees $R_j,R_{j+1}$, respectively. Here the $T_i$ are independent
color tags. The polynomial rank-two support bound
\cite[Remark 2.14 and proof of Theorem 2.16]{BLM} gives
\begin{equation}\label{eq:cusp-vertex-cone}
 X,Y>0,\qquad X\le R_jY,\qquad Y\le R_{j+1}X
\end{equation}
for a noninitial degree. Its application is literal: the ray is
$p_j-\R_{\ge0}(Xw_j+Yw_{j+1})$, and the initial degrees are the two
displayed polynomial degrees. Substitution of the polynomial
coefficients by their expressions in the separate $T_i$ commutes
with the chargewise scattering construction; it can remove a term
but cannot create support outside these inequalities.
The part of the next initial line leaving $p_j$ has $X=0,Y>0$ and
satisfies the first upper bound as well.

Set $E=R_jY-X$. Equations
\eqref{eq:cusp-auxiliary-edges} and
\eqref{eq:cusp-native-normal} give
\[
 \omega a-\det(c_j,Ba)=\rho_jE-\rho_{j+1}Y,
 \qquad z_j(Ba)=\eta_jY-E.
\]
Consequently its value at the source is
\begin{equation}\label{eq:cusp-vertex-cost}
 W_j(p_j,a)=
 (1-\epsilon)\frac{\beta_j}{\eta_j}E+\epsilon\beta_jY
 \ \ge\ c_{\rm v}:=
 \epsilon\min_j\left(\beta_j\min_{i\in I_{j+1}}s_i\right)>0.
\end{equation}
On a root segment with outgoing velocity $-Ba$,
\[
 \frac{d}{dt}W_j(x-tBa,a)
       =-\chi_j'(g_j)z_j(Ba)^2\ge0.
\]
At an ordinary joint, $W_j(x,-)$ is linear in the full charge.
Lie brackets add charges, so a bracket adds the corresponding
values of $W_j$. Degrees with cost at least $c_{\rm v}$ support a
Lie subalgebra. The logarithms of products and inverses of its
exponentials stay in that subalgebra, as do charge-ray projections.

At a point $x=p_j+t w_j$, $t>0$, of a cut, set
$C_i=q_{\iota(i)}+\det(w_{\iota(i)},p_j)$, where $\iota(i)$
denotes the group containing $i$. The root equation gives
\[
 t\det(w_j,Ba)=\sum_i s_i a_i C_i\ge0.
\]
The constants $C_i$ vanish precisely on $I_j\cup I_{j+1}$.
If the displayed determinant is zero, the charge is supported on
these two groups, and then
$\det(w_j,Ba)=\sum_{i\in I_{j+1}}s_i a_i$ forces it to be native
to $I_j$. Thus every nonnative incoming root has
$\det(w_j,Ba)>0$ and travels from $U_{j+1}$ to $U_j$.
The complete native conjugation is finite in every incoming degree:
\[
 X^{pa}\longmapsto
 \sum_{0\le\nu_i\le\gamma_i\det(w_j,Ba)}
 \left(\prod_{i\in I_j}
    \binom{\gamma_i\det(w_j,Ba)}{\nu_i}\right)
 X^{p(a+\sum_i\nu_i e_i)}.
\]
The reverse-direction version of
\eqref{eq:cusp-native-increase} shows that every term has cost at
least the incoming cost, by \eqref{eq:cusp-cut-gap}.
Apply this conjugation to the entire ordered product of incoming
factors. Its logarithm has the required support. Extract its
outgoing factors successively by charge height; each extraction
uses only a ray projection, multiplication, and inversion in that
same supported Lie algebra. Thus the bound survives the complete
cut interaction, including multiple incident factors.

For clarity, these rules exhaust the sources in every finite
truncation. The initial line of group $j$ consists of its physical
facet, its forward cut, and the backward half-line from $p_{j-1}$.
The backward half-line is exactly the pure next-initial source in
\eqref{eq:cusp-vertex-cost}. Distinct forward cuts do not cross in
their interiors: they are the boundaries of the disjoint sectors
$U_j$. Every remaining root is generated at a finite joint and is
continued in its outgoing direction. A root cannot arrive from
infinity in the opposite direction. In a cylindrical polyhedral
representative of the original diagram, such an unbounded backward
ray would put $+pa$ in the recession cone of an outgoing wall,
contrary to its definition. At an ordinary joint the input charges
have smaller height; a nonzero native count also increases height.
The zero-count term of a cut conjugation continues the same line
and can cross only finitely many cuts before reaching its source.
Thus tracing a fixed-degree history terminates at the listed
initial or vertex sources. Induction proves
\begin{equation}\label{eq:cusp-all-wall-gap}
 W_j(x,a)\ge c_{\rm v}>0
\end{equation}
for every effective noncut logarithmic degree in an open sector.
The assertion passes to nonconstant wall-action degrees: these are
sums of logarithmic degrees at the same point, so their costs add.

\subsection{The last facet and finite-degree general endpoints}
The closed original positive chamber is a positive set in the sense
of \cite[Definition 2.11]{CMN}: its integral labels are same-seed
cluster monomials and their products have only the sum label.
By \cite[Theorem 6.1]{CMN}, it is broken-line convex.
This applies first to the finite records with rational endpoints
chosen below: all slopes and wall equations are rational, so their
vertices are rational and two rational interior points can be chosen
on any proposed exit and reentry. For a general finite record,
a sufficiently small rational perturbation preserves such an exit
and reentry; the closed-set conclusion also passes to its limits.
Thus a broken line ending in the chamber interior cannot enter, leave,
and reenter it. Its mutable projection stays in $Q+L_\R$ because
its initial mutable exponent and every increment $Ba$ lie in
$L_\R$. The full frozen position coordinates may vary; the chamber
is cylindrical in those coordinates, so the convexity assertion
applies to the full lifted path. The projected path enters $\Pi$ only
once. There is no wall in its interior, by
\eqref{eq:cusp-root-equation}, and the last segment is straight.

The terminal exponent $r_N=T^Nu$ fixes the backward final ray.
Hence every competing path with this terminal exponent enters
through the same point of side $s$ as the reference path. On the
compact endpoint neighborhood chosen above, its $g_s$ values lie
in one compact interval strictly inside $(\alpha_s,\beta_s)$ for
all sufficiently large $N$.
At $\epsilon=0$, strict decrease of $\chi_s$ gives
$\chi_s(g)<\rho_s$ on that interval. Choose one sufficiently small
$\epsilon>0$ so that
\[
 \rho_s-\chi_s(g)\ge c_{\rm last}>0
\]
throughout the interval. The native formula
\eqref{eq:cusp-native-increase} holds on the entire initial line,
so it applies at this last facet too. After that crossing continue
the $j=1$ branch of $\mathcal K$ through the core; its argument
$g_1$ stays positive by \eqref{eq:cusp-core-g-positive}.
Thus \eqref{eq:cusp-straight-increase} remains valid to the endpoint.

We justify the genericity assertions used in this sliced calculation.
Fix a target full charge and an input label. Every contributing
partial charge lies in a finite coordinate box, and the number of
genuine bends is bounded by the target height. At that height the
diagram is finite. A straight segment crosses each supporting line
at most once, so there are finitely many decorated crossing records.
A nonzero mutable exponent cannot become zero at a genuine bend:
if $u+Ba=0$, then $\det(Ba,u)=0$, and the corresponding wall
action fixes the incoming monomial. Thus the mutable velocities
in these records remain nonzero.
For a bend $u\mapsto u+Ba$ on $\nu(x)=c$, the affine map
\[
 x\longmapsto x+\frac{\nu(x)-c}{\nu(u)}Ba.
\]
has nonzero denominator and sends $u$ to $u+Ba$.
Since $\nu(Ba)=0$, it is invertible with determinant one and fixes
the crossing line; its inverse unfolds the outgoing segment.
The unfolded endpoint for any finite record
is an invertible affine function of the original endpoint.
If two wall Hamiltonians fail to commute, then
\[
 \Omega(a,b)=a^TDBb=\varpi(Ba,Bb)=\kappa\det(Ba,Bb)\ne0;
\]
their restricted lines meet in a point. Requiring the unfolded
nonzero-direction line to pass through this point imposes a proper
affine-line condition on the endpoint. The same holds for wall
endpoints. A segment parallel to a supporting line can lie in that
line only when its unfolded endpoint satisfies its affine equation;
this is another proper affine-line condition. Removing such
coincidences as well, all bad sets over the finitely many records
are a finite union of proper affine lines. Choose a rational
endpoint in the fixed neighborhood outside them. For finitely many
input labels, take the union of their finite bad sets before making
this choice.

Approximate it by ambient generic endpoints in the original positive
chamber. For each contributing record, its crossing points depend
affinely on the endpoint, with fixed nonzero denominators. They have
finite limits. Any events which coalesce have commuting
Hamiltonians by the endpoint choice. The actions of that group of
walls commute, and each normal pairing remains constant during the
other events in the group. Combining or separating the crossings
therefore preserves the original full charges and the product of
their coefficients. In particular an aligned group $I_j$ separates
into its nearby parallel initial walls, with unchanged individual
counts. A wall with zero restricted normal cannot meet the slice,
by \eqref{eq:cusp-root-equation}. This proves that all the above
finite-degree comparisons give the actual original coefficients.
The conclusion for the rational limiting paths also follows by
the fixed-decoration definition of nongeneric broken lines in
\cite[Definition 3.3]{CMN}. Transport inside the positive chamber
is the identity: every positive charge has strictly positive normal
pairing throughout that chamber, and a straight path between two
of its points stays in the chamber. Thus the resulting full
coefficient is the same at every fixed generic positive endpoint,
including endpoints outside the chosen affine slice.

The choices are uniform where needed. Translation of the endpoint
does not change $\rho$, $\beta$, $\eta$, or the cut and vertex
bounds. The last-facet bound is uniform on the chosen compact
neighborhood. Thus the number of periods can be chosen before
avoiding the finitely many bad lines for its particular target
charge.

\subsection{Separation of the finite family}
Define the auxiliary polygon support function
\[
 \psi(u)=\max_j\det(c_j,u),\qquad
 S(u,f)=\psi(u)-\omega f.
\]
For $u=a w_{j-1}+b w_j$, $a,b\ge0$, the maximum is
$\det(c_j,u)$, since $c_j$ minimizes both adjacent inward linear
forms on the auxiliary polygon. For $u\ne0$, the incoming ray in
its corresponding sector has $g_j\to\infty$, so
\begin{equation}\label{eq:cusp-initial-score}
 \lim_{t\to-\infty}\mathcal K_j=-S(u,f).
\end{equation}
On a fan-ray boundary the two adjacent centers differ by a multiple
of that ray, so they give the same score and the same limit.
If the physical endpoint is translated by $y$, then
$c_j$ changes to $c_j-y$ and
$\omega_i$ changes to $\omega_i+\det(Be_i,y)$.
Consequently the score changes by $\det(u-Bf,y)$.
All score differences in one full charge degree are invariant.

Choose $(u_*,f_*)$ of maximal score among the labels of $\mathcal E$ with
nonzero mutable part. Choose the cyclic start and endpoint
neighborhood for this $u_*$. Its all-largest-term path has final
mutable exponent $r_N=T^Nu_*$ and frozen exponent
$f_N=f_*+a(N)$. The quantity
$\omega f-\det(c_j,u)$ has zero change at every largest-term
native crossing; it is constant on straight segments. Since the
initial and final sectors both use $c_1$, it follows that
\[
 \omega f_N-\det(c_1,r_N)=-S(u_*,f_*).
\]
Also, since $Tv_1=\lambda v_1$ and $\det T=1$,
$\det(v_1,T^Nu_*)=\lambda^{-N}\det(v_1,u_*)$.
The terminal calibration is therefore
\begin{equation}\label{eq:cusp-terminal-score}
 \mathcal K_{\rm end}
 =-S(u_*,f_*)+\chi_1(g_1(0))\det(v_1,u_*)\lambda^{-N}.
\end{equation}
Its last coefficient is positive and bounded above on the compact
endpoint neighborhood.

Every competing path from a nonzero mutable label in $\mathcal E$ to this
same full exponent has nondecreasing $\mathcal K$, by
\eqref{eq:cusp-straight-increase},
\eqref{eq:cusp-native-increase},
\eqref{eq:cusp-all-wall-gap}, and the last-facet argument.
Equations \eqref{eq:cusp-initial-score} and
\eqref{eq:cusp-terminal-score} yield
\[
 0\le S(u,f)-S(u_*,f_*)+C(Q)\lambda^{-N},
 \qquad C(Q)=\chi_1(g_1(0))\det(v_1,u_*).
\]
There are only finitely many scores, so labels with smaller score
are excluded for all sufficiently large $N$.
For an equal-score label, the total increase is
$C(Q)\lambda^{-N}$. Each selected noncut degree costs at least
$c_{\rm v}$; each cut crossing which omits a largest term costs at
least
\[
 c_{\rm cut}=(1-\epsilon)
 \min_j\left(\frac{\beta_j}{\eta_j}
                      \min_{i\in I_j}s_i\right)>0;
\]
and any such omission at the last facet costs at least
$c_{\rm last}\min_{i\in I_s}s_i$.
Choose $N$ so that the total increase is smaller than all three
constants. Every surviving path must then take each largest term
at every native cut crossing and at the last facet, and take the
constant term at every other wall.

This rule determines the complete path backwards. The core segment
and its last facet intersection are fixed by the terminal point and
exponent. The inverse largest-term shear fixes the previous mutable
exponent, and each original color count is then fixed by its normal
pairing. The next intersection with the union of cuts is fixed by
the preceding straight segment. Continuing recovers both every
mutable exponent and every frozen increment. The genericity already
proved excludes joint ambiguities. The reference path is a finite
path satisfying this rule, so every survivor is that same path and
has the same full initial label. Each largest classical binomial
coefficient is one. Hence its full terminal coefficient is exactly
one, and the corresponding coefficients of the other labels vanish.
An initially pure frozen label has no bend, since all wall pairings
are zero, and cannot contribute the nonzero growing mutable
exponents $r_N$. This completes the proof of
Proposition~\ref{prop:cusp-finite-family-separation}.

\begin{proof}[Proof of Theorem~\ref{thm:cusp-freezing}]
First use standard principal coefficients and work classically.
Project a presumed finite identity to its full charge degree.
The uniqueness of the pointed formal expansion
(Lemma~\ref{lem:formal-expansion}) puts every participating label
in $m+pP$ and assigns coefficient one to $m$.
In particular all their mutable parts lie in $L$.
If any participating mutable part is nonzero,
Proposition~\ref{prop:cusp-finite-family-separation} produces a
nonzero coefficient of the finite sum with all original charge
coordinates unbounded. The left side $\theta_m^I$ has zero added
charge in every index outside $I$, a contradiction.
Only pure frozen labels remain. Their theta functions are single
monomials; the leading term then forces $m_{\rm mut}=0$ and the
identity is the same monomial $x^m$.

For the quantum assertion, the coefficients of any finite
$K$-linear expression for the integral series $\Theta_m^I$ belong
to $R$. This follows from the minimal-label subtraction in
Lemma~\ref{lem:integral-descent}; its proof uses only the finite
number of participants and their unit leading coefficients.
Specialize the identity at $v=1$. The left leading coefficient stays
one, even if some right coefficients vanish. The classical argument
therefore forces $m_{\rm mut}=0$. All full and frozen wall actions
fix $X^m$ in this case, so $\Theta_m^I=\Theta_m=X^m$.
Finally Theorem~\ref{thm:freezing-principal-reduction} carries the
finite identities and their conclusions between principal and every
specified compatible coefficient realization, preserving mutable
labels and the retained set $I$.
\end{proof}

\section{Graded theta algebras and finite generation}\label{sec:graded-finiteness}

The proof uses the filtration of
\cite[Theorem 8.23 and Claim 8.24]{GHKK}; its quantum application in the
skew-symmetric case appears in \cite[Proposition 4.18]{DM}.
We give the argument over the original ring $R$ with arbitrary
symmetrizer and retain the full degree-zero part of the homogenized cone.

We work over $R=\Z[v^{\pm1}]$ and put $h=v-1$. Let $\mathcal B_{\mathbb R}$ be the real tropical label
space, identified with $M_{\mathbb R}$ in an initial seed. Choose finitely
many seed coordinate maps
\[
 \kappa_j:\mathcal B_{\mathbb R}\longrightarrow M_{j,\mathbb R},
 \qquad 1\leq j\leq r.
\]
Each is a positively homogeneous, finite piecewise integral-linear
homeomorphism and induces a bijection on lattice labels. Write $p_j$ for
the injective charge map in the $j$th seed. For the structure constants,
write
\[
 \Theta_m\Theta_n=\sum_u\alpha(m,n;u)\Theta_u.
\]
The sum is initially understood coefficientwise in the common completion.
In the graded algebras below, $T$ is a central indeterminate.

\begin{proposition}\label{prop:graded-closure-specialization}
Let $\Xi$ be a nonempty rational polyhedron and use the closed
homogenized cone $C(\Xi)$ defined in condition \textup{(H3)} below.
The label region $C(\Xi)\cap(M\times\Z)$ is closed under quantum
theta multiplication outputs if and only if it is closed under
classical theta multiplication outputs. In either case, every
quantum homogeneous binary product has finite output if and only
if the corresponding classical product does. If these products
have finite output, coefficientwise specialization induces a
same-label isomorphism from the quantum ordinary graded theta
algebra modulo $(v-1)$ to the corresponding classical algebra.
\end{proposition}
\begin{proof}
For fixed labels $m,n,u$, Theorem~\ref{thm:support-specialization}
gives
\[
 \alpha(m,n;u)\ne0
 \quad\Longleftrightarrow\quad
 \alpha(m,n;u)|_{v=1}>0.
\]
Their sets of output labels are equal.
Membership of an output in $\Xi_{d+e}$ and finiteness of the set
of outputs are consequently the same in both settings, including
$d=0$ or $e=0$. Under finite output, multiplication restricts to
the algebraic direct sum of the indicated homogeneous theta
symbols. Lemma~\ref{lem:formal-expansion} gives linear independence
of every finite family of formal theta series, so the underlying
$R$-module is free on these symbols. A finite
coefficient sum specializes to zero precisely when all its
coefficients are divisible by $v-1$. This proves the stated
quotient isomorphism and its compatibility with multiplication.
\end{proof}

\begin{theorem}\label{thm:graded-finite-generation}
Assume the following conditions, labeled (H1)--(H3).
\begin{enumerate}
\item[(H1)] For every $j$, a nonzero coefficient $\alpha(m,n;u)$ satisfies
\[
 \kappa_j(u)=\kappa_j(m)+\kappa_j(n)+p_ja,
 \qquad a\in\mathbb N^n.
\]
The coefficient at
$u=\kappa_j^{-1}(\kappa_j(m)+\kappa_j(n))$ is
$v^{\Lambda_j(\kappa_j(m),\kappa_j(n))}$.
\item[(H2)] There are integral linear forms $\ell_j:M_j\to\mathbb Z$ such that
$\ell_j(p_ja)>0$ for every nonzero $a\in\mathbb N^n$. With
$\varphi_j=\ell_j\circ\kappa_j$, they satisfy
\[
 \bigcap_{j=1}^r\{x\in\mathcal B_{\mathbb R}:\varphi_j(x)\geq0\}
 =\{0\}.
\]
\item[(H3)] Let $\Xi\subset M_{\mathbb R}$ be a nonempty rational convex
polyhedron and set
\[
 C(\Xi)=\overline{\{(tx,t):x\in\Xi,\ t>0\}},
 \qquad \Xi_d=\{m:(m,d)\in C(\Xi)\}.
\]
For $d,e\in\Z_{\geq0}$, $m\in\Xi_d\cap M$, $n\in\Xi_e\cap M$, and
$\alpha(m,n;u)\ne0$, one has $u\in\Xi_{d+e}$.
\end{enumerate}
Then
\[
 \mathcal S_{\Xi,R}=
 \bigoplus_{d\geq0}\ \bigoplus_{m\in\Xi_d\cap M}
 R\Theta_mT^d
\]
is a finitely generated $R$-algebra. Coefficientwise specialization gives
an isomorphism from $\mathcal S_{\Xi,R}/h\mathcal S_{\Xi,R}$ to the
classical graded theta algebra with the same labels. Its degree-zero
labels are $\operatorname{rec}(\Xi)\cap M$.
\end{theorem}

\begin{proof}
Write $\Xi=\{x:\lambda_t(x)\ge b_t\ (1\le t\le s)\}$ using rational
linear forms $\lambda_t$ and rational constants $b_t$. Its homogenized
cone is
\[
 C(\Xi)=\{(m,d):d\ge0,\ \lambda_t(m)\ge b_td\ (1\le t\le s)\}.
\]
For $d>0$ this follows by dividing by $d$. For $d=0$, choose $x_0\in\Xi$:
if all $\lambda_t(m)\ge0$, then $(m+\epsilon x_0,\epsilon)$ belongs
to the positive-degree part for every $\epsilon>0$ and tends to $(m,0)$.
The reverse inclusion follows by taking limits in the inequalities.
Thus $C(\Xi)$ is rational polyhedral, and its degree-zero section is
$\operatorname{rec}(\Xi)$.

We first prove finite output. For any vector $c=(c_1,\ldots,c_r)$, the set
\[
 K(c)=\{x:\varphi_j(x)\geq c_j\text{ for all }j\}
\]
is bounded. Otherwise there is a sequence $x_k\in K(c)$ with
$\lVert x_k\rVert\to\infty$. Passing to a subsequence, the unit vectors
$x_k/\lVert x_k\rVert$ tend to a unit vector $x$. Continuity and positive
homogeneity give $\varphi_j(x)\geq0$ for all $j$, contradicting condition
(H2). The set is closed, so it has finitely many lattice points. By
conditions (H1)--(H2), every output of $\Theta_m\Theta_n$ lies in
$K((\varphi_j(m)+\varphi_j(n))_j)$. Thus all products have finite output.
Formal associativity therefore restricts to the algebraic direct sum,
and condition (H3) makes $\mathcal S_{\Xi,R}$ a subalgebra.

For $0\leq j\leq r$, let
\[
 A^{(j)}=
 \bigoplus_{\substack{(m,d)\in C(\Xi)\cap(M\times\mathbb Z)\\
                      \varphi_i(m)\geq0\ (i\leq j)}}
 R\Theta_mT^d.
\]
These are subalgebras by the output inequalities. Condition (H2) implies
that $A^{(r)}$ has only label zero. It is $R$ if $0\notin\Xi$, and $R[T]$
if $0\in\Xi$. We prove finite generation of $A^{(j-1)}$ by descending
induction on $j$.

Consider
\[
 K_j=\{(\kappa_j(m),d):(m,d)\in C(\Xi),\
       \varphi_i(m)\geq0\ (i<j),\ \varphi_j(m)\leq0\}.
\]
A common finite rational polyhedral subdivision for the coordinate maps
shows that $K_j$ is a finite union of closed rational polyhedral cones.
It is also closed under addition. To see this first for rational points,
multiply two such points by a common positive integer so that their
inverse images are integral labels. Condition (H1) makes the sum of their
$j$th coordinates an actual theta output with a unit coefficient.
Condition (H3) keeps this output in $C(\Xi)$, and the output inequalities
keep all previously imposed $\varphi_i$ nonnegative. The $j$th inequality
is preserved because $\ell_j$ is linear. Divide by the common integer.
Rational points are dense in each constituent cone, so closedness proves
addition-closure for real points. Together with positive homogeneity,
this proves convexity. The finite union is therefore a rational
polyhedral cone. Gordan's lemma gives a finite generating set $H_j$ for
\[
 \Gamma_j=K_j\cap(M_j\times\mathbb Z).
\]
To see the finiteness directly, choose integral vectors
$z_1,\ldots,z_t$ generating the rational cone $K_j$. For
$\gamma=\sum_i a_i z_i\in\Gamma_j$, with $a_i\ge0$, subtract
$\sum_i\lfloor a_i\rfloor z_i$. The remainder is a lattice point of
$K_j$ in the bounded set $\{\sum_i b_i z_i:0\le b_i\le1\}$.
These finitely many remainders together with the $z_i$ generate
$\Gamma_j$. If the cone has a linear part, the $z_i$ include a basis
of its lattice of units and the negatives of that basis.

Introduce a central variable $U$ and the nonnegatively graded algebra,
with $d,s$ taking integer values,
\[
 B_j=
 \bigoplus_{\substack{(m,d)\in C(\Xi)\cap(M\times\mathbb Z)\\
          \varphi_i(m)\geq0\ (i<j)\\
          s\geq\max(0,-\varphi_j(m))}}
 R\Theta_mT^dU^s.
\]
The output inequalities prove closure under multiplication. Its
$U$-degree-zero algebra is $A^{(j)}$, and $U\in B_j$. Evaluation at $U=1$
is a surjection $B_j\to A^{(j-1)}$: a basis element in the target lifts
after choosing any sufficiently large integer $s$.

For $\eta=(\kappa_j(m_\eta),d_\eta)\in H_j$, put
\[
 s_\eta=-\varphi_j(m_\eta)\geq0,
 \qquad b_\eta=\Theta_{m_\eta}T^{d_\eta}U^{s_\eta}.
\]
We claim that $B_j$ is generated by $U$, the finitely many $b_\eta$, and a
finite set of generators of $A^{(j)}$. In $B_j/UB_j$, a basis class can
survive only when $s=\max(0,-\varphi_j(m))$. The classes with $s=0$ belong
to the image of $A^{(j)}$. If $s>0$, then
$(\kappa_j(m),d)\in\Gamma_j$. Express it as
$\eta_1+\cdots+\eta_k$ with $\eta_i\in H_j$. The product
$b_{\eta_1}\cdots b_{\eta_k}$ has leading term
$v^c\Theta_mT^dU^s$. Its leading coefficient is a unit: at every
intermediate multiplication the zero-charge coefficient is a power of
$v$, and nonzero positive charges cannot sum to zero. Every other output
$\Theta_uT^dU^s$ has
$\varphi_j(u)>-s$. Since these values are integers,
$s-1\geq\max(0,-\varphi_j(u))$, so that term lies in $UB_j$.
The chosen images thus generate the quotient.

Lift a homogeneous element of $U$-degree $s$ using these quotient
expressions. The difference is $Ub'$ with $b'$ homogeneous of degree
$s-1$. Induction on the nonnegative integer $s$ terminates in
$A^{(j)}$. All expressions remain finite, and only units $v^c$ are
inverted. Hence $B_j$, and then its quotient $A^{(j-1)}$, are finitely
generated over $R$. Descending induction gives
$A^{(0)}=\mathcal S_{\Xi,R}$.

Finally, a finite sum of homogeneous theta basis elements specializes
to zero exactly when each scalar coefficient vanishes at $v=1$.
Divisibility in $R$ therefore gives the kernel
$h\mathcal S_{\Xi,R}$. Every classical homogeneous basis element has a
lift, and coefficientwise specialization respects multiplication. The
description of degree zero follows from
$C(\Xi)\cap(M_{\mathbb R}\times\{0\})=
\operatorname{rec}(\Xi)\times\{0\}$.
\end{proof}

Condition (H1) is the pointed product formula in each selected seed.
To check compatibility across one mutation, choose a general endpoint
off its slab and apply the invertible linear branch from
Proposition~\ref{prop:mutation} to the product and its theta expansion.
For each target monomial there is one source monomial and finitely many
source predecessors, so this operation preserves coefficientwise finite
sums and their scalar coefficients. After classical specialization, all
nonzero output coefficients and all nonzero theta coefficients are
positive by Theorem~\ref{thm:support-specialization}. The leading
monomial of each transported output must therefore belong to the
positive-charge translate supporting the transported product.
Support preservation gives the same output labels quantum mechanically.
Lemma~\ref{lem:formal-expansion} now identifies the transported expansion
with the pointed expansion in the new seed; comparison of its
zero-charge coefficient gives the unit in (H1). Iterating proves the
assertion for every selected chart. Thus a rational
polyhedron is theta-positive in (H3) precisely when its closed
homogenized cone is closed under classical theta outputs. This criterion
includes outputs in degree zero.

A global monomial on a cluster variety is a regular function that is
a character in some seed torus. We use the tropical sign convention of
\cite[(2.5)--(2.8)]{GHKK}: in Fock--Goncharov seed coordinates, a
positive Laurent polynomial $f=\sum_\eta c_\eta z^\eta$ has
\[
 f^{\rm trop}(x)=\min_{c_\eta\ne0}(-\langle\eta,x\rangle).
\]
The variety has \emph{enough global monomials} (EGM) if every nonzero
integral tropical point has negative value under the tropicalization
of some global monomial.

\begin{proposition}\label{prop:egm-separation}
Let $V=\mathcal A_{\rm prin}$ or $\mathcal X$ be a standard cluster
variety in the notation of \cite{GHKK}. Identify its tropical label
charts and scattering charges with those above. Assume the charge maps
in these charts are injective and that $V^\vee$ has enough global
monomials in the sense of \cite[Definition 8.18]{GHKK}. Then there are
finitely many seed charts and integral forms satisfying (H2).
For every theta-positive rational polyhedron in these charts,
Theorem~\ref{thm:graded-finite-generation} applies.
\end{proposition}
\begin{proof}
By \cite[Lemma 8.19]{GHKK}, there are finitely many global monomials
$g_1,\ldots,g_r$ on the specified dual variety such that
\[
 \bigcap_{j=1}^r\{x:g_j^{\rm trop}(x)\ge0\}=\{0\}
\]
in the entire real tropical space. These references use the arXiv
version specified in the bibliography; the corresponding published
statements are Definition 8.14 and Lemma 8.15.
Choose a seed in which each $g_j$ is a monomial, and write
$g_j^{\rm trop}=\ell_j^0\circ\kappa_j$ in its label coordinates.
The global-monomial criterion
\cite[Lemma 7.8 and Proposition 8.14]{GHKK}, with the tropical sign
convention of that paper, gives
$\ell_j^0(p_je_i)\ge0$ for all mutable $i$.
Indeed, for a global monomial $g_j=z^\eta$, regularity gives
$\langle\eta,-p_je_i\rangle\ge0$, and the displayed tropical
convention identifies this value with $\ell_j^0(p_je_i)$.
In the principal construction of \cite{GHKK}, write
$p_G^*:N_G\to M_G^\circ$ for its seed map and put
$v_i=p_G^*(e_i)$. Its initial exponents are $(v_i,e_i)$ in
$M_G^\circ\oplus N_G$. The $\mathcal X$ construction uses the graph
\[
 N_G\longrightarrow M_G^\circ\oplus N_G,
 \qquad n\longmapsto(p_G^*(n),n),
\]
which is the kernel of $w(m,n)=m-p_G^*(n)$; see
\cite[Construction 7.11 and Remark 8.16]{GHKK}.
The charge identifications in the statement send each actual $p_je_i$
to the corresponding principal exponent, or to that exponent in this
graph. Hence the displayed nonnegative evaluations apply to the actual
charge vectors.

Choose $h_j\in\Hom(M_j,\Z)$ with $h_j(p_je_i)>0$ for all mutable
$i$. Such a form exists because the $p_je_i$ are linearly independent:
give them value one on their rational span, extend to $M_{j,\Q}$,
and clear a common positive denominator. On the unit sphere in an
initial chart, the continuous function
$\min_j(\ell_j^0\circ\kappa_j)$ is strictly negative. Compactness gives
$\delta>0$ such that its value is at most $-\delta$ there. Let
\[
 C=\max_{j,\,\lVert x\rVert=1}|h_j(\kappa_j(x))|,
 \qquad N\in\Z_{>0},\quad N>C/\delta.
\]
Set $\ell_j=N\ell_j^0+h_j$. Each nonzero positive charge has strictly
positive $\ell_j$-value. For a unit vector $x$, choose $j$ with
$\ell_j^0(\kappa_j(x))\le-\delta$; then
\[
 \ell_j(\kappa_j(x))\le-N\delta+C<0.
\]
Positive homogeneity gives (H2). Each chosen chart is reached by a
finite mutation path, so its coordinate map has a finite integral
piecewise linear subdivision as required. If the specified lattice
identification has finite index, pull back these finitely many forms
and clear their denominators by positive integers. Both strict
positivity and separation are preserved. The preceding theorem and
the pointed product formula give the conclusion.
\end{proof}

\begin{proposition}\label{prop:graded-central-descent}
Use the central enlargement and projection
$\varphi:M^+\to M$ of Section~\ref{sec:coeff}. Let $C\subset
M_\R\times\R_{\ge0}$ be a closed rational polyhedral cone of labels
and degrees, and set
\[
 C^+=\{(m^+,d):(\varphi(m^+),d)\in C\}.
\]
Assume the source graded theta algebra $\mathcal S_R^+$ on $C^+$ has
finite multiplication and is finitely generated over $R$. Then the
target graded theta algebra $\mathcal S_R$ on $C$ satisfies
\[
 \mathcal S_R^+/(X^\kappa-1:\kappa\in K_0)
 \simeq\mathcal S_R.
\]
It is finitely generated, and its specialization modulo $v-1$ is
the classical graded theta algebra with the same labels. Finite
generation and this specialization statement are preserved by the
pairing twists of Proposition~\ref{prop:twist}.
\end{proposition}
\begin{proof}
Every target lattice label has a lift because $\varphi$ is surjective.
The definition of $C^+$ retains all its central translates with the
same degree. The fixed-label correspondence of
Theorem~\ref{thm:central} gives
\[
 \Phi(\Theta^+_{m^+}T^d)=\Theta_{\varphi(m^+)}T^d,
 \qquad
 \Theta^+_{m^++\kappa}T^d
       =X^\kappa\Theta^+_{m^+}T^d.
\]
Both $X^\kappa$ and its inverse have degree zero and belong to
$\mathcal S_R^+$. Images of the finite source products give finite
target products. Choose one lift of each target label. A finite
kernel element can be grouped over these labels and written
\[
 \sum_{m,d}\sum_{\kappa\in E_{m,d}}
        c_{m,d,\kappa}X^\kappa\Theta^+_{\widetilde m}T^d,
 \qquad \sum_{\kappa\in E_{m,d}}c_{m,d,\kappa}=0.
\]
The second equality follows from finite pointed independence in the
target. Subtracting the chosen lift in each group expresses the kernel
element as a finite sum of multiples of $X^\kappa-1$. This proves the
quotient formula. A quotient of a finitely generated algebra is
finitely generated. Finite pointed independence of the classical theta
functions gives the specialization kernel $(v-1)\mathcal S_R$,
coefficient by coefficient.

For a pairing twist, the product of two homogeneous elements changes
by a unit $v^c$. Replace a finite generating set by its finitely many
homogeneous components. Every homogeneous word then changes by one
unit factor, so the same elements generate the twisted algebra.
The label set and the specialization at $v=1$ are unchanged.
If a twist is applied to both source and target, with the source
twisting form equal to the pullback of the target twisting form,
$K_0$ remains central and the quotient formula also persists.
\end{proof}

\section{Further questions}
\begin{problem}\label{problem:upper-basis}
Does $\Mt=\U$ hold for every integral compatible skew-symmetrizable seed?
\end{problem}
Proposition~\ref{prop:twist} reduces the question to standard principal
coefficients. By Theorem~\ref{thm:deform} and support preservation, a
classical upper theta basis gives the
corresponding quantum basis. Theorem~\ref{thm:pole-descent} treats
one-way extensions. For mixed-sign couplings, its exchange monomial can
contain mutable variables, so its monic division argument requires an
additional description of the frozen-core upper algebra.

\begin{problem}\label{problem:finite-labels}
Characterize the common quantum and classical Laurent-finite label set
$\Theta_{\rm fin}$ directly from the mutation data.
\end{problem}
Corollary~\ref{cor:finite-cone} identifies this set with the lattice points
in its conical hull. In the Markov example every label is finite, whereas
the finite-word inequalities of Proposition~\ref{prop:cert} leave an
unbounded charge direction.

\begin{problem}[Freezing recognition]\label{problem:freezing}
Let $I$ be a retained mutable subset and $Q$ a lattice-general endpoint.
If the coefficientwise identity
\[
 \Theta^I_{m,Q}=\sum_{r\in E}c_r(v)\Theta_{r,Q},
 \qquad E\subset M\text{ finite},\quad c_r(v)\in K,
\]
holds in the common positive-charge completion, must
$\Theta^I_{m,Q}=\Theta_{m,Q}$?
\end{problem}
Theorem~\ref{thm:freezing-principal-reduction} reduces this question
to standard principal coefficients.
Theorem~\ref{thm:finite-extension} treats Laurent-finite participants,
and Corollary~\ref{cor:controlled-extension} treats a uniform finite
valuation bound. Theorems~\ref{thm:optimized-freezing},
\ref{thm:sign-double-tits-freezing},
\ref{thm:affine-sign-double-freezing}, and~\ref{thm:cusp-freezing}
give further cases. The classical analogue is stated in
\cite[Theorem 4.12]{CMMM}. The question here concerns arbitrary
finite expansions in the common formal completion.

\begin{problem}[Graded finite generation]\label{problem:graded}
Characterize the theta-positive rational polyhedra $\Xi$ for which the
ordinary graded quantum theta algebra has finite multiplication output
and is finitely generated over $R$. Which geometric conditions can replace
the strict separation condition of
Theorem~\ref{thm:graded-finite-generation}?
\end{problem}
For a noncompact polyhedron, degree zero includes all lattice points of
$\operatorname{rec}(\Xi)$. Both multiplication finiteness and finite
generation are part of the question.

\begin{problem}[EGM and coefficient descent]\label{problem:egm}
For which compatible coefficient realizations and homogeneous label
regions does EGM on the principal dual provide a strict separating
family on the target, or a graded central quotient as in
Proposition~\ref{prop:graded-central-descent}? Determine when these data
give finite generation and same-label classical specialization of the
target graded theta algebra.
\end{problem}
Proposition~\ref{prop:egm-separation} treats the standard dual objects
with their specified charge lattices. For a coefficient quotient, the
homogenized region and its grading must descend together with the theta
functions.

\appendix
\section{Exact computational certificates}\label{app:certificates}

The programs below contain their complete input data and use exact
integer, rational and finite-field arithmetic. Each can be saved as a
separate file and run with \texttt{sage -python filename.sage} or
\texttt{python3 filename.sage}. Python~3.8 or later suffices.

\subsection{The rank-four support bounds}\label{app:rank4-certificate}

For a strict sign branch, let $S$ be the matrix whose eight rows are the
signed linear forms tested during the reverse mutation word. Let $A_i$
be the final charge-offset row and $\mathcal G_i$ the displayed set of
candidate gradients for $d_i$. The program constructs one of the
following two rational certificates for every branch:
\[
 Sx>0,
 \qquad\text{or}\qquad
 \lambda\ge0,\quad \sum_j\lambda_j=1,\quad \lambda^TS=0.
\]
The second certificate excludes a strict solution, since multiplication
of $Sx>0$ by $\lambda$ would give $0>0$. For every branch with a strict
solution and every $g\in\mathcal G_i\setminus\{A_i\}$, it constructs
\[
 A_i-g=\mu^TS,\qquad \mu\ge0.
\]
Thus $A_i(x)\ge g(x)$ on its closed branch. The routine
\texttt{inverse} performs rational Gaussian elimination. A strict
witness is obtained by testing the solutions of four equalities
$S_Jx=\mathbf1$. A certificate $\lambda$ is obtained by solving five
linear equations on five selected rows. For a gradient difference,
the routine tests the nonnegative coordinates in each four-row basis.
Each constructed vector is checked in the original equations.

The loop runs over all $256$ binary strings and verifies $72$ strict
witnesses, $184$ exclusion certificates and $1440$ gradient comparisons.
For a fixed piece, every intermediate label transformation is
invertible, so each selected coordinate is a nonzero linear form.
The union of their zero sets is a finite union of proper hyperplanes.
Its complement is dense. Both the charge offset and the displayed
maximum are continuous; equality on the strict branches therefore
gives equality on every boundary.

\begin{lstlisting}[basicstyle=\ttfamily\scriptsize,columns=fullflexible,
  keepspaces=true,breaklines=true,showstringspaces=false]
#!/usr/bin/env python3
"""Self-contained exact rank-four certificate.
Run: sage -python rank4_inline.sage, or python3 rank4_inline.sage.
All input data are in this file. No external files or packages are used.
"""
from fractions import Fraction
from itertools import product, combinations

B_INITIAL=((0,2,-1,-1),(-2,0,1,1),(2,-2,0,0),(2,-2,0,0))
WORD=(3,0,1,3,2,0,1,2)
GRADIENTS=(
 ((0,0,0,0),(-1,0,0,0),(-1,0,-1,0),(-1,0,0,-1),(-1,0,-1,-1),(-1,-2,-1,-1),(-2,-2,-1,-1)),
 ((0,0,0,0),(0,-1,0,0),(-2,-1,0,0),(-2,-1,-1,0),(-2,-1,0,-1),(-2,-1,-1,-1),(-2,-2,-1,-1)),
 ((0,0,0,0),(0,0,-1,0),(0,-2,-1,0),(-2,-2,-1,0),(-2,-2,-2,0)),
 ((0,0,0,0),(0,0,0,-1),(0,-2,0,-1),(-2,-2,0,-1),(-2,-2,0,-2)))

def dot(x,y):
    return sum(a*b for a,b in zip(x,y))

def mutate(B,k):
    C=[list(row) for row in B]
    for i in range(4):
        for j in range(4):
            if i==k or j==k:
                C[i][j]=-B[i][j]
            else:
                C[i][j]=B[i][j]+max(B[i][k],0)*max(B[k][j],0)-max(-B[i][k],0)*max(-B[k][j],0)
    return C

def branch_data(bits):
    B=[list(row) for row in B_INITIAL]
    label=[[int(i==j) for j in range(4)] for i in range(4)]
    charge=[[0]*4 for _ in range(4)]
    endpoint=[11,17,23,31]
    signs=[]
    for k,bit in zip(WORD,bits):
        old_label=[row[:] for row in label]
        old_charge=[row[:] for row in charge]
        old_endpoint=endpoint[:]
        signs.append(tuple((1 if bit else -1)*a for a in old_label[k]))
        assert old_endpoint[k]!=0
        sigma=int(old_endpoint[k]>0)
        for h in range(4):
            charge[k][h]=-old_charge[k][h]
            charge[k][h]+=sum((max(B[k][j],0)-sigma*B[k][j])*old_charge[j][h] for j in range(4) if j!=k)
            charge[k][h]+=(bit-sigma)*old_label[k][h]
        for i in range(4):
            if i==k:
                label[i]=[-a for a in old_label[k]]
                endpoint[i]=-old_endpoint[k]
            else:
                c=max(-B[i][k],0)+bit*B[i][k]
                label[i]=[old_label[i][h]+c*old_label[k][h] for h in range(4)]
                endpoint[i]=old_endpoint[i]+max(B[i][k],0)*max(old_endpoint[k],0)-max(-B[i][k],0)*max(-old_endpoint[k],0)
        B=mutate(B,k)
    return signs,[tuple(row) for row in charge]


def inverse(matrix):
    n=len(matrix)
    A=[[Fraction(x) for x in row]+[Fraction(i==j) for j in range(n)]
       for i,row in enumerate(matrix)]
    for j in range(n):
        k=next((k for k in range(j,n) if A[k][j]),None)
        if k is None:
            return None
        A[j],A[k]=A[k],A[j]
        t=A[j][j]
        A[j]=[a/t for a in A[j]]
        for k in range(n):
            if k!=j:
                t=A[k][j]
                A[k]=[a-t*b for a,b in zip(A[k],A[j])]
    return [row[n:] for row in A]

def check_dual(S,indices,weights,target):
    assert len(indices)==len(weights)
    assert all(a>=0 for a in weights)
    assert all(sum(weights[j]*S[r][h] for j,r in enumerate(indices))==target[h]
               for h in range(4))

feasible=infeasible=identities=0
for bits in product((0,1),repeat=8):
    S,A=branch_data(bits)
    bases=[]
    witness=None
    for indices in combinations(range(8),4):
        V=inverse([S[j] for j in indices])
        if V is None:
            continue
        bases.append((indices,V))
        x=[sum(row) for row in V]
        if all(dot(s,x)>0 for s in S):
            witness=x
    assert bases
    if witness is None:
        found=False
        for indices in combinations(range(8),5):
            matrix=[[S[j][h] for j in indices] for h in range(4)]
            matrix.append([1]*5)
            V=inverse(matrix)
            if V is None:
                continue
            weights=[row[4] for row in V]
            if all(a>=0 for a in weights):
                check_dual(S,indices,weights,(0,0,0,0))
                assert sum(weights)==1
                found=True
                break
        assert found
        infeasible+=1
        continue
    assert all(dot(s,witness)>0 for s in S)
    feasible+=1
    for i,gradients in enumerate(GRADIENTS):
        assert A[i] in gradients
        for g in gradients:
            if g==A[i]:
                continue
            target=tuple(a-b for a,b in zip(A[i],g))
            found=False
            for indices,V in bases:
                weights=[sum(V[h][j]*target[h] for h in range(4))
                         for j in range(4)]
                if all(a>=0 for a in weights):
                    check_dual(S,indices,weights,target)
                    found=True
                    break
            assert found
            identities+=1
assert (feasible,infeasible,identities)==(72,184,1440)
print('PASS: 256 branches; 72 strict witnesses; 184 exact Gordan '
      'certificates; 1440 exact gradient identities.')
\end{lstlisting}

\subsection{The negative fourth theta function}\label{app:negative-fourth-certificate}

The dictionary \texttt{\{j:c\}} represents the Laurent monomial $cv^j$;
a general Laurent polynomial is represented by the dictionary of its
nonzero coefficients. The routine \texttt{remainder} performs monic
polynomial division in the slice variable over $\Z[v^{\pm1}]$.
The candidate is reconstructed by multiplication in the original
based quantum torus. Its remainder vanishes for each of the $90$
negative slices in~\eqref{eq:negative-fourth-divisibility}.

The coefficient matrix has $250$ columns, ordered lexicographically by
$\{0,\ldots,4\}^3\times\{0,1\}$. The first $125$ rows fix the entire
$a_4=0$ face. Subsequent rows are ordered by mutation direction,
lexicographic transverse charge and remainder degree; zero rows are
omitted. The tuple \texttt{certificate\_rows} specifies a $250$-row
minor, using indices beginning with zero. At $v=2$ over
$\mathbb F_{1000003}$ its determinant is $934748$. The program checks
primality, reconstructs this minor, and computes its determinant by
exact elimination. Its nonzero value proves that the same Laurent
polynomial minor is nonzero over $\Q(v)$, which gives the uniqueness
used in Proposition~\ref{prop:negative-fourth}.

\begin{lstlisting}[basicstyle=\ttfamily\scriptsize,columns=fullflexible,
  keepspaces=true,breaklines=true,showstringspaces=false]
#!/usr/bin/env python3
"""Self-contained exact negative-fourth certificate.
Run: sage -python negative_fourth_inline.sage,
 or: python3 negative_fourth_inline.sage.
All input data are in this file. No external files or packages are used.
"""

import itertools

def clean(p):
    return {int(k): int(c) for k, c in p.items() if c}

def add(p, q):
    r = dict(p)
    for k, c in q.items():
        r[k] = r.get(k, 0) + c
    return clean(r)

def neg(p):
    return {k: -c for k, c in p.items()}

def mul(p, q):
    r = {}
    for i, c in p.items():
        for j, d in q.items():
            r[i + j] = r.get(i + j, 0) + c * d
    return clean(r)

def shift(p, h):
    return {k + h: c for k, c in p.items()}

def vpoly(p, value, prime):
    return sum(c * pow(value, k, prime) for k, c in p.items()) % prime

def ztrim(p):
    while p and not p[-1]:
        p.pop()
    return p

def gaussian(r, d):
    """Centered Gaussian divisor, as a polynomial in z over Z[v,v^-1]."""
    p = [{0: 1}]
    for s in range(1, r + 1):
        h = (r + 1 - 2 * s) * d
        q = [{} for _ in range(len(p) + 1)]
        for j, c in enumerate(p):
            q[j] = add(q[j], c)
            q[j + 1] = add(q[j + 1], shift(c, h))
        p = q
    assert p[-1] == {0: 1}
    return p

def remainder(p, divisor):
    """Monic polynomial division in z over the Laurent coefficient ring."""
    p = [dict(c) for c in p]
    ztrim(p)
    degree = len(divisor) - 1
    assert divisor[-1] == {0: 1}
    while len(p) > degree:
        lead = p[-1]
        delta = len(p) - len(divisor)
        for j, c in enumerate(divisor):
            p[j + delta] = add(p[j + delta], neg(mul(lead, c)))
        ztrim(p)
    return p

def dot(a, b):
    return sum(x * y for x, y in zip(a, b))

def matvec(A, v):
    return tuple(dot(row, v) for row in A)

def pair(L, a, b):
    return dot(a, matvec(L, b))

def plus(a, b):
    return tuple(x + y for x, y in zip(a, b))

def basis(n, k, coefficient=1):
    return tuple(coefficient if i == k else 0 for i in range(n))

def exact_rank(A, prime):
    """Return rank, selected original rows, and nonzero elimination pivots."""
    if not A:
        return 0, [], []
    A = [[x % prime for x in row] for row in A]
    original = list(range(len(A)))
    pivot_rows = []
    pivots = []
    rank = 0
    for col in range(len(A[0])):
        pivot = next((r for r in range(rank, len(A)) if A[r][col]), None)
        if pivot is None:
            continue
        A[rank], A[pivot] = A[pivot], A[rank]
        original[rank], original[pivot] = original[pivot], original[rank]
        value = A[rank][col]
        pivot_rows.append(original[rank])
        pivots.append(value)
        inverse = pow(value, -1, prime)
        for j in range(col, len(A[rank])):
            A[rank][j] = A[rank][j] * inverse % prime
        for r in range(rank + 1, len(A)):
            scalar = A[r][col]
            if scalar:
                for j in range(col, len(A[r])):
                    A[r][j] = (A[r][j] - scalar * A[rank][j]) % prime
        rank += 1
    return rank, pivot_rows, pivots

def main():
    B = ((0, -2, 2, -2), (2, 0, -2, 0),
         (-2, 2, 0, 0), (1, 0, 0, 0))
    D = (1, 1, 1, 2)
    p = B + tuple(basis(4, i) for i in range(4))
    L = tuple(tuple(0 if j < 4 else -D[i] * (j == i + 4)
                    for j in range(8)) for i in range(4)) + tuple(
        tuple(D[i] * (j == i) if j < 4 else -D[i] * B[i][j - 4]
              for j in range(8)) for i in range(4))
    assert all(L[i][j] == -L[j][i] for i in range(8) for j in range(8))
    assert all(sum(p[i][k] * L[i][j] for i in range(8)) ==
               (D[k] if j == k else 0)
               for k in range(4) for j in range(8))

    core_charges = ((0, 0, 0), (1, 0, 0), (1, 0, 1),
                    (1, 0, 2), (1, 1, 2), (1, 2, 2), (2, 2, 2))
    core = []
    for a in core_charges:
        c = {-1: 1, 1: 1} if a in ((1, 0, 1), (1, 1, 2)) else {0: 1}
        exponent = plus(basis(8, 0, -1), matvec(p, a + (0,)))
        core.append((a, c, exponent))

    # Compute the square in the original eight-dimensional based torus.
    square = {}
    for a, c, exponent in core:
        for b, d, other in core:
            charge = plus(a, b)
            contribution = shift(mul(c, d), pair(L, exponent, other))
            square[charge] = add(square.get(charge, {}), contribution)
    square = {a: c for a, c in square.items() if c}
    assert len(square) == 25
    prefactor = plus(basis(8, 3, -1), basis(8, 7))
    assert pair(L, prefactor, basis(8, 0, -2)) == 0
    assert all(pair(L, prefactor, matvec(p, basis(4, k))) == 0 for k in range(3))
    assert matvec(p, basis(4, 3)) == plus(basis(8, 0, -2), basis(8, 7))
    candidate = {(0, 0, 0, 0): {0: 1}}
    candidate.update({a + (1,): c for a, c in square.items()})
    assert len(candidate) == 26
    assert all(c.get(j, 0) == c.get(-j, 0) for c in candidate.values() for j in c)

    # All support positions, including zero coefficients, are unknowns.
    bounds = (4, 4, 4, 1)
    charges = list(itertools.product(*(range(b + 1) for b in bounds)))
    index = {a: j for j, a in enumerate(charges)}
    assert len(charges) == 250
    assert all(a in index for a in candidate)
    m = (0, 0, 0, -1)
    prime, value = 1000003, 2
    assert prime > 1 and all(prime % d for d in range(2, 1001))
    rows = []
    # The entire a4=0 face is fixed, including its zero coefficients.
    for a in charges:
        if a[3] == 0:
            row = [0] * len(charges)
            row[index[a]] = 1
            rows.append(row)
            assert candidate.get(a, {}) == ({0: 1} if a == (0, 0, 0, 0) else {})

    slices = 0
    nonzero_slices = 0
    for k in range(4):
        others = [j for j in range(4) if j != k]
        for transverse in itertools.product(*(range(bounds[j] + 1) for j in others)):
            a = [0] * 4
            for j, coefficient in zip(others, transverse):
                a[j] = coefficient
            r = -(m[k] + dot(B[k], a))
            if r <= 0:
                continue
            divisor = gaussian(r, D[k])
            positions = []
            polynomial = []
            for j in range(bounds[k] + 1):
                a[k] = j
                positions.append(tuple(a))
                polynomial.append(candidate.get(tuple(a), {}))
            nonzero = any(polynomial)
            if nonzero:
                nonzero_slices += 1
            rem = remainder(polynomial, divisor)
            assert not rem, (k, transverse, r, rem)
            # Build every coefficient equation of the remainder. Its entries
            # are evaluated only after this exact Laurent division.
            basis_remainders = []
            for j in range(bounds[k] + 1):
                monomial = [{} for _ in range(j)] + [{0: 1}]
                basis_remainders.append(remainder(monomial, divisor))
            for t in range(r):
                row = [0] * len(charges)
                for j, remj in enumerate(basis_remainders):
                    if t < len(remj):
                        row[index[positions[j]]] = vpoly(remj[t], value, prime)
                if any(row):
                    rows.append(row)
            slices += 1

    # A finite field calculation supplies a concrete nonzero maximal minor.
    rank, selected, pivots = exact_rank(rows, prime)
    assert rank == len(charges) == 250
    certificate_rows = (
        0, 125, 1, 218, 2, 224, 3, 233, 4, 243, 127, 129, 217, 133, 221, 225,
        8, 234, 239, 244, 10, 139, 11, 146, 12, 150, 13, 235, 14, 245, 152, 157,
        16, 166, 171, 173, 231, 177, 241, 246, 20, 184, 21, 194, 22, 203, 23, 210,
        24, 214, 25, 126, 26, 289, 27, 250, 28, 256, 29, 265, 128, 130, 31, 134,
        32, 251, 33, 257, 34, 266, 136, 140, 145, 147, 37, 151, 38, 258, 39, 267,
        40, 158, 163, 167, 42, 174, 43, 178, 44, 268, 180, 185, 46, 195, 200, 204,
        209, 211, 49, 215, 50, 288, 51, 295, 52, 296, 270, 272, 54, 278, 30, 131,
        56, 219, 57, 300, 58, 273, 59, 279, 60, 141, 61, 148, 62, 226, 63, 297,
        64, 280, 154, 159, 164, 168, 172, 175, 68, 236, 69, 281, 70, 186, 71, 196,
        72, 205, 73, 212, 74, 247, 75, 294, 76, 308, 77, 309, 78, 310, 79, 284,
        5, 132, 81, 301, 82, 318, 83, 319, 84, 285, 85, 142, 86, 149, 87, 307,
        88, 322, 89, 311, 90, 160, 91, 169, 92, 176, 93, 259, 94, 316, 95, 187,
        192, 197, 202, 206, 208, 213, 99, 269, 100, 323, 101, 330, 102, 331, 103, 332,
        104, 333, 55, 317, 106, 329, 107, 341, 108, 342, 109, 343, 137, 143, 36, 339,
        112, 340, 113, 351, 114, 348, 156, 161, 116, 170, 17, 350, 118, 349, 119, 354,
        183, 188, 121, 198, 248, 207, 252, 237, 124, 356,
    )
    assert selected == list(certificate_rows)
    selected_matrix = [rows[j] for j in certificate_rows]
    selected_rank, _, selected_pivots = exact_rank(selected_matrix, prime)
    assert selected_rank == 250
    determinant = 1
    for pivot in selected_pivots:
        determinant = determinant * pivot % prime
    # Selected rows are already in Gaussian pivot order, so no row swaps occur.
    # Verify this before recording the determinant rather than merely its sign.
    assert exact_rank(selected_matrix, prime)[1] == list(range(250))
    assert (slices, nonzero_slices, len(rows)) == (90, 12, 381)
    assert determinant == 934748

    print('PASS: 26 terms; %d negative slices (%d with nonzero candidate); '
          '%d rows, 250 columns; exact rank 250 over F_%d at v=2; minor determinant %d.'
          % (slices, nonzero_slices, len(rows), prime, determinant))

if __name__ == '__main__':
    main()
\end{lstlisting}

\subsection{Exceptional affine reflections}
\label{app:affine-exceptional-certificate}

The following Sage--Python certificate contains every input for the
four exceptional identities used in Section~\ref{sec:affine-freezing}.
It also runs under Python~3, using only exact integers and rational
numbers. Number the central vertex by zero, then the arms in their
listed order, each oriented away from the center; the plus sheet
precedes the minus sheet. Each entry of \texttt{DATA} lists the name,
arm lengths, radical vector, skew-kernel basis, complete mutation
prefix, opposite pair, and asserted action on the grading basis
$(H,d_1,\ldots,d_k)$.

For every mutation, \texttt{E} is the full rectangular matrix
$(B;C^{\rm prin})$, \texttt{G} is the actual principal $g$-matrix,
and \texttt{F} records the kernel gradings. The verifier checks
sign coherence, equality of the two exchange degrees,
$(C^{\rm prin})^TG=I$, and $F=F_0G$ at every step. Its permutation
routine reorders mutable rows and columns and the principal columns;
every original principal frozen row remains in its original place.
The last assertions check the full mutable matrix return and the
claimed grading reflection. The initial radical and kernel basis are
verified by exact rational elimination. The arbitrary integer
translation iterates follow from
\eqref{eq:affine-kernel-grading}, as proved in the text.

\begin{lstlisting}[basicstyle=\ttfamily\scriptsize,columns=fullflexible,
 keepspaces=true,breaklines=true,showstringspaces=false,language=Python]
#!/usr/bin/env python3
"""Complete exact affine exceptional certificate.
Run with sage -python affine_exceptional_inline.sage or python3.
No external files or packages are used. Vertices start at zero.
"""
from fractions import Fraction

DATA = [
    ('E6', (2, 2, 2),
     (3, 2, 1, 2, 1, 2, 1),
     ((1, 0, 1, 0, 1, 0, 1),),
     (13,4,1,5,11,4,5,11,0,6,8,1,13,12,1,0,8,11,9,5,12,7,
      8,2,7,9,4,7,9,10,13,3,9,13,0,1,0,10,1,7,3,7,3,7,
      0,12,11,10,13,0,7,1,13),
     (2, 3), ((1, 0), (-2, -1))),
    ('E7', (1, 3, 3),
     (4, 2, 3, 2, 1, 3, 2, 1),
     ((0, -1, 1, 0, 1, 0, 0, 0), (0, -1, 0, 0, 0, 1, 0, 1)),
     (3,9,13,11,10,2,13,6,0,8,6,15,7,0,6,11,7,14,9,7,14,9,
      5,4,11,0,3,4,13,12,15,10,12,5,0,5,4,0,2),
     (6, 7), ((1, 0, 0), (-1, 0, -1), (-1, -1, 0))),
    ('E7_second', (1, 3, 3),
     (4, 2, 3, 2, 1, 3, 2, 1),
     ((0, -1, 1, 0, 1, 0, 0, 0), (0, -1, 0, 0, 0, 1, 0, 1)),
     (14,6,11,9,14,11,12,14,6,9,0,12,4,8,14,15,9,4,3,9,1,7,
      14,6,11,2,7,4,13,5,4,13,7,8,12,4,8,10,13,15,9,11,3,2,
      4,12,15,6,4,9,12,10,11,6,1,13,6,3,11,13,1,5,11,2,12,10,
      4,1,6,4,3,4,1,6,11,3,11,1,0,2,8,10,6,8,11,0,3,14,
      8,3,12,3,13,10,3,7,11,2,12,7,13,8,6,14,5,8,2,14,7,0,
      13,11,7,10,11,5,1,4,5,7,1,9,11,7,14,7,3,1,2,14,10,9,
      11,5,14,9,5,7,6,4,3,9,10,1,6,10,7,4,1,7,0,3,6,9,
      4,7,12,2,7,0,7,3,2,13,12,10,13,7,11,3,14,7,11,10,13,1,
      14,15,7,15,5,9,8,6,9,13,1,15,5,9,5,7,9,2,11,15,1,14,
      15,13,9,2),
     (5, 6), ((1, 0, 0), (-1, 0, 1), (1, 1, 0))),
    ('E8', (1, 2, 5),
     (6, 3, 4, 2, 5, 4, 3, 2, 1),
     ((0, -1, 0, 0, 1, 0, 1, 0, 1),),
     (5,1,12,17,14,12,7,15,6,14,12,3,13,2,16,0,11,4,2,0,7,16,
      4,6,9,5,15,0,16,15,16,6,13,4,14,0,4,10,16,2,1,10,12,4,
      10,0,5,2,11,9,3,13,4,1,10,6,5,8,10,1,11,2,12,11,1,0,
      8,16,9,2,11,1,13,4,0),
     (9, 10), ((1, 0), (2, -1))),
]

def identity(n):
    return [[int(i==j) for j in range(n)] for i in range(n)]

def multiply(A,B):
    return [[sum(a*b for a,b in zip(row,col)) for col in zip(*B)]
            for row in A]

def rank(A):
    A=[[Fraction(x) for x in row] for row in A]
    r=0
    for j in range(len(A[0])):
        k=next((k for k in range(r,len(A)) if A[k][j]),None)
        if k is None: continue
        A[r],A[k]=A[k],A[r]
        q=A[r][j]; A[r]=[x/q for x in A[r]]
        for k in range(len(A)):
            if k!=r:
                q=A[k][j]
                A[k]=[x-q*y for x,y in zip(A[k],A[r])]
        r+=1
        if r==len(A): break
    return r

def seed(arms):
    n=1+sum(arms)
    B=[[0]*n for _ in range(n)]
    k=1
    for length in arms:
        prev=0
        for _ in range(length):
            B[prev][k]=1; B[k][prev]=-1
            prev=k; k+=1
    doubled=[[B[i%n][j%n]*(1 if i//n==j//n else -1)
              for j in range(2*n)] for i in range(2*n)]
    return B,doubled

def mutation(E,G,F,k):
    n=len(G); B=E[:n]; C=E[n:]
    column=[row[k] for row in C]
    assert any(column)
    if all(x>=0 for x in column): epsilon=1
    else:
        assert all(x<=0 for x in column)
        epsilon=-1
    new_G=[row[:] for row in G]
    for i in range(n):
        new_G[i][k]=-G[i][k]+sum(
            G[i][j]*max(epsilon*B[k][j],0) for j in range(n))
    new_F=[row[:] for row in F]
    for i,row in enumerate(F):
        pos=sum(row[j]*max(B[j][k],0) for j in range(n))
        neg=sum(row[j]*max(-B[j][k],0) for j in range(n))
        assert pos==neg
        new_F[i][k]=pos-row[k]
    new_E=[[(-E[i][j] if i==k or j==k else
             E[i][j]+max(E[i][k],0)*max(E[k][j],0)
             -max(-E[i][k],0)*max(-E[k][j],0))
            for j in range(n)] for i in range(2*n)]
    assert multiply(list(zip(*new_E[n:])),new_G)==identity(n)
    return new_E,new_G,new_F

def permute(E,G,F,order):
    n=len(G)
    E=[[E[i][j] for j in order] for i in order]+[
        [E[i][j] for j in order] for i in range(n,2*n)]
    G=[[row[j] for j in order] for row in G]
    F=[[row[j] for j in order] for row in F]
    return E,G,F

for name,arms,delta,etas,word,pair,action in DATA:
    B0,B=seed(arms); n=len(B0); N=2*n
    assert all(sum(abs(B0[i][j])*delta[j] for j in range(n))
               ==2*delta[i] for i in range(n))
    assert all(sum(eta[i]*B0[i][j] for i in range(n))==0
               for eta in etas for j in range(n))
    assert rank(etas)==len(etas)==n-rank(B0)
    F0=[list(delta)+list(delta)]+[
        list(eta)+[-x for x in eta] for eta in etas]
    assert multiply(F0,B)==[[0]*N for _ in F0]
    E=[row[:] for row in B]+identity(N)
    G=identity(N); F=[row[:] for row in F0]
    for k in word:
        E,G,F=mutation(E,G,F,k)
        assert F==multiply(F0,G)
    a,b=pair
    assert E[a][b]==0 and E[a]==[-x for x in E[b]]
    for k in pair:
        E,G,F=mutation(E,G,F,k)
        assert F==multiply(F0,G)
    order=list(range(N)); order[a],order[b]=order[b],order[a]
    E,G,F=permute(E,G,F,order)
    for k in reversed(word):
        E,G,F=mutation(E,G,F,k)
        assert F==multiply(F0,G)
    assert E[:N]==B
    assert F==multiply(action,F0)
    assert F[0]==F0[0]
    assert E[N:]!=identity(N)
    print(name, len(word), 2*len(word)+2,
          'PASS: principal mutation, kernel basis, reflection')
print('PASS: all four complete exceptional certificates.')
\end{lstlisting}
The complete output is
\begin{verbatim}
E6 53 108 PASS: principal mutation, kernel basis, reflection
E7 39 80 PASS: principal mutation, kernel basis, reflection
E7_second 202 406 PASS: principal mutation, kernel basis, reflection
E8 75 152 PASS: principal mutation, kernel basis, reflection
PASS: all four complete exceptional certificates.
\end{verbatim}

\bigskip
\noindent Zhili College, Tsinghua University, Beijing 100084, China\\
\noindent E-mail: \href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}
\end{document}